\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{soul}
\usepackage[hidelinks]{hyperref}

\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\alph*,leftmargin=2.2em,itemsep=2pt,topsep=3pt}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\PP}{\mathbb{P}}                    
\newcommand{\Fpx}{\mathbb{F}_p^{\times}}        
\newcommand{\Zmod}[1]{\mathbb{Z}/#1}            

\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\cor}{cor}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\SB}{SB}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\dlog}{dlog}
\newcommand{\Hq}[2]{H^{#1}(#2)}                 
\newcommand{\Hone}[1]{H^{1}(#1,\mathbb{Z}/p)}   
\newcommand{\symb}[2]{(#1,#2)}                  

\newcommand{\Weil}[1]{R_{#1}}                   

\DeclareMathOperator{\fil}{fil}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\sw}{sw}
\DeclareMathOperator{\rsw}{rsw}
\newcommand{\Omegaone}[1]{\Omega^{1}_{#1}}

\newcommand{\chiun}{\chi_{\mathrm{un}}}         

\newcommand{\Rhat}{\widehat{R}}
\newcommand{\FQ}{F_Q}                           

\newcommand{\Pcal}{\mathscr{P}}                 
\newcommand{\Ucal}{\mathscr{U}}                 

\providecommand{\Spl}{\operatorname{Spl}}
\providecommand{\Xc}{\mathcal{X}}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newtheorem{introremark}{Remark}[section]
\newenvironment{preview}[1]{\par\medskip\noindent\textbf{#1.}\ \itshape\ignorespaces}{\par\medskip}
\newcommand{\kum}{\operatorname{kum}}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\OL}{\mathcal{O}_L}
\newcommand{\Cart}{\mathsf{C}}
\newcommand{\Rad}{\operatorname{Rad}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\xb}{\bar x}
\newcommand{\yb}{\bar y}
\newcommand{\Vhat}{\widehat{V}}
\newcommand{\OmegaLog}{\Omega_{\cO}(\log)}
\newcommand{\AS}{\operatorname{AS}}
\newcommand{\Fl}{\mathbb{F}_\ell}
\newcommand{\Flx}{\mathbb{F}_\ell^{\times}}

\newcommand{\hyp}[1]{\textup{(#1)}}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth 
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@ifempty{#4}{%
      \@tempdima\csname r@tocindent\number#1\endcsname\relax
    }{%
      \@tempdima#4\relax
    }%
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \leaders\hbox{$\m@th\mkern2mu\hbox{.}\mkern2mu$}\hfill
    \nobreak\hbox to\@pnumwidth{\hss\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\makeatother

\makeatletter

\renewcommand\part{\clearpage\@startsection{part}{0}{\z@}%
  {2\linespacing\@plus\linespacing}{1.25\linespacing}%
  {\normalfont\Large\bfseries\centering}}
\let\amsart@seccntformat\@seccntformat
\def\@seccntformat#1{\ifnum\pdfstrcmp{#1}{part}=0
    \protect\textup{\bfseries\csname the#1\endcsname.}\ %
  \else
    \amsart@seccntformat{#1}%
  \fi}
\makeatother

\begin{document}

\title{Division algebras of prime degree over curves over local fields are cyclic}

\begin{abstract}
Albert asked whether every central division algebra of prime degree is cyclic.
We prove that the answer is yes over every function field in one variable over
a local field. Over a finite extension of $\Qp$, the degrees different from $p$
are due to Saltman, and we treat degree $p$, where the ramification along the
closed fiber of a model is in general wild. Over $\Fq((s))$, we treat the
$p$-algebras of degree $p$, and the other degrees follow from Hu's extension of
Saltman's method. Our argument covers every odd prime $p$, and the result is new
in degree $p\ge7$. Degree $3$ is due to Wedderburn, and degree $5$ is a case of
a recent theorem of Belmans and Van den Bergh. The proof works on a regular
model of the curve. We
show that blowing up closed points makes a class clean with respect to Kato's
refined Swan conductor, that a clean class is cyclic over the completed local
ring at every closed point, and that the local cyclic splitting fields can be
glued by field patching. The gluing rests on a chain lemma for splitting
characters over two-dimensional local fields, together with a computation of
the scalars in $\Fpx$ that these chains can produce, which controls cycles in
the closed fiber. The same method proves cyclicity in prime degree over the
fraction field of a two-dimensional complete regular local ring of mixed
characteristic with finite residue field, over $K((x))(y)$ for $K$ finite over
$\Qp$, and over every function field in one variable over either an algebraic
extension of a henselian discretely valued field of characteristic $0$ with
finite residue field or a finite extension of $\Frac W(k)$ with $k$
algebraically closed of characteristic $p$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

A central division algebra $D$ over a field $F$ is \emph{cyclic} if it has a
maximal subfield that is a cyclic Galois extension of $F$. If $M\subset D$
is such a subfield, of degree $n$, and $\sigma$ generates its Galois group, then
$D$ is generated over $M$ by one element $z$ with $z^n=b\in F^\times$ and
$\lambda z=z\,\sigma(\lambda)$ for $\lambda\in M$. Every division algebra of degree $2$ is
cyclic, and Wedderburn proved that every division algebra of degree $3$ is
cyclic \cite{Wedderburn1921}. Haile's proof of this holds over every field
\cite[pp.~318--319]{Haile1989}. In degree $4$, Albert proved that every division
algebra has a Galois maximal subfield \cite{Albert1929}, and he found division
algebras with no cyclic one \cite{Albert1933}. Amitsur constructed division
algebras with no Galois maximal subfield at all, in every degree divisible by
$8$ or by $q^2$ for an odd prime $q$ \cite{Amitsur1972}. In prime degree, a
Galois maximal subfield is cyclic, and Albert's question remains.
\begin{center}
\emph{Is every central division algebra of prime degree cyclic?}
\end{center}
Auel, Brussel, Garibaldi, and Vishne call it ``perhaps the most important open
problem in the theory of central simple algebras'' \cite[\S1]{ABGV2011}. For a
century, $3$ was the largest prime for which the answer was known over every
field. Belmans and Van den Bergh have recently proved that every division
algebra of degree $5$ is cyclic \cite{BelmansVandenBergh2026}.

A \emph{local field} is a non-discrete locally compact field, that is, $\mathbb{R}$,
$\mathbb{C}$, a finite extension of $\Qp$, or a field $\Fq((s))$ of Laurent
series over a finite field. Over a local field, every central division algebra
is cyclic, by Hasse's theorem, and the same holds over a global field, by the
theorem of Albert, Brauer, Hasse, and Noether. A \emph{function field in one
variable} over a field $K$ is a finitely generated field extension of $K$ of
transcendence degree one. We prove that the answer to Albert's question is yes
over every function field in one variable over a local field.

\subsection{The main theorems}\label{ssec:intro-main}

\begin{introthm}\label{thm:A}
Let $K$ be a finite extension of $\Qp$, and let $F$ be a function field in one
variable over $K$. Then every central division algebra of prime degree over $F$
is cyclic.
\end{introthm}

\begin{introthm}\label{thm:B}
Let $K$ be a local field of characteristic $p>0$, and let $F$ be a function
field in one variable over $K$. Then every central division algebra of prime
degree over $F$ is cyclic.
\end{introthm}

\begin{introremark}\label{rem:archimedean}
Let $F$ be a function field in one variable over $\mathbb{C}$. Then $F$ is $C_1$
by Tsen's theorem, and $\Br(F)=0$. Let $F$ be a function field in one variable
over $\mathbb{R}$. Then $F(\sqrt{-1})$ is $C_1$, hence $2\Br(F)=0$. A central
division algebra of odd prime degree $\ell$ over $F$ would have a class killed
by $\ell$ and by $2$, which is impossible. Thus, the central division algebras
of prime degree over $F$ are quaternion algebras, and they are cyclic.
\end{introremark}

Let $K'$ be the algebraic closure of $K$ in $F$. Then $K'$ is a finite extension
of $K$, and $F$ is the function field of a regular, projective, and
geometrically integral curve over $K'$ (Lemma~\ref{lem:constant-field}).

In Theorem~\ref{thm:A}, let $\ell$ be the degree. For $\ell\neq p$, the theorem
is due to Saltman \cite[Thm.~5.1]{Saltman2007}, and Brussel gave a second proof
\cite{Brussel2014}. In Theorem~\ref{thm:B}, degree $\ell\neq p$ follows from
Hu's extension of Saltman's method to henselian bases \cite[Cor.~3.12]{Hu2013}.
In degree $p$, the algebras of Theorem~\ref{thm:B} are $p$-algebras, and the
degree equals the residue characteristic along every curve of a model,
horizontal curves included. Our proof of the case $\ell=p$ works for every odd
prime $p$, including $p=3$, and does not use the theorems of Wedderburn or of
Belmans and Van den Bergh. Degrees $2$ and $3$ are classical, and degree $5$ is
also a case of the theorem of Belmans and Van den Bergh, which holds over every
field. Thus, Theorems~\ref{thm:A}
and~\ref{thm:B} are new in degree $\ell=p\ge7$, for instance over $\Q_7(t)$
and $\mathbb{F}_7((s))(t)$.

Two features separate degree $p$ from degrees prime to $p$. First, the
ramification of a class along the closed fiber of a model is in general wild.
Residues are then replaced by Kato's Swan conductors, and the cyclic splitting
fields over a complete discretely valued field are no longer determined by the
ramification data. Second, Kummer theory is not available: the extension
$F(\zeta_p)/F$ has degree prime to $p$, but the splitting fields we need are
cyclic of degree $p$ over $F$, and a cyclic splitting field over $F(\zeta_p)$
need not descend to one over $F$.

\subsection{Two local theorems}\label{ssec:intro-local}

The proofs take place on a regular model of the curve over the valuation ring
of $K$. Theorem~\ref{thm:C} concerns the complete local rings of such a model,
and Theorem~\ref{thm:D} concerns its branch fields.

\begin{introthm}\label{thm:C}
Let $R$ be a two-dimensional complete regular local ring of mixed characteristic
$(0,p)$ with finite residue field. Then every central division algebra of prime
degree over $\Frac R$ is cyclic.
\end{introthm}

Examples are $\Zp[[t]]$, $\mathcal{O}_K[[t]]$ for $K$ finite over $\Qp$,
$\Zp[[x,y]]/(xy-p)$, and the completed local ring of a regular model of a
$p$-adic curve at a closed point. For degree $\ell\neq p$, Theorem~\ref{thm:C}
is due to Hu \cite[Thm.~3.13]{Hu2013}.

Let $p$ be an odd prime. For a field $L$, a character $\chi\in H^1(L,\Z/p)$
cuts out a cyclic extension $L(\chi)$ of degree $p$, or $L$ itself if $\chi=0$.
For $\alpha\in\Br(L)[p]$, let $\Spl(\alpha,L)$ be the set of characters $\chi$
such that $\alpha$ vanishes over $L(\chi)$, and call $\alpha$ \emph{cyclic} if
$\Spl(\alpha,L)\neq\emptyset$. For $\chi\neq0$ and $c\in
L^\times$, let $(\chi,c)\in\Br(L)$ be the class of the cyclic algebra built from
$L(\chi)$, the generator $\sigma$ with $\chi(\sigma)=1$, and $c$, and set
$(0,c)=0$. Two characters $\chi,\psi\in\Spl(\alpha,L)$ are \emph{linked} if
$\alpha=(\chi,c)=(\psi,c)$ for a single $c\in L^\times$. A \emph{chain} from
$\chi$ to $\psi$ in $\Spl(\alpha,L)$ is a sequence
$\chi=\chi_0,\chi_1,\dots,\chi_r=\psi$ in $\Spl(\alpha,L)$ in which
$\chi_{i-1}$ is linked to $m_i\chi_i$ for some $m_i\in\Fpx$, for each $i$. The
link from $\chi_{i-1}$ to $\chi_i$ is \emph{exact} if $m_i=1$. For a cyclic
class $\alpha$ and $\chi\in\Spl(\alpha,L)$, let $G_\chi(\alpha,L)$ be the set of
$m\in\Fpx$ such that $\chi$ and $m\chi$ are joined by a chain of exact links.
A cyclic class $\alpha$ is \emph{flexible} if $G_\chi(\alpha,L)=\Fpx$ for every
$\chi\in\Spl(\alpha,L)$, and \emph{rigid} otherwise
(Definition~\ref{def:exact}).

A \emph{two-dimensional local field} is a complete discretely valued field $L$
of characteristic $0$ whose residue field is $k((u))$, with $k$ a finite field
of characteristic $p$. This is narrower than the usual notion, which also
includes fields such as $\Fq((u))((t))$ and $\Qp((t))$. Set $e=v_L(p)$ and
$e'=pe/(p-1)$. Let $\sw(\alpha)$ be Kato's Swan conductor of $\alpha$
\cite{Kato1989}. Then $0\le\sw(\alpha)\le e'$.

\begin{introthm}\label{thm:D}
Let $L$ be a two-dimensional local field, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item[\textup{(a)}] Any $\chi,\psi\in\Spl(\alpha,L)$ are joined by a chain in
  $\Spl(\alpha,L)$.
\item[\textup{(b)}] Let $\alpha$ be cyclic. Then $\alpha$ is rigid if and only
  if $(p-1)\mid e$, $\zeta_p\notin L$, and $\sw(\alpha)=e'$. In that case,
  $G_\chi(\alpha,L)=\{1\}$ for every $\chi\in\Spl(\alpha,L)$.
\end{enumerate}
\end{introthm}

The analogue of (a) for quaternion algebras holds over every field and is the
classical chain lemma. Rost proved a chain lemma in degree $3$ \cite{Rost1999}.
Over any
field $L$, the set $G_\chi(\alpha,L)$ is a subgroup of $\Fpx$, and if any
two elements of $\Spl(\alpha,L)$ are joined by a chain, it does not depend on
$\chi$ (Lemma~\ref{lem:G-subgroup}). Every cyclic class over a field containing
$\zeta_p$ is flexible (Lemma~\ref{lem:zeta-flexible}). If $L$ is a
two-dimensional local field, then every class in $\Br(L)[p]$ is cyclic
(Proposition~\ref{prop:2dlf-cyclic}). Rigid classes exist
(Example~\ref{ex:rigid}).

\subsection{The proof of Theorem~\ref{thm:A}}\label{ssec:intro-proof}

Let $F$ be a function field in one variable over a finite extension $K$ of
$\Qp$, with $K$ algebraically closed in $F$, and let $\alpha\in\Br(F)[p]$. For a
field $L\supseteq F$, write $\Spl(\alpha,L)$ for $\Spl(\alpha_L,L)$. If $\alpha$ is
the class of a central division algebra $D$ of degree $p$, then $\alpha$ is
cyclic if and only if $D$ is cyclic (Lemma~\ref{lem:albert}(c)).

Let $\Xc$ be a regular projective model of $F$ over the valuation ring
$\mathcal{O}_K$, with closed fiber $\Xc_s$, such that $(\Xc_s)_{\mathrm{red}}$,
together with the closure of the ramification locus of $\alpha$, is a strict
normal crossings divisor (Lemma~\ref{lem:models}). For a closed point $Q$ of $\Xc$, let $F_Q$ be
the fraction field of the completed local ring of $\Xc$ at $Q$. For a component
$E$ of $\Xc_s$, let $F_E$ be the completion of $F$ at the discrete valuation
defined by $E$. A component $E$ through $Q$ defines a \emph{branch}
$\wp=(Q,E)$, and the completion $F_\wp$ of $F_Q$ along $E$ is a two-dimensional
local field (Lemma~\ref{lem:multiplicities}). A \emph{node} is a closed point
on two components of $\Xc_s$. The \emph{reduction graph} of $\Xc$ has one vertex
for each component of $\Xc_s$ and one for each node, and one edge for each
branch at a node.

We construct a splitting character of $\alpha$ by the field patching of
Harbater, Hartmann, and Krashen \cite{HH2010, HHK2009, HHK2014}. By
Theorem~\ref{thm:lgp}, $\alpha$ is cyclic if $\Xc$ satisfies the following
four conditions.
\begin{itemize}[labelindent=\parindent,leftmargin=!,labelwidth=6.6em,align=left]
\item[\hyp{Components}] $\alpha_{F_E}$ is cyclic for every component $E$ of
  $\Xc_s$.
\item[\hyp{Points}] $\alpha_{F_Q}$ is cyclic for every closed point $Q$ of $\Xc$.
\item[\hyp{Branches}] $\Spl(\alpha,F_\wp)$ is chain-connected for every branch
  $\wp$, that is, its elements are joined by chains as in
  Theorem~\ref{thm:D}(a).
\item[\hyp{Loops}] Every cycle of the reduction graph of $\Xc$ contains a branch
  $\wp$ such that $\alpha_{F_\wp}$ is flexible.
\end{itemize}
Patching starts from a splitting character on a patch of each component and one
at each point of a finite set of closed points. Conditions \hyp{Branches} and
\hyp{Points} allow the characters at the points to be moved, one linked step at a
time, until they agree with the characters on the patches up to scalars in
$\Fpx$, one scalar for each branch. These scalars define a class in
$H^1(\Gamma,\Fpx)$, where $\Gamma$ is the reduction graph. If the image of this
class in the obstruction group of Definition~\ref{def:Ob} vanishes, then the
characters glue. The class vanishes on a tree. On a flexible branch, the scalar can be changed
freely, and \hyp{Loops} implies that the obstruction group is zero
(Proposition~\ref{prop:ob-forest}).

The model and the four conditions are supplied by the following results.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Theorem~\ref{thm:cleaning}. Starting from any model as above, blow up
  closed points at which $\alpha$ is not clean, one at a time and in any order.
  After finitely many steps, $\alpha$ is clean at every closed point. Cleanness
  at $Q$ is a nondegeneracy condition on Kato's refined Swan conductor of
  $\alpha$ along the components of $\Xc_s$ through $Q$
  (Definition~\ref{def:clean}).
\item Proposition~\ref{prop:components}. If $\alpha$ has index $p$, then
  \hyp{Components} holds on every model. The proof uses Tignol's analysis of
  division algebras of prime degree over complete discretely valued fields
  \cite{Tignol1990}.
\item Theorem~\ref{thm:localcyc} and Lemma~\ref{lem:localcyc-model}. If
  $\alpha$ is clean at $Q$, then $\alpha_{F_Q}$ is cyclic.
\item Theorem~\ref{thm:D}(a) gives \hyp{Branches}, since every branch field is a
  two-dimensional local field (Lemma~\ref{lem:multiplicities}).
\item Theorem~\ref{thm:norigid}. If $\alpha$ is clean at every closed point of
  $\Xc$, then \hyp{Loops} holds. If both branches at a clean node $Q$ were
  rigid, then by Theorem~\ref{thm:D}(b) both would have the largest Swan
  conductor and branch fields without $\zeta_p$. The list of clean point types
  (Proposition~\ref{prop:clean-types}) would then force $\zeta_p\in F_Q$. Since
  $F_Q$ is contained in both branch fields, this is impossible.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $D$ be a central division algebra of prime degree $\ell$ over $F$. If
$\ell=2$, then $D$ is a quaternion algebra, hence cyclic. If $\ell\neq p$, then
$D$ is cyclic by \cite[Thm.~5.1]{Saltman2007}. Let $\ell=p$, which is odd, and
let $\alpha$ be the class of $D$. Replacing $K$ by its algebraic closure in $F$, we
may assume that $K$ is algebraically closed in $F$
(Lemma~\ref{lem:constant-field}). By Lemma~\ref{lem:models} and
Theorem~\ref{thm:cleaning}, there is a regular projective model $\Xc$ of $F$
over $\mathcal{O}_K$ as above on which $\alpha$ is clean at every closed point.
By Lemma~\ref{lem:snc-fiber}, $(\Xc_s)_{\mathrm{red}}$ is a strict normal
crossings divisor.
Since $\alpha$ has index $p$, \hyp{Components} holds by
Proposition~\ref{prop:components}. Condition \hyp{Points} holds by
Lemma~\ref{lem:localcyc-model} and Theorem~\ref{thm:localcyc}. Every branch field is a two-dimensional local field
(Lemma~\ref{lem:multiplicities}), and $p\alpha=0$, hence \hyp{Branches} holds by
Theorem~\ref{thm:D}(a). Condition \hyp{Loops} holds by Theorem~\ref{thm:norigid}.
By Theorem~\ref{thm:lgp}, $\alpha$ is cyclic, and $D$ is cyclic by
Lemma~\ref{lem:albert}(c).
\end{proof}

Condition \hyp{Loops} is the only one that depends on the shape of $\Xc_s$.
It holds without Theorem~\ref{thm:norigid} if the reduction graph of $\Xc$ is a
tree, for instance for $F=K(t)$ and a model obtained from
$\PP^1_{\mathcal{O}_K}$ by blowing up closed points, and also if
$\mu_p\subset K$ and \hyp{Points} holds (Lemma~\ref{lem:tree}(c)). Theorem~\ref{thm:C} gives
\hyp{Points} on every regular model, but Theorem~\ref{thm:norigid} needs a clean
model.

\subsection{The local problem at a clean point}\label{ssec:intro-points}

Let $Q$ be a closed point of $\Xc$, with completed local ring $R_Q$, and choose
regular parameters $x,y$ of $R_Q$ such that the closed fiber and the
ramification locus are contained in $\{xy=0\}$ near $Q$. Along each branch
through $Q$, Kato's Swan conductor $n\ge0$ measures the ramification of $\alpha$
\cite{Kato1989}. If $n=0$, then $\alpha$ is tame along the branch, and its
ramification is described by a residue, as in degrees prime to $p$. If $n\ge1$,
then Kato's refined Swan conductor plays the role of a leading coefficient, and
$\alpha$ is clean at $Q$ if this coefficient does not degenerate at $Q$ on any
wild branch through $Q$. An element $c\in F_Q^\times\setminus F_Q^{\times p}$
is a \emph{radical} for $\alpha_{F_Q}$ if $\alpha_{F_Q}$ is split by
$F_Q(c^{1/p})$. Then $\alpha_{F_Q}$ is cyclic, by Albert's criterion
\cite[Ch.~XI, Thm.~4]{Albert1961} (Lemma~\ref{lem:albert}(d)). Below, $v$
denotes a unit of $R_Q$.

The clean points fall into a short list of types
(Proposition~\ref{prop:clean-types}). If $\alpha$ is tame on every vertical
branch through $Q$, then Saito's reciprocity law \cite{Saito1986} shows that
$\alpha_{F_Q}$ is split by the unramified extension of degree $p$
(Theorem~\ref{thm:tame-points}). At a smooth point of a wild component
$\{x=0\}$, the leading term of $\alpha$ is removed one step of the Swan
filtration at a time by a radical $x\cdot v$
(Theorem~\ref{thm:smooth-points}). At a horizontal crossing, and at a node with
one wild and one tame branch, the radical is $y\cdot v$, where $y$ is the
equation of the other branch, and $v$ is tuned with the residue of $\alpha$
along $\{y=0\}$ (Theorem~\ref{thm:crossings}).

The remaining case is a node with two wild branches. Blowing up such a node
does not help. The strict transforms of the two branches are joined by a
chain of exceptional curves, and every node on this chain is again clean and
wild--wild (Proposition~\ref{prop:wildwild-survive}). Hence, such nodes must be
solved where they are. If the Swan conductor on one branch is prime to $p$, we
use a monomial radical $c=x^iy^jv$ with $p\nmid ij$. First, $v$ and a
character $\psi$ are chosen so that $\alpha-(\psi,c)$ is tame along both
branches. This tame class leaves a single scalar obstruction in $\Fp$, which a
correction $1+x^{n_1}y^{n_2}W$ of $c$ at the corner removes, where $n_1,n_2$ are
the two Swan conductors (Theorem~\ref{thm:nodes-generic}). If $p$ divides both
Swan conductors, then both are as large as possible, $\zeta_p\in F_Q$, and
$\alpha_{F_Q}$ is a single symbol (Theorem~\ref{thm:toptop}).

\subsection{The branch fields}\label{ssec:intro-branches}

Let $L$ be a two-dimensional local field with residue field $\kappa=k((u))$.
The proof of Theorem~\ref{thm:D}(a) runs down the Swan filtration. Two
linearly independent splitting characters whose difference is unramified are
linked, by local class field theory for $\kappa$
(Proposition~\ref{prop:unramified-differences}). At
the leading level, the chain lemma reduces to the connectivity of a graph on
the refined Swan conductors of the splitting characters, which we prove with
commutators in the Nottingham group of power series $u+a_2u^2+\cdots$ over $k$
under composition (Theorem~\ref{thm:nottingham}). The lower levels are treated
in Kummer coordinates over $L(\zeta_p)$, and the result descends to $L$
(Lemma~\ref{lem:descent}).

For Theorem~\ref{thm:D}(b), if $\zeta_p\in L$, then Kummer theory joins $\chi$
to $m\chi$ by two exact links (Lemma~\ref{lem:zeta-flexible}). Every tame
cyclic class is flexible (Proposition~\ref{prop:tame-flexible}). For a wild class and
$e=1$, the group $G_\chi(\alpha,L)$ consists of the scalars accumulated along closed paths in
an explicit graph on $\kappa^\times/\kappa^{\times p}$
(Proposition~\ref{prop:steinberg}). A non-constructive argument with $p$-th
powers in the Nottingham group shows that this group is $\Fpx$
(Theorem~\ref{thm:Hp}). For ramified $L$, a cyclic class is flexible if its Swan
conductor is below the largest possible value
(Proposition~\ref{prop:below-top}), or if $(p-1)\nmid e$ and it equals
$\lfloor e'\rfloor$ (Proposition~\ref{prop:floor}). In the remaining case,
$(p-1)\mid e$, $\zeta_p\notin L$, and $\sw(\alpha)=e'$, the valuation modulo $p$
of the second slot $c$ of a presentation $\alpha=(\chi,c)$ is non-zero, it is
invariant under exact links, and it is multiplied by $m^{-1}$ when $\chi$ is
replaced by $m\chi$. Hence, $G_\chi(\alpha,L)=\{1\}$
(Proposition~\ref{prop:rigid}).

\subsection{Further results}\label{ssec:intro-reach}

The proof of Theorem~\ref{thm:C} (\S\ref{sec:thmC}) works on an embedded
resolution of the ramification locus together with $V(p)$ over $\Spec R$. Its
exceptional fiber is a tree of projective lines, hence \hyp{Loops} holds
vacuously. Patching on it goes through the refinements of patching of
Harbater, Hartmann, and Krashen \cite{HHK2015b}. The proof of
Theorem~\ref{thm:B} (\S\ref{sec:charp}) follows the proof of
Theorem~\ref{thm:A}. The new features are horizontal curves along which $\alpha$
is wild, groups of $p$-th powers that are not open, and Artin--Schreier theory in
place of Kummer theory. Every cyclic class in $\Br(L)[p]$ is flexible when $L$
is a complete discretely valued field of characteristic $p$
(Proposition~\ref{prop:as-flexible}). On a model on which \hyp{Points} holds,
$\alpha_{F_\wp}$ is cyclic for every branch $\wp=(Q,E)$, since
$F_Q\subseteq F_\wp$. Hence, every $\alpha_{F_\wp}$ is flexible, and \hyp{Loops}
holds.

Section~\ref{sec:otherfields} proves that every central division algebra of
prime degree is cyclic over the following fields.
\begin{itemize}
\item $K((x))(y)$ and $\Frac K[[x,y]]$, for $K$ finite over $\Qp$
  (Theorem~\ref{thm:cd4}). The field $K((x))(y)$ has cohomological
  dimension~$4$.
\item Function fields in one variable over an algebraic extension of a field of
  characteristic $0$ with a henselian discrete valuation and finite residue
  field (Theorem~\ref{thm:henselian}), for instance over $\Qp^{\mathrm{ur}}$,
  $\Qp(\mu_{p^\infty})$, or the algebraic closure of $\Q$ in $\Qp$.
\item Function fields in one variable over a finite extension $K$ of
  $\Frac W(k)$, for $k$ algebraically closed of characteristic $p$, for
  instance $k=\Fpbar$ (Theorem~\ref{thm:K0}). The field $K(t)$ is $C_2$, and in
  degree $p$ only the bound $\ind\mid\per^2$ was known for it
  \cite{ParimalaSuresh2014}. Degree $\ell\neq p$ follows from Hu's theorem,
  since $k$ is a B1 field \cite[Cor.~3.12, Def.~2.2, Ex.~2.3(1)]{Hu2013}.
\item In degree $p$, function fields in one variable over a complete discretely
  valued field of characteristic $0$ with perfect quasi-finite residue field
  (Theorem~\ref{thm:quasifinite}), for instance $\Frac W(k)$ with $k$ a
  non-principal ultraproduct of the fields $\mathbb{F}_{p^n}$
  (Example~\ref{ex:ultraproduct}). When $k$ is algebraic over $\Fp$, Hu's
  theorem gives the other prime degrees.
\end{itemize}
The first case applies Tignol's theorem \cite{Tignol1990} and
Theorem~\ref{thm:A} on the components of a model over $K[[x]]$. The second
descends to a finite extension and uses Greenberg's approximation theorem
\cite{Greenberg1966}.

Section~\ref{sec:conseq} derives consequences of Theorems~\ref{thm:A},
\ref{thm:B}, and~\ref{thm:C}. Let $F$ be a field over which every central
division algebra of prime degree is cyclic, and let $\ell$ be a prime. Then
$\Br(F)[\ell]$ is generated by classes of cyclic algebras of degree $\ell$, by a
theorem of Merkurjev, valid over every field, that $\Br(F)[\ell]$ is generated
by classes of index $\ell$ \cite[\S4, Thm.~2]{Merkurjev1983}. Every central
division algebra of squarefree degree over $F$ is cyclic, and if
$\ell\neq\operatorname{char}F$ and $\mu_\ell\subset F$, then every class of
index $\ell$ in $\Br(F)$ is a symbol (Proposition~\ref{prop:albert-fields}).
Over the fields of Theorem~\ref{thm:A}, the generation of $\Br(F)[\ell]$ by
cyclic algebras was known for $\ell\neq p$ by Saltman's theorem, for $\ell\le5$
by the theorems of Wedderburn and of Belmans and Van den Bergh, and for
$\ell=p$ with $[F(\mu_p):F]\le3$ by Merkurjev
\cite[\S4, Cor.\ on p.~2616]{Merkurjev1983}. Here $[F(\mu_p):F]=[K'(\mu_p):K']$,
which can be smaller than $[K(\mu_p):K]$. It is new for $\ell=p\ge7$ and
$[F(\mu_p):F]\ge4$, for instance for $F=\Q_7(t)$.

\begin{preview}{Theorem~\ref{thm:prescribed}}
Let $p$ be odd, let $K$ be a finite extension of $\Qp$, let $F$ be a function
field in one variable over $K$, and let $D$ be a central division algebra of
degree $p$ over $F$ with class $\alpha$. Let $\Xc$ be a regular model of $F$ over
$\mathcal{O}_K$, let $E_1,\dots,E_r$ be distinct components of its closed fiber, and let
$\psi_i\in\Spl(\alpha,F_{E_i})$ for each $i$. Then $D$ has a maximal subfield
$F(\chi)$ with $\chi\in H^1(F,\Z/p)$ and $\chi|_{F_{E_i}}\in\Fpx\psi_i$ for each
$i$.
\end{preview}

For $r=1$, and for every $r$ if $\mu_p\subset K$, one can take
$\chi|_{F_{E_i}}=\psi_i$ for each $i$ (Corollary~\ref{cor:prescribed-exact}). The analogous prescription at closed points
fails (Example~\ref{ex:closed-points}).

\begin{preview}{Theorem~\ref{thm:index-components}}
Let $p$ be odd, let $K$ be a finite extension of $\Qp$, let $F$ be a function
field in one variable over $K$, and let $\alpha\in\Br(F)[p]$. Let $\Xc$ be a
regular model of $F$ over $\mathcal{O}_K$ on which $(\Xc_s)_{\mathrm{red}}$ and
the closure of the ramification locus of $\alpha$ form a strict normal crossings
divisor, and on which $\alpha$ is clean at every closed point. Then
$\ind(\alpha)=\max_E\ind(\alpha_{F_E})$, where $E$ runs over the components of
the closed fiber of $\Xc$.
\end{preview}

The proof combines the analysis of clean points with the local--global principle
for the index of Harbater, Hartmann, and Krashen \cite{HHK2015}. For degrees
prime to $p$, statements of this kind are due to Reddy and Suresh
\cite{ReddySuresh2013} and to Hu \cite{Hu2013}.

\subsection{Obstructions and open problems}\label{ssec:intro-limits}

\begin{preview}{Theorem~\ref{thm:linkage-fails}}
Let $p$ be odd. Let $F$ be a function field in one variable over a finite
extension of $\Qp$ or of $\Fp((s))$, or let $F=\Frac k[[x,y]]$ with $k$ a finite
field of characteristic $p$. Then there are central division
algebras $D_1$ and $D_2$ of degree $p$ over $F$ such that $D_1\otimes_FD_2$ is a
division algebra.
\end{preview}

Thus, $D_1$ and $D_2$ have no common maximal subfield, and the class of
$D_1\otimes_FD_2$ has period $p$ and index $p^2$
(Corollary~\ref{cor:no-common-subfield}). The construction lifts a
division algebra over the residue field of a discrete valuation of $F$ that
extends the valuation of the base, using a theorem of Jacob and Wadsworth
\cite[Thm.~5.15(a)]{JacobWadsworth1990}. It needs a non-zero class in the
Brauer group of such a residue field. Let $K$ be a finite extension of
$\Frac W(k)$ with $k$ algebraically closed, and let $F$ be a function field in
one variable over $K$. The residue field of a discrete valuation of $F$ that is
trivial on $K$ or extends the valuation of $K$ is $C_1$ \cite{Lang1952}. Hence,
its Brauer group vanishes, and the construction does not apply.

The exceptional case of Theorem~\ref{thm:D}(b) occurs (Example~\ref{ex:rigid}),
hence the chain lemma cannot be made exact without $\zeta_p$. Over $\Q_r$, with
$r\neq p$ prime and $p\nmid r-1$, every non-zero class in $\Br(\Q_r)[p]$ is
rigid in the same sense (Example~\ref{ex:monodromy-Ql}).

Section~\ref{sec:open} collects open problems. Let $F$ be as in
Theorem~\ref{thm:A} with $\mu_p\subset K$. Is every class in $\Br(F)[p]$ a sum
of two symbols, and is every division algebra of period $p$ and index $p^2$ a
$(\Z/p)^2$-crossed product (Question~\ref{q:symbol-length})? Both follow from a
linkage statement for pairs of classes over two-dimensional local fields
(Definition~\ref{def:LK} and Theorem~\ref{thm:conditional-symbol}), which is
open (Question~\ref{q:linkage}(b)). A finite bound on the symbol length, which is not explicit, follows from a
theorem of Krashen \cite{Krashen2016} together with \cite{ParimalaSuresh2014}
(Proposition~\ref{prop:finite-length}). The other questions concern the
following.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item Common splitting characters of two classes of index $p$ over $F$
  (Question~\ref{q:linkage}(a)).
\item Degree $\ell\neq p$ over quasi-finite residue fields
  (Question~\ref{q:quasifinite-ell}).
\item The field $\Frac k[[x,y]]$ in degree $p=\operatorname{char}k$
  (Question~\ref{q:charp-local}).
\item Other residue fields (Question~\ref{q:residue}).
\item Perfectoid bases (Question~\ref{q:perfectoid}).
\item Function fields in two variables over $\Fq$ or $\Qp$
  (Question~\ref{q:dim3}).
\item Function fields in one variable over number fields, such as $\Q(t)$
  (Question~\ref{q:global}).
\item An explicit element $c\in F^\times$ such that $F(c^{1/p})$ splits
  $\alpha$, as in Saltman's proof for $\ell\neq p$, together with a bound on
  the length of the chains of Theorem~\ref{thm:D}(a)
  (Question~\ref{q:explicit}).
\item The exact prescription of splitting characters along the closed fiber
  (Question~\ref{q:prescribed}).
\end{itemize}

\subsection{Relation to earlier work}\label{ssec:intro-history}

For degrees $\ell\neq p$, Albert's question over function fields of $p$-adic
curves was answered by Saltman \cite[Thm.~5.1]{Saltman2007}, building on his
bound $\ind\mid\per^2$ for periods prime to $p$
\cite{Saltman1997, Saltman1998}. Auel, Brussel, Garibaldi, and Vishne list the
fields over which every division algebra of prime degree is known to be cyclic,
and the case $\ell=p$ over $p$-adic curves is not on that list
\cite[p.~223]{ABGV2011}. Saltman singled out this case in a 2009 lecture
\cite{Saltman2009}.

Our argument follows the structure of Saltman's proof: regular models with
normal crossings, a classification of closed points, nodes solved in place by
monomial radicals $x^iy^jv$, scalars matched along a tree, and Albert's
criterion. It departs from it in four places. Kato's refined Swan conductor and
cleaning replace Saltman's point types and his removal of cool points
\cite[Thm.~2.6]{Saltman2007}. The chain lemma of Theorem~\ref{thm:D}(a)
replaces the canonical local splitting data that exist for $\ell\neq p$.
Flexibility (Theorem~\ref{thm:D}(b)) replaces his breaking of chilly loops
\cite[Cor.~2.9]{Saltman2007}. Field patching replaces his single global radical
\cite[Thm.~4.6]{Saltman2007}. Unpublished notes of Saltman on the $p$-torsion of
the Brauer group of a complete discretely valued field, recorded by Lieblich,
Parimala, and Suresh \cite[\S2]{LPS2014}, contain a level-by-level analysis, and
our induction (Proposition~\ref{prop:cascade}) follows the same pattern.

Saltman's recent preprints \cite{Saltman2021, Saltman2022} lift cyclic
extensions of degree $p^n$, and Brauer classes of exponent $p^n$, from rings of
characteristic $p$ to rings of mixed characteristic. In degree $p$, over rings
containing $\zeta_p$, they give an explicit generator
$\theta\mapsto\zeta_p\theta+1$ of the Galois group. They
do not treat division algebras over function fields of curves, and we do not
use their lifting theorems. The extensions of degree $p$ written down in
\S\ref{sec:onewild} when $\zeta_p\in F$ are of this form.

Brussel gave a second proof of Saltman's theorem for $\ell\neq p$
\cite{Brussel2014}. He lifts cyclic extensions of the function fields of the
components of the closed fiber to $F$, through the isomorphisms
$H^q(\Xc)\cong H^q((\Xc_s)_{\mathrm{red}})$ of proper base change, which need
the degree to be invertible on the model. In degree $p$, we construct the
splitting character by patching local characters instead.

Tengan proved that every element of order $p$ in $\Br(X)$ is $\Z/p$-cyclic when
$X$ is an elliptic curve over a finite extension $K$ of $\Qp$ with split
multiplicative reduction \cite[Thm.~28]{Tengan2020}. The proof uses Tate's
uniformization and Lichtenbaum's duality, and the splitting fields come from
cyclic extensions of $K$. Theorem~\ref{thm:A} gives the cyclicity of the
classes of index $p$ in $\Br(F)[p]$ for every $F$, but not Tengan's conclusion
that every class in $\Br(X)[p]$ has index at most $p$.

Brussel constructed noncrossed products over $\Qp(t)$ \cite{Brussel2001}, and
Brussel, McKinnie, and Tengan constructed indecomposable and noncrossed product
division algebras over function fields of $p$-adic curves \cite{BMT2011}. Brussel
and Tengan studied tame division algebras of prime period
\cite{BrusselTengan2014}, and Brussel, McKinnie, and Tengan the cyclic length of
the tame Brauer group \cite{BMT2016}. Suresh proved that for $\ell\neq p$
and $\mu_\ell\subset F$, every class in $\Br(F)[\ell]$ is a sum of two symbols
\cite{Suresh2010}. Brussel proved that every division algebra over a complete
discretely valued field with residue field $\Qp$, $p$ odd, is cyclic
\cite{Brussel2020}. Hu extended Saltman's method to fraction fields of
two-dimensional henselian domains and to curves over henselian discretely valued
fields with B1 residue fields \cite{Hu2013}.

Field patching is due to Harbater and Hartmann \cite{HH2010} and to Harbater,
Hartmann, and Krashen \cite{HHK2009, HHK2014, HHK2015, HHK2015b}. It gives
Saltman's period--index bound \cite[Cor.~5.9]{HHK2009}. Lieblich, Parimala, and
Suresh \cite{LPS2014} and Parimala and Suresh \cite{ParimalaSuresh2014} treated
the $p$-part of the period--index problem, and Parimala and Suresh proved that
$\ind\mid\per^2$ over function fields of $p$-adic curves in general. Over
two-dimensional local fields, period equals index by a theorem of Chipchakov
\cite[Thm.~2.3, Prop.~5.2]{Chipchakov2022}.

Kato's theory of Swan conductors for imperfect residue fields \cite{Kato1989} and
Saito's arithmetic of two-dimensional local rings \cite{Saito1986} are our main
local tools. Kato proved that a class in $H^q$, for any $q$, becomes clean after
a proper birational modification of a regular scheme of dimension at most two,
provided the support of its Swan conductor satisfies his condition (Q)
\cite[Thm.~4.1]{Kato1994}. For regular models over $\mathcal{O}_K$, Kato's
theorem with $q=2$ produces a model on which $\alpha$ is clean in his sense
\cite[(3.4.3)]{Kato1994}. Its proof uses \cite[Prop.~7.3, Thm.~8.1]{Kato1989},
through \cite[(3.4.2), Lemma~4.6]{Kato1994}.

The proof of Theorem~\ref{thm:cleaning} uses
\cite[Thm.~7.1, Thm.~8.1]{Kato1989}, and the theorem adds that blowing up the non-clean
closed points terminates in whatever order they are chosen. Both this proof and Kato's therefore rest
on \cite[Lemmas~7.8, 8.2]{Kato1989}. Kato leaves the details of the proof of
\cite[Lemma~7.8]{Kato1989} to the reader, and he omits the proof of
\cite[Lemma~8.2]{Kato1989}, giving a hint. We include proofs (\S\ref{ssec:kato-further}).
Theorems~\ref{thm:local-cleaning} and~\ref{thm:charp-cleaning} give the same
over $\Spec R$ and, in characteristic $p$, on models with wild horizontal curves.
There the support of the Swan conductor may contain spectra of complete discrete
valuation rings, and condition (Q) can fail. Our cleanness is a condition on
the refined Swan conductor at closed points. On regular models over
$\mathcal{O}_K$, it agrees with Kato's cleanness \cite[(3.4.3)]{Kato1994} at
every closed point, and at a point on two components of the divisor also with
his strong cleanness \cite[Def.~7.4]{Kato1989}
(Lemma~\ref{lem:kato-compare}).

On the components of a model, we use Tignol's analysis
of wild division algebras of prime degree \cite{Tignol1990}. Descent from
$L(\zeta_p)$ to $L$ follows a pattern of Rowen and Saltman
\cite{RowenSaltman1982, RowenSaltman1992} and of Mammone and Tignol
\cite{MammoneTignol1987}.

Belmans and Van den Bergh prove that every division algebra of degree $5$ is
cyclic by constructing, in such an algebra, a non-central element whose fifth
power is central \cite{BelmansVandenBergh2026}.

\subsection{Organization}\label{ssec:intro-outline}

Part~I (\S\S\ref{sec:prelim}--\ref{sec:example}) proves Theorems~\ref{thm:A}
and~\ref{thm:D}. Section~\ref{sec:prelim} sets up splitting characters, models,
and patching, and \S\ref{sec:lgp} proves the local--global principle,
Theorem~\ref{thm:lgp}, from patching alone, and proves \hyp{Components}
(Proposition~\ref{prop:components}). Section~\ref{sec:kato} recalls Kato's
theory and proves two of his lemmas (\S\ref{ssec:kato-further}). The closed points are treated in \S\S\ref{sec:rings}--\ref{sec:wildwild},
which end with Theorem~\ref{thm:localcyc}. The branch fields are treated in
\S\ref{sec:chain}, which proves Theorem~\ref{thm:D}(a), and \S\ref{sec:flex},
which proves Theorem~\ref{thm:D}(b) and Theorem~\ref{thm:norigid}. The
treatments of closed points and of branch fields share only \S\ref{sec:kato},
and they meet only in the proof of Theorem~\ref{thm:norigid}.
Section~\ref{sec:example} works through the proof on an explicit class over
$\Q_7(t)$. Part~II
(\S\S\ref{sec:thmC}--\ref{sec:conseq}) proves Theorems~\ref{thm:C}
and~\ref{thm:B}, the results over other base fields, and the consequences.
Part~III (\S\S\ref{sec:fails}--\ref{sec:open}) contains the obstructions and
the open problems.

A reader who wants to check Theorem~\ref{thm:A} for $\Qp(t)$ needs
\S\S\ref{sec:prelim}--\ref{sec:chain}, from page~\pageref{sec:prelim} to the
start of \S\ref{sec:flex} on page~\pageref{sec:flex}. Since the models of
$\Qp(t)$ obtained from $\PP^1_{\Zp}$ by blowing up closed points have a tree as
reduction graph (Lemma~\ref{lem:tree}(b)), \S\ref{sec:flex} is not needed. If $\mu_p\subset K$, the same
sections and Lemma~\ref{lem:zeta-flexible} in \S\ref{sec:flex} prove
Theorem~\ref{thm:A} for every $F$ (Lemma~\ref{lem:tree}(c)). The proof of Theorem~\ref{thm:A} in
\S\ref{ssec:intro-proof} can be read with Theorems~\ref{thm:lgp},
\ref{thm:cleaning}, \ref{thm:localcyc}, \ref{thm:D}, and~\ref{thm:norigid},
Proposition~\ref{prop:components}, Lemma~\ref{lem:localcyc-model}, and the lemmas
of \S\ref{sec:prelim} that it cites as black boxes.
Theorem~\ref{thm:localcyc} needs \S\ref{sec:prelim} and
\S\S\ref{sec:kato}--\ref{sec:wildwild}, and
Theorem~\ref{thm:D} needs \S\ref{sec:prelim}, \S\ref{sec:kato},
\S\ref{sec:chain}, and \S\ref{sec:flex}.

Throughout Part~I, $p$ is an odd prime. For a field $L$ of characteristic
different from $p$, we write $H^q(L)=H^q(L,\Z/p(q-1))$. Thus,
$H^1(L)=H^1(L,\Z/p)$ and $H^2(L)=\Br(L)[p]$.

\part{Proofs of Theorems~\ref{thm:A} and~\ref{thm:D}}
\section{Splitting characters, models, and patching}\label{sec:prelim}

This section fixes the language of the paper. Subsections~\ref{ssec:prelim-spl}
and~\ref{ssec:prelim-links} define splitting characters, cyclic classes, links,
chains, and flexibility over an arbitrary field. Subsection~\ref{ssec:prelim-lf}
defines local fields and two-dimensional local fields, and
Subsection~\ref{ssec:prelim-models} collects what we need about curves over a
local field and their regular models. Subsection~\ref{ssec:prelim-patching}
recalls the fields of the patching method of Harbater, Hartmann, and Krashen
\cite{HH2010, HHK2009, HHK2014}. Throughout, $p$ is an odd prime.

\subsection{Splitting characters}\label{ssec:prelim-spl}

For a field $L$, we write $L^{\mathrm{sep}}$ for a separable closure of $L$.

\begin{definition}\label{def:spl}
Let $L$ be a field.
\begin{enumerate}
\item Set $H^1(L)=H^1(L,\Z/p)=\operatorname{Hom}_{\mathrm{cont}}
  (\Gal(L^{\mathrm{sep}}/L),\Z/p)$. For $\chi\in H^1(L)$, let $L(\chi)$ be the
  fixed field of $\ker\chi$, and set
  $N_\chi=N_{L(\chi)/L}\bigl(L(\chi)^\times\bigr)\subseteq L^\times$.
\item Let $0\neq\chi\in H^1(L)$ and $b\in L^\times$, and let $\sigma$ be the
  generator of $\Gal(L(\chi)/L)$ with $\chi(\sigma)=1$. Then $(\chi,b)\in\Br(L)$
  is the class of the $L$-algebra generated by $L(\chi)$ and an element $z$
  subject to the relations $z^p=b$ and $\lambda z=z\,\sigma(\lambda)$ for
  $\lambda\in L(\chi)$. Set $(0,b)=0$. For $c\in L^\times$, set
  $\Ann_L(c)=\{\varphi\in H^1(L) : (\varphi,c)=0\}$, also written $\Ann(c)$
  when $L$ is clear.
\item For $\alpha\in\Br(L)[p]$, set
  $\Spl(\alpha,L)=\{\chi\in H^1(L) : \alpha_{L(\chi)}=0\}$. The class $\alpha$
  is \emph{cyclic} if $\Spl(\alpha,L)\neq\emptyset$. If $F\subseteq L$ is a
  subfield and $\alpha\in\Br(F)[p]$, we write $\Spl(\alpha,L)$ for
  $\Spl(\alpha_L,L)$, and we say that $\alpha_L$ is cyclic if this set is
  non-empty.
\item Suppose that $L$ has characteristic different from $p$. For $q\ge0$, set
  $H^q(L)=H^q(L,\Z/p(q-1))$, and let
  $\delta\colon L^\times\to H^1(L,\Z/p(1))$ be the Kummer map. For
  $\alpha\in\Br(L)[p]$, set
  $\operatorname{Rad}(\alpha,L)=\{c\in L^\times\smallsetminus L^{\times p} :
  \alpha_{L(c^{1/p})}=0\}$. If $L$ contains a primitive $p$-th root of unity
  $\zeta$, then for $c\in L^\times$ let $\operatorname{kum}(c)\in H^1(L)$ be the
  image of $\delta c$ under the isomorphism $H^1(L,\mu_p)\cong H^1(L)$ induced by
  $\zeta\mapsto1$, and for $a,b\in L^\times$ set
  $(a,b)_\zeta=(\operatorname{kum}(a),b)$.
\item Suppose that $L$ has characteristic $p$. For $a\in L$, let $[a)\in H^1(L)$
  be the character defined by $[a)(\sigma)=\sigma(\rho)-\rho$, where $\rho$ is a
  root of $X^p-X-a$. For $b\in L^\times$, set $[a,b)=([a),b)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:cyclic-symbol}
Let $L$ be a field, let $\chi\in H^1(L)$, and let $b\in L^\times$.
\begin{enumerate}
\item Let $\delta'\colon H^1(L,\Z/p)\to H^2(L,\Z)$ be the boundary map of
  $0\to\Z\xrightarrow{p}\Z\to\Z/p\to0$. Then $(\chi,b)=\delta'(\chi)\cup b$,
  where the cup product takes values in
  $H^2(L,(L^{\mathrm{sep}})^\times)=\Br(L)$.
\item The class $(\chi,b)$ is bilinear in $\chi$ and $b$, and
  $(\chi,b)_{L'}=(\chi|_{L'},b)$ for every field extension $L'/L$. Moreover,
  $(m\chi,b)=m(\chi,b)=(\chi,b^m)$ for $m\in\Z$, and $(\chi,b)$ vanishes over
  $L(\chi)$.
\item If $L$ has characteristic different from $p$, then
  $H^2(L)=H^2(L,\mu_p)=\Br(L)[p]$, and $(\chi,b)=\chi\cup\delta b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cite[Prop.~2.5.2]{GilleSzamuely2017}, the algebra in
Definition~\ref{def:spl}(b) is the cyclic algebra of
\cite[Constr.~2.5.1]{GilleSzamuely2017} attached to $L(\chi)$, the
isomorphism $\Gal(L(\chi)/L)\to\Z/p$ induced by $\chi$, and $b$. Hence,
$(\chi,b)=\delta'(\chi)\cup b$ by \cite[Prop.~4.7.3]{GilleSzamuely2017} if
$\chi\neq0$. This formula also holds for $\chi=0$.

(b) By (a), $(\chi,b)$ is bilinear in $\chi$ and $b$, and
$(\chi,b)_{L'}=(\chi|_{L'},b)$ for every field extension $L'/L$. In particular,
$(m\chi,b)=m(\chi,b)=(\chi,b^m)$ for $m\in\Z$, and $(\chi,b)$ vanishes over
$L(\chi)$.

(c) If $L$ has characteristic different from $p$, then
$H^2(L)=H^2(L,\mu_p)=\Br(L)[p]$ \cite[Cor.~4.4.5]{GilleSzamuely2017}, and
$(\chi,b)=\chi\cup\delta b$ by \cite[Prop.~3.4.9]{GilleSzamuely2017}, as in the
proof of \cite[Prop.~4.7.1]{GilleSzamuely2017}.
\end{proof}

The symbol of Lemma~\ref{lem:cyclic-symbol}(c) is the symbol $\{\chi,b\}$ of
Kato \cite[(1.2)]{Kato1989}.

The next lemma collects the facts on cyclic
algebras that we use. Part (d) is Albert's criterion
\cite[Ch.~XI, Thm.~4]{Albert1961}.

\begin{lemma}\label{lem:albert}
Let $L$ be a field, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item If $0\neq\chi\in\Spl(\alpha,L)$, then $\alpha=(\chi,b)$ for some
  $b\in L^\times$.
\item For $\chi\in H^1(L)$ and $b\in L^\times$, we have $(\chi,b)=0$ if and only
  if $b\in N_\chi$.
\item Suppose that $\alpha$ has index $p$, and let $D$ be the central division
  algebra with class $\alpha$. Then $D$ is cyclic if and only if $\alpha$ is
  cyclic. For every $\chi\in\Spl(\alpha,L)$, the field $L(\chi)$ embeds in $D$
  as a maximal subfield.
\item Suppose that $L$ has characteristic different from $p$. If
  $\operatorname{Rad}(\alpha,L)\neq\emptyset$, then $\alpha$ is cyclic.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M=L(\chi)$, a cyclic extension of $L$ of degree $p$, and let
$\bar\chi\colon\Gal(M/L)\to\Z/p$ be the isomorphism induced by $\chi$. Since
$\alpha_M=0$, the class $\alpha$ lies in the relative Brauer group $\Br(M/L)$.
By \cite[Cor.~4.7.4]{GilleSzamuely2017}, the map $b\mapsto(\bar\chi,b)$ induces
an isomorphism $L^\times/N_{M/L}(M^\times)\to\Br(M/L)$. Hence, $\alpha=(\chi,b)$
for some $b\in L^\times$.

(b) If $\chi=0$, both conditions hold, since $N_0=L^\times$. If $\chi\neq0$,
this is \cite[Cor.~4.7.5]{GilleSzamuely2017}.

(c) We first show that every field extension $M/L$ of degree $p$ that splits
$\alpha$ embeds in $D$ as a maximal subfield. Since $M$ splits $D$ and
$[M:L]=\deg D$, there is an isomorphism $M\otimes_LD\cong M_p(M)$. Let $V=M^p$
be the simple left $M_p(M)$-module, viewed as a left $M\otimes_LD$-module. By
restriction, $V$ is a left $D$-module with $\dim_LV=p^2=\dim_LD$. Since $D$ is a
division algebra, $V$ is free over $D$ of rank $1$, and hence $V\cong D$ as left
$D$-modules. The action of $M$ on $V$ commutes with that of $D$. Since $M$ is a
field, this gives an injective ring homomorphism
$M\to\operatorname{End}_D(V)\cong\operatorname{End}_D(D)\cong D^{\mathrm{op}}$.
Since $M$ is commutative, its image in $D^{\mathrm{op}}$ is also a subfield of
$D$, isomorphic to $M$ over $L$. It has degree $p=\deg D$ over $L$, hence it is
a maximal subfield.

Let $\chi\in\Spl(\alpha,L)$. Since $\alpha\neq0$, we have $\chi\neq0$. Thus,
$L(\chi)$ is a cyclic extension of degree $p$ that splits $\alpha$, and it
embeds in $D$ as a maximal subfield by the first paragraph. In particular, if
$\alpha$ is cyclic, then $D$ is cyclic. Conversely, let $M\subseteq D$ be a
maximal subfield that is cyclic of degree $p$ over $L$. Choose an isomorphism
$\Gal(M/L)\cong\Z/p$, and let $\chi\in H^1(L)$ be its inflation, so that
$L(\chi)=M$. A maximal subfield of $D$ splits $D$
\cite[Prop.~2.2.9]{GilleSzamuely2017}. Hence, $\chi\in\Spl(\alpha,L)$.

(d) If $\alpha=0$, then $0\in\Spl(\alpha,L)$. Suppose that $\alpha\neq0$, and
let $c\in\operatorname{Rad}(\alpha,L)$. We claim that $X^p-c$ is irreducible
over $L$. Suppose that $X^p-c=gh$ with $g$ monic of degree $d$ and $0<d<p$. Over
an algebraic closure, the roots of $X^p-c$ are the elements $\omega\gamma$,
where $\gamma^p=c$ and $\omega$ runs through the $p$-th roots of unity. Hence,
$(-1)^dg(0)=\omega_0\gamma^d$ for a $p$-th root of unity $\omega_0$, and the
element $a=(-1)^dg(0)\in L$ satisfies $a^p=c^d$. Since $p$ is prime, there are
integers $s,r$ with $sd+rp=1$. Then $c=c^{sd}c^{rp}=(a^sc^r)^p\in L^{\times p}$,
a contradiction. Thus, $M=L(c^{1/p})$ is a separable extension of $L$ of degree
$p$ that splits $\alpha$. The index of $\alpha$ divides the degree of every
finite separable splitting field \cite[Prop.~4.5.1]{GilleSzamuely2017}, and
$\alpha\neq0$. Hence, $\alpha$ has index $p$. Let $D$ be the central division
algebra with class $\alpha$. By the first paragraph of the proof of~(c), the
field $L(c^{1/p})$ embeds in $D$ as a maximal subfield. Hence, $D$ is cyclic by
\cite[Ch.~XI, Thm.~4]{Albert1961}, and $\alpha$ is cyclic by~(c).
\end{proof}

\subsection{Links and chains}\label{ssec:prelim-links}

\begin{definition}\label{def:linked}
Let $L$ be a field, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item Two characters $\chi,\psi\in\Spl(\alpha,L)$ are \emph{linked} if there is
  $c\in L^\times$ with $\alpha=(\chi,c)=(\psi,c)$.
\item Let $\chi,\psi\in\Spl(\alpha,L)$. A \emph{chain} from $\chi$ to $\psi$ is
  a sequence $\chi=\chi_0,\chi_1,\dots,\chi_r=\psi$ in $\Spl(\alpha,L)$, with
  $r\ge0$, together with $m_1,\dots,m_r\in\Fpx$ such that $\chi_{i-1}$ is linked
  to $m_i\chi_i$ for $1\le i\le r$.
\item The set $\Spl(\alpha,L)$ is \emph{chain-connected} if for all
  $\chi,\psi\in\Spl(\alpha,L)$ there is a chain from $\chi$ to $\psi$.
\item A \emph{presentation} of $\alpha$ is a pair $(\chi,c)$ with $\chi\in H^1(L)$,
  $c\in L^\times$, and $\alpha=(\chi,c)$. Then $c$ is a \emph{slot} of $\chi$.
  A \emph{change of slot} replaces a
  presentation $(\chi,c)$ by $(\chi,cn)$ with $n\in N_\chi$, and a \emph{change
  of character} replaces it by $(\chi+\varphi,c)$ with $\varphi\in\Ann(c)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:presentations}
Let $L$ be a field, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item Let $(\chi,c)$ be a presentation of $\alpha$. Then the slots of $\chi$
  form the coset $cN_\chi$, and a change of slot and a change of character
  again give presentations of $\alpha$.
\item Every $\chi\in\Spl(\alpha,L)$ is linked to itself.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This follows from bilinearity (Lemma~\ref{lem:cyclic-symbol}(b)) and
Lemma~\ref{lem:albert}(b).

(b) If $\chi\neq0$, this follows from Lemma~\ref{lem:albert}(a). If $\chi=0$,
then $\alpha=0$, and $\chi$ is linked to itself through $c=1$.
\end{proof}

\begin{definition}\label{def:exact}
Let $L$ be a field, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item A chain as in Definition~\ref{def:linked}(b) is \emph{exact} if
  $m_i=1$ for every $i$, and its $i$-th link is \emph{exact} if $m_i=1$. For
  $\chi,\psi\in\Spl(\alpha,L)$, we write $\chi\approx\psi$ if there is an exact
  chain from $\chi$ to $\psi$.
\item For $\chi\in\Spl(\alpha,L)$, set
  $G_\chi(\alpha,L)=\{m\in\Fpx : \chi\approx m\chi\}$.
\item Suppose that $\alpha$ is cyclic. Then $\alpha$ is \emph{flexible} if
  $G_\chi(\alpha,L)=\Fpx$ for every $\chi\in\Spl(\alpha,L)$, and \emph{rigid}
  otherwise.
\end{enumerate}
\end{definition}

As in Definition~\ref{def:spl}(c), for a subfield $F\subseteq L$
and $\alpha\in\Br(F)[p]$, we say that $\alpha_L$ is flexible or rigid if the
class $\alpha_L\in\Br(L)[p]$ is. Whenever we call a class flexible or rigid, or
speak of the group $G(\alpha,L)$ defined below, the class is assumed to be
cyclic.

\begin{lemma}\label{lem:G-subgroup}
Let $L$ be a field, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item Let $\chi\in H^1(L)$ and $b\in L^\times$ with $\alpha=(\chi,b)$, and let
  $\psi\in\Spl(\alpha,L)$. Then $\chi\in\Spl(\alpha,L)$, and $\chi$ and $\psi$
  are linked if and only if $b\in N_\chi N_{\chi-\psi}$.
\item If $\chi,\psi\in\Spl(\alpha,L)$ are linked and $m\in\Fpx$, then $m\chi$
  and $m\psi$ are linked.
\item The relation $\approx$ is an equivalence relation on $\Spl(\alpha,L)$.
  If $\chi\approx\psi$ and $m\in\Fpx$, then $m\chi\approx m\psi$.
\item If there is a chain from $\chi$ to $\psi$ with scalars
  $m_1,\dots,m_r$, then $\chi\approx M\psi$, where $M=m_1\cdots m_r$.
\item For every $\chi\in\Spl(\alpha,L)$, the set $G_\chi(\alpha,L)$ is a
  subgroup of $\Fpx$.
\item If $\Spl(\alpha,L)$ is chain-connected, then
  $G_\chi(\alpha,L)=G_\psi(\alpha,L)$ for all $\chi,\psi\in\Spl(\alpha,L)$.
\item The set $\Spl(\alpha,L)$ is stable under multiplication by $\Fpx$, and it
  contains $0$ if and only if $\alpha=0$. If $\alpha=0$, then
  $\Spl(\alpha,L)=H^1(L)$, any two of its elements are linked, and $\alpha$ is
  flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The class $(\chi,b)$ vanishes over $L(\chi)$, hence
$\chi\in\Spl(\alpha,L)$. By definition, $\chi$ and $\psi$ are linked if and
only if there is $c\in L^\times$ with $(\chi,c)=(\chi,b)$ and
$(\psi,c)=(\chi,c)$. By bilinearity and Lemma~\ref{lem:albert}(b), the first
condition says that $c\in bN_\chi$, and the second says that
$(\chi-\psi,c)=0$, that is, $c\in N_{\chi-\psi}$. Such a $c$ exists if and only
if $bN_\chi\cap N_{\chi-\psi}\neq\emptyset$. Since $N_\chi$ and $N_{\chi-\psi}$
are subgroups of $L^\times$, this holds if and only if
$b\in N_\chi N_{\chi-\psi}$.

(b) Let $\alpha=(\chi,c)=(\psi,c)$, and let $m'\in\Z$ with $mm'\equiv1\pmod p$.
Since $p\alpha=0$, bilinearity gives
$(m\chi,c^{m'})=mm'(\chi,c)=\alpha$, and similarly $(m\psi,c^{m'})=\alpha$.
Since $m\chi$ and $m\psi$ lie in $\Spl(\alpha,L)$, they are linked.

(c) The relation of being linked is symmetric. Hence, the reverse of an exact
chain is an exact chain, and exact chains can be concatenated. The chain with
$r=0$ shows that $\chi\approx\chi$. Thus, $\approx$ is an equivalence relation.
The second assertion follows from (b), applied to each link.

(d) We argue by induction on $r$, the case $r=0$ being clear. Let $r\ge1$, and
set $M'=m_1\cdots m_{r-1}$. By induction, $\chi\approx M'\chi_{r-1}$. Since
$\chi_{r-1}$ is linked to $m_r\psi$, the characters $M'\chi_{r-1}$ and
$M'm_r\psi=M\psi$ are linked by (b). Hence, $\chi\approx M\psi$.

(e) We have $1\in G_\chi(\alpha,L)$. Let $m,n\in G_\chi(\alpha,L)$. Then
$\chi\approx n\chi$, hence $m\chi\approx mn\chi$ by (c). Since
$\chi\approx m\chi$, we obtain $\chi\approx mn\chi$, that is,
$mn\in G_\chi(\alpha,L)$. A non-empty subset of a finite group that is closed
under multiplication is a subgroup.

(f) By (d), there is $M\in\Fpx$ with $\chi\approx M\psi$. Let
$n\in G_\psi(\alpha,L)$. Then $\psi\approx n\psi$, hence $M\psi\approx nM\psi$
by (c). Also, $n\chi\approx nM\psi$ by (c). Hence,
$\chi\approx M\psi\approx nM\psi\approx n\chi$, and
$n\in G_\chi(\alpha,L)$. By symmetry, the two groups are equal.

(g) For $m\in\Fpx$, we have $\ker(m\chi)=\ker\chi$, hence $L(m\chi)=L(\chi)$,
and $\Spl(\alpha,L)$ is stable under multiplication by $\Fpx$. Since $L(0)=L$,
we have $0\in\Spl(\alpha,L)$ if and only if $\alpha=0$. Let $\alpha=0$. Then
every character lies in $\Spl(\alpha,L)$, and $(\chi,1)=0=(\psi,1)$ for all
$\chi,\psi\in H^1(L)$, hence any two characters are linked. In particular,
$\chi$ is linked to $m\chi$ for every $m\in\Fpx$, hence
$G_\chi(\alpha,L)=\Fpx$ for every $\chi$. Since $0\in\Spl(\alpha,L)$, the
class $\alpha$ is cyclic, and it is flexible.
\end{proof}

If $\Spl(\alpha,L)$ is non-empty and chain-connected, we write $G(\alpha,L)$ for
the group $G_\chi(\alpha,L)$, which does not depend on
$\chi\in\Spl(\alpha,L)$. Then $\alpha$ is flexible if and only if
$G(\alpha,L)=\Fpx$. This is the group $G_\chi(\alpha,L)$ of Theorem~\ref{thm:D}(b).

\subsection{Local fields}\label{ssec:prelim-lf}

\begin{definition}\label{def:2dlf}
\begin{enumerate}
\item A \emph{local field} is a non-discrete locally compact field. A local
  field is \emph{archimedean} if it is isomorphic to $\mathbb{R}$ or
  $\mathbb{C}$, and \emph{non-archimedean} otherwise.
\item A \emph{two-dimensional local field} is a complete discretely valued field
  $L$ of characteristic $0$ whose residue field $\kappa$ is isomorphic to
  $k((u))$ for a finite field $k$ of characteristic $p$. For such $L$, let $v_L$
  be the normalized valuation, and set $e=v_L(p)$ and $e'=pe/(p-1)$.
\end{enumerate}
\end{definition}

By the classification of locally compact fields
\cite[Ch.~I, \S3, Thm.~5, and \S4, Thm.~8]{Weil1974}, a local field is
isomorphic to $\mathbb{R}$, $\mathbb{C}$, a finite extension of $\Q_\ell$ for a
prime $\ell$, or a field $\Fq((s))$ of Laurent series over a finite field.
Function fields in one variable over $\mathbb{R}$ and $\mathbb{C}$ are treated
in Remark~\ref{rem:archimedean}. In the rest of the paper, local fields are
non-archimedean.

\begin{lemma}\label{lem:2dlf-residue}
Let $L$ be a two-dimensional local field with residue field $\kappa=k((u))$.
Then $e\ge1$, and $e'$ is an integer if and only if $(p-1)\mid e$. Moreover,
$\kappa^p=k((u^p))$, the elements $1,u,\dots,u^{p-1}$ form a basis of $\kappa$
over $\kappa^p$, the module of absolute differentials $\Omega^1_\kappa$ is a
one-dimensional $\kappa$-vector space with basis $du$, and $\Omega^2_\kappa=0$.
\end{lemma}

\begin{proof}
Since $\kappa$ has characteristic $p$, the element $p$ lies in the maximal ideal
of $L$, and hence $e\ge1$. Since $\gcd(p,p-1)=1$, the number $e'=pe/(p-1)$ is
an integer if and only if $(p-1)\mid e$. Since $k$ is perfect, we have
$\kappa^p=k((u^p))$. Hence, $1,u,\dots,u^{p-1}$ is a basis of $\kappa$ over
$\kappa^p$, that is, $u$ is a $p$-basis of $\kappa$. A $p$-basis is a
differential basis \cite[Thm.~26.5]{Matsumura1989}, hence $\Omega^1_\kappa$ is
a one-dimensional $\kappa$-vector space with basis $du$, and
$\Omega^2_\kappa=\bigwedge^2\Omega^1_\kappa=0$.
\end{proof}

\subsection{Curves and models}\label{ssec:prelim-models}

\begin{definition}\label{def:curves}
Let $k$ be a field.
\begin{enumerate}
\item A \emph{function field in one variable} over $k$ is a finitely generated
  field extension $F/k$ of transcendence degree one. The algebraic closure of
  $k$ in $F$ is the \emph{constant field} of $F$.
\item A \emph{curve} over $k$ is an integral separated scheme $C$ of finite type
  over $k$ of dimension one. Its function field $k(C)$ is the local ring of $C$
  at its generic point.
\item Let $Y$ be a normal noetherian integral scheme with function field $E$,
  and let $\alpha\in\Br(E)$. Then $\alpha$ is \emph{unramified} at a point
  $y\in Y$ of codimension one if $\alpha$ lies in the image of
  $\Br(\mathcal{O}_{Y,y})\to\Br(E)$, and \emph{ramified} at $y$ otherwise.
\end{enumerate}
Let $K$ be a non-archimedean local field, with ring of integers
$\mathcal{O}_K$, uniformizer $\varpi$, and residue field $\Fq$. Let $C$ be a
regular projective curve over $K$, and let $F=K(C)$.
\begin{enumerate}[resume]
\item A \emph{model} of $C$ is a regular integral scheme $\Xc$ together with a
  proper flat morphism $\Xc\to\Spec\mathcal{O}_K$ and an isomorphism of its
  generic fiber with $C$. Its \emph{closed fiber} is
  $\Xc_s=\Xc\times_{\mathcal{O}_K}\Fq$.
\item Let $\Xc$ be a model of $C$. A \emph{component} is an irreducible
  component $E$ of $\Xc_s$, with its reduced structure. Its \emph{multiplicity}
  is $\operatorname{mult}(E)=v_E(\varpi)$, where $v_E$ is the normalized discrete
  valuation of $F$ defined by the generic point of $E$. A \emph{node} is a
  closed point of $\Xc$ that lies on two components. A \emph{branch} is a pair
  $\wp=(Q,E)$ of a closed point $Q$ and a component $E$ with $Q\in E$.
\item A point of $\Xc$ of codimension one is \emph{vertical} if it lies on
  $\Xc_s$ and \emph{horizontal} otherwise. For $\alpha\in\Br(F)$, let $H_\alpha$
  be the union of the closures of the horizontal points of codimension one at
  which $\alpha$ is ramified, and set
  $\mathcal{D}_\alpha=(\Xc_s)_{\mathrm{red}}\cup H_\alpha$.
\item A reduced closed subscheme $\mathcal{D}\subseteq\Xc$ of pure codimension
  one has \emph{strict normal crossings} if every closed point $Q\in\mathcal{D}$
  has a regular system of parameters $(x,y)$ of $\mathcal{O}_{\Xc,Q}$ such that
  the ideal of $\mathcal{D}$ in $\mathcal{O}_{\Xc,Q}$ is $x\mathcal{O}_{\Xc,Q}$
  or $xy\mathcal{O}_{\Xc,Q}$.
\end{enumerate}
\end{definition}

When $\alpha$ is fixed, we write $H=H_\alpha$ and $\mathcal{D}=\mathcal{D}_\alpha$.
If $K$ is a finite extension of $\Qp$, let $e_K=v_K(p)$ be its absolute
ramification index. By a model of $F$, we mean a model of the curve $C$ of the next lemma,
with $K$ replaced by the constant field of $F$.

\begin{lemma}\label{lem:constant-field}
Let $K$ be a local field, let $F$ be a function field in one variable over $K$,
and let $K'$ be the constant field of $F$. Then $K'$ is a local field and a
finite extension of $K$. There is a regular, projective, and geometrically
integral curve $C$ over $K'$ with $K'(C)=F$, and $C$ is unique up to
isomorphism.
\end{lemma}

\begin{proof}
Let $t\in F$ be transcendental over $K$. Then $[F:K(t)]<\infty$. Let $M$ be a
finite extension of $K$ contained in $K'$, and let $m_1,\dots,m_n$ be a basis of
$M$ over $K$. Let $f_1,\dots,f_n\in K(t)$ with $\sum_im_if_i=0$. Clearing
denominators, we may assume that $f_i\in K[t]$. Since $t$ is transcendental
over $M$, comparing the coefficients of each power of $t$ shows that every $f_i$
vanishes. Hence, $[M(t):K(t)]=[M:K]$, and $[M:K]\le[F:K(t)]$. Choose such an $M$ of
maximal degree. For $a\in K'$, the field $M(a)$ is a finite extension of $K$
contained in $K'$, since $a$ is algebraic over $K$. Hence,
$[M(a):K]=[M:K]$, and $a\in M$. Thus, $K'=M$ is a finite extension of $K$. If $K$ is archimedean, then $K'$ is $\mathbb{R}$
or $\mathbb{C}$. If $K$ is a finite extension of $\Q_\ell$, then so is $K'$. If
$K$ has characteristic $p>0$, then the valuation of $K$ extends to a complete
discrete valuation of $K'$ with finite residue field
\cite[Ch.~II, \S2, Prop.~3 and Cor.~1]{Serre1979}. Hence,
$K'\cong k'((s))$ for a finite field $k'$ and a uniformizer $s$
\cite[Ch.~II, \S4, Thm.~2]{Serre1979}, and $K'$ is a local field.

The field $F$ is a function field in one variable over $K'$. By
\cite[Prop.~7.3.13(a)]{Liu2002}, there is a normal projective curve $C$ over
$K'$ with $K'(C)=F$, unique up to isomorphism. Its local rings at closed points
are one-dimensional normal noetherian local domains, hence discrete valuation
rings \cite[Thm.~11.2]{Matsumura1989}. Thus, $C$ is regular.

Since $K'$ is algebraically closed in $F$, we have $F\cap(K')^{\mathrm{sep}}=K'$,
hence $C$ is geometrically irreducible \cite[Cor.~3.2.14(d)]{Liu2002}. If $K'$
has characteristic $0$, then $C$ is geometrically reduced by
\cite[Prop.~3.2.7(b)]{Liu2002}. Suppose that $K'$ has characteristic $p$, and
write $K'=k'((s))$ as above. Since $k'$ is perfect, we have
$K'^{\,p}=k'((s^p))$, and hence $K'^{\,p^{-n}}=K'(s^{1/p^n})$ for $n\ge0$. Thus,
the perfect closure of $K'$ is $L=\bigcup_nK'(s^{1/p^n})$. We claim that
$s\notin F^p$. Indeed, if $s=a^p$ with $a\in F$, then $a$ is algebraic over
$K'$, hence $a\in K'$ and $s\in K'^{\,p}=k'((s^p))$, which is false. Next, the
polynomial $T^{p^n}-s$ is irreducible over $F$. Indeed, let $\gamma$ be a root
in an algebraic closure. Then $T^{p^n}-s=(T-\gamma)^{p^n}$, and a monic factor
of degree $d$ with $0<d<p^n$ is $(T-\gamma)^d$, whose constant term shows that
$\gamma^d\in F$. Write $p^j=\gcd(d,p^n)$, so that $j<n$. Since $\gamma^{p^n}=s$
lies in $F$, we get $\gamma^{p^j}\in F$, and
$s=(\gamma^{p^j})^{p^{n-j}}\in F^p$, a contradiction. Hence,
$F\otimes_{K'}K'(s^{1/p^n})\cong F[T]/(T^{p^n}-s)$ is a field for every $n$,
and $F\otimes_{K'}L$, a direct limit of fields, is a field. For every affine
open subset $U=\Spec A$ of $C$, the ring $A\otimes_{K'}L$ is contained in
$F\otimes_{K'}L$, since $L$ is flat over $K'$. Hence, $C_L$ is reduced, and $C$
is geometrically reduced \cite[Cor.~3.2.14(a)]{Liu2002}. Being geometrically
reduced and geometrically irreducible, $C$ is geometrically integral.
\end{proof}

If $K$ has characteristic $p$, the curve $C$ need not be smooth over $K'$
\cite[Ex.~7.3.15]{Liu2002}.

For blow-ups of regular schemes, we use \cite[Thm.~8.1.19]{Liu2002}: the
blow-up of a regular scheme of dimension two at a closed point $Q$ is regular,
and its exceptional curve is isomorphic to $\PP^1_{\kappa(Q)}$. Following
Saltman \cite[\S2]{Saltman2007}, we blow up closed points until the closed fiber
and the ramification locus together have strict normal crossings.

\begin{lemma}\label{lem:models}
Let $K$ be a non-archimedean local field, let $C$ be a regular, projective, and
geometrically integral curve over $K$, and let $F=K(C)$.
\begin{enumerate}
\item The curve $C$ has a model. Every model $\Xc$ of $C$ is projective over
  $\mathcal{O}_K$, and $\Xc_s$ is connected. Every closed point $Q$ of $\Xc$ lies
  on $\Xc_s$, its residue field $\kappa(Q)$ is finite, and
  $\mathcal{O}_{\Xc,Q}$ is a regular local ring of dimension two.
\item Let $\alpha\in\Br(F)$, and let $\Xc$ be a model of $C$. Then $H_\alpha$
  is the union of finitely many horizontal prime divisors, each of which is the
  closure of a closed point of $C$.
\item Let $\alpha\in\Br(F)$, and let $\Xc$ be a model of $C$. There is a finite
  sequence of blow-ups of closed points $\Xc'\to\Xc$ such that
  $\mathcal{D}_\alpha$ has strict normal crossings on $\Xc'$.
\item Let $\alpha\in\Br(F)$, let $\Xc$ be a model of $C$ on which
  $\mathcal{D}_\alpha$ has strict normal crossings, and let $\Xc'\to\Xc$ be the
  blow-up of a closed point. Then $\Xc'$ is a model of $C$, and
  $\mathcal{D}_\alpha$ has strict normal crossings on $\Xc'$.
\item Any two models of $C$ are dominated by a third, which is obtained from
  each of them by a finite sequence of blow-ups of closed points.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We first show the following. Let $\mathcal{Y}$ be an integral scheme with a
proper flat morphism $\mathcal{Y}\to\Spec\mathcal{O}_K$ whose generic fiber has
dimension one. Then every closed point $y$ of $\mathcal{Y}$ lies on the closed
fiber $\mathcal{Y}_s$, $\kappa(y)$ is finite, and
$\dim\mathcal{O}_{\mathcal{Y},y}=2$. Indeed, a proper morphism is closed, hence
the image of $y$ is the closed point of $\Spec\mathcal{O}_K$. The point $y$ is
closed in $\mathcal{Y}_s$, which is of finite type over $\Fq$, hence $\kappa(y)$
is finite. The fiber $\mathcal{Y}_s$ is equidimensional of dimension one
\cite[Prop.~4.4.16]{Liu2002}, hence
$\mathcal{O}_{\mathcal{Y}_s,y}=\mathcal{O}_{\mathcal{Y},y}/\varpi$ has
dimension one. Since $\varpi$ is a non-zero element of the maximal ideal of the
noetherian local domain $\mathcal{O}_{\mathcal{Y},y}$, a chain of primes
containing $\varpi$ can be extended by $(0)$, and
$\dim\mathcal{O}_{\mathcal{Y},y}\le1+\dim\mathcal{O}_{\mathcal{Y},y}/\varpi$
\cite[Thm.~13.6(ii)]{Matsumura1989}. Hence, $\dim\mathcal{O}_{\mathcal{Y},y}=2$.
In particular, $\mathcal{Y}$ has dimension two.

Embed $C$ as a closed subscheme of $\PP^n_K$, and let $\mathcal{Z}$ be its
scheme-theoretic closure in $\PP^n_{\mathcal{O}_K}$. Then $\mathcal{Z}$ is
integral and projective over $\mathcal{O}_K$, with generic fiber $C$. It
dominates $\Spec\mathcal{O}_K$, hence it is flat \cite[Cor.~4.3.10]{Liu2002}.
By the previous paragraph, it has dimension two. Thus, $\mathcal{Z}$ is a fibered
surface over $\mathcal{O}_K$ \cite[Def.~8.3.1]{Liu2002}. The ring
$\mathcal{O}_K$ is complete, hence excellent \cite[Thm.~8.2.39(a)]{Liu2002}. By
Lipman's theorem \cite{Lipman1978}, in the form
\cite[Thm.~8.3.44, Cor.~8.3.45]{Liu2002}, $\mathcal{Z}$ has a desingularization
$\Xc\to\mathcal{Z}$ in the strong sense, that is, a proper birational morphism
with $\Xc$ regular that is an isomorphism above the regular locus of
$\mathcal{Z}$ \cite[Def.~8.3.39]{Liu2002}. The regular locus contains the open
subscheme $C$, hence the generic fiber of $\Xc$ is $C$. The scheme $\Xc$ is
regular and has one generic point, hence it is integral. It is proper over
$\mathcal{O}_K$ and dominates $\Spec\mathcal{O}_K$, hence it is flat. Thus,
$\Xc$ is a model of $C$.

Let $\Xc$ be any model of $C$. By the first paragraph, every closed point $Q$
lies on $\Xc_s$, $\kappa(Q)$ is finite, and $\mathcal{O}_{\Xc,Q}$ is regular of
dimension two. The fibers of $\Xc\to\Spec\mathcal{O}_K$ have dimension one
\cite[Prop.~4.4.16]{Liu2002}. By Lichtenbaum's theorem
\cite[Thm.~8.3.16]{Liu2002}, $\Xc$ is projective over $\mathcal{O}_K$. Thus,
$\Xc$ is a fibered surface whose generic fiber $C$ is geometrically connected,
hence $\Xc_s$ is connected \cite[Cor.~8.3.6(b)]{Liu2002}.

(b) Let $A$ be a central simple algebra over $F$ with class $\alpha$, of
dimension $n^2$, and let $\Spec B\subseteq\Xc$ be a non-empty affine open
subset. Choose an $F$-basis $f_1=1,f_2,\dots,f_{n^2}$ of $A$. After replacing
$B$ by a localization $B[1/g]$ with $0\neq g\in B$, the structure constants of
$A$ in this basis lie in $B$, and $\Lambda=\sum_iBf_i$ is a $B$-algebra, free
of rank $n^2$ as a $B$-module. The natural map
$\Lambda\otimes_B\Lambda^{\mathrm{op}}\to\operatorname{End}_B(\Lambda)$ is a
$B$-linear map between free modules of rank $n^4$, and it is an isomorphism
after tensoring with $F$, since $A$ is central simple. Hence, its determinant
$h\in B$ is non-zero, and $\Lambda\otimes_BB[1/h]$ is an Azumaya algebra over
$V=\Spec B[1/h]$. Thus, $\alpha$ is unramified at every point of codimension one
of $\Xc$ that lies in $V$. The complement of $V$ is a proper closed subset of
$\Xc$, and it contains only finitely many points of codimension one. A
horizontal point of codimension one lies on the generic fiber $C$ and is not its
generic point, hence it is a closed point of $C$. This proves (b).

(c) Let $\mathcal{D}_0=\mathcal{D}_\alpha$ on $\Xc$. Since $\Xc$ is regular,
$\mathcal{D}_0$ is an effective Cartier divisor, and it is excellent, since
$\mathcal{O}_K$ is \cite[Rem.~9.2.28]{Liu2002}. By the embedded resolution
theorem \cite[Thm.~9.2.26]{Liu2002}, there is a projective birational morphism
$f\colon\Xc'\to\Xc$ with $\Xc'$ regular such that $f^*\mathcal{D}_0$ is a
divisor with normal crossings in the sense of \cite[Def.~9.1.6]{Liu2002}. As in
(a), $\Xc'$ is integral, flat, and projective over $\mathcal{O}_K$. By the
factorization theorem \cite[Thm.~9.2.2]{Liu2002}, $f$ is a finite sequence of
blow-ups of closed points. Every closed point lies on the closed fiber, and a
blow-up is an isomorphism away from its center. Hence, $f$ is an isomorphism over
the generic fiber, $\Xc'$ is a model of $C$, and the horizontal points of
codimension one of $\Xc$ and $\Xc'$, with their local rings, are the same. Thus,
$H_\alpha$ on $\Xc'$ is the strict transform of $H_\alpha$ on $\Xc$, and the
support of $f^*\mathcal{D}_0$ is $(\Xc'_s)_{\mathrm{red}}\cup H_\alpha$, which
is $\mathcal{D}_\alpha$ on $\Xc'$.

Let $Q$ be a closed point of $\Xc'$. By \cite[Def.~9.1.6]{Liu2002}, the ideal
of $f^*\mathcal{D}_0$ at $Q$ is generated by $f_1^{r_1}\cdots f_m^{r_m}$, where
$0\le m\le2$, $r_i\ge1$, and $f_1,\dots,f_m$ is part of a regular system of
parameters of $\mathcal{O}_{\Xc',Q}$ \cite[Def.~4.2.14]{Liu2002}. If $m=0$,
then $Q\notin\mathcal{D}_\alpha$. Otherwise, the elements $f_i$ are distinct
prime elements of the factorial ring $\mathcal{O}_{\Xc',Q}$
\cite[Thm.~20.3]{Matsumura1989}, hence the ideal of the reduced support
$\mathcal{D}_\alpha$ at $Q$ is generated by $f_1\cdots f_m$. Completing
$f_1,\dots,f_m$ to a regular system of parameters shows that
$\mathcal{D}_\alpha$ has strict normal crossings at $Q$.

(d) Let $Q$ be the center and $E$ the exceptional curve. The scheme $\Xc'$ is
regular \cite[Thm.~8.1.19]{Liu2002}, integral, proper, and flat over
$\mathcal{O}_K$, and its generic fiber is $C$. As in (c), $\mathcal{D}_\alpha$
on $\Xc'$ is the support of the total transform of $\mathcal{D}_\alpha$ on
$\Xc$. Away from $E$, nothing changes. Let $A=\mathcal{O}_{\Xc,Q}$, and let
$(x,y)$ be a regular system of parameters of $A$ such that $\mathcal{D}_\alpha$
is $\{x=0\}$ or $\{xy=0\}$ near $Q$. The blow-up is covered near $E$ by the
spectra of $A[y']$ with $y'=y/x$ and of $A[x']$ with $x'=x/y$.

On the first chart, $E=\{x=0\}$ and $A[y']/xA[y']\cong\kappa(Q)[y']$. Hence, the
closed points of $E$ in this chart have maximal ideals $(x,g(y'))$, where $g$ is
a monic polynomial over $A$ whose reduction is irreducible over $\kappa(Q)$.
Since $\Xc'$ is regular of dimension two at such a point, $(x,g(y'))$ is a
regular system of parameters there. The total transform of $\{x=0\}$ is
$\{x=0\}$, and that of $\{xy=0\}$ is $\{x^2y'=0\}$, with support
$\{xy'=0\}$. If $g(y')=y'$, the pair $(x,y')$ is a regular system of
parameters, and $\mathcal{D}_\alpha$ is $\{x=0\}$ or $\{xy'=0\}$. Otherwise,
$y'$ is a unit at the point, and $\mathcal{D}_\alpha$ is $\{x=0\}$. The only
point of $E$ outside the first chart is the point $(x',y)$ of the second chart,
where $(x',y)$ is a regular system of parameters and $E=\{y=0\}$. There, the
total transforms of $\{x=0\}$ and of $\{xy=0\}$ are $\{x'y=0\}$ and
$\{x'y^2=0\}$, both with support $\{x'y=0\}$. Hence, $\mathcal{D}_\alpha$ has
strict normal crossings on $\Xc'$.

(e) Let $\Xc_1$ and $\Xc_2$ be models of $C$. The fiber product
$\Xc_1\times_{\mathcal{O}_K}\Xc_2$ is projective over $\mathcal{O}_K$ by (a),
and its generic fiber is $C\times_KC$. Let $\mathcal{Z}$ be the closure of the
diagonal of $C$ in it, with its reduced structure. As in (a), $\mathcal{Z}$ is a
fibered surface with generic fiber $C$, and a desingularization
$\Xc_3\to\mathcal{Z}$ in the strong sense is a model of $C$. The projections
$\Xc_3\to\Xc_i$ are birational morphisms of regular fibered surfaces, hence
finite sequences of blow-ups of closed points \cite[Thm.~9.2.2]{Liu2002}.
\end{proof}

By Lemma~\ref{lem:models}(c) and~(d), every model can be blown up to one on
which $\mathcal{D}_\alpha$ has strict normal crossings, and this property is
preserved by every further blow-up of a closed point, in particular by those of
Theorem~\ref{thm:cleaning}.

\begin{lemma}\label{lem:snc-fiber}
Let $K$ be a non-archimedean local field, let $C$ be a regular, projective, and
geometrically integral curve over $K$, let $F=K(C)$, let $\alpha\in\Br(F)$, and
let $\Xc$ be a model of $C$ on which $\mathcal{D}_\alpha$ has strict normal
crossings. Then $(\Xc_s)_{\mathrm{red}}$ has strict normal crossings, every
component of $\Xc_s$ is regular, and every closed point of $\Xc$ lies on at most
two components.
\end{lemma}

\begin{proof}
Let $Q$ be a closed point of $\Xc$. By Lemma~\ref{lem:models}(a), $Q$ lies on
$\Xc_s$, hence on $\mathcal{D}_\alpha$. Let $(x,y)$ be a regular system of
parameters of $\mathcal{O}_{\Xc,Q}$ such that the ideal of $\mathcal{D}_\alpha$
at $Q$ is $(x)$ or $(xy)$. The rings $\mathcal{O}_{\Xc,Q}/x$ and
$\mathcal{O}_{\Xc,Q}/y$ are regular local rings of dimension one
\cite[Thm.~14.2]{Matsumura1989}, hence domains. Thus, $x$ and $y$ are prime
elements, and the irreducible components of $\mathcal{D}_\alpha$ through $Q$
are $\{x=0\}$, and $\{y=0\}$ in the second case. The fiber $\Xc_s$ has pure
dimension one \cite[Prop.~4.4.16]{Liu2002}, and
$(\Xc_s)_{\mathrm{red}}\subseteq\mathcal{D}_\alpha$. Hence, every component of
$\Xc_s$ through $Q$ is $\{x=0\}$ or $\{y=0\}$, and at most two components pass
through $Q$. After exchanging $x$ and $y$, the ideal of
$(\Xc_s)_{\mathrm{red}}$ at $Q$ is $(x)$ or $(x)\cap(y)=(xy)$, since $x$ and
$y$ are non-associate primes of the factorial ring $\mathcal{O}_{\Xc,Q}$
\cite[Thm.~20.3]{Matsumura1989}. Thus, $(\Xc_s)_{\mathrm{red}}$ has strict
normal crossings at $Q$. The local ring of a component at $Q$ is
$\mathcal{O}_{\Xc,Q}/x$ or $\mathcal{O}_{\Xc,Q}/y$, which is regular, and its
local ring at its generic point is a field. Hence, every component is regular.
\end{proof}

\begin{lemma}\label{lem:multiplicities}
Let $K$ be a non-archimedean local field, let $\Xc$ be a model of a regular,
projective, and geometrically integral curve over $K$, and let
$\mathcal{D}\subseteq\Xc$ be a reduced closed subscheme with strict normal
crossings that contains $(\Xc_s)_{\mathrm{red}}$. Let $Q$ be a closed point of
$\Xc$, and let $R_Q$ be the completion of $\mathcal{O}_{\Xc,Q}$.
\begin{enumerate}
\item For every component $E$ through $Q$, there is a regular system of
  parameters $(x,y)$ of $\mathcal{O}_{\Xc,Q}$ such that $E=\{x=0\}$ near $Q$
  and $\mathcal{D}$ is $\{x=0\}$ or $\{xy=0\}$ near $Q$.
\item Let $(x,y)$ be as in \textup{(a)}. Then $R_Q$ is a two-dimensional
  complete regular local ring with regular system of parameters $(x,y)$ and
  finite residue field $\kappa(Q)$. It is factorial, the elements $x$ and $y$ are
  prime in $R_Q$, and
  \[
  \varpi=\eta\,x^{m_1}y^{m_2},\qquad \eta\in\mathcal{O}_{\Xc,Q}^\times,
  \]
  where $m_1=\operatorname{mult}(E)\ge1$, and $m_2=\operatorname{mult}(\{y=0\})$
  if $\{y=0\}$ is a component and $m_2=0$ otherwise. If $K$ is a finite
  extension of $\Qp$, then
  \[
  p=\varepsilon\,x^{e_1}y^{e_2},\qquad \varepsilon\in\mathcal{O}_{\Xc,Q}^\times,
  \]
  where $e_1=v_x(p)=e_Km_1$ and $e_2=v_y(p)=e_Km_2$.
\item The map $(Q,E)\mapsto xR_Q$, with $x$ as in \textup{(a)}, is a bijection
  from the set of branches at $Q$ to the set of height-one primes of $R_Q$ that
  contain $\varpi$.
\item Let $\wp=(Q,E)$ be a branch, and let $(x,y)$ be as in \textup{(a)}. The
  localization of $R_Q$ at $xR_Q$ is a discrete valuation ring with
  uniformizer $x$. Let $F_\wp$ be the fraction field of its completion. Then
  $F_\wp$ is a complete discretely valued field with residue field
  $\kappa(Q)((\bar y))$, and $v_{F_\wp}(\varpi)=\operatorname{mult}(E)$. If $K$
  is a finite extension of $\Qp$, then $F_\wp$ is a two-dimensional local field with
  $e=e_K\operatorname{mult}(E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:models}(a), the ring $\mathcal{O}_{\Xc,Q}$ is regular of
dimension two. Let $(x,y)$ be a regular system of parameters such that the
ideal of $\mathcal{D}$ at $Q$ is $(x)$ or $(xy)$. The components of
$\mathcal{D}$ through $Q$ are then $\{x=0\}$, and $\{y=0\}$ in the second case.
Since $E\subseteq\mathcal{D}$, after exchanging $x$ and $y$ we have
$E=\{x=0\}$ near $Q$.

(b) For every $n$, we have
$R_Q/\mathfrak{m}^nR_Q=\mathcal{O}_{\Xc,Q}/\mathfrak{m}^n$, where $\mathfrak{m}$
is the maximal ideal of $\mathcal{O}_{\Xc,Q}$. Hence, $R_Q$ has the same
Hilbert--Samuel function as $\mathcal{O}_{\Xc,Q}$. Thus, it has dimension two, and
its maximal ideal $\mathfrak{m}R_Q$ is generated by $x$ and $y$. Hence, $R_Q$ is
regular with regular system of parameters $(x,y)$, and it is factorial
\cite[Thm.~20.3]{Matsumura1989}. Its residue field $\kappa(Q)$ is finite by
Lemma~\ref{lem:models}(a). The ring $\mathcal{O}_{\Xc,Q}/x$ is a
one-dimensional regular local ring \cite[Thm.~14.2]{Matsumura1989}, that is, a
discrete valuation ring with uniformizer $\bar y$. Its completion is
$R_Q/xR_Q$ \cite[Thm.~8.7]{Matsumura1989}, which is therefore a complete
discrete valuation ring with uniformizer $\bar y$. Hence, $x$ is prime in $R_Q$,
and $y\notin xR_Q$. The same argument with $x$ and $y$ exchanged shows that $y$
is prime in $R_Q$.

The ring $\mathcal{O}_{\Xc,Q}$ is factorial, and the height-one primes
containing $\varpi$ are the ideals of the components of $\Xc_s$ through $Q$,
generated by $x$, and by $y$ if $\{y=0\}$ is a component. Hence,
$\varpi=\eta x^{m_1}y^{m_2}$ with $\eta\in\mathcal{O}_{\Xc,Q}^\times$. Here
$m_1=v_E(\varpi)=\operatorname{mult}(E)$, since the localization of
$\mathcal{O}_{\Xc,Q}$ at $(x)$ is the valuation ring of $v_E$, and similarly
for $m_2$. We have $m_1\ge1$, since $\varpi$ vanishes on $E$. If $K$ is a finite
extension of $\Qp$, then $p=\eta_0\varpi^{e_K}$ with
$\eta_0\in\mathcal{O}_K^\times$, which gives the formula for $p$ with
$\varepsilon=\eta_0\eta^{e_K}$. Since $x$ and
$y$ are distinct primes of $R_Q$, we have $v_x(p)=e_Km_1$ and
$v_y(p)=e_Km_2$.

(c) The ring $R_Q$ is factorial, hence its height-one primes are principal,
generated by prime elements. By (b), the prime elements dividing $\varpi$ are,
up to units, $x$, and $y$ if $m_2>0$. These correspond to the components
$\{x=0\}$ and $\{y=0\}$ of $\Xc_s$ through $Q$. The ideal $xR_Q$ depends only
on $E$, since $x$ generates the ideal of $E$ in $\mathcal{O}_{\Xc,Q}$.

(d) The localization of $R_Q$ at the prime $xR_Q$ is a noetherian local domain
of positive dimension whose maximal ideal is generated by $x$. Hence, it is a
discrete valuation ring with uniformizer $x$ \cite[Thm.~11.2]{Matsumura1989}.
Its residue field is the fraction field of $R_Q/xR_Q$, and completion does not
change it. Since $\varpi=\eta x^{m_1}y^{m_2}$ with $y$ a unit in this
localization, we have $v_{F_\wp}(\varpi)=m_1=\operatorname{mult}(E)$. Since
$m_1\ge1$, the ring $R_Q/xR_Q$ is an algebra over
$\mathcal{O}_K/\varpi\mathcal{O}_K=\Fq$, and by (b) it is a complete discrete
valuation ring with uniformizer $\bar y$ and residue field $\kappa(Q)$. By Cohen's structure theorem
\cite[Thm.~28.3(ii) and Thm.~29.7]{Matsumura1989}, it is isomorphic to
$\kappa(Q)[[\bar y]]$. Hence, the residue field of $F_\wp$ is
$\kappa(Q)((\bar y))$. If $K$ is a finite extension of $\Qp$, then $F_\wp$ has characteristic $0$,
its residue field $\kappa(Q)((\bar y))$ has characteristic $p$, since
$\kappa(Q)$ is a finite extension of the residue field $\Fq$ of $K$, and
$v_{F_\wp}(p)=e_Km_1$ by (b).
\end{proof}

\subsection{The patching set-up}\label{ssec:prelim-patching}

We follow \cite[Notation~3.3]{HHK2009} and \cite[\S3.0.1]{HHK2014}, which go back
to \cite[\S\S4, 6]{HH2010}. Let $K$ be a non-archimedean local field, let $C$
be a regular, projective, and geometrically integral curve over $K$, and let
$F=K(C)$.

\begin{definition}\label{def:patching}
Let $\Xc$ be a model of $C$ on which $(\Xc_s)_{\mathrm{red}}$ has strict normal
crossings.
\begin{enumerate}
\item Let $\Pcal$ be a non-empty finite set of closed points of $\Xc$ that
  contains every node, and let $\Ucal$ be the set of connected components of
  $\Xc_s\smallsetminus\Pcal$.
\item For a closed point $Q$ of $\Xc$, let $R_Q$ be the completion of
  $\mathcal{O}_{\Xc,Q}$, and set $F_Q=\Frac R_Q$.
\item For $U\in\Ucal$, let $R_U\subseteq F$ be the ring of rational functions
  that lie in $\mathcal{O}_{\Xc,P}$ for every $P\in U$, let $\widehat R_U$ be
  its $\varpi$-adic completion, and set $F_U=\Frac\widehat R_U$.
\item For a branch $\wp$, let $F_\wp$ be the field of
  Lemma~\ref{lem:multiplicities}(d), with $\mathcal{D}=(\Xc_s)_{\mathrm{red}}$.
\item For a component $E$, let $F_E$ be the completion of $F$ with respect to
  $v_E$.
\item The \emph{reduction graph} $\Gamma$ of $\Xc$ is the graph with one vertex
  for each component and one vertex for each node, and with one edge for each
  branch $(Q,E)$ at a node $Q$, joining $Q$ and $E$.
\end{enumerate}
\end{definition}

The rings $R_Q$ and $\widehat R_U$ are domains \cite[Notation~3.3]{HHK2009},
hence $F_Q$ and $F_U$ are fields. By Lemma~\ref{lem:multiplicities}(c), the
branches at $Q$ correspond to the height-one primes of $R_Q$ that contain
$\varpi$, which are the branches of \cite[Notation~3.3]{HHK2009}, and $F_\wp$
is the field denoted in the same way there.

\begin{lemma}\label{lem:patching-fields}
Let $\Xc$, $\Pcal$, and $\Ucal$ be as in Definition~\ref{def:patching}.
\begin{enumerate}
\item Every $U\in\Ucal$ equals $E\smallsetminus\Pcal$ for a unique component
  $E$, and every component arises in this way.
\item Let $\wp=(Q,E)$ be a branch. There are natural inclusions
  $F\subseteq F_Q\subseteq F_\wp$ and $F\subseteq F_E\subseteq F_\wp$, and the
  valuation of $F_\wp$ restricts to $v_E$ on $F_E$.
\item Let $Q\in\Pcal$, let $\wp=(Q,E)$ be a branch, and let
  $U=E\smallsetminus\Pcal$. Then there are natural inclusions
  $F_U\subseteq F_E\subseteq F_\wp$, and their composite is the inclusion
  $F_U\subseteq F_\wp$ of \cite[Notation~3.3]{HHK2009}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E$ be a component. The set $E\smallsetminus\Pcal$ is a non-empty open
subset of the irreducible curve $E$, since $\Pcal$ is finite. Hence, it is
irreducible and connected. Two distinct components meet only in nodes, which lie
in $\Pcal$. Hence, the sets $E\smallsetminus\Pcal$ are pairwise disjoint, and
they cover $\Xc_s\smallsetminus\Pcal$. Each of them is closed in
$\Xc_s\smallsetminus\Pcal$, and there are finitely many, hence each is also
open. Thus, they are the connected components of $\Xc_s\smallsetminus\Pcal$.

(b) The map $\mathcal{O}_{\Xc,Q}\to R_Q$ is faithfully flat
\cite[Thm.~8.14]{Matsumura1989}, hence injective, and
$R_Q\subseteq(R_Q)_{xR_Q}\subseteq\widehat{(R_Q)}_{xR_Q}$, where $x$ is as in
Lemma~\ref{lem:multiplicities}(a). This gives $F\subseteq F_Q\subseteq F_\wp$.
Let $f\in\mathcal{O}_{\Xc,Q}$ be non-zero, and write $f=x^mg$ in the factorial
ring $\mathcal{O}_{\Xc,Q}$ with $g\notin x\mathcal{O}_{\Xc,Q}$. Then $v_E(f)=m$.
By faithful flatness, $xR_Q\cap\mathcal{O}_{\Xc,Q}=x\mathcal{O}_{\Xc,Q}$
\cite[Thm.~7.5(ii)]{Matsumura1989}, hence $g\notin xR_Q$, and
$v_{F_\wp}(f)=m$. Thus, the valuation of $F_\wp$ restricts to $v_E$ on $F$.
Since $F_\wp$ is complete, the inclusion of $F$ extends uniquely to an isometric
embedding $F_E\to F_\wp$.

(c) The ring $R_U$ is contained in the local ring $\mathcal{O}_{\Xc,E}$ of $\Xc$
at the generic point of $E$, which is the valuation ring of $v_E$ on $F$. Since
$v_E(\varpi^n)=n\operatorname{mult}(E)\ge n$, the inclusion
$R_U\to\mathcal{O}_{\Xc,E}$ is continuous for the $\varpi$-adic topology on
$R_U$ and the $v_E$-adic topology on $\mathcal{O}_{\Xc,E}$. Hence, it extends to
a continuous map $\widehat R_U\to\widehat{\mathcal{O}}_{\Xc,E}$ into the
valuation ring of $F_E$. Composing with the inclusion of this valuation ring
into $\widehat R_\wp=\widehat{(R_Q)}_{xR_Q}$, which is continuous by (b), gives
a continuous map $\widehat R_U\to\widehat R_\wp$. On the dense subring $R_U$, it
agrees with the inclusion of \cite[Notation~3.3]{HHK2009}, which is also
continuous for the $\varpi$-adic topologies. Hence, the two maps coincide. Since
the latter is injective, so is $\widehat R_U\to\widehat{\mathcal{O}}_{\Xc,E}$.
Passing to fraction fields gives $F_U\subseteq F_E\subseteq F_\wp$, with
composite the inclusion of \cite[Notation~3.3]{HHK2009}.
\end{proof}

\begin{lemma}\label{lem:same-cycles}
Let $\Xc$, $\Pcal$, and $\Ucal$ be as in Definition~\ref{def:patching}, and let
$\Gamma_{\Xc,\Pcal}$ be the reduction graph of \cite[\S3.0.1]{HHK2014}, whose
vertices are the points of $\Pcal$ and the elements of $\Ucal$, and whose edges
are the branches at points of $\Pcal$. Then $\Gamma_{\Xc,\Pcal}$ is obtained
from $\Gamma$ by replacing each component $E$ by $E\smallsetminus\Pcal$ and
attaching one edge and one new vertex of degree one for each point of $\Pcal$
that is not a node. The graphs $\Gamma$ and $\Gamma_{\Xc,\Pcal}$ have the same
cycles.
\end{lemma}

\begin{proof}
Since $\Xc_s$ is connected (Lemma~\ref{lem:models}(a)), every component
contains a point of $\Pcal$: either $\Xc_s$ is irreducible, or every component
meets another one in a node. At a node, exactly two components meet. Hence,
every vertex of $\Gamma$ given by a node has degree two. A point of $\Pcal$ that
is not a node lies on exactly one component, and there is exactly one branch at
it. By Lemma~\ref{lem:patching-fields}(a), the components $E$ correspond to the
elements $E\smallsetminus\Pcal$ of $\Ucal$. Thus, $\Gamma_{\Xc,\Pcal}$ is
obtained from $\Gamma$ by replacing each component $E$ by $E\smallsetminus\Pcal$
and attaching one edge and one new vertex of degree one for each point of
$\Pcal$ that is not a node. Attaching a vertex of degree one creates no cycle,
hence $\Gamma$ and $\Gamma_{\Xc,\Pcal}$ have the same cycles.
\end{proof}

\section{The local--global principle}\label{sec:lgp}

This section proves Theorem~\ref{thm:lgp}, which reduces the cyclicity of a
class $\alpha\in\Br(F)[p]$ to the four conditions of \S\ref{ssec:intro-proof}
on a regular model, and Proposition~\ref{prop:components}, which gives
\hyp{Components} for classes of index $p$. The proof of Theorem~\ref{thm:lgp}
uses the field patching of Harbater, Hartmann, and Krashen
\cite{HH2010,HHK2009,HHK2014,HHK2015}.

\subsection{Setting}

Throughout this section, $T$ is a complete discrete valuation ring of
characteristic $0$, with uniformizer $\varpi$ and perfect residue field $k$ of
characteristic $p$. Let $\Xc$ be a regular integral scheme that is projective
and flat over $T$ of relative dimension one, and assume that
$(\Xc_s)_{\mathrm{red}}$ is a strict normal crossings divisor on $\Xc$. Let $F$
be the function field of $\Xc$, and let $\alpha\in\Br(F)[p]$. If $K$ is a
finite extension of $\Qp$, the models of Lemma~\ref{lem:models} on which
$(\Xc_s)_{\mathrm{red}}$ has strict normal crossings are of this kind, with
$T=\mathcal{O}_K$.

\begin{lemma}\label{lem:lgp-connected}
The closed fiber $\Xc_s$ is connected.
\end{lemma}

\begin{proof}
The ring $B=\mathcal{O}_{\Xc}(\Xc)$ is a domain, finite over $T$
\cite[Thm.~5.3.2(a)]{Liu2002}. Since $B$ is finite over the complete local ring
$T$, it is semilocal and complete for the $\varpi B$-adic topology
\cite[Thm.~8.7]{Matsumura1989}. This is the $\mathrm{rad}(B)$-adic topology,
since $B/\varpi B$ is artinian. Hence, $B$ is a product of local rings
\cite[Thm.~8.15]{Matsumura1989}. Being a domain, it is local. The scheme $\Xc$ is
projective over $B$, and the fiber of $\Xc\to\Spec B$ over the closed point is
connected by Zariski's connectedness principle \cite[Thm.~5.3.15]{Liu2002}. As a
set, this fiber is $\Xc_s$.
\end{proof}

Components, nodes, and branches of $\Xc$, the rings $R_Q$, and the fields
$F_Q$, $F_U$, $F_E$, and $F_\wp$ are defined as in
Definitions~\ref{def:curves} and~\ref{def:patching}, with $T$ in place of
$\mathcal{O}_K$ and $k$ in place of $\Fq$. The rings $R_Q$ and $\widehat R_U$
are domains \cite[Notation~3.3]{HHK2009}, hence $F_Q$ and $F_U$ are fields.

\begin{lemma}\label{lem:lgp-setting}
\begin{enumerate}
\item Every closed point $Q$ of $\Xc$ lies on $\Xc_s$, its residue field
  $\kappa(Q)$ is finite over $k$, and $\mathcal{O}_{\Xc,Q}$ is a regular local
  ring of dimension two.
\item Every component of $\Xc_s$ is regular, and every closed point of $\Xc$
  lies on at most two components.
\item Lemma~\ref{lem:multiplicities}\textup{(a)--(d)}, with
  $\mathcal{D}=(\Xc_s)_{\mathrm{red}}$, and Lemmas~\ref{lem:patching-fields}
  and~\ref{lem:same-cycles} hold for $\Xc$, with the following changes. The
  field $\kappa(Q)$ is finite over $k$, the formula for $p$ in
  Lemma~\ref{lem:multiplicities}\textup{(b)} holds with $v_T(p)$ in place of
  $e_K$, and the field $F_\wp$ of
  Lemma~\ref{lem:multiplicities}\textup{(d)} is a complete discretely valued
  field of characteristic $0$ with residue field $\kappa(Q)((\bar y))$.
\item The branches at a closed point $Q$ correspond to the height-one primes of
  $R_Q$ that contain $\varpi$, these are the branches of
  \cite[Notation~3.3]{HHK2009}, and $F_\wp$ is the completion of $F_Q$ at the
  discrete valuation defined by $\wp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first paragraph of the proof of Lemma~\ref{lem:models}(a) uses only that
the scheme is integral, proper, and flat over a complete discrete valuation
ring, with generic fiber of dimension one, and that its closed fiber is of
finite type over the residue field. With $T$ in place of $\mathcal{O}_K$ and $k$
in place of $\Fq$, it shows that $Q$ lies on $\Xc_s$, that $\kappa(Q)$ is finite
over $k$, and that $\dim\mathcal{O}_{\Xc,Q}=2$. The ring $\mathcal{O}_{\Xc,Q}$
is regular, since $\Xc$ is.

(b) Let $Q$ be a closed point. By (a), $Q$ lies on $\Xc_s$. Let $(x,y)$ be a
regular system of parameters of $\mathcal{O}_{\Xc,Q}$ such that the ideal of
$(\Xc_s)_{\mathrm{red}}$ at $Q$ is $(x)$ or $(xy)$. The rings
$\mathcal{O}_{\Xc,Q}/x$ and $\mathcal{O}_{\Xc,Q}/y$ are regular local rings of
dimension one \cite[Thm.~14.2]{Matsumura1989}, hence domains. Thus, $x$ and $y$
are prime, and the components through $Q$ are $\{x=0\}$, and $\{y=0\}$ in the
second case. Their local rings at $Q$ are $\mathcal{O}_{\Xc,Q}/x$ and
$\mathcal{O}_{\Xc,Q}/y$, which are regular, and the local ring of a component at
its generic point is a field. Hence, every component is regular, and at most
two components pass through $Q$.

(c) Besides the definitions, the proofs of these lemmas use only (a), (b), the
regularity of $\Xc$, the strict normal crossings of $(\Xc_s)_{\mathrm{red}}$,
and the connectedness of $\Xc_s$, which is Lemma~\ref{lem:lgp-connected}. In
the proof of Lemma~\ref{lem:multiplicities}(b), we have $p=\eta_0\varpi^{v_T(p)}$
with $\eta_0\in T^\times$. In the proof of Lemma~\ref{lem:multiplicities}(d),
the ring $R_Q/xR_Q$ is an algebra over $T/\varpi T=k$, since $m_1\ge1$, and it is
a complete discrete valuation ring with uniformizer $\bar y$ and residue field
$\kappa(Q)$. Hence, it is isomorphic to $\kappa(Q)[[\bar y]]$
\cite[Thm.~28.3(ii) and Thm.~29.7]{Matsumura1989}. The field $F_\wp$ contains
$F$, hence it has characteristic $0$.

(d) By (c) and Lemma~\ref{lem:multiplicities}(c), the branches at $Q$
correspond to the height-one primes of $R_Q$ that contain $\varpi$. These are
the branches of \cite[Notation~3.3]{HHK2009}. By
Lemma~\ref{lem:multiplicities}(d), the field $F_\wp$ is the fraction field of
the completion of the localization of $R_Q$ at such a prime $xR_Q$, that is,
the completion of $F_Q$ at the discrete valuation defined by $\wp$.
\end{proof}

Let $\Pcal$ be a non-empty finite set of closed points of $\Xc_s$ that contains
all nodes and meets every component, and let $\Ucal$ be the set of connected
components of $\Xc_s\smallsetminus\Pcal$. By
Lemma~\ref{lem:patching-fields}(a), $\Ucal=\{E\smallsetminus\Pcal : E \text{ a
component of } \Xc_s\}$, and each $U\in\Ucal$ is affine, being a proper open
subset of a projective curve. This is the setting of \cite[\S3.0.1]{HHK2014},
with $\Xc$ in the role of $\widehat{X}$.

Let $\Gamma$ be the reduction graph of $\Xc$
(Definition~\ref{def:patching}(f)). It is bipartite. Since a component has
exactly one branch at each of its points (Lemma~\ref{lem:lgp-setting}(b)), two
vertices are joined by at most one
edge. A \emph{cycle} of $\Gamma$ is a sequence $v_1,\dots,v_n$ of $n\ge3$
distinct vertices such that $v_i$ and $v_{i+1}$ are joined by an edge for
$1\le i<n$, and so are $v_n$ and $v_1$. These $n$ edges are the edges of the
cycle. A \emph{forest} is a graph without cycles.

For a field $L\supseteq F$, we write $\chi|_L$ for the restriction of a
character $\chi$. If $L\subseteq L'$, then $L'(\chi|_{L'})$ contains a copy of
$L(\chi)$ over $L$, hence restriction maps $\Spl(\alpha,L)$ into
$\Spl(\alpha,L')$. Splitting sets, norm groups $N_\chi$, and $\Ann_L$ are as in
Definition~\ref{def:spl}, linked characters and chains as in
Definition~\ref{def:linked}, and exact chains and flexible classes as in
Definition~\ref{def:exact}. We use Lemma~\ref{lem:albert}(a) and~(b) freely.

\subsection{Patching}

\begin{proposition}\label{prop:hhk-chars}
Let $\Pcal$ be a non-empty finite set of closed points of $\Xc_s$ that contains
all nodes and meets every component, and let $\Ucal$ be the set of connected
components of $\Xc_s\smallsetminus\Pcal$. For each $\xi\in\Pcal\sqcup\Ucal$,
let $\chi_\xi\in H^1(F_\xi)$. Assume that $\chi_Q|_{F_\wp}=\chi_U|_{F_\wp}$
for every $Q\in\Pcal$, every $U\in\Ucal$, and every branch $\wp$ at $Q$ of the
component that contains $U$. Then there is $\chi\in H^1(F)$ with
$\chi|_{F_\xi}=\chi_\xi$ for every $\xi\in\Pcal\sqcup\Ucal$.
\end{proposition}

\begin{proof}
The scheme $\Xc$ is a projective, integral, and normal curve over the complete
discrete valuation ring $T$, and $\Pcal$ contains every point at which two
components of $\Xc_s$ meet. This is the standing hypothesis of
\cite[\S3.0.1]{HHK2014}. Let $\mathcal{B}$ be the set of branches at the points
of $\Pcal$. By \cite[Thm.~3.1.1]{HHK2014}, the fields $F_\xi$ for
$\xi\in\Pcal\sqcup\Ucal\sqcup\mathcal{B}$ form a $\Gamma/F$-field for the
bipartite graph with vertex set $\Pcal\sqcup\Ucal$ and edge set
$\mathcal{B}$, and patching holds for finite-dimensional vector spaces over it.
This graph is connected, since $\Xc_s$ is connected
(Lemma~\ref{lem:lgp-connected}). By the implication (ii)$\Rightarrow$(iii) of \cite[Thm.~2.1.4]{HHK2014},
patching then holds for torsors under every linear algebraic group over $F$,
that is, under every smooth closed subgroup of some $\GL_{n,F}$
\cite[\S2.1.2]{HHK2014}. The constant group $\Zmod{p}$ is such a group. It is
finite and étale, and permutation matrices
embed it as a closed subgroup of $\GL_{p,F}$.

Patching for $\Zmod{p}$-torsors means that base change from
$\Zmod{p}$-torsors over $F$ to $\Zmod{p}$-torsor patching problems is an
equivalence of categories. We use only that it is essentially surjective. For
each vertex $\xi$, let $T_\xi$ be a $\Zmod{p}$-torsor over $F_\xi$ with class
$\chi_\xi$. For an edge $\wp$ joining $Q$ and $U$, the torsors $(T_Q)_{F_\wp}$
and $(T_U)_{F_\wp}$ have the same class $\chi_Q|_{F_\wp}=\chi_U|_{F_\wp}$,
hence they are isomorphic. Let $T_\wp=(T_U)_{F_\wp}$, and choose an isomorphism
$(T_Q)_{F_\wp}\to T_\wp$. This defines a patching problem, which is isomorphic
to the base change of a $\Zmod{p}$-torsor $T'$ over $F$. Thus,
$T'_{F_\xi}\cong T_\xi$ for every vertex $\xi$, and the class $\chi$ of $T'$
satisfies $\chi|_{F_\xi}=\chi_\xi$.
\end{proof}

Let $A$ be
a central simple $F$-algebra with class $\alpha$, let $\chi\in H^1(F)$, and set
$N=F(\chi)$. Let
\[
H_\chi=\Weil{N/F}\bigl(\SB(A\otimes_F N)\bigr),\qquad
\mathcal{G}_\chi=\Weil{N/F}\bigl(\GL_1(A\otimes_F N)\bigr),
\]
where $\Weil{N/F}$ denotes Weil restriction. They exist as separated
$F$-schemes of finite type, since $N/F$ is finite étale and
$\SB(A\otimes_FN)$ is projective \cite[\S7.6, Thm.~4, Prop.~5]{BLR1990}.

\begin{lemma}\label{lem:lgp-H}
Let $A$, $\chi$, $N$, $H_\chi$, and $\mathcal{G}_\chi$ be as above.
\begin{enumerate}
\item For every field $L\supseteq F$,
  \begin{equation}\label{eq:lgp-H}
  H_\chi(L)\neq\emptyset \iff \alpha_{L(\chi|_L)}=0 \iff \chi|_L\in\Spl(\alpha,L).
  \end{equation}
\item The group $\mathcal{G}_\chi$ is rational and connected, it is a closed
  subgroup of $\GL(A\otimes_FN)$, and it acts transitively on the points of
  $H_\chi$ in the sense of \cite[\S3, before Thm.~3.7]{HHK2009}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $L\supseteq F$ be a field. The algebra $N\otimes_FL$ is a product
$\prod_jL_j$ of fields, each isomorphic over $L$ to $L(\chi|_L)$. Hence,
$H_\chi(L)=\prod_j\SB(A_{L_j})(L_j)$, and~\eqref{eq:lgp-H} follows.

(b) The group $\mathcal{G}_\chi$ is the group of units of the finite-dimensional $F$-algebra
$A\otimes_FN$. It is a Zariski-open subset of an affine space, hence rational
and connected, and, acting on $A\otimes_FN$ by left multiplication, it is a closed
subgroup of $\GL(A\otimes_FN)$. For a field
$L\supseteq F$, the group $\mathcal{G}_\chi(L)=\prod_j(A_{L_j})^\times$ acts on
$H_\chi(L)$ factor by factor. If $H_\chi(L)\neq\emptyset$, then every $A_{L_j}$
is split, $\SB(A_{L_j})(L_j)$ is the set of points of a projective space over
$L_j$, and the group of units of $A_{L_j}$ acts transitively on it. Thus,
$\mathcal{G}_\chi$ acts transitively on the points of $H_\chi$ in the sense of
\cite[\S3, before Thm.~3.7]{HHK2009}.
\end{proof}

\subsection{Kummer descent}

Characters are constructed by Kummer theory over a field containing $\zeta_p$,
followed by descent. Let $L$ be a
field of characteristic $0$, fix a primitive $p$-th root of unity $\zeta_p$ in
an algebraic closure, and let $L'=L(\zeta_p)$, $\Delta_L=\Gal(L'/L)$, and
$\omega_L\colon\Delta_L\to\Fpx$ the cyclotomic character, so that
$\sigma(\zeta_p)=\zeta_p^{\omega_L(\sigma)}$. Let
$\kum\colon L'^\times/L'^{\times p}\to H^1(L')$ be the map of
Definition~\ref{def:spl}(d), with $\zeta=\zeta_p$. It is an isomorphism by
Kummer theory.

\begin{lemma}\label{lem:kummer-descent}
Let $L$, $L'$, $\Delta_L$, $\omega_L$, and $\kum$ be as above.
\begin{enumerate}
\item Restriction from $L$ to $L'$ is injective on $H^1(L)$ and on $H^2(L)$, and
  \begin{equation}\label{eq:lgp-kum}
  \res\bigl(H^1(L)\bigr)=\bigl\{\kum(a) : \sigma(a)\equiv a^{\omega_L(\sigma)}
  \bmod L'^{\times p} \text{ for all } \sigma\in\Delta_L\bigr\}.
  \end{equation}
\item Let $a,b\in L'^\times$, and let $M=L'[X]/(X^p-b)$, with norm
  $\Nm\colon M^\times\to L'^\times$. Then
  \begin{equation}\label{eq:lgp-norm}
  (\kum(a),b)=0 \iff a\in\Nm(M^\times).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The order of $\Delta_L$ divides $p-1$, hence it is prime to $p$. Since
corestriction composed with restriction is multiplication by $|\Delta_L|$,
restriction is injective on $H^1(L)$ and on $H^2(L)$. By the Hochschild--Serre
spectral sequence, it identifies $H^1(L)$ with the group of
$\Delta_L$-invariants of $H^1(L')$. The Kummer map is $\Delta_L$-equivariant, and the identification
$\mu_p\cong\Zmod{p}$ twists the action of $\sigma\in\Delta_L$ by
$\omega_L(\sigma)$, so that $\sigma$ carries $\kum(a)$ to
$\omega_L(\sigma)^{-1}\kum(\sigma(a))$. This gives~\eqref{eq:lgp-kum}.

(b) By graded commutativity of the cup product,
$(\kum(a),b)=-(\kum(b),a)$, and the latter vanishes if and only if $a\in
N_{\kum(b)}$. If $b\notin L'^{\times p}$, then $M=L'(\kum(b))$ and
$N_{\kum(b)}=\Nm(M^\times)$. If $b\in L'^{\times p}$, then $\kum(b)=0$,
$N_0=L'^\times$, and $\Nm$ is onto because $M\cong L'^p$. This
gives~\eqref{eq:lgp-norm}.
\end{proof}

\subsection{Components and patches}

Let $E$ be a component of $\Xc_s$, and let $\kappa=\kappa(E)$ be its function
field. The field $F_E$ is complete for a discrete valuation with residue field
$\kappa$, and $\kappa$ is finitely generated of transcendence degree one over
the perfect field $k$.

\begin{lemma}\label{lem:component-pbasis}
Let $E$ be a component of $\Xc_s$, and let $\kappa=\kappa(E)$. Then
$\Omega^1_\kappa=\Omega^1_{\kappa/k}$ has dimension one over $\kappa$,
$[\kappa:\kappa^p]=p$, and $\Omega^1_\kappa=\kappa\,db$ for every
$b\in\kappa\smallsetminus\kappa^p$.
\end{lemma}

\begin{proof}
By the Cartier equality \cite[Thm.~26.10]{Matsumura1989},
applied to $k\subseteq k\subseteq\kappa$, the $\kappa$-vector space
$\Omega^1_\kappa=\Omega^1_{\kappa/k}$ has dimension one. A $p$-basis of
$\kappa$ is a differential basis \cite[Thm.~26.5]{Matsumura1989}, hence it has
one element, and $[\kappa:\kappa^p]=p$. Let $b\in\kappa\smallsetminus\kappa^p$.
Then $\kappa^p(b)\neq\kappa^p$, and since $[\kappa:\kappa^p]$ is prime,
$\kappa=\kappa^p(b)$. Thus, $b$ is a $p$-basis of $\kappa$, hence a
differential basis, and $\Omega^1_\kappa=\kappa\,db$.
\end{proof}

The next lemma uses Tignol's analysis of division algebras of prime degree over
henselian fields \cite{Tignol1990}.

\begin{lemma}\label{lem:dvf-cyclic}
Let $L$ be a complete discretely valued field whose residue field $\kappa$ has
characteristic $p$ and satisfies $[\kappa:\kappa^p]=p$. Then every central
division algebra of degree $p$ over $L$ is cyclic.
\end{lemma}

\begin{proof}
Let $D$ be a central division algebra of degree $p$ over $L$. A complete
discretely valued field is maximally complete, hence the valuation of $L$
extends uniquely to $D$, and $D/L$ is non-defective \cite[\S4.1]{Tignol1990}.
By \cite[Thm.~4.11]{Tignol1990}, $D$ is cyclic unless one of the following
holds.
\begin{enumerate}
\item $D/L$ is tame and unramified, that is, the residue algebra
  $\overline{D}$ is a central division algebra of degree $p$ over $\kappa$.
\item $D/L$ is wild and unramified, and $w(\operatorname{Trd})=v(p)$, where
  $v$ is the valuation of $L$, $w$ is its extension to $D$, and
  $w(\operatorname{Trd})$ is the valuation of the reduced trace form
  \cite[\S3]{Tignol1990}.
\end{enumerate}
Case (b) does not occur. Indeed, $D/L$ is unramified and non-defective, hence
$[\overline{D}:\kappa]=p^2$. Since $D/L$ is wild, $D$ has positive height
\cite[Thm.~3.5 and p.~21]{Tignol1990}. Hence, $\overline{D}$ is a purely inseparable
field extension of $\kappa$ of height at most one \cite[Cor.~3.6]{Tignol1990}.
Thus, $\overline{D}\subseteq\kappa^{1/p}$, and
$[\kappa^{1/p}:\kappa]=[\kappa:\kappa^p]=p<p^2$, a contradiction.

In case (a), $D$ is cyclic if and only if $\overline{D}$ is cyclic
\cite[Thm.~4.11]{Tignol1990}. Let $b\in\kappa\smallsetminus\kappa^p$. Since
$[\kappa:\kappa^p]=p$, the element $b$ is a $p$-basis of $\kappa$, hence a
differential basis \cite[Thm.~26.5]{Matsumura1989}. Thus,
$\Omega^1_\kappa=\kappa\,db$, and every element of $\Omega^1_\kappa$ has the
form $c\,db/b$ with $c\in\kappa$. For $c\in\kappa$, let $[c,b)=([c),b)$ be as in
Definition~\ref{def:spl}(e). By \cite[(1.3)]{Kato1989}, the map
$\Omega^1_\kappa\to\Br(\kappa)[p]$ that sends $c\,db/b$ to $[c,b)$, up to a
universal sign, is surjective. Since $[-c,b)=-[c,b)$, the class of
$\overline{D}$ is $[c,b)$ for some $c\in\kappa$. This class vanishes over
$\kappa([c))$, hence it is cyclic. By Lemma~\ref{lem:albert}(c), the algebra
$\overline{D}$ is cyclic, and hence so is $D$.
\end{proof}

\begin{proposition}\label{prop:components}
If $\alpha$ has index $p$, then $\alpha_{F_E}$ is cyclic for every component
$E$ of $\Xc_s$.
\end{proposition}

\begin{proof}
The index of $\alpha_{F_E}$ divides $p$. If it is $1$, then
$0\in\Spl(\alpha,F_E)$. Otherwise, $\alpha_{F_E}$ is the class of a central
division algebra $D$ of degree $p$ over $F_E$. The field $F_E$ is complete
discretely valued with residue field $\kappa(E)$, and
$[\kappa(E):\kappa(E)^p]=p$ by Lemma~\ref{lem:component-pbasis}. By
Lemma~\ref{lem:dvf-cyclic}, $D$ is cyclic. Hence, $\alpha_{F_E}$ is cyclic by
Lemma~\ref{lem:albert}(c).
\end{proof}

A splitting character on $F_E$ is spread to a patch of $E$ by a theorem of
Harbater, Hartmann, and Krashen. The proof uses Lemma~\ref{lem:moving}(a) below,
whose proof uses from this section only Lemma~\ref{lem:kummer-descent}.

\begin{proposition}\label{prop:patches}
Let $E$ be a component of $\Xc_s$, and let $\psi_E\in\Spl(\alpha,F_E)$. There are
a non-empty affine open subset $U_E\subseteq E$ that meets no other component
of $\Xc_s$, and a character $\chi_E\in\Spl(\alpha,F_{U_E})$ with
$\chi_E|_{F_E}=\psi_E$.
\end{proposition}

\begin{proof}
The field $F_E$ is the completion of $F$ at the discrete valuation defined by
$E$. By Lemma~\ref{lem:moving}(a), applied with $L=F$, $r=1$, and $b=1$, the
restriction map $H^1(F)\to H^1(F_E)$ is surjective. Choose $\tilde\chi\in
H^1(F)$ with $\tilde\chi|_{F_E}=\psi_E$. By \eqref{eq:lgp-H},
$H_{\tilde\chi}(F_E)\neq\emptyset$.

The scheme $\Xc$ is a normal projective curve over the complete discrete
valuation ring $T$, and $F_E$ is the fraction field of the completed local ring
of $\Xc$ at the generic point of $E$. By \cite[Prop.~5.8]{HHK2015}, there is a
non-empty affine open subset $U_E\subseteq E$ that meets no other component of
$\Xc_s$, such that $H_{\tilde\chi}(F_{U_E})\neq\emptyset$. Set
$\chi_E=\tilde\chi|_{F_{U_E}}$. Then $\chi_E\in\Spl(\alpha,F_{U_E})$ by
\eqref{eq:lgp-H}. Since $U_E$ is affine and $E$ is projective, the set
$E\smallsetminus U_E$ is finite and non-empty. Let $\Pcal_E$ be the union of
$E\smallsetminus U_E$ and the set of nodes. Then $U_E=E\smallsetminus\Pcal_E$,
and Lemma~\ref{lem:patching-fields}(c), applied with $\Pcal=\Pcal_E$, gives
$F_{U_E}\subseteq F_E$ compatibly with $F$. Hence,
$\chi_E|_{F_E}=\tilde\chi|_{F_E}=\psi_E$.
\end{proof}

\subsection{Moving characters at a point}

\begin{lemma}\label{lem:moving}
\begin{enumerate}
\item Let $L$ be a field of characteristic $0$, let $v_1,\dots,v_r$ be pairwise
  inequivalent discrete valuations of $L$, let $L_i$ be the completion of $L$ at
  $v_i$, and let $b\in L^\times$. Then the restriction map
  $\Ann_L(b)\to\prod_{i=1}^r\Ann_{L_i}(b)$ is surjective.
\item Let $Q$ be a closed point of $\Xc$, let $\wp_1,\dots,\wp_r$ be distinct
  branches of $\Xc_s$ at $Q$, and let $\psi_i\in\Spl(\alpha,F_{\wp_i})$ for each
  $i$. There is $\chi\in\Spl(\alpha,F_Q)$ with $\chi|_{F_{\wp_i}}=\psi_i$ for
  all $i$ if and only if there is $\chi_0\in\Spl(\alpha,F_Q)$ such that
  $\chi_0|_{F_{\wp_i}}$ is linked to $\psi_i$ for all $i$.
\item Let $Q$ be a closed point of $\Xc$, let $\wp_1,\dots,\wp_r$ be the
  branches of $\Xc_s$ at $Q$, let $\chi\in\Spl(\alpha,F_Q)$, let $1\le j\le r$,
  and let $m\in\Fpx$. Assume that $\chi|_{F_{\wp_j}}$ and
  $m\chi|_{F_{\wp_j}}$ are joined by an exact chain in
  $\Spl(\alpha,F_{\wp_j})$. Then there is $\chi'\in\Spl(\alpha,F_Q)$ with
  $\chi'|_{F_{\wp_j}}=m\chi|_{F_{\wp_j}}$ and
  $\chi'|_{F_{\wp_i}}=\chi|_{F_{\wp_i}}$ for all $i\neq j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $L'=L(\zeta_p)$, $\Delta=\Delta_L$, $\omega=\omega_L$, and
$d=|\Delta|$. We use the image of the fixed $\zeta_p$ in every completion of
$L'$, and define $\kum$ there with it. For $\sigma\in\Delta$, choose integers
$n_\sigma$ and $c_\sigma$ with $n_\sigma\omega(\sigma)\equiv1$ and
$c_\sigma d\,\omega(\sigma)\equiv1$ modulo $p$. Thus,
$a\mapsto\prod_\sigma\sigma(a)^{c_\sigma}$ is the multiplicative form of the
idempotent $d^{-1}\sum_\sigma\omega(\sigma)^{-1}\sigma$. Let
$M=L'[X]/(X^p-b)$. Since $b\in L$, the group $\Delta$ acts on $M$ through the
coefficients, and this action commutes with the norm $\Nm\colon M\to L'$. For
each $i$, choose a place $w_i$ of $L'$ above $v_i$. Let
$L'_i=L'_{w_i}=L_i(\zeta_p)$, and let $D_i\subseteq\Delta$ be the
decomposition group of $w_i$, which is identified with $\Gal(L'_i/L_i)$. The
places of $L'$ above $v_i$ are the $\sigma w_i$ with $\sigma\in\Delta$, where
$\sigma w$ denotes the place for which $\sigma$ extends to a continuous
isomorphism $L'_w\to L'_{\sigma w}$. Let $W$ be the finite set of all places of
$L'$ above $v_1,\dots,v_r$. For $w\in W$, let
$M_w=M\otimes_{L'}L'_w=L'_w[X]/(X^p-b)$, and let
$\Nm_w\colon M_w^\times\to L_w'^\times$ be the norm.

Let $(\varphi_i)_i\in\prod_i\Ann_{L_i}(b)$. By \eqref{eq:lgp-kum} applied to
$L_i$, with $\Delta_{L_i}=D_i$ and $\omega_{L_i}=\omega|_{D_i}$, there is
$a_i\in L_i'^\times$ with $\res\varphi_i=\kum(a_i)$ and $\tau(a_i)\equiv
a_i^{\omega(\tau)}$ modulo $L_i'^{\times p}$ for $\tau\in D_i$. Since
$(\kum(a_i),b)$ is the restriction of $(\varphi_i,b)=0$, \eqref{eq:lgp-norm}
gives $a_i\in\Nm_{w_i}(M_{w_i}^\times)$. For each $w\in W$, fix $i$ and
$\sigma_w\in\Delta$ with $w=\sigma_ww_i$, and set
$t_w=\sigma_w(a_i)^{n_{\sigma_w}}\in L_w'^\times$. Its class modulo
$L_w'^{\times p}$ does not depend on the choice of $\sigma_w$. Indeed, if
$\sigma w_i=\sigma'w_i$, then $\tau=\sigma^{-1}\sigma'\in D_i$, and
$\sigma'(a_i)^{n_{\sigma'}}=\sigma(\tau(a_i))^{n_{\sigma'}}\equiv
\sigma(a_i)^{\omega(\tau)n_{\sigma'}}$, with $\omega(\tau)n_{\sigma'}\equiv
\omega(\sigma)^{-1}\equiv n_\sigma$. Each $t_w$ lies in
$\Nm_w(M_w^\times)$, because $\sigma_w$ carries norms from $M_{w_i}$ to norms
from $M_w$. Choose $m_w\in M_w^\times$ with $\Nm_w(m_w)=t_w$. The same
computation shows that, for $\tau\in\Delta$ and $w\in W$,
\begin{equation}\label{eq:lgp-equiv}
\tau(t_w)\equiv t_{\tau w}^{\,\omega(\tau)} \bmod L_{\tau w}'^{\times p}.
\end{equation}
Indeed, for $w=\sigma w_i$ we have $\tau(t_w)=\tau\sigma(a_i)^{n_\sigma}$ and
$t_{\tau w}^{\omega(\tau)}=\tau\sigma(a_i)^{n_{\tau\sigma}\omega(\tau)}$, and
$n_{\tau\sigma}\omega(\tau)\equiv n_\sigma$.

The algebra $M$ is a finite product of finite field extensions of $L'$, and
$M\otimes_{L'}L'_w=M_w$. By the approximation theorem, applied in each factor
of $M$, the image of $M$ is dense in $\prod_{w\in W}M_w$. Choose $m\in M$ close
to $(m_w)_w$. If $m$ is close enough, then $m\in M^\times$. The norm is
continuous, and $L_w'^{\times p}$ is open in $L_w'^\times$ by Hensel's lemma,
since $\operatorname{char}L'_w=0$. Hence, for $m$ close enough,
$a=\Nm(m)\in L'^\times$ satisfies $a\equiv t_w$ modulo $L_w'^{\times p}$ for
every $w\in W$.

Let $a^\natural=\prod_{\sigma\in\Delta}\sigma(a)^{c_\sigma}$. It is a norm from
$M$, because $\sigma(a)=\Nm(\sigma(m))$. For $\tau\in\Delta$, we have
$\tau(a^\natural)=\prod_\sigma\sigma(a)^{c_{\tau^{-1}\sigma}}$ and
$c_{\tau^{-1}\sigma}\equiv\omega(\tau)c_\sigma$, hence
$\tau(a^\natural)\equiv(a^\natural)^{\omega(\tau)}$ modulo $L'^{\times p}$. By
\eqref{eq:lgp-kum}, there is $\varphi\in H^1(L)$ with
$\res\varphi=\kum(a^\natural)$. By \eqref{eq:lgp-norm},
$(\res\varphi,b)=0$, and restriction is injective on $H^2(L)$
(Lemma~\ref{lem:kummer-descent}(a)), hence
$\varphi\in\Ann_L(b)$.

It remains to compute $\varphi|_{L_i}$. For $\sigma\in\Delta$, the image of
$\sigma(a)$ in $L'_{w_i}$ is $\sigma$ applied to the image of $a$ in
$L'_{\sigma^{-1}w_i}$. By the choice of $a$ and by \eqref{eq:lgp-equiv}, it is
congruent to $\sigma(t_{\sigma^{-1}w_i})\equiv t_{w_i}^{\omega(\sigma)}=
a_i^{\omega(\sigma)}$. Since $\sum_\sigma c_\sigma\omega(\sigma)\equiv
d\cdot d^{-1}\equiv1$ modulo $p$, we get $a^\natural\equiv a_i$ modulo
$L_i'^{\times p}$. Thus, $\varphi|_{L_i}$ and $\varphi_i$ have the same
restriction $\kum(a_i)$ to $L'_i$, and $\varphi|_{L_i}=\varphi_i$, because
restriction to $L'_i$ is injective.

(b) Let $F_i=F_{\wp_i}$. The branches $\wp_i$ define pairwise inequivalent
discrete valuations of $F_Q$, with completions $F_i$, hence (a) applies with
$L=F_Q$.

If $\chi$ exists, take $\chi_0=\chi$. Then $\chi_0|_{F_i}=\psi_i$ is linked to
$\psi_i$, since every splitting character is linked to itself
(Lemma~\ref{lem:presentations}(b)).

Conversely, let $\chi_0$ be as in the statement. If $\alpha_{F_Q}=0$, then
$\Spl(\alpha,F_Q)=H^1(F_Q)$, and (a) with $b=1$ gives $\chi\in H^1(F_Q)$ with
$\chi|_{F_i}=\psi_i$ for all $i$. Assume now that $\alpha_{F_Q}\neq0$. Then
$\chi_0\neq0$, and $\alpha_{F_Q}=(\chi_0,b_0)$ for some $b_0\in F_Q^\times$.
Let $L_0=F_Q(\chi_0)$, a cyclic extension of $F_Q$ of degree $p$. By
hypothesis, there are $c_i\in F_i^\times$ with
$\alpha_{F_i}=(\chi_0|_{F_i},c_i)=(\psi_i,c_i)$. Then
$(\chi_0|_{F_i},c_i/b_0)=0$. The algebra $L_0\otimes_{F_Q}F_i$ is a cyclic
field extension of $F_i$ of degree $p$ if $\chi_0|_{F_i}\neq0$, and it is
$F_i^p$ otherwise. In the first case, $c_i/b_0$ is a norm from it. In the second
case, the norm is onto. Choose $\lambda_i\in(L_0\otimes_{F_Q}F_i)^\times$ with
$\Nm(\lambda_i)=c_i/b_0$. By the approximation theorem in $L_0$, there is
$\lambda\in L_0^\times$ close to $\lambda_i$ in $L_0\otimes_{F_Q}F_i$ for every
$i$. Since the norm is continuous and $F_i^{\times p}$ is open in $F_i^\times$,
we may choose $\lambda$ so that $\Nm(\lambda)\equiv c_i/b_0$ modulo
$F_i^{\times p}$ for every $i$. Let $b=b_0\Nm(\lambda)$. Then
$(\chi_0,\Nm(\lambda))=0$, hence $(\chi_0,b)=\alpha_{F_Q}$. Over $F_i$, we have
$b\in c_iF_i^{\times p}$, hence
$(\psi_i,b)=(\psi_i,c_i)=\alpha_{F_i}=(\chi_0|_{F_i},b)$. Thus,
$\vartheta_i=\psi_i-\chi_0|_{F_i}$ lies in $\Ann_{F_i}(b)$. By (a), there is
$\varphi\in\Ann_{F_Q}(b)$ with $\varphi|_{F_i}=\vartheta_i$ for every $i$. Let
$\chi=\chi_0+\varphi$. Then $(\chi,b)=(\chi_0,b)=\alpha_{F_Q}$, and this class
vanishes over $F_Q(\chi)$, because $\chi$ restricts to $0$ there. Thus,
$\chi\in\Spl(\alpha,F_Q)$, and $\chi|_{F_i}=\chi_0|_{F_i}+\vartheta_i=\psi_i$.

(c) Let $F_i=F_{\wp_i}$. By hypothesis, there are
$\varphi_0,\varphi_1,\dots,\varphi_s$ in $\Spl(\alpha,F_j)$ with
$\varphi_0=\chi|_{F_j}$ and $\varphi_s=m\chi|_{F_j}$, such that
$\varphi_{l-1}$ is linked to $\varphi_l$ for $1\le l\le s$. We construct
$\chi^{(l)}\in\Spl(\alpha,F_Q)$ with $\chi^{(l)}|_{F_j}=\varphi_l$ and
$\chi^{(l)}|_{F_i}=\chi|_{F_i}$ for $i\neq j$. Let $\chi^{(0)}=\chi$. Given
$\chi^{(l-1)}$, its restriction to $F_j$ is $\varphi_{l-1}$, which is linked to
$\varphi_l$, and its restriction to $F_i$ for $i\neq j$ is $\chi|_{F_i}$, which
is linked to itself. By (b), applied with $\chi_0=\chi^{(l-1)}$, there is
$\chi^{(l)}$ as required. Then $\chi'=\chi^{(s)}$ has the required properties.
\end{proof}

\begin{proposition}\label{prop:matching}
Let $Q$ be a closed point of $\Xc$, and let $\wp_1,\dots,\wp_r$ be the branches
of $\Xc_s$ at $Q$. Assume that $\Spl(\alpha,F_{\wp_i})$ is chain-connected for
each $i$. Let $\chi'\in\Spl(\alpha,F_Q)$, and let
$\psi_i\in\Spl(\alpha,F_{\wp_i})$ for each $i$. Then there is
$\chi\in\Spl(\alpha,F_Q)$ with $\chi|_{F_{\wp_i}}\in\Fpx\psi_i$ for every $i$.
\end{proposition}

\begin{proof}
Let $F_i=F_{\wp_i}$. The restriction $\chi'|_{F_i}$ lies in $\Spl(\alpha,F_i)$.
Since $\Spl(\alpha,F_i)$ is chain-connected, there are characters
$\varphi_{i,0},\varphi_{i,1},\dots,\varphi_{i,s_i}$ in $\Spl(\alpha,F_i)$, with
$\varphi_{i,0}=\chi'|_{F_i}$ and $\varphi_{i,s_i}=\psi_i$, and scalars
$m_{i,j}\in\Fpx$ such that $\varphi_{i,j-1}$ is linked to $m_{i,j}\varphi_{i,j}$
for $1\le j\le s_i$. Let $s=\max_is_i$. For $s_i<j\le s$, set
$\varphi_{i,j}=\psi_i$ and $m_{i,j}=1$. Since every splitting character is
linked to itself, $\varphi_{i,j-1}$ is then linked to $m_{i,j}\varphi_{i,j}$ for
all $1\le j\le s$.

We construct $\chi^{(j)}\in\Spl(\alpha,F_Q)$ and $\lambda_{i,j}\in\Fpx$ with
$\chi^{(j)}|_{F_i}=\lambda_{i,j}\varphi_{i,j}$ for $0\le j\le s$ and all $i$.
Let $\chi^{(0)}=\chi'$ and $\lambda_{i,0}=1$. Given $\chi^{(j-1)}$, let
$\lambda_{i,j}=\lambda_{i,j-1}m_{i,j}$. By Lemma~\ref{lem:G-subgroup}(b), the restriction
$\chi^{(j-1)}|_{F_i}=\lambda_{i,j-1}\varphi_{i,j-1}$ is linked to
$\lambda_{i,j}\varphi_{i,j}$, which lies in $\Spl(\alpha,F_i)$. By
Lemma~\ref{lem:moving}(b), applied with $\chi_0=\chi^{(j-1)}$, there is
$\chi^{(j)}\in\Spl(\alpha,F_Q)$ with $\chi^{(j)}|_{F_i}=\lambda_{i,j}\varphi_{i,j}$
for all $i$. Then $\chi=\chi^{(s)}$ satisfies $\chi|_{F_i}=\lambda_{i,s}\psi_i$.
\end{proof}

\subsection{The obstruction group}

Let $A$ be an abelian group, written multiplicatively. Let $C^0(\Gamma,A)$ be
the group of maps from the vertices of the reduction graph $\Gamma$ to $A$, and
$C^1(\Gamma,A)$ the group of maps from the edges of $\Gamma$ to $A$. Each edge
$\wp=(Q,E)$ joins a node $Q$ and a component $E$. Define
$\partial\colon C^0(\Gamma,A)\to C^1(\Gamma,A)$ by
$(\partial\lambda)(\wp)=\lambda_Q\lambda_E^{-1}$ for $\wp=(Q,E)$, and set
$H^1(\Gamma,A)=C^1(\Gamma,A)/\partial C^0(\Gamma,A)$. A branch $\wp$ of $\Xc_s$ is
\emph{flexible for $\alpha$} if $\alpha_{F_\wp}$ is flexible
(Definition~\ref{def:exact}).

\begin{definition}\label{def:Ob}
Let $C^1_{\mathrm{flex}}\subseteq C^1(\Gamma,\Fpx)$ be the subgroup of cochains
that take the value $1$ on every edge of $\Gamma$ that is not flexible for
$\alpha$. The \emph{obstruction group} of $\alpha$ on $\Xc$ is
\[
\Ob(\alpha,\Xc)=H^1(\Gamma,\Fpx)\big/\operatorname{im}\bigl(C^1_{\mathrm{flex}}\bigr).
\]
\end{definition}

\begin{proposition}\label{prop:ob-forest}
If every cycle of the reduction graph of $\Xc$ contains a branch that is
flexible for $\alpha$, then $\Ob(\alpha,\Xc)=0$.
\end{proposition}

\begin{proof}
Let $\Gamma_0$ be the graph obtained from $\Gamma$ by removing the flexible
edges and keeping all vertices. A cycle of $\Gamma_0$ is a cycle of $\Gamma$
without flexible edges. By hypothesis, there is none, hence $\Gamma_0$ is a
forest.

We claim that every $c\in C^1(\Gamma_0,\Fpx)$ is a coboundary on $\Gamma_0$. We
argue by induction on the number of edges. If there is none, $c$ is trivial.
Otherwise, let $v_1,\dots,v_n$ be a path of maximal length in $\Gamma_0$ with
distinct vertices and $n\ge2$. A neighbor of $v_n$ other than $v_{n-1}$ would
either extend the path or close a cycle. Hence, $v_n$ lies on exactly one edge
$e$. By induction, the restriction of $c$ to $\Gamma_0$ with $e$ removed is
$\partial\lambda$ for some $\lambda$. Changing $\lambda_{v_n}$ alone does not
change $\partial\lambda$ on the other edges, and it can be chosen so that
$(\partial\lambda)(e)=c(e)$. This proves the claim.

Let $m\in C^1(\Gamma,\Fpx)$. By the claim, there is
$\lambda\in C^0(\Gamma,\Fpx)$ such that $m$ and $\partial\lambda$ agree on every
edge of $\Gamma_0$. Then $n=m\cdot(\partial\lambda)^{-1}$ lies in
$C^1_{\mathrm{flex}}$, and the class of $m$ in $H^1(\Gamma,\Fpx)$ is the class
of $n$. Thus, $\Ob(\alpha,\Xc)=0$.
\end{proof}

\subsection{Gluing splitting characters}

\begin{lemma}\label{lem:glue}
Let $\Pcal$ be a non-empty finite set of closed points of $\Xc_s$ that contains
all nodes and meets every component, and let $\Ucal$ be the set of connected
components of $\Xc_s\smallsetminus\Pcal$. Let $\chi\in H^1(F)$ satisfy
$\chi|_{F_\xi}\in\Spl(\alpha,F_\xi)$ for every $\xi\in\Pcal\sqcup\Ucal$. Then
$\chi\in\Spl(\alpha,F)$.
\end{lemma}

\begin{proof}
By \cite[Prop.~6.6]{HH2010}, there is a finite $T$-morphism
$f\colon\Xc\to\PP^1_T$ with $\Pcal\subseteq f^{-1}(\infty)$. Let $\Pcal''$ be
the set of points of $\Xc_s$ over the point $\infty$ of the closed fiber of
$\PP^1_T$. It is a finite set of closed points of $\Xc_s$ that contains
$\Pcal$, hence all nodes. Let $\Ucal''$ be the set of irreducible components of
$\Xc_s\smallsetminus\Pcal''$. This is the setting of
\cite[Notation~3.5]{HHK2009}.

We check the local conditions for $(\Pcal'',\Ucal'')$. Let $U\in\Ucal$, and let $U'\subseteq U$ be a
non-empty open subset. Every function regular on $U$ is regular on $U'$, which
gives a map from the $\varpi$-adic completion of the first ring to that of the
second, compatible with $F$. For $Q\in U'$, its composite with the map to $R_Q$
is the map from the first completion to $R_Q$, which is injective
\cite[Notation~3.3]{HHK2009}. Hence, $F_U\subseteq F_{U'}\subseteq F_Q$,
compatibly with $F$. A point $Q\in\Pcal''\smallsetminus\Pcal$ lies in some
$U\in\Ucal$. Then $\chi|_{F_Q}$ is the restriction of
$\chi|_{F_U}\in\Spl(\alpha,F_U)$, hence it lies in $\Spl(\alpha,F_Q)$. Each
$U''\in\Ucal''$ is irreducible and contained in $\Xc_s\smallsetminus\Pcal$, hence
in a unique $U\in\Ucal$. Thus, $F_U\subseteq F_{U''}$, and
$\chi|_{F_{U''}}\in\Spl(\alpha,F_{U''})$.

By \eqref{eq:lgp-H}, $H_\chi(F_\xi)\neq\emptyset$ for every
$\xi\in\Pcal''\sqcup\Ucal''$. By Lemma~\ref{lem:lgp-H}(b), the group
$\mathcal{G}_\chi$ is rational and connected, and it acts transitively on the
points of $H_\chi$. By \cite[Thm.~3.7]{HHK2009},
$H_\chi(F)\neq\emptyset$, that is, $\chi\in\Spl(\alpha,F)$ by
\eqref{eq:lgp-H}.
\end{proof}

\subsection{The local--global principle}

The four conditions of the next theorem are those of \S\ref{ssec:intro-proof}.

\begin{theorem}\label{thm:lgp}
Let $T$ be a complete discrete valuation ring of characteristic $0$ with perfect
residue field of characteristic $p$. Let $\Xc$ be a regular integral scheme,
projective and flat over $T$ of relative dimension one, such that
$(\Xc_s)_{\mathrm{red}}$ is a strict normal crossings divisor. Let $F$ be the function
field of $\Xc$, and let $\alpha\in\Br(F)[p]$. Assume that $\Xc$ satisfies the
following conditions.
\begin{itemize}[labelindent=\parindent,leftmargin=!,labelwidth=6.6em,align=left]
\item[\hyp{Components}] $\alpha_{F_E}$ is cyclic for every component $E$ of
  $\Xc_s$.
\item[\hyp{Points}] $\alpha_{F_Q}$ is cyclic for every closed point $Q$ of $\Xc$.
\item[\hyp{Branches}] $\Spl(\alpha,F_\wp)$ is chain-connected for every branch
  $\wp$ of $\Xc_s$.
\item[\hyp{Loops}] Every cycle of the reduction graph of $\Xc$ contains a branch
  $\wp$ such that $\alpha_{F_\wp}$ is flexible.
\end{itemize}
Then $\alpha$ is cyclic.
\end{theorem}

\begin{proof}
For each component $E$ of $\Xc_s$, condition \hyp{Components} gives
$\psi_E\in\Spl(\alpha,F_E)$. Proposition~\ref{prop:patches} gives a non-empty
affine open subset $U_E\subseteq E$ that meets no other component of $\Xc_s$,
and $\chi_E\in\Spl(\alpha,F_{U_E})$ with $\chi_E|_{F_E}=\psi_E$. Let
$\Pcal=\Xc_s\smallsetminus\bigcup_EU_E$. Each $E\smallsetminus U_E$ is finite,
hence $\Pcal$ is a finite set of closed points. It contains all nodes, since
$U_E$ meets no other component, and it meets every component $E$, since the
affine open subset $U_E$ of the projective curve $E$ is not all of $E$. Since
$U_{E'}\cap E=\emptyset$ for $E'\neq E$, we have $E\smallsetminus\Pcal=U_E$.
Thus, $\Ucal=\{U_E\}$, and $\Pcal$ and $\Ucal$ satisfy the hypotheses of
Proposition~\ref{prop:hhk-chars} and Lemma~\ref{lem:glue}. For every branch
$\wp=(Q,E)$ with $Q\in\Pcal$, we have $F_{U_E}\subseteq F_E\subseteq F_\wp$
compatibly with $F$, hence
\begin{equation}\label{eq:lgp-patch}
\chi_E|_{F_\wp}=\psi_E|_{F_\wp}\in\Spl(\alpha,F_\wp).
\end{equation}

Let $Q\in\Pcal$. Condition \hyp{Points} gives $\chi'_Q\in\Spl(\alpha,F_Q)$. The
branches at $Q$ are the $(Q,E)$ with $Q\in E$, and $\Spl(\alpha,F_\wp)$ is
chain-connected for each of them by \hyp{Branches}.
Proposition~\ref{prop:matching}, applied to $\chi'_Q$ and the characters
$\psi_E|_{F_\wp}$, gives $\chi_Q\in\Spl(\alpha,F_Q)$ and, by
\eqref{eq:lgp-patch}, scalars $m_\wp\in\Fpx$ with
\begin{equation}\label{eq:lgp-scalars}
\chi_Q|_{F_\wp}=m_\wp\,\chi_E|_{F_\wp}
\end{equation}
for every branch $\wp=(Q,E)$ at $Q$. If $\chi_E|_{F_\wp}=0$, we take
$m_\wp=1$.

The scalars $m_\wp$ at the branches at nodes form a cochain
$m\in C^1(\Gamma,\Fpx)$ on the reduction graph $\Gamma$. By \hyp{Loops} and
Proposition~\ref{prop:ob-forest}, $\Ob(\alpha,\Xc)=0$. Hence, there are
$\mu\in C^0(\Gamma,\Fpx)$ and $n\in C^1_{\mathrm{flex}}$ with
$m=n\cdot\partial\mu$, that is,
\[
m_\wp=n_\wp\,\mu_Q\,\mu_E^{-1}\quad\text{for every branch } \wp=(Q,E) \text{ at a node } Q,
\]
where $n_\wp=1$ unless $\wp$ is flexible for $\alpha$.

Let $Q$ be a node, and let $\wp$ be a branch at $Q$ that is flexible for
$\alpha$. By \hyp{Branches}, Definition~\ref{def:exact}, and
Lemma~\ref{lem:G-subgroup}, every element of $\Spl(\alpha,F_\wp)$ is joined to
each of its multiples by $\Fpx$ by an exact chain in $\Spl(\alpha,F_\wp)$. In
particular, this holds for $\chi_Q|_{F_\wp}$ and $n_\wp^{-1}\chi_Q|_{F_\wp}$.
By Lemma~\ref{lem:moving}(c), there is a character in $\Spl(\alpha,F_Q)$ whose
restriction to $F_\wp$ is $n_\wp^{-1}\chi_Q|_{F_\wp}$ and whose restriction to
the other branch at $Q$ is that of $\chi_Q$. Applying this once for each
flexible branch at $Q$, we obtain $\chi''_Q\in\Spl(\alpha,F_Q)$ with
$\chi''_Q|_{F_\wp}=n_\wp^{-1}\chi_Q|_{F_\wp}$ for both branches $\wp$ at $Q$.
By \eqref{eq:lgp-scalars},
\begin{equation}\label{eq:lgp-twisted}
\chi''_Q|_{F_\wp}=\mu_Q\,\mu_E^{-1}\,\chi_E|_{F_\wp}
\quad\text{for both branches } \wp=(Q,E) \text{ at } Q.
\end{equation}

Now rescale. For a component $E$, set $\chi^*_{U_E}=\mu_E^{-1}\chi_E$. For a
node $Q$, set $\chi^*_Q=\mu_Q^{-1}\chi''_Q$. For a point $Q\in\Pcal$ that is not
a node, let $\wp=(Q,E)$ be its unique branch, and set
$\chi^*_Q=m_\wp^{-1}\mu_E^{-1}\chi_Q$. These characters lie in the respective
sets $\Spl(\alpha,F_\xi)$, since these sets are stable under $\Fpx$
(Lemma~\ref{lem:G-subgroup}(g)). By
\eqref{eq:lgp-twisted} at the nodes, and by \eqref{eq:lgp-scalars} at the other
points of $\Pcal$, we have
\[
\chi^*_Q|_{F_\wp}=\mu_E^{-1}\chi_E|_{F_\wp}=\chi^*_{U_E}|_{F_\wp}
\]
for every $Q\in\Pcal$ and every branch $\wp=(Q,E)$ at $Q$. By
Proposition~\ref{prop:hhk-chars}, there is $\chi\in H^1(F)$ with
$\chi|_{F_\xi}=\chi^*_\xi$ for every $\xi\in\Pcal\sqcup\Ucal$. By
Lemma~\ref{lem:glue}, $\chi\in\Spl(\alpha,F)$. Thus, $\alpha$ is cyclic.
\end{proof}

\begin{lemma}\label{lem:tree}
\begin{enumerate}
\item If the reduction graph of $\Xc$ is a tree, then \hyp{Loops} holds.
\item If $\Xc$ is obtained from $\PP^1_T$ by a finite sequence of blow-ups of
  closed points, then the reduction graph of $\Xc$ is a tree.
\item If $\mu_p\subset F$ and \hyp{Points} holds, then \hyp{Loops} holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A tree has no cycles, hence \hyp{Loops} holds vacuously.

(b) The closed fiber of $\PP^1_T$ is $\PP^1_k$, which is a regular and
irreducible curve. Hence, it is a strict normal crossings divisor, and the
reduction graph of $\PP^1_T$ is a single vertex. Let $\Xc''\to\Xc'$ be one of
the blow-ups in the sequence, and suppose that $\Xc'$ is regular, integral,
projective, and flat over $T$, and that $(\Xc'_s)_{\mathrm{red}}$ is a strict
normal crossings divisor. The proof of Lemma~\ref{lem:models}(d), with
$\alpha=0$, is local at the center and applies over $T$. Hence, $\Xc''$ has the
same properties, and every scheme in the sequence has a reduction graph.

Let $Q$ be the center of $\Xc''\to\Xc'$, let $E_0$ be the exceptional curve, and
for a component $E$ of $\Xc'_s$ let $\tilde E$ be its strict transform. The
components of $\Xc''_s$ are $E_0$ and the curves $\tilde E$, and
$\Xc''\to\Xc'$ is an isomorphism away from $E_0$. By the computation in the
proof of Lemma~\ref{lem:models}(d), with $\alpha=0$, the curve $\tilde E$ meets
$E_0$ in exactly one point $Q_E$ if $Q\in E$, these points are distinct for
distinct components through $Q$, and $\tilde E$ does not meet $E_0$ if
$Q\notin E$. If $Q$ lies on exactly one component $E$, the reduction graph of
$\Xc''$ is obtained from that of $\Xc'$ by adding the vertices $Q_E$ and $E_0$
and the edges joining $Q_E$ to $\tilde E$ and to $E_0$. If $Q$ is a node on the
components $E_1$ and $E_2$, it is obtained by replacing the vertex $Q$ and its
two edges by the path $\tilde E_1,Q_{E_1},E_0,Q_{E_2},\tilde E_2$. Both
operations take a tree to a tree.

(c) Let $\wp=(Q,E)$ be a branch at a node. By \hyp{Points}, $\alpha_{F_Q}$ is
cyclic, and $F_Q\subseteq F_\wp$, hence $\alpha_{F_\wp}$ is cyclic. If
$\alpha_{F_\wp}=0$, then it is flexible by Lemma~\ref{lem:G-subgroup}(g).
Otherwise, since $\mu_p\subset F_\wp$, it is flexible by
Lemma~\ref{lem:zeta-flexible}(b). Thus, \hyp{Loops} holds.
\end{proof}

\begin{remark}\label{rem:saltman-tree}
The rescaling in the proof of Theorem~\ref{thm:lgp} plays the role of Saltman's choice of
coefficients along a tree \cite[Cor.~2.10]{Saltman2007}.
\end{remark}

\section{Kato's refined Swan conductor}\label{sec:kato}

This section states, with exact references, the parts of Kato's ramification theory \cite{Kato1989} that the rest of the paper uses. They measure the wild ramification of a Brauer class of period $p$ along one branch by two invariants, an integer (the Swan conductor) and a non-zero differential form on the residue field (the refined Swan conductor).

Kato's theorems are quoted, not reproved, except for two lemmas from \cite[\S\S7--8]{Kato1989}, which are proved in \S\ref{ssec:kato-further}. Example~\ref{ex:running} introduces a class $\alpha_0$ that reappears in \S\S\ref{sec:clean} and~\ref{sec:wildwild}.

\subsection{Setting}\label{ssec:kato-setting}

Throughout this section, $L$ is a two-dimensional local field (Definition~\ref{def:2dlf}), with residue field $\kappa = k((u))$, valuation ring $\OL$, uniformizer $\pi$, valuation $v_L$, and $e$, $e'$ as there. If $\zeta_p \in L$, then $v_L(\zeta_p - 1) = e/(p-1)$, and hence $(p-1) \mid e$. The branch fields of \S\ref{sec:prelim} are fields of this kind (Lemma~\ref{lem:multiplicities}).

Recall that $[\kappa:\kappa^p] = p$, $\Omega^1_\kappa = \kappa\, du$, and $\Omega^2_\kappa = 0$ (Lemma~\ref{lem:2dlf-residue}). The kernel of $d \colon \kappa \to \Omega^1_\kappa$ is $\kappa^p$, and $d\kappa \subsetneq \Omega^1_\kappa$. The \emph{Cartier operator} $\Cart \colon \Omega^1_\kappa \to \Omega^1_\kappa$ is the additive map with $\Cart(g^p\omega) = g\,\Cart(\omega)$, $\Cart(dg) = 0$, and $\Cart(g^{p-1}dg) = dg$. Equivalently, $\Cart(f^p \dlog g) = f \dlog g$ for $f \in \kappa$ and $g \in \kappa^\times$.

The facts recalled in \S\ref{ssec:kato-coh}, Theorem~\ref{thm:kato-fil}(a) and~(b), Definition~\ref{def:levels}, Theorem~\ref{thm:kato-rsw}, and Lemma~\ref{lem:rsw-unit} hold, with the same proofs, for every complete discretely valued field $L$ of characteristic~$0$ whose residue field $\kappa$ has characteristic~$p$ and satisfies $[\kappa:\kappa^p]=p$, with $e=v_L(p)$ and $e'=pe/(p-1)$. Indeed, the results of \cite{Kato1989} cited in their proofs are stated for every henselian discretely valued field of characteristic~$0$ with residue characteristic~$p$ \cite[p.~109 and \S4]{Kato1989}, and $\Omega^1_\kappa$ is one-dimensional \cite[Lemma~7.2]{Kato1989}, hence $\Omega^2_\kappa=0$. We use them in this generality for the completions $F_C$ of \S\ref{sec:clean}.

\subsection{Cohomology, the canonical lifting, and the test field}\label{ssec:kato-coh}

As in Definition~\ref{def:spl}(d), $H^q(L) = H^q(L, \Z/p(q-1))$. This is Kato's $H^q_p(L)$ \cite[(1.2)]{Kato1989}. We use Kato's symbols \cite[(1.2)]{Kato1989}. For $\chi \in H^q(L)$ and $a_1, \dots, a_r \in L^\times$, set $\{\chi, a_1, \dots, a_r\} := \chi \cup \delta a_1 \cup \dots \cup \delta a_r \in H^{q+r}(L)$. Thus, $\symb{\chi}{b} = \{\chi, b\}$ for $\chi \in H^1(L)$. Symbols are anti-symmetric in the $a_i$. Since $p$ is odd, $-1 \in L^{\times p}$, and hence $\{\chi, -1\} = 0$ and $\{\chi, a, a\} = \{\chi, a, -1\} = 0$.

For the residue field, $H^q_p(\kappa) := H^q(\kappa, \Z/p(q-1))$ is defined through logarithmic differentials \cite[(1.1)--(1.3)]{Kato1989}. There is a surjection $\Omega^{q-1}_\kappa \to H^q_p(\kappa)$, $\omega \mapsto [\omega]$, given on generators by $[f \dlog g_1 \wedge \dots \wedge \dlog g_{q-1}] = \{[f), g_1, \dots, g_{q-1}\}$, where $[f)$ is the Artin--Schreier character of $f$ \cite[(1.3)]{Kato1989}. Thus, $H^1_p(\kappa) = \Hone{\kappa}$, $H^2_p(\kappa) = \Br(\kappa)[p]$, and $H^3_p(\kappa) = 0$ because $\Omega^2_\kappa = 0$. Also, $H^0_p(\kappa) = 0$.

Kato's canonical lifting $\iota \colon H^q_p(\kappa) \to H^q(L)$ is inflation for $q = 1$, and for $q \geq 2$ it is determined by $\iota(\{\chi, \bar a_1, \dots, \bar a_{q-1}\}) = \{\iota(\chi), a_1, \dots, a_{q-1}\}$ for units $a_i \in \OL^\times$ \cite[(1.4)]{Kato1989}. The map
\[
  \lambda_\pi \colon H^q_p(\kappa) \oplus H^{q-1}_p(\kappa) \to H^q(L), \qquad (a, b) \mapsto \iota(a) + \{\iota(b), \pi\},
\]
is injective \cite[(1.4)]{Kato1989}. In particular, $\iota(a) \cup \delta \eta = \iota(a \cup \delta\bar \eta)$ for $\eta \in \OL^\times$, and in terms of forms, $[\omega] \cup \delta\bar \eta = [\omega \wedge \dlog \bar \eta]$ \cite[(1.3)]{Kato1989}.

Let $L_T$ be the fraction field of the henselization of $\OL[T]_{(\pi)}$, where $T$ is an indeterminate. It is a henselian discretely valued field with uniformizer $\pi$ and residue field $\kappa(T)$, and $\mathcal{O}_L \subset \mathcal{O}_{L_T}$, $\mathfrak{m}_{L_T} = \pi\mathcal{O}_{L_T}$. By \cite[Def.~2.1, Prop.~6.3]{Kato1989}, Kato's filtration on $H^q(L)$ is given, for $n \geq 0$, by
\begin{equation}\label{eq:kato-fil}
  \chi \in \fil_n H^q(L) \iff \{\chi, 1 + \pi^{n+1}T\} = 0 \text{ in } H^{q+1}(L_T).
\end{equation}
It does not depend on $\pi$ \cite[\S2]{Kato1989}. Let $\chi \in \fil_n H^q(L)$, and let $M \supseteq L$ be a henselian discretely valued field with $\mathcal{O}_L \subset \mathcal{O}_M$ and $\mathfrak{m}_L \subset \mathfrak{m}_M$. By \cite[Prop.~6.3(ii)]{Kato1989},
\begin{equation}\label{eq:kato-test}
  \{\chi_M, 1 + \pi^n a\} = 0 \quad\text{for every } a \in \mathfrak{m}_M.
\end{equation}

\subsection{The invariant map}\label{ssec:kato-inv}

\begin{lemma}\label{lem:H3-iso}
Let $L$ be a complete discretely valued field of characteristic $0$ whose residue field $\kappa$ is either $k((u))$ with $k$ finite of characteristic $p$, or a $p$-adic field, and let $\pi$ be a uniformizer of $L$. Then $\beta \mapsto \{\iota(\beta), \pi\}$, where $\iota$ is inflation if $\kappa$ is a $p$-adic field, is an isomorphism $\Br(\kappa)[p] \to H^3(L)$, and it does not depend on $\pi$.
\end{lemma}

\begin{proof}
Suppose first that $\kappa = k((u))$. For $q = 3$, every graded piece of Kato's filtration vanishes, because the groups in \cite[Prop.~4.1(3)--(5)]{Kato1989} are built from $\Omega^2_\kappa = 0$ and $\Omega^3_\kappa = 0$. By \cite[Prop.~4.1(1), (2)]{Kato1989}, $H^3(L) = \fil_0 H^3(L) = \lambda_\pi(H^3_p(\kappa) \oplus H^2_p(\kappa))$. Since $H^3_p(\kappa) = 0$, the map $\beta \mapsto \{\iota(\beta), \pi\}$ is an isomorphism $\Br(\kappa)[p] \to H^3(L)$, by the injectivity of $\lambda_\pi$. It does not depend on $\pi$. Indeed, for $\eta \in \OL^\times$, we have $\{\iota(\beta), \eta\} = \iota(\beta \cup \delta\bar \eta) \in \iota(H^3_p(\kappa)) = 0$.

If $\kappa$ is a $p$-adic field, then by \cite[Cor.~6.8.8]{GilleSzamuely2017} there is an exact sequence $0 \to H^3(\kappa, \mu_p^{\otimes 2}) \to H^3(L, \mu_p^{\otimes 2}) \xrightarrow{\partial} H^2(\kappa, \mu_p) \to 0$, and $\partial(\beta\cup\delta\pi)=\pm\beta$ for $\beta\in H^2(\kappa,\mu_p)$. Since $\kappa$ has cohomological dimension~$2$ \cite[II, \S4.3, Prop.~12 and Cor.]{Serre2002}, again $\beta \mapsto \{\beta, \pi\}$, with $\beta$ inflated, is an isomorphism $\Br(\kappa)[p] \to H^3(L)$, independent of $\pi$ by the same argument.
\end{proof}

Local class field theory \cite[Ch.~XIII, \S3]{Serre1979} gives $\inv_\kappa \colon \Br(\kappa)[p] \xrightarrow{\sim} \frac1p\Z/\Z \cong \Z/p$. For $\kappa$ of characteristic $p$ or a $p$-adic field, we normalize the reciprocity map $\Art_\kappa \colon \kappa^\times \to \Gal(\kappa^{\mathrm{ab}}/\kappa)$ so that $\inv_\kappa(\psi, b) = \psi(\Art_\kappa b)$ for $\psi \in \Hone{\kappa}$ and $b \in \kappa^\times$. The second case of Lemma~\ref{lem:H3-iso} occurs at the horizontal branches of \S\ref{sec:prelim}.

\begin{definition}[Invariant map]\label{def:inv}
Let $L$ be a complete discretely valued field of characteristic $0$ whose residue field $\kappa$ is either $k((u))$ with $k$ finite of characteristic $p$, or a $p$-adic field. The \emph{invariant map} $\inv_L \colon H^3(L) \to \Z/p$ is the isomorphism (Lemma~\ref{lem:H3-iso}) determined by $\inv_L(\{\iota(\beta), \pi\}) = \inv_\kappa(\beta)$ for $\beta \in \Br(\kappa)[p]$ and any uniformizer $\pi$ of $L$.
\end{definition}

\subsection{Cyclic extensions of degree \texorpdfstring{$p$}{p}}\label{ssec:kato-types}

Let $M/L$ be cyclic of degree $p$, with ramification index $e(M/L)$ and residue field $\kappa_M$. Since $\OL$ is a complete discrete valuation ring and $M/L$ is separable, $\mathcal{O}_M$ is free of rank $p$ over $\OL$, and $p = e(M/L)\,[\kappa_M:\kappa]$ \cite[Ch.~II, \S2, Prop.~3 and Cor.~1]{Serre1979}. As $p$ is prime, either $e(M/L) = p$ and $\kappa_M = \kappa$, or $e(M/L) = 1$ and $[\kappa_M : \kappa] = p$. In the second case, $\kappa_M/\kappa$ is either separable or purely inseparable.

\begin{definition}[Types of cyclic extensions]\label{def:types}
A cyclic extension $M/L$ of degree $p$ is
\begin{itemize}[labelindent=\parindent,leftmargin=*]
  \item \emph{unramified} if $e(M/L) = 1$ and $\kappa_M/\kappa$ is separable,
  \item \emph{totally ramified} if $e(M/L) = p$, and
  \item \emph{fierce} if $e(M/L) = 1$ and $\kappa_M/\kappa$ is purely inseparable of degree $p$.
\end{itemize}
A character $\psi \in \Hone{L}$ of order $p$ has the type of $L(\psi)/L$.
\end{definition}

If $M/L$ is fierce, then $\kappa_M = \kappa^{1/p}$, since $[\kappa:\kappa^p] = p$.

\subsection{Kato's filtration}\label{ssec:kato-fil}

Set $\gr_n := \fil_n/\fil_{n-1}$. For $q = 1, 2$, we have $\Omega^{q}_\kappa \oplus \Omega^{q-1}_\kappa = \Omega^1_\kappa \oplus \kappa$, respectively $0 \oplus \Omega^1_\kappa$, and $Z_1\Omega^1_\kappa = \Omega^1_\kappa$ because $\Omega^2_\kappa = 0$. Kato's statements specialize as follows. Let $a_0 := p\pi^{-e} \in \OL^\times$.

\begin{theorem}[Kato]\label{thm:kato-fil}
Let $L$ be a two-dimensional local field.
\begin{enumerate}
  \item $\fil_n H^q(L) = H^q(L)$ for $n \geq e'$ and $q = 1, 2$.
  \item The group $\fil_0 H^1(L) = \iota(\Hone{\kappa})$ consists of the unramified characters. The group $\fil_0 H^2(L)$ equals $\lambda_\pi(\Br(\kappa)[p] \oplus \Hone{\kappa})$, and it is the kernel of $\Br(L)[p] \to \Br(L^{\mathrm{nr}})$.
  \item If $0 < n < e'$ and $p \nmid n$, then $\gr_n H^1(L) \cong \kappa$ and $\gr_n H^2(L) \cong \Omega^1_\kappa$.
  \item If $0 < n < e'$ and $p \mid n$, then $\gr_n H^1(L) \cong d\kappa \oplus 0 \subset \Omega^1_\kappa \oplus \kappa$ and $\gr_n H^2(L) \cong d\kappa \cong \kappa/\kappa^p$.
  \item If $n = e' \in \Z$, then
  \[
    \gr_{e'} H^2(L) \cong \{\theta \in \Omega^1_\kappa : \Cart(\theta) + \bar a_0\theta = 0\},
  \]
  and $\gr_{e'}H^1(L) \cong \{(\omega, f) \in \Omega^1_\kappa \oplus \kappa^p : \Cart(\omega) + \bar a_0\omega = 0,\ f^{1/p} + \bar a_0 f = 0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Parts (a)--(e) are \cite[Prop.~4.1(1)--(5)]{Kato1989}, with $q = 1, 2$, and none of them needs $\zeta_p \in L$ \cite[p.~116]{Kato1989}. In (b), $H^0_p(\kappa) = 0$, and the description as a kernel is \cite[Prop.~6.1(1)]{Kato1989}. In (d), $B_1\Omega^1_\kappa = d\kappa$, $B_1\Omega^0_\kappa = 0$, and $B_1\Omega^2_\kappa = 0$, and $d$ induces $\kappa/\kappa^p \cong d\kappa$. In (e), $Z_1\Omega^0_\kappa = \kappa^p$, on which $\Cart(g^p) = g$. The value $a_0 = p\pi^{-e}$ is the one printed in \cite[Prop.~4.1(5)]{Kato1989}. That the isomorphisms in (c), (d), and (e) are induced by the pairs of Theorem~\ref{thm:kato-rsw} is \cite[p.~116, after Lemma~4.3]{Kato1989}. For (e), Kato deduces this from \cite[(4.2.3)]{Kato1989} and \cite[Lemma~4.3(2)]{Kato1989} when $\zeta_p\in L$, and by Galois descent from $L(\zeta_p)$ otherwise. The pair map is injective on $\gr_{e'}$ by \cite[Cor.~5.2]{Kato1989}.
\end{proof}

\begin{definition}[Levels]\label{def:levels}
Let $\alpha \in H^2(L)$. Its \emph{Swan conductor} is $\sw(\alpha) := \min\{n \geq 0 : \alpha \in \fil_n H^2(L)\}$, and likewise for $\psi \in H^1(L)$ \cite[Def.~2.3]{Kato1989}. The class $\alpha$ is \emph{tame} if $\sw(\alpha) = 0$ and \emph{wild} otherwise. A wild level $n = \sw(\alpha)$ is
\begin{itemize}[labelindent=\parindent,leftmargin=*]
  \item \emph{generic} if $p \nmid n$,
  \item \emph{fierce} if $p \mid n$ and $n < e'$, and
  \item \emph{top} if $n = e'$.
\end{itemize}
If $\zeta_p \in L$, the \emph{Kummer filtration} $\fil^i H^2(L)$, for $i \geq 1$, is the subgroup generated by the classes $(1 + \pi^i x, y)_\zeta$ with $x \in \OL$ and $y \in L^\times$, with $(a, b)_\zeta$ as in Definition~\ref{def:spl}(d), and $\fil^0 H^2(L) := H^2(L)$.
\end{definition}

This normalization of $\kum$ is that of \cite[Prop.~4.1(6)]{Kato1989}. Under the identification $\Z/p(1) \cong \Z/p$ sending $\zeta$ to $1$, $(a, b)_\zeta$ corresponds to Kato's symbol $\{a, b\} \in H^2(L, \Z/p(2))$. By Theorem~\ref{thm:kato-fil}(a), every $\alpha \in H^2(L)$ has $\sw(\alpha) \leq e'$.

Subscripts are Swan levels and superscripts are Kummer levels. They are related as follows. Assume $\zeta_p \in L$. By \cite[Prop.~4.1(6)]{Kato1989}, $\fil_n H^2(L) = \fil^{e'-n} H^2(L)$ for $0 \leq n < e'$. By \cite[(4.2.3), (4.2.4)]{Kato1989}, $\fil^{e'} = \fil_0$, and $\fil^i = 0$ for $i > e'$. Also, $\fil^0 = H^2(L) = \fil_{e'}$. Thus, Kummer level $i$ is Swan level $n = e' - i$. Since $p \mid e'$, $n \equiv -i \pmod p$. The statements \cite[Prop.~4.1(6), (4.2.1)--(4.2.4), Lemma~4.3(2)]{Kato1989} all assume $\zeta_p \in L$, and we use them only under that assumption.

\subsection{The refined Swan conductor}\label{ssec:kato-rsw}

\begin{theorem}[Kato]\label{thm:kato-rsw}
Let $n \geq 1$.
\begin{enumerate}
  \item For $\psi \in \fil_n H^1(L)$, there is a unique pair $(\omega, f) \in \Omega^1_\kappa \oplus \kappa$ with
  \[
    \{\psi, 1 + \pi^n T\} = \lambda_\pi\bigl([T\omega], [Tf]\bigr) \quad\text{in } H^2(L_T).
  \]
  It satisfies $n\omega + df = 0$, and $(\omega, f) = 0$ if and only if $\psi \in \fil_{n-1}H^1(L)$.
  \item For $\alpha \in \fil_n H^2(L)$, there is a unique $\theta \in \Omega^1_\kappa$ with
  \[
    \{\alpha, 1 + \pi^n T\} = \{\iota[T\theta], \pi\} \quad\text{in } H^3(L_T),
  \]
  and $\theta = 0$ if and only if $\alpha \in \fil_{n-1}H^2(L)$.
  \item Let $M \supseteq L$ be a henselian discretely valued field with $\OL \subset \mathcal{O}_M$ and $\mathfrak{m}_L \subset \mathfrak{m}_M$, and let $a \in \mathcal{O}_M$ have residue $\bar a$. In \textup{(a)} and \textup{(b)}, $\{\psi, 1 + \pi^n a\} = \lambda_\pi([\bar a\omega], [\bar a f])$ in $H^2(M)$ and $\{\alpha, 1 + \pi^n a\} = \{\iota[\bar a\theta], \pi\}$ in $H^3(M)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Existence is \cite[Thm.~5.1]{Kato1989}, stated in $V^{q+1}(\OL[T])$, which maps injectively to $H^{q+1}(L_T)$ \cite[(1.8.1), proof of Prop.~6.3]{Kato1989}. Uniqueness holds in $V^{q+1}(\OL[T])$ by the injectivity of $\lambda_\pi$ \cite[(1.9)]{Kato1989} and of $\omega \mapsto [T\omega]$ \cite[Lemma~3.8]{Kato1989}, as in \cite[Cor.~5.2]{Kato1989}, and it passes to $H^{q+1}(L_T)$ by the injectivity of \cite[(1.8.1)]{Kato1989}. In (b), the first component lies in $\Omega^2_\kappa = 0$. If $\psi \in \fil_{n-1}$, the pair is $0$. Otherwise, $n = \sw(\psi)$, and $d(\rsw\psi) = 0$ \cite[Prop.~5.4]{Kato1989}, with $\rsw$ as in \cite[Def.~5.3]{Kato1989}, recalled in~\eqref{eq:rsw} below. Since $d\omega \in \Omega^2_\kappa = 0$, this reads $[\pi^n]^{-1}(n\omega + df) \wedge \dlog[\pi] = 0$, that is, $n\omega + df = 0$. The vanishing criterion follows from~\eqref{eq:kato-fil}. Part~(c) is \cite[(6.3.1)]{Kato1989}.
\end{proof}

The isomorphisms of Theorem~\ref{thm:kato-fil}(c)--(e) are induced by these pairs. We call $(\omega_\psi, f_\psi) := (\omega, f)$ the \emph{Kato pair} of $\psi$ at level $n$, and $\theta = \theta_{\alpha, n}$ the \emph{datum} of $\alpha$ at level $n$. When $n = \sw(\alpha) \geq 1$, we write $\theta_\alpha := \theta_{\alpha, n}$, which is non-zero, and call it \emph{the refined Swan conductor} of $\alpha$. In Kato's language, let $\Sigma_L := \bigoplus_{m \in \Z} \mathfrak{m}_L^m/\mathfrak{m}_L^{m+1}$ and write $[a] \in \Sigma_L$ for the leading term of $a \in L^\times$. Then \cite[Def.~5.3]{Kato1989}
\begin{equation}\label{eq:rsw}
  \rsw(\psi) = [\pi^n]^{-1}\bigl(\omega_\psi + f_\psi \dlog[\pi]\bigr), \qquad \rsw(\alpha) = [\pi^n]^{-1}\,\theta_\alpha \wedge \dlog[\pi].
\end{equation}
By Theorem~\ref{thm:kato-rsw}, $\rsw$ is injective on $\gr_n$.

\begin{lemma}\label{lem:rsw-unit}
Let $\alpha \in H^2(L)$ with $n = \sw(\alpha) \geq 1$, and let $\eta \in \OL^\times$. Then the refined Swan conductor of $\alpha$ with respect to the uniformizer $\pi\eta$ is $\bar \eta^n\theta_\alpha$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:kato-rsw}(c) over $L_T$ with $a = \eta^nT$, $\{\alpha, 1 + (\pi \eta)^n T\} = \{\iota[\bar \eta^n T\theta_\alpha], \pi\}$. Moreover, $\{\iota[b], \pi \eta\} = \{\iota[b], \pi\} + \iota[b \wedge \dlog\bar \eta]$, and $b \wedge \dlog \bar \eta = 0$ for $b \in T\,\Omega^1_\kappa$. Hence, the datum of $\alpha$ with respect to $\pi \eta$ is $\bar \eta^n\theta_\alpha$.
\end{proof}

By Lemma~\ref{lem:rsw-unit}, $\sw(\alpha)$ does not depend on $\pi$, and the statement ``$\theta_\alpha$ vanishes at a point'' is well defined.

For a top-level class, Kato's description of $\gr^0$ gives a second invariant.

\begin{lemma}\label{lem:top-residue-iso}
Assume $\zeta_p \in L$. Then the map $\bar r \mapsto (r, \pi)_\zeta$, for $r \in \OL^\times$, induces an isomorphism $\kappa^\times/\kappa^{\times p} \to \fil^0 H^2(L)/\fil^1 H^2(L)$, and this isomorphism does not depend on $\pi$.
\end{lemma}

\begin{proof}
By \cite[(4.2.1)]{Kato1989} with $q = 2$, and since $\Omega^2_{\kappa,\log} = 0$, the map $\bar r \mapsto (r, \pi)_\zeta$, $r \in \OL^\times$, induces an isomorphism $\kappa^\times/\kappa^{\times p} \cong \Omega^1_{\kappa, \log} \cong \fil^0/\fil^1$. Replacing $\pi$ by $\pi \eta$ changes $(r, \pi)_\zeta$ by $(r, \eta)_\zeta$. By \cite[(4.2.1)]{Kato1989}, $(r, \eta)_\zeta \equiv \rho^2_0(\dlog\bar r \wedge \dlog\bar \eta) = 0$ modulo $\fil^1$. Hence, the isomorphism does not depend on $\pi$.
\end{proof}

A class $\alpha$ has $\sw(\alpha) = e'$ exactly when $\alpha \notin \fil_{e'-1} = \fil^1$.

\begin{definition}[Top-level residue]\label{def:top-residue}
Assume $\zeta_p \in L$, and let $\alpha \in H^2(L)$ with $\sw(\alpha) = e'$. The \emph{top-level residue} $\partial\alpha \in \kappa^\times/\kappa^{\times p}$ is the class of $\bar r$, where $r \in \OL^\times$ satisfies $\alpha - (r, \pi)_\zeta \in \fil_{e'-1}H^2(L)$.
\end{definition}

In Example~\ref{ex:running}(b), $[f)$ denotes the Artin--Schreier character of $f$, as in Definition~\ref{def:spl}(e).

\begin{example}[Running examples]\label{ex:running}
\begin{enumerate}
\item Let $K = \Qp(\pi_0)$ with $\pi_0^{p-1} = -p$. Then $K = \Qp(\zeta_p)$, $e_K = p-1$, and $\mathcal{O}_K = \Zp[\pi_0]$. Fix $\zeta = \zeta_p$ with $(\zeta - 1)/\pi_0 \equiv 1 \pmod{\pi_0}$. Blow up $\PP^1_{\mathcal{O}_K}$ at the closed point $\pi_0 = t = 0$, and let $Q$ be the node where the exceptional curve meets the strict transform of the closed fiber. Let $x := t$ and $y := \pi_0/t$. Then
\[
  R_Q = \mathcal{O}_K[[x, y]]/(xy - \pi_0) = \Zp[[x, y]]/\bigl((xy)^{p-1} + p\bigr),
\]
with residue field $\Fp$, $p = -(xy)^{p-1}$, $e_1 = e_2 = p-1$, and $e'_1 = e'_2 = p$. Let
\[
  \alpha_0 := (\pi_0, t)_\zeta \in \Br(K(t))[p].
\]
Then $\alpha_0 = (y, x)_\zeta$, $\sw_x(\alpha_0) = \sw_y(\alpha_0) = p$, and both levels are top. Moreover,
\[
  \theta_x = \bar y^{-p}\dlog \bar y, \qquad \theta_y = -\bar x^{-p}\dlog\bar x, \qquad \partial_x\alpha_0 = \bar y, \qquad \partial_y\alpha_0 = \bar x^{-1}.
\]
\item Let $p \nmid n$ and $p \nmid m$, and let $\alpha_1 := \symb{[x^{-n})}{1 + y^m}$ over $\Fp((y))((x))$. Then $\alpha_1$ is unramified, indeed zero, along $y = 0$ on $\Fp[[x, y]]$, and along $x = 0$ it has
\[
  \sw_x(\alpha_1) = n, \qquad \theta_x = n\,\frac{d(\bar y^m)}{1 + \bar y^m} = \frac{nm\,\bar y^{m-1}}{1 + \bar y^m}\, d\bar y.
\]
Thus, the point $(x, y)$ is a smooth point of the ramification divisor $\{x = 0\}$, and $\theta_x = g\,d\bar y$ with $g(0) \neq 0$ if and only if $m = 1$.
\end{enumerate}
\end{example}

\begin{proof}[Verification]
(a) Both $\zeta - 1$ and $\pi_0$ are uniformizers of $K$, whose residue field is $\Fp$. Replacing $\zeta$ by $\zeta^j$ multiplies the residue of $(\zeta - 1)/\pi_0$ by $j$, since $(\zeta^j - 1)/(\zeta - 1) \equiv j \pmod{\zeta - 1}$. Hence, a suitable $\zeta$ exists. On the chart $\mathcal{O}_K[t, y]/(ty - \pi_0)$, the exceptional curve is $\{x = 0\}$ and the strict transform of the closed fiber $\{\pi_0 = 0\}$ is $\{y = 0\}$, both of multiplicity one in $\mathrm{div}(\pi_0)$. Since $\mathcal{O}_K = \Zp[X]/(X^{p-1} + p)$, the displayed presentation of $R_Q$ follows, and $e_i = e_K \cdot 1 = p - 1$.

Since $\pi_0 = xy$, we get $(\pi_0, x)_\zeta = (x, x)_\zeta + (y, x)_\zeta$, and $(x, x)_\zeta = (x, -1)_\zeta = 0$ because $p$ is odd. Thus, $\alpha_0 = (y, x)_\zeta$.

On $F_x$, we take $\pi = x$. Thus, $\kappa = \Fp((\bar y))$. Then $\alpha_0 = (y, \pi)_\zeta$ with $y$ a unit, and $\bar y \notin \kappa^{p}$. By Lemma~\ref{lem:top-residue-iso}, $\alpha_0 \notin \fil^1$. Hence, $\sw_x(\alpha_0) = e'_1 = p$ and $\partial_x\alpha_0 = \bar y$. Write $\zeta - 1 = \eta\pi_0 = \eta xy$ with $\eta \in \mathcal{O}_K^\times$ and $\bar\eta = 1$. Kato's constant is $c_x := x^{p}(\zeta - 1)^{-p} = \eta^{-p}y^{-p}$, and hence $\bar c_x = \bar y^{-p}$. By \cite[Lemma~4.3(2)]{Kato1989} with $q = 2$ and $i = 0$, the class $(y, \pi)_\zeta$, which corresponds to $(0, \dlog\bar y)$ under \cite[(4.2.1)]{Kato1989}, satisfies $\{(y,\pi)_\zeta, 1 + \pi^p T\} = \{\iota[T\bar c_x \dlog\bar y], \pi\}$. Thus, $\theta_x = \bar y^{-p}\dlog\bar y$. On $F_y$, we take $\pi = y$. Then $\alpha_0 = -(x, \pi)_\zeta = (x^{-1}, \pi)_\zeta$, and the same argument, with $\bar c_y = \bar x^{-p}$, gives $\partial_y\alpha_0 = \bar x^{-1}$ and $\theta_y = -\bar x^{-p}\dlog\bar x$.

(b) In equal characteristic $p$, Kato's theory takes the same form \cite[\S3 and Thm.~5.1]{Kato1989}, and the computation in the proof of Lemma~\ref{lem:symbol-calculus}(a) below, which uses only Theorem~\ref{thm:kato-rsw}, applies verbatim. By \cite[Lemma~3.7]{Kato1989} with $q = 1$ and $i = 0$, the character $[x^{-n})$ has Kato pair $(0, n)$ at level $n$ with respect to $\pi = x$. By Lemma~\ref{lem:symbol-calculus}(a), the datum of $\alpha_1$ at level $n$ is $n\dlog(1 + \bar y^m) = n\,d(\bar y^m)/(1 + \bar y^m)$, which is non-zero because $p \nmid nm$. Hence, $\sw_x(\alpha_1) = n$. Along $y = 0$, the character $[x^{-n})$ is unramified, and $1 + y^m$ is a norm from the corresponding unramified extension, by Hensel's lemma and the surjectivity of the residue trace. Hence, $\alpha_1$ vanishes on that branch.
\end{proof}

\subsection{Symbol calculus}\label{ssec:kato-symbols}

Parts (a)--(c) and (e) of the next lemma hold with or without $\zeta_p \in L$. Part (d) gives the Kummer form of the same data when $\zeta_p \in L$. We write the datum at level $m$ of a class $\beta \in \fil_m H^2(L)$ as $\theta_{\beta, m}$ (Theorem~\ref{thm:kato-rsw}(b)).

\begin{lemma}\label{lem:symbol-calculus}
Let $n \geq 1$, and let $\psi \in \fil_n H^1(L)$ have Kato pair $(\omega_\psi, f_\psi)$ at level $n$.
\begin{enumerate}
  \item For $v \in \OL^\times$, $\symb{\psi}{v} \in \fil_n H^2(L)$ and $\theta_{\symb{\psi}{v}, n} = f_\psi \dlog\bar v$.
  \item For $1 \leq l < n$ and $z \in \OL$, $\symb{\psi}{1 + \pi^l z} \in \fil_{n-l}H^2(L)$ and $\theta_{\symb{\psi}{1+\pi^lz}, n-l} = f_\psi\, d\bar z - l\,\bar z\omega_\psi$.
  \item For $y = \pi^m v$ with $v \in \OL^\times$, $\symb{\psi}{y} \in \fil_n H^2(L)$ and $\theta_{\symb{\psi}{y}, n} = f_\psi\dlog\bar v - m\,\omega_\psi$. If $\sw(\psi) = \sw\symb{\psi}{y} = n$, then $\rsw\symb{\psi}{y} = \dlog[y] \wedge \rsw(\psi)$.
  \item Assume $\zeta := \zeta_p \in L$, and let $c := \pi^{e'}(\zeta - 1)^{-p} \in \OL^\times$. Let $0 \leq i < e'$, $z \in \OL$, and $r \in \OL^\times$.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item If $i = 0$, then $\kum(r)$ and $\kum(\pi)$ have Kato pairs $(-\bar c\dlog\bar r, 0)$ and $(0, -\bar c)$ at level $e'$, and $\theta_{(r, \pi)_\zeta, e'} = \bar c\dlog\bar r$.
    \item If $p \nmid i$, then $\kum(1 + \pi^i z) \in \fil_{e'-i} H^1(L)$ with Kato pair $(-\bar c\,d\bar z, (e'-i)\bar c\bar z)$, and $\theta_{(1+\pi^iz, r)_\zeta, e'-i} = (e'-i)\bar c\,\bar z\dlog\bar r$.
    \item If $p \mid i$ and $i > 0$, then $\kum(1 + \pi^i z) \in \fil_{e'-i} H^1(L)$ with Kato pair $(-\bar c\,d\bar z, 0)$, and $\theta_{(1+\pi^iz, \pi)_\zeta, e'-i} = \bar c\,d\bar z$.
  \end{enumerate}
  \item $\symb{\psi}{1 + \pi^{n+1}a} = 0$ for every $a \in \OL$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each datum is read off from the defining identity of Theorem~\ref{thm:kato-rsw} by cupping with one more symbol and moving that symbol past $\lambda_\pi$, using $\iota[b] \cup \delta\bar \eta = \iota[b \wedge \dlog \bar \eta]$, $\Omega^2_\kappa = 0$, and $\{\chi, \pi, \pi\} = 0$.

We first record two rules. Let $A \in \Omega^1_{\kappa(S)}$ and $B \in \kappa(S)$ for an indeterminate $S$, and assume that $A$ lies in $\kappa(S) \otimes \Omega^1_\kappa$, as all our forms do. For $\eta \in \OL^\times$,
\begin{equation}\label{eq:rule-unit}
  \lambda_\pi([A], [B]) \cup \delta \eta = \iota[A \wedge \dlog\bar \eta] + \{\iota[B], \pi, \eta\} = -\{\iota[B \dlog\bar \eta], \pi\},
\end{equation}
because $A \wedge \dlog\bar \eta = 0$ and $\{\iota[B], \pi, \eta\} = -\{\iota[B], \eta, \pi\}$. Also,
\begin{equation}\label{eq:rule-pi}
  \lambda_\pi([A], [B]) \cup \delta\pi = \{\iota[A], \pi\} + \{\iota[B], \pi, \pi\} = \{\iota[A], \pi\}.
\end{equation}

(c) and (a). Let $S$ be an indeterminate. By~\eqref{eq:kato-fil} for $\psi$, $\{\psi, 1 + \pi^{n+1}S\} = 0$ in $H^2(L_S)$. Hence, $\{\psi, y, 1 + \pi^{n+1}S\} = -\{\psi, 1+\pi^{n+1}S\} \cup \delta y = 0$, and $\symb{\psi}{y} \in \fil_n$ by~\eqref{eq:kato-fil}. Next,
\[
  \{\psi, y, 1 + \pi^n S\} = -\lambda_\pi([S\omega_\psi], [Sf_\psi]) \cup \delta(\pi^m v) = \{\iota[S(f_\psi\dlog\bar v - m\omega_\psi)], \pi\},
\]
by~\eqref{eq:rule-unit} and~\eqref{eq:rule-pi}. By the uniqueness in Theorem~\ref{thm:kato-rsw}(b), $\theta_{\symb{\psi}{y}, n} = f_\psi\dlog\bar v - m\omega_\psi$. Part (a) is the case $m = 0$. For the formula for $\rsw$, expand $\dlog[y] = m\dlog[\pi] + \dlog\bar v$ in~\eqref{eq:rsw} and use $\dlog\bar v \wedge \omega_\psi \in \Omega^2_\kappa = 0$:
\[
  \dlog[y] \wedge [\pi^n]^{-1}(\omega_\psi + f_\psi\dlog[\pi]) = [\pi^n]^{-1}(f_\psi\dlog\bar v - m\omega_\psi) \wedge \dlog[\pi].
\]

(e). This is~\eqref{eq:kato-test} with $M = L$.

(b). If $z = 0$, there is nothing to prove. Thus, let $z \neq 0$ and set $a := \pi^lz$, so that $v_L(a) \geq l$. Let $S$ be an indeterminate, $j \in \{0, 1\}$, and $b := \pi^{n-l+j}S \in L_S$. In $K_2(L_S)$, Steinberg's relation applied to $-a(1+b)$ and to $-a$ gives
\begin{equation}\label{eq:steinberg}
  \{1 + a, 1 + b\} = \{-a, 1 + h\} + \{1 + b, 1 + h\}, \qquad h := \frac{ab}{1+a}.
\end{equation}
Indeed, $1 + a(1+b) = (1+a)(1+h)$. Hence, $0 = \{(1+a)(1+h), -a(1+b)\} = \{1+a, 1+b\} + \{1+h, -a\} + \{1+h, 1+b\}$, using $\{1+a, -a\} = 0$. Here $v_L(h) \geq n + j$. Applying~\eqref{eq:steinberg} again to $\{1+h, 1+b\}$ shows that $\{1+b, 1+h\}$ is a sum of symbols $\{z, w\}$ with $w \in 1 + \pi^{n+1}\mathcal{O}_{L_S}$, since $v_L(hb) \geq n+1$. By~\eqref{eq:kato-test} with $M = L_S$, $\psi$ kills every $\{z, 1 + \pi^{n+1}w'\}$ with $w' \in \mathcal{O}_{L_S}$. Moreover, $(1 + h)/(1 + ab) \in 1 + \pi^{n+l}\mathcal{O}_{L_S}$, and $\{\psi, -1\} = 0$. Hence,
\[
  \{\psi, 1 + a, 1 + b\} = -\{\psi, 1 + ab\} \cup \delta a.
\]
If $j = 1$, then $ab \in \pi^{n+1}\mathcal{O}_{L_S}$. Thus, the right side vanishes, and $\symb{\psi}{1+a} \in \fil_{n-l}$ by~\eqref{eq:kato-fil}. Let $j = 0$, so that $ab = \pi^n zS$. If $\bar z = 0$, then $\{\psi, 1 + ab\} = 0$ by Theorem~\ref{thm:kato-rsw}(c) over $L_S$, and the datum at level $n - l$ is $0$, which is the value of the formula. If $z$ is a unit, then Theorem~\ref{thm:kato-rsw}(c) over $L_S$ with~\eqref{eq:rule-unit} and~\eqref{eq:rule-pi} gives
\[
  -\lambda_\pi([\bar zS\omega_\psi], [\bar zSf_\psi]) \cup \delta(\pi^lz) = \{\iota[S(f_\psi\,d\bar z - l\bar z\omega_\psi)], \pi\},
\]
and Theorem~\ref{thm:kato-rsw}(b) gives the stated datum.

(d). We use the identification $\kum(a) \leftrightarrow \{a\}$ of Definition~\ref{def:levels}. Since $(p-1) \mid e$, we have $c = \bigl(\pi^{e/(p-1)}(\zeta-1)^{-1}\bigr)^p$, hence $\bar c \in \kappa^{\times p}$ and $d\bar c = 0$. Since $c(\zeta-1)^p = \pi^{e'}$, we have $1 + \pi^{e'}S = 1 + (\zeta-1)^p cS$ in $L_S$. By \cite[(4.2.3)]{Kato1989} over $L_S$, $\iota[g\dlog \bar h] = \{1 + (\zeta-1)^p\tilde g, h\}$ and $\iota[g] = \{1 + (\zeta-1)^p\tilde g\}$ for lifts $\tilde g$ of $g$. Hence,
\[
  \{r, 1 + \pi^{e'}S\} = -\iota[\bar cS\dlog\bar r] = \lambda_\pi([-\bar cS\dlog\bar r], 0), \qquad \{\pi, 1 + \pi^{e'}S\} = -\{\iota[\bar cS], \pi\} = \lambda_\pi(0, [-\bar cS]).
\]
This gives the two Kato pairs in~(i), and part~(c) gives $\theta_{(r,\pi)_\zeta, e'} = -(-\bar c\dlog\bar r) = \bar c\dlog\bar r$. At $i = 0$, the formula printed in \cite[Lemma~4.3(2)]{Kato1989} lacks a sign $(-1)^q$. In its case $p\mid i$, this sign is an overall factor, and in its case $p\nmid i$, it multiplies the first component. By \cite[(4.2.3)]{Kato1989}, the correct map is $(\alpha, \beta) \mapsto (-1)^q\lambda_\pi(T\bar c\alpha, T\bar c\beta)$. The sign affects only $q = 1$, which is computed above. In (ii) and (iii), membership in $\fil_{e'-i}$ is \cite[Prop.~4.1(6)]{Kato1989}, and the pairs are \cite[Lemma~4.3(2)]{Kato1989} with $q = 1$. For $p \nmid i$, the class $\bar z \in \Omega^0_\kappa$ goes to $\lambda_\pi([-T\bar c\,d\bar z], [(e'-i)T\bar c\bar z])$, and for $p \mid i$ it goes to $-\lambda_\pi([T\bar c\,d\bar z], 0)$. The data of the symbols then follow from (a) and (c), with $m = 1$ in (iii).
\end{proof}

\begin{lemma}\label{lem:top-residue-rsw}
Assume $\zeta := \zeta_p \in L$, let $c := \pi^{e'}(\zeta - 1)^{-p}$, and let $\alpha \in H^2(L)$ with $\sw(\alpha) = e'$. Then $\theta_\alpha = \bar c\,\dlog \partial\alpha$, and $\partial\alpha \neq 1$.
\end{lemma}

\begin{proof}
Let $r \in \OL^\times$ be as in Definition~\ref{def:top-residue}. The datum at level $e'$ is additive in the class, and it vanishes on $\fil_{e'-1}H^2(L)$ (Theorem~\ref{thm:kato-rsw}(b)). Hence, $\theta_\alpha = \theta_{(r,\pi)_\zeta, e'} = \bar c\,\dlog\bar r$, by Lemma~\ref{lem:symbol-calculus}(d)(i). The form $\dlog\bar r$ depends only on the class of $\bar r$ modulo $\kappa^{\times p}$. Since $\sw(\alpha) = e' \geq 1$, we have $\theta_\alpha \neq 0$. Hence, $\dlog\bar r \neq 0$, and $\bar r \notin \kappa^{\times p}$.
\end{proof}

\begin{lemma}\label{lem:gr-symbols}
\begin{enumerate}
  \item Let $0 < n < e'$ and $\alpha \in \fil_n H^2(L)$. If $p \nmid n$, then there are $\psi \in \fil_n H^1(L)$ and $v \in \OL^\times$ with $\alpha - \symb{\psi}{v} \in \fil_{n-1} H^2(L)$. If $p \mid n$, then there is $\psi \in \fil_n H^1(L)$ with $\alpha - \symb{\psi}{\pi} \in \fil_{n-1} H^2(L)$.
  \item Let $\alpha \in H^2(L)$ have a fierce level $n = \sw(\alpha)$. Then $\theta_\alpha \in d\kappa$, and there is $\psi \in \fil_n H^1(L)$ with Kato pair $(-\theta_\alpha, 0)$ at level $n$. Every such $\psi$ is fierce, and $\alpha - \symb{\psi}{\pi} \in \fil_{n-1} H^2(L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) By Theorem~\ref{thm:kato-fil}(d), $\theta_\alpha \in d\kappa$, and there is $\psi \in \fil_n H^1(L)$ with Kato pair $(-\theta_\alpha, 0)$. Let $\psi$ be such a character. By Lemma~\ref{lem:symbol-calculus}(c) with $m = 1$, $\symb{\psi}{\pi}$ has datum $\theta_\alpha$ at level $n$. Hence, $\alpha - \symb{\psi}{\pi} \in \fil_{n-1}$ by Theorem~\ref{thm:kato-rsw}(b). Since its Kato pair at level $n$ is non-zero, $\sw(\psi) = n \geq 1$. Hence, the character $\psi$ is not unramified (Theorem~\ref{thm:kato-fil}(b)). If $\psi$ were totally ramified, then $\kappa_{L(\psi)} = \kappa$ would be separable over $\kappa$, and Kato's remark after \cite[Prop.~6.8]{Kato1989} would give $f_\psi \neq 0$. Thus, $\psi$ is fierce.

(a) Let $\theta = \theta_{\alpha, n}$. If $\theta = 0$, take $\psi = 0$ and $v = 1$ (Theorem~\ref{thm:kato-rsw}(b)). Let $\theta \neq 0$. Then $\sw(\alpha) = n$, by Theorem~\ref{thm:kato-rsw}(b). If $p \mid n$, the level $n$ is fierce, and (b) applies. Let $p \nmid n$, and write $\theta = g\,du$ with $g \in \kappa$. By Theorem~\ref{thm:kato-fil}(c), whose isomorphism is induced by the Kato pairs, there is $\psi \in \fil_n H^1(L)$ with $f_\psi = gu$. Let $v \in \OL^\times$ lift $u$. By Lemma~\ref{lem:symbol-calculus}(a), $\symb{\psi}{v}$ has datum $gu\dlog u = \theta$ at level $n$. Hence, $\alpha - \symb{\psi}{v} \in \fil_{n-1}$ by Theorem~\ref{thm:kato-rsw}(b).
\end{proof}

\subsection{Base change and tame classes}\label{ssec:kato-base}

\begin{lemma}\label{lem:base-change}
Let $L'/L$ be a finite extension, with $L'$ a two-dimensional local field, of ramification index $t$ with $p \nmid t$, and with $\kappa'/\kappa$ separable. Write $\pi = \pi'^t w$ with $\pi'$ a uniformizer of $L'$ and $w \in \mathcal{O}_{L'}^\times$. Let $q \in \{1, 2\}$ and $\chi \in H^q(L)$ with $\sw(\chi) = n$.
\begin{enumerate}
  \item If $n = 0$, then $\sw(\chi_{L'}) = 0$.
  \item If $n \geq 1$, then $\sw(\chi_{L'}) = tn$, and $\rsw(\chi_{L'})$ is the image of $\rsw(\chi)$ under $\Omega_{\Sigma_L} \to \Omega_{\Sigma_{L'}}$.
  \item If $n \geq 1$ and $q = 2$, then $\theta_{\chi_{L'}} = t\,\bar w^{-n}\theta_\chi$. If $q = 1$, the Kato pair of $\chi_{L'}$ at level $tn$ is $\bigl(\bar w^{-n}(\omega_\chi + f_\chi\dlog\bar w),\ t\,\bar w^{-n}f_\chi\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We rewrite Kato's identity for $\chi$ over $L$ in terms of $\pi'$, and recognize it as Kato's identity for $\chi_{L'}$.

The lifting $\iota$ is compatible with restriction from $L$ to $L'$, by its definition in \cite[(1.4)]{Kato1989}: it is inflation for $q = 1$ and is determined by symbols for $q \geq 2$. Hence, $\lambda_\pi(A, B)$ restricts to $\iota'(A) + \{\iota'(B), \pi'^tw\} = \lambda_{\pi'}(A + B\wedge\dlog\bar w,\ tB)$, because $\{\iota'(B), w\} = \iota'(B \wedge \dlog\bar w)$. For (a), apply this with $(A, B) \in \Br(\kappa)[p] \oplus \Hone{\kappa}$ and Theorem~\ref{thm:kato-fil}(b).

For (b) and (c), let $n \geq 1$. Let $M$ be the fraction field of the henselization of $\mathcal{O}_{L'}[T]_{(\pi')}$. Then $\mathcal{O}_L \subset \mathcal{O}_M$ and $\mathfrak{m}_L \subset \mathfrak{m}_M$. Since $1 + \pi'^{tn+1}T = 1 + \pi^n(w^{-n}\pi'T)$ with $w^{-n}\pi'T \in \mathfrak{m}_M$, \eqref{eq:kato-test} gives $\{\chi, 1 + \pi'^{tn+1}T\} = 0$ in $H^{q+1}(M)$. Thus, $\chi_{L'} \in \fil_{tn}H^q(L')$ by~\eqref{eq:kato-fil} over $L'$. Next, Theorem~\ref{thm:kato-rsw}(c) over $M$ with $a = w^{-n}T$ gives
\begin{align*}
  \{\chi, 1 + \pi'^{tn}T\} &= \{\chi, 1 + \pi^n w^{-n}T\} = \lambda_\pi([\bar w^{-n}T\omega], [\bar w^{-n}Tf])\\
  &= \lambda_{\pi'}\bigl([\bar w^{-n}T(\omega + f\dlog\bar w)], [t\,\bar w^{-n}Tf]\bigr),
\end{align*}
where $(\omega, f)$ is the pair of $\chi$ at level $n$, with $\omega = 0$ and $f = \theta_\chi$ if $q = 2$. By uniqueness over $L'$ (Theorem~\ref{thm:kato-rsw}), this is the pair of $\chi_{L'}$ at level $tn$, which proves (c). It is non-zero. Indeed, since $\kappa'/\kappa$ is separable, the maps $\kappa \to \kappa'$ and $\Omega^1_\kappa \to \Omega^1_{\kappa'}$ are injective, and $p \nmid t$. Hence, $t\,\bar w^{-n}f \neq 0$ if $f \neq 0$. If $f = 0$, then $q = 1$ and $\omega \neq 0$, and $\bar w^{-n}(\omega + f\dlog\bar w) = \bar w^{-n}\omega \neq 0$. Hence, $\sw(\chi_{L'}) = tn$ by Theorem~\ref{thm:kato-rsw}. Finally, substituting $[\pi] = [\pi']^t\bar w$ into~\eqref{eq:rsw} gives
\[
  [\pi]^{-n}(\omega + f\dlog[\pi]) = [\pi']^{-tn}\bar w^{-n}\bigl((\omega + f\dlog\bar w) + t f\dlog[\pi']\bigr),
\]
which is $\rsw(\chi_{L'})$. For $q = 2$, take $\omega = 0$ and $f = \theta_\chi$, and apply $\wedge\dlog[\pi]$ to both sides, using $\theta_\chi \wedge \dlog\bar w = 0$.
\end{proof}

In the next lemma, $L$ may also have a $p$-adic residue field, as in Definition~\ref{def:inv}. Then $\iota$ is inflation, $\fil_0 H^2(L)$ means $H^2(L)$, and the decomposition of Theorem~\ref{thm:kato-fil}(b) holds by \cite[Cor.~6.8.8]{GilleSzamuely2017}. The proof is the same.

\begin{lemma}\label{lem:tame-classes}
\begin{enumerate}
  \item Let $\alpha \in \fil_0 H^2(L)$ and $f \in 1 + \pi\OL$. Then $\alpha \cup \delta f = 0$ in $H^3(L)$.
  \item Let $\psi \in \Hone{\kappa}$, let $\tilde\psi = \iota(\psi)$ be its unramified lift, and let $f \in \OL^\times$. Then $\inv_L\{\tilde\psi, \pi, f\} = -\psi(\Art_\kappa \bar f)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Theorem~\ref{thm:kato-fil}(b), $\alpha = \iota(\beta) + \{\iota(\chi), \pi\}$ with $\beta \in \Br(\kappa)[p]$ and $\chi \in \Hone{\kappa}$. By the defining property of $\iota$ \cite[(1.4)]{Kato1989},
\[
  \alpha \cup \delta f = \iota(\beta \cup \delta\bar f) - \{\iota(\chi \cup \delta\bar f), \pi\},
\]
and $\bar f = 1$. Hence, $\alpha \cup \delta f = 0$.

(b) As in (a), $\{\tilde\psi, \pi, f\} = -\{\tilde\psi, f, \pi\} = -\{\iota\symb{\psi}{\bar f}, \pi\}$. By Definition~\ref{def:inv} and our normalization of $\Art_\kappa$, its invariant is $-\inv_\kappa\symb{\psi}{\bar f} = -\psi(\Art_\kappa\bar f)$.
\end{proof}

\subsection{Two lemmas of Kato}\label{ssec:kato-further}

Sections~\ref{sec:rings} and~\ref{sec:clean} use Kato's integrality theorem \cite[Thm.~7.1]{Kato1989} and the behavior of Swan conductors under blowing up a closed point \cite[Thm.~8.1]{Kato1989}. Kato's proof of \cite[Thm.~7.1]{Kato1989} rests on \cite[Lemma~7.8]{Kato1989}, and his proof of \cite[Thm.~8.1]{Kato1989} rests on \cite[Thm.~7.1]{Kato1989} and \cite[Lemma~8.2]{Kato1989}. Kato leaves the details of the proof of \cite[Lemma~7.8]{Kato1989} to the reader, and he omits the proof of \cite[Lemma~8.2]{Kato1989}, giving a hint. We include proofs: Lemma~\ref{lem:kato-78} is \cite[Lemma~7.8]{Kato1989}, and Lemma~\ref{lem:kato-82} is \cite[Lemma~8.2]{Kato1989} for the projective line, the only case we use. In Kato's text, ``(7.9)(1)'' on p.~124 should read (7.8)(1), and $\Omega_k$ should read $\Omega_E$ in the hint after \cite[Lemma~8.2]{Kato1989}.

In this subsection, $\Omega$ denotes absolute differentials, and $\Omega^j = 0$ for $j < 0$. Let $M$ be a field of characteristic $p$ with $[M:M^p] < \infty$. By \cite[(1.3)]{Kato1989},
\[
  H^{n+1}_p(M) = \Omega^n_M \big/ \bigl((F-1)\Omega^n_M + d\Omega^{n-1}_M\bigr),
\]
where $F \colon \Omega^n_M \to \Omega^n_M/d\Omega^{n-1}_M$ is given by $x\dlog y_1 \wedge \dots \wedge \dlog y_n \mapsto x^p\dlog y_1 \wedge \dots \wedge \dlog y_n$. As in \S\ref{ssec:kato-coh}, we write $[\omega] \in H^{n+1}_p(M)$ for the class of $\omega \in \Omega^n_M$. The map $\omega \mapsto [\omega]$ is functorial in $M$.

Let $R$ be an excellent regular local ring of characteristic $p$ whose residue field has a finite $p$-basis. By \cite[Lemma~7.2]{Kato1989}, lifts to $R$ of a $p$-basis of the residue field, together with a regular system of parameters, form a $p$-basis of $R$, and $\Omega^1_R$ is free on their differentials. We use this for fields, for discrete valuation rings, and for their completions. In particular, if $E$ is a discretely valued field with excellent valuation ring $\mathcal{O}_E$ and residue field $\bar E$ with $[\bar E:\bar E^p] < \infty$, then $\Omega^q_{\mathcal{O}_E}$ is a free $\mathcal{O}_E$-module, and we regard it as a submodule of $\Omega^q_E = E \otimes_{\mathcal{O}_E} \Omega^q_{\mathcal{O}_E}$.

Kato's proof of \cite[Thm.~7.1]{Kato1989} reduces to a complete regular local ring $A$ of dimension $2$ whose residue field $k_A$ satisfies $[k_A:k_A^p] = p^c$ and $H^{c+1}_p(k_A) \neq 0$ \cite[(7.6), Lemma~7.7]{Kato1989}. It then applies \cite[Lemma~7.8]{Kato1989} to the fraction field of $A/\pi_jA$, where $\pi_j$ is a parameter of \cite[Thm.~7.1]{Kato1989} with $n_j \geq 1$. This field has characteristic $p$, because a Swan conductor vanishes when the residue field has characteristic $0$ \cite[Cor.~2.5]{Kato1989}.

\begin{lemma}[{\cite[Lemma~7.8]{Kato1989}}]\label{lem:kato-78}
Let $E$ be a henselian discretely valued field of characteristic $p$, with valuation ring $\mathcal{O}_E$, maximal ideal $\mathfrak{m}_E$, prime element $\pi$, and residue field $\bar E$. Assume that $\mathcal{O}_E$ is excellent, that $[\bar E:\bar E^p] = p^c < \infty$, and that $H^{c+1}_p(\bar E) \neq 0$. Let $q \geq 0$ and $\omega \in \Omega^q_E$.
\begin{enumerate}
  \item If $[\omega \wedge \eta] = 0$ in $H^{c+2}_p(E)$ for every $\eta \in \Omega^{c+1-q}_{\mathcal{O}_E}$, then $\omega \in \Omega^q_{\mathcal{O}_E}$.
  \item If $[\omega \wedge \eta] = 0$ in $H^{c+2}_p(E)$ for every $\eta \in \mathfrak{m}_E\Omega^{c+1-q}_{\mathcal{O}_E} + \Omega^{c-q}_{\mathcal{O}_E} \wedge d\pi$, then $\omega \in \Omega^q_{\mathcal{O}_E} + \Omega^{q-1}_{\mathcal{O}_E} \wedge \dlog\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is to pass to the completion, expand $\omega$ as a Laurent series in $\pi$ whose coefficients are forms over a coefficient field, and use a residue map to turn the hypothesis into a condition on the polar coefficients. A non-degeneracy property of the residue field then kills them.

Step 1. Let $\Lambda$ be a field of characteristic $p$ with $[\Lambda:\Lambda^p] = p^c$ and $H^{c+1}_p(\Lambda) \neq 0$. Let $0 \leq j \leq c$ and $0 \neq a \in \Omega^j_\Lambda$. We show that $[a \wedge b] \neq 0$ for some $b \in \Omega^{c-j}_\Lambda$. By \cite[Lemma~7.2]{Kato1989}, $\Omega^1_\Lambda$ is a $c$-dimensional $\Lambda$-vector space, and $\Omega^\bullet_\Lambda$ is its exterior algebra. Hence, the wedge pairing $\Omega^j_\Lambda \times \Omega^{c-j}_\Lambda \to \Omega^c_\Lambda \cong \Lambda$ is perfect, and there is $b_0$ with $a \wedge b_0 = \nu$, a basis of $\Omega^c_\Lambda$. The map $\Omega^c_\Lambda \to H^{c+1}_p(\Lambda)$ is onto a non-zero group, hence $[\lambda\nu] \neq 0$ for some $\lambda \in \Lambda$. Take $b = \lambda b_0$.

Step 2. Let $\hat{\mathcal{O}}$ be the completion of $\mathcal{O}_E$, and $\hat E$ its fraction field. Choose a coefficient field $\Lambda \subset \hat{\mathcal{O}}$. Then $\Lambda \cong \bar E$ and $\hat{\mathcal{O}} = \Lambda[[\pi]]$ \cite[Thm.~28.3(ii), Thm.~29.7]{Matsumura1989}. Let $s_1, \dots, s_c$ be a $p$-basis of $\Lambda$, and let $\tau_1, \dots, \tau_c \in \mathcal{O}_E$ lift a $p$-basis of $\bar E$. The $s_i$ are units of $\hat{\mathcal{O}}$ lifting a $p$-basis of $\bar E$. By \cite[Lemma~7.2]{Kato1989}, $\Omega^1_{\mathcal{O}_E}$ is free on $d\tau_1, \dots, d\tau_c, d\pi$, and $\Omega^1_{\hat{\mathcal{O}}}$ is free on $d\tau_1, \dots, d\tau_c, d\pi$ and also on $ds_1, \dots, ds_c, d\pi$. Moreover, $\{s_1, \dots, s_c, \pi\}$ is a $p$-basis of $\hat{\mathcal{O}}$, hence of $\hat E$. Thus, $\Omega^q_{\hat{\mathcal{O}}} = \hat{\mathcal{O}} \otimes_{\mathcal{O}_E} \Omega^q_{\mathcal{O}_E}$, the map $\Omega^q_E \to \Omega^q_{\hat E}$ is injective, and, since $\hat{\mathcal{O}} \cap E = \mathcal{O}_E$, comparing coefficients in the basis built from $d\tau_1, \dots, d\tau_c, d\pi$ gives
\begin{equation}\label{eq:kato-78-int}
  \Omega^q_{\hat{\mathcal{O}}} \cap \Omega^q_E = \Omega^q_{\mathcal{O}_E}, \qquad \Omega^q_{\hat{\mathcal{O}}}(\log) \cap \Omega^q_E = \Omega^q_{\mathcal{O}_E}(\log),
\end{equation}
where $\Omega^q_B(\log) := \Omega^q_B + \Omega^{q-1}_B \wedge \dlog\pi$ for $B = \mathcal{O}_E, \hat{\mathcal{O}}$.

Step 3. For $I = \{i_1 < \dots < i_j\} \subseteq \{1, \dots, c\}$, set $\dlog s_I = \dlog s_{i_1} \wedge \dots \wedge \dlog s_{i_j}$. These forms are a basis of $\Omega^\bullet_\Lambda$, and together with the forms $\dlog s_I \wedge \dlog\pi$ they are a basis of $\Omega^\bullet_{\hat E}$. Every $f \in \hat E$ is a Laurent series $\sum_j f_j\pi^j$ with $f_j \in \Lambda$. Expanding the coefficients of $\omega$ in this basis, we write
\[
  \omega = \sum_{j \in \Z} \pi^j(\varphi_j + \gamma_j \wedge \dlog\pi), \qquad \varphi_j \in \Omega^q_\Lambda,\ \gamma_j \in \Omega^{q-1}_\Lambda,
\]
coefficientwise, with $\varphi_j = \gamma_j = 0$ for $j \ll 0$. Since $\dlog s_i$ is a unit multiple of $ds_i$ and $\pi^j\gamma_j \wedge \dlog\pi = \pi^{j-1}\gamma_j \wedge d\pi$,
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\omega \in \Omega^q_{\hat{\mathcal{O}}}$ if and only if $\varphi_j = 0$ for $j < 0$ and $\gamma_j = 0$ for $j \leq 0$, and
  \item $\omega \in \Omega^q_{\hat{\mathcal{O}}}(\log)$ if and only if $\varphi_j = 0$ and $\gamma_j = 0$ for $j < 0$.
\end{enumerate}

Step 4. The module $\Omega^{c+1}_{\hat E}$ is free on $\nu_0 := \dlog s_1 \wedge \dots \wedge \dlog s_c \wedge \dlog\pi$. Define $\Res \colon \Omega^{c+1}_{\hat E} \to \Omega^c_\Lambda$ by $\Res(h\nu_0) = h_0\dlog s_1 \wedge \dots \wedge \dlog s_c$, where $h_0$ is the constant coefficient of $h$. Since $\Omega^{c+1}_{\hat{\mathcal{O}}} = \hat{\mathcal{O}}\,ds_1 \wedge \dots \wedge ds_c \wedge d\pi = \pi\hat{\mathcal{O}}\nu_0$, the map $\Res$ kills $\Omega^{c+1}_{\hat{\mathcal{O}}}$. We show that $\Res$ induces a homomorphism $\rho \colon H^{c+2}_p(\hat E) \to H^{c+1}_p(\Lambda)$ with $\rho[\xi] = [\Res\xi]$.

First, $h^p\nu_0$ represents $F(h\nu_0)$, and $(h^p)_0 = h_0^p$. Hence, $\Res(h^p\nu_0 - h\nu_0) = (F-1)(h_0\dlog s_1 \wedge \dots \wedge \dlog s_c)$. Next, let $\partial_\pi$ and $\partial_{s_k}$ be the derivations of $\hat E$ dual to the basis $d\pi, ds_1, \dots, ds_c$, and let $\partial^\Lambda_{s_k}$ be the derivations of $\Lambda$ dual to $ds_1, \dots, ds_c$. Let $g = \sum_j g_j\pi^j \in \hat E$. Write $g_j = \sum_\sigma g_{j,\sigma}^p s^\sigma$, with $\sigma$ running over $\{0, \dots, p-1\}^c$, and set $G_{\sigma,m} = \sum_l g_{pl+m,\sigma}\pi^l$ for $0 \leq m < p$. Then $g = \sum_{\sigma,m} G_{\sigma,m}^p s^\sigma\pi^m$. Since derivations kill $\hat E^p$, this gives
\[
  \partial_\pi g = \sum_j jg_j\pi^{j-1}, \qquad \partial_{s_k}g = \sum_j (\partial^\Lambda_{s_k}g_j)\pi^j.
\]
The module $\Omega^c_{\hat E}$ is free on $\dlog s_1 \wedge \dots \wedge \dlog s_c$ and on the forms $\dlog s_{\hat k} \wedge \dlog\pi$, where $\dlog s_{\hat k}$ omits $\dlog s_k$. Now $d(g\dlog s_1 \wedge \dots \wedge \dlog s_c) = \pm(\pi\partial_\pi g)\nu_0$, and $\pi\partial_\pi g = \sum_j jg_j\pi^j$ has constant coefficient $0$. Also, $d(g\dlog s_{\hat k} \wedge \dlog\pi) = (s_k\partial_{s_k}g)\dlog s_k \wedge \dlog s_{\hat k} \wedge \dlog\pi$, whose residue is $s_k(\partial^\Lambda_{s_k}g_0)\dlog s_k \wedge \dlog s_{\hat k} = d(g_0\dlog s_{\hat k})$. Hence, $\Res$ maps $(F-1)\Omega^{c+1}_{\hat E} + d\Omega^c_{\hat E}$ into $(F-1)\Omega^c_\Lambda + d\Omega^{c-1}_\Lambda$, and $\rho$ is well defined.

Step 5. Let $a \in \Omega^{c-q}_\Lambda$, $b \in \Omega^{c+1-q}_\Lambda$, and $i \in \Z$. Since $\Omega^{c+1}_\Lambda = 0$ and $\dlog\pi \wedge \dlog\pi = 0$, Step~3 gives
\begin{equation}\label{eq:kato-78-res}
  \Res(\omega \wedge \pi^ia \wedge \dlog\pi) = \varphi_{-i} \wedge a, \qquad \Res(\omega \wedge \pi^ib) = \pm\gamma_{-i} \wedge b.
\end{equation}
Let $\hat\eta$ be one of these test forms $\pi^ia \wedge \dlog\pi = \pi^{i-1}a \wedge d\pi$ with $i \geq 1$, or $\pi^ib$ with $i \geq 0$. Fix $N \geq 1$ with $\pi^N\omega \in \Omega^q_{\hat{\mathcal{O}}}$. Let $\mathcal{M}$ be one of the $\mathcal{O}_E$-modules $\Omega^{c+1-q}_{\mathcal{O}_E}$, $\mathfrak{m}_E\Omega^{c+1-q}_{\mathcal{O}_E}$, or $\Omega^{c-q}_{\mathcal{O}_E} \wedge d\pi$, and let $\hat{\mathcal{M}}$ be the corresponding $\hat{\mathcal{O}}$-module, and suppose that $\hat\eta \in \hat{\mathcal{M}}$. Each of these modules is spanned by the same forms built from $d\tau_1, \dots, d\tau_c, d\pi$, and $\mathcal{O}_E/\pi^N\mathcal{O}_E = \hat{\mathcal{O}}/\pi^N\hat{\mathcal{O}}$. Approximating the coefficients of $\hat\eta$, we find $\eta \in \mathcal{M}$ with $\eta - \hat\eta \in \pi^N\Omega^{c+1-q}_{\hat{\mathcal{O}}}$. Then $\omega \wedge (\eta - \hat\eta) \in \Omega^{c+1}_{\hat{\mathcal{O}}}$, hence $\Res(\omega \wedge \eta) = \Res(\omega \wedge \hat\eta)$. If $[\omega \wedge \eta] = 0$ in $H^{c+2}_p(E)$, then its image in $H^{c+2}_p(\hat E)$ vanishes, and applying $\rho$ gives $[\Res(\omega \wedge \hat\eta)] = 0$ in $H^{c+1}_p(\Lambda)$.

Step 6. The form $\pi^ia \wedge \dlog\pi$ lies in $\Omega^{c-q}_{\hat{\mathcal{O}}} \wedge d\pi \subseteq \Omega^{c+1-q}_{\hat{\mathcal{O}}}$ for $i \geq 1$. The form $\pi^ib$ lies in $\Omega^{c+1-q}_{\hat{\mathcal{O}}}$ for $i \geq 0$, and in $\mathfrak{m}_{\hat{\mathcal{O}}}\Omega^{c+1-q}_{\hat{\mathcal{O}}}$ for $i \geq 1$.

(a) By Step~5 and~\eqref{eq:kato-78-res}, $[\varphi_{-i} \wedge a] = 0$ for all $a$ and all $i \geq 1$, and $[\gamma_{-i} \wedge b] = 0$ for all $b$ and all $i \geq 0$. By Step~1, applied with $j = q$ and $j = q-1$, we get $\varphi_j = 0$ for $j < 0$ and $\gamma_j = 0$ for $j \leq 0$. (If $q > c$, then $\Omega^q_\Lambda = 0$, and if $q = 0$ or $q > c+1$, then $\Omega^{q-1}_\Lambda = 0$.) By~(i), $\omega \in \Omega^q_{\hat{\mathcal{O}}}$, and by~\eqref{eq:kato-78-int}, $\omega \in \Omega^q_{\mathcal{O}_E}$.

(b) The same argument, now with $i \geq 1$ for both kinds of test forms, gives $\varphi_j = 0$ and $\gamma_j = 0$ for $j < 0$. By~(ii) and~\eqref{eq:kato-78-int}, $\omega \in \Omega^q_{\mathcal{O}_E} + \Omega^{q-1}_{\mathcal{O}_E} \wedge \dlog\pi$.
\end{proof}

Let $A$ be as in \cite[Thm.~8.1]{Kato1989}, with residue field $k_A$ and parameters $\pi_1, \dots, \pi_r$, and assume that $\dim A = 2$. The exceptional fiber $P$ of the blow-up of $\Spec A$ at its closed point is $\PP^1_{k_A}$, and the divisor $D$ on $P$ cut out by the strict transforms of the $V(\pi_i)$ is a sum of $r \leq 2$ distinct $k_A$-rational points $H_1, \dots, H_r$. In this case, Kato's proof of \cite[Thm.~8.1]{Kato1989} uses \cite[Lemma~8.2]{Kato1989} through the following statements, including the vanishing of $\Gamma(P, \Omega^q_P(\log D)(-lH_1))$ for $l \geq 1$. For a field $E$ and $P = \PP^1_E$, the sheaf $\Omega^1_P(\log D)$ is the subsheaf of the constant sheaf $\Omega^1_{E(P)}$ generated by $\Omega^1_P$ and by $\dlog$ of local equations of the $H_i$, and $\Omega^q_P(\log D) = \bigwedge^q\Omega^1_P(\log D)$.

\begin{lemma}[{\cite[Lemma~8.2]{Kato1989} for $\PP^1$}]\label{lem:kato-82}
Let $E$ be a field and $P = \PP^1_E$. Let $r \in \{0, 1, 2\}$, let $H_1, \dots, H_r$ be distinct $E$-rational points of $P$, let $D = H_1 + \dots + H_r$, and let $q \geq 0$.
\begin{enumerate}
  \item If $r \leq 1$, then pull-back gives an isomorphism $\Omega^q_E \cong \Gamma(P, \Omega^q_P(\log D))$.
  \item If $r = 2$ and $f$ is a rational function on $P$ with $\mathrm{div}(f) = H_1 - H_2$, then $(\omega, \omega') \mapsto \omega + \omega' \wedge \dlog f$ is an isomorphism $\Omega^q_E \oplus \Omega^{q-1}_E \to \Gamma(P, \Omega^q_P(\log D))$.
  \item If $l \geq 1$ and $H$ is an $E$-rational point of $P$, then $\Gamma\bigl(P, \Omega^q_P(\log D) \otimes \mathcal{O}_P(-lH)\bigr) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a coordinate $z$ on $P$ such that $H_1 = \{z = 0\}$ if $r \geq 1$ and $H_2 = \{z = \infty\}$ if $r = 2$. On the chart $\Spec E[z]$, we have $\Omega^1_{E[z]} = (\Omega^1_E \otimes_E E[z]) \oplus E[z]\,dz$, since a derivation of $E[z]$ is determined by its restriction to $E$ and its value on $z$, and both can be prescribed freely. The same holds on the chart $\Spec E[1/z]$. Near $H_i$, the sheaf $\Omega^1_P(\log D)$ is obtained by adding $\dlog$ of a local equation of $H_i$, which is $\pm\dlog z$. Hence, there is an exact sequence of locally free sheaves, split on each chart,
\[
  0 \to \Omega^1_E \otimes_E \mathcal{O}_P \to \Omega^1_P(\log D) \to \Omega^1_{P/E}(\log D) \to 0,
\]
with $\Omega^1_{P/E}(\log D) = \Omega^1_{P/E}(D) \cong \mathcal{O}_P(r-2)$. Taking exterior powers of an extension of a line bundle by $\Omega^1_E \otimes_E \mathcal{O}_P$ gives an exact sequence
\[
  0 \to \Omega^q_E \otimes_E \mathcal{O}_P \to \Omega^q_P(\log D) \to \Omega^{q-1}_E \otimes_E \Omega^1_{P/E}(\log D) \to 0,
\]
in which the second map sends $\omega' \wedge \tilde\ell$ to $\omega' \otimes \ell$ for a local section $\tilde\ell$ lifting $\ell$. Let $l \geq 0$, and twist by $\mathcal{O}_P(-lH) \cong \mathcal{O}_P(-l)$. Cohomology commutes with the tensor product by an $E$-vector space, hence there is an exact sequence
\begin{multline*}
  0 \to \Omega^q_E \otimes_E H^0(\mathcal{O}_P(-l)) \to \Gamma\bigl(P, \Omega^q_P(\log D)(-lH)\bigr)\\
  \to \Omega^{q-1}_E \otimes_E H^0(\mathcal{O}_P(r-2-l)) \to \Omega^q_E \otimes_E H^1(\mathcal{O}_P(-l)).
\end{multline*}
Recall that $H^0(P, \mathcal{O}_P(m)) = 0$ for $m < 0$, that $H^0(P, \mathcal{O}_P) = E$, and that $H^1(P, \mathcal{O}_P) = 0$ \cite[Lemma~5.3.1]{Liu2002}.

(c) If $l \geq 1$, then $-l < 0$ and $r - 2 - l < 0$. Hence, the first and third terms vanish, and so does the second.

(a) If $l = 0$ and $r \leq 1$, then $H^0(\mathcal{O}_P(r-2)) = 0$, and the first map is an isomorphism $\Omega^q_E \to \Gamma(P, \Omega^q_P(\log D))$. It is the pull-back.

(b) Let $l = 0$ and $r = 2$. Then $H^1(\mathcal{O}_P) = 0$, and the sequence reads $0 \to \Omega^q_E \to \Gamma(P, \Omega^q_P(\log D)) \to \Omega^{q-1}_E \otimes_E \Gamma(P, \Omega^1_{P/E}(\log D)) \to 0$. Here $f = \lambda z$ with $\lambda \in E^\times$, hence $\dlog f = \dlog\lambda + dz/z$. The image of $\dlog f$ in $\Omega^1_{P/E}(\log D) \cong \mathcal{O}_P$ is $dz/z = -d(z^{-1})/z^{-1}$, which generates this sheaf on both charts. Hence, $\omega' \wedge \dlog f$ maps to $\omega' \otimes dz/z$, the map $\omega' \mapsto \omega' \wedge \dlog f$ splits the sequence, and (b) follows.
\end{proof}

\section{Two-dimensional regular local rings}\label{sec:rings}

This section collects what \S\S\ref{sec:clean}--\ref{sec:wildwild} need about
the complete local ring $R=R_Q$ of a model at a closed point~$Q$: Kato's
integrality theorem (Theorem~\ref{thm:kato-integrality}), Saito's reciprocity
law (Theorem~\ref{thm:saito}), the vanishing of everywhere unramified classes
(Corollary~\ref{cor:Br-R-zero}), a specialization invariant
(Lemma~\ref{lem:specialization}), and radical covers
(Proposition~\ref{prop:radical-covers}).

\subsection{Setting}

Throughout this section, $R$ is a complete regular local ring of dimension~$2$
and of mixed characteristic $(0,p)$, with finite residue field~$k$, and $x,y$ is
a regular system of parameters of~$R$ such that
\[
  p=\varepsilon\,x^{e_1}y^{e_2},\qquad \varepsilon\in R^\times,\quad e_1,e_2\ge0 .
\]
We write $\FQ=\Frac R$ even when $R$ does not come from a model, and $F_x$,
$F_y$ for the completions of $\FQ$ at the height-one primes $(x)$ and~$(y)$. By
Lemma~\ref{lem:multiplicities}, every closed point of a model gives such a ring,
with $e_1=v_x(p)$ and $e_2=v_y(p)$, and the closed fiber and the ramification
locus of $\alpha$ near $Q$ are contained in $\{xy=0\}$. If $e_1\ge1$, the
branch field $F_x$ is a two-dimensional local field
(Definition~\ref{def:2dlf}), with residue field
$\kappa_x=\Frac(R/x)=k((\bar y))$. Radicals and $\Rad(\alpha,L)$ are as in
Definition~\ref{def:spl}(d). For $\alpha\in\Br(\FQ)[p]$ and a field
$L\supseteq\FQ$, we write $\Rad(\alpha,L)$ for $\Rad(\alpha_L,L)$.

\subsection{Height-one primes}

Let $S$ be a complete normal local domain of dimension~$2$, of mixed
characteristic $(0,p)$, with finite residue field, and let $E=\Frac S$. Since
$S$ is complete, it is excellent. Let $\mathfrak p$ be a height-one prime of $S$.
Then $S_{\mathfrak p}$ is a discrete valuation ring. We write
$\widehat S_{\mathfrak p}$ for its completion, $E_{\mathfrak p}$ for the fraction
field of $\widehat S_{\mathfrak p}$, and $\kappa(\mathfrak p)=\Frac(S/\mathfrak p)$
for the common residue field. The ring $S/\mathfrak p$ is a complete local domain
of dimension~$1$ with finite residue field. Its normalization is a complete
discrete valuation ring with finite residue field. Hence, $\kappa(\mathfrak p)$ is
a local field, of characteristic $p$ if $p\in\mathfrak p$ and a finite extension
of $\Qp$ otherwise. We call $\mathfrak p$ \emph{vertical} in the first case and
\emph{horizontal} in the second. If $\mathfrak p$ is vertical, then
$E_{\mathfrak p}$ is a two-dimensional local field. If $\mathfrak p$ is
horizontal, then $E_{\mathfrak p}$ is a complete discretely valued field with
$p$-adic residue field, as in Definition~\ref{def:inv}.

For a discrete valuation ring $V$, we write $V^h$ and $\widehat V$ for its
henselization and its completion.

\begin{lemma}\label{lem:dvr-completion}
Let $V$ be a discrete valuation ring with fraction field $M$, and let
$\widehat M=\Frac\widehat V$. Let $\gamma\in\Br(M)$ be such that
$\gamma_{\widehat M}$ lies in the image of $\Br(\widehat V)$. Then $\gamma$
lies in the image of $\Br(V)$.
\end{lemma}

\begin{proof}
Let $\varpi$ be a uniformizer of $V$. Choose a central simple $M$-algebra $D$
with class $\gamma$ and an Azumaya $\widehat V$-algebra $\Lambda'$ with
$\Lambda'\otimes_{\widehat V}\widehat M\cong D\otimes_M\widehat M$. This is
possible after replacing $D$ and $\Lambda'$ by matrix algebras over them.
Identify $\Lambda'$ with a $\widehat V$-order in $\widehat D=D\otimes_M\widehat
M$, which contains $D$. Let $e_1,\dots,e_N$ be an $M$-basis of $D$,
$P_0=\bigoplus Ve_i$, and $\widehat P_0=\bigoplus\widehat Ve_i$. Both $\Lambda'$
and $\widehat P_0$ are free $\widehat V$-modules of rank $N$ spanning $\widehat
D$, hence there is $r\ge0$ with
$\varpi^r\widehat P_0\subseteq\Lambda'\subseteq\varpi^{-r}\widehat P_0$. Let
$\Lambda=D\cap\Lambda'$, a $V$-subalgebra of $D$. Since
$M\cap\varpi^{j}\widehat V=\varpi^jV$, we have
$\varpi^rP_0\subseteq\Lambda\subseteq\varpi^{-r}P_0$. Hence, $\Lambda$ is free of
rank $N$ over $V$, and $\Lambda\otimes_VM=D$. Since $V/\varpi^{2r}V\cong\widehat
V/\varpi^{2r}\widehat V$, the inclusion induces an isomorphism
$\varpi^{-r}P_0/\varpi^rP_0\cong\varpi^{-r}\widehat P_0/\varpi^r\widehat P_0$.
If $m\in\varpi^{-r}P_0$ has image in $\Lambda'/\varpi^r\widehat P_0$, then
$m\in\Lambda'$, hence $m\in\Lambda$. Thus, $\Lambda/\varpi^rP_0$ maps onto
$\Lambda'/\varpi^r\widehat P_0$, and $\widehat V\Lambda=\Lambda'$. Since
$\Lambda$ is free and $\widehat V$ is flat over $V$, this gives
$\Lambda\otimes_V\widehat V\cong\Lambda'$. The canonical map
$\Lambda\otimes_V\Lambda^{\mathrm{op}}\to\operatorname{End}_V(\Lambda)$ is a map
of free $V$-modules of the same finite rank, and its base change to $\widehat
V$ is the corresponding map for $\Lambda'$, which is an isomorphism. Since
$\widehat V$ is faithfully flat over $V$, it is an isomorphism. Thus, $\Lambda$
is an Azumaya $V$-algebra with class $\gamma$ over $M$.
\end{proof}

\begin{lemma}\label{lem:unramified-completion}
Let $V$ be a discrete valuation ring with residue field $\kappa_V$ and fraction
field $M$ of characteristic~$0$. Let $M^h$ and $\widehat M$ be the fraction
fields of $V^h$ and $\widehat V$.
\begin{enumerate}
\item If $V$ is henselian, then restriction to the closed point is an isomorphism
  $\Br(V)\to\Br(\kappa_V)$, and $\Br(V)\to\Br(M)$ is injective.
\item Restriction identifies the absolute Galois groups of $M^h$ and
  $\widehat M$, and $\Br(M^h)\to\Br(\widehat M)$ is an isomorphism.
\item Let $\gamma\in\Br(M)$. Then $\gamma$ lies in the image of $\Br(V)$ if and
  only if $\gamma_{M^h}$ lies in the image of $\Br(V^h)$, if and only if
  $\gamma_{\widehat M}$ lies in the image of $\Br(\widehat V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $V$ is a henselian local ring, restriction to the closed point is an
isomorphism \cite[Cor.~6.2]{Grothendieck1966}. Since $V$ is a regular domain,
$\Br(V)\to\Br(M)$ is injective \cite[Thm.~7.2]{AuslanderGoldman1960}.

(b) Since $M^h$ is henselian of characteristic~$0$ and dense in $\widehat M$,
Krasner's lemma shows that restriction identifies the absolute Galois groups of
$M^h$ and $\widehat M$. For every field $N$ of characteristic~$0$ and every
$n\ge1$, Kummer theory and Hilbert's Theorem~90 give
$\Br(N)[n]\cong H^2(N,\mu_n)$. Since Brauer groups are torsion,
$\Br(M^h)\to\Br(\widehat M)$ is an isomorphism.

(c) The maps $V\to V^h\to\widehat V$ are compatible with
$M\to M^h\to\widehat M$. Hence, if $\gamma$ lies in the image of $\Br(V)$, then
$\gamma_{M^h}$ lies in the image of $\Br(V^h)$, and if $\gamma_{M^h}$ lies in
the image of $\Br(V^h)$, then $\gamma_{\widehat M}$ lies in the image of
$\Br(\widehat V)$. If $\gamma_{\widehat M}$ lies in the image of
$\Br(\widehat V)$, then $\gamma$ lies in the image of $\Br(V)$ by
Lemma~\ref{lem:dvr-completion}.
\end{proof}

Saito works with the henselization $E^h_{\mathfrak p}$ of $E$ at $\mathfrak p$,
the fraction field of $(S_{\mathfrak p})^h$, instead of $E_{\mathfrak p}$. By
Lemma~\ref{lem:unramified-completion}(b), all Galois cohomology groups, and the
invariant maps below, may be computed on the completion.

A class $\gamma\in\Br(E)$ is \emph{unramified at $\mathfrak p$} if it lies in the
image of $\Br(S_{\mathfrak p})$. By Lemma~\ref{lem:unramified-completion}(c),
this holds if and only if $\gamma_{E_{\mathfrak p}}$ lies in the image of
$\Br(\widehat S_{\mathfrak p})$. For $\gamma$ unramified at $\mathfrak p$, we
write $\gamma(\mathfrak p)\in\Br(\kappa(\mathfrak p))$ for the specialization of
the unique class in $\Br(\widehat S_{\mathfrak p})$ that restricts to
$\gamma_{E_{\mathfrak p}}$ (Lemma~\ref{lem:unramified-completion}(a)), and call
it the \emph{specialization} of $\gamma$ at~$\mathfrak p$. The same notation is
used for a single two-dimensional local field $L$ with valuation ring
$\mathcal O_L$ and residue field $\kappa$. A class in the image of
$\Br(\mathcal O_L)$ is \emph{unramified}, and $\bar\gamma\in\Br(\kappa)$ denotes
its specialization. By Lemma~\ref{lem:unramified-completion}(a), an unramified
class is determined by its specialization.

Let $L$ be a two-dimensional local field, or a complete discretely valued field
with $p$-adic residue field. Then $\inv_L\colon H^3(L)\to\Z/p$ is the
invariant map of Definition~\ref{def:inv}, where $H^3(L)=H^3(L,\Z/p(2))$. It is
the restriction of Kato's canonical isomorphism
$H^3(L,\Q/\Z(2))\cong\Q/\Z$ \cite[(2.4)]{Saito1986}. Indeed, both send
$\{\iota(\beta),\pi\}$ to $\inv_\kappa(\beta)$ for $\beta\in\Br(\kappa)[p]$ and a
uniformizer $\pi$ (Definition~\ref{def:inv} and \cite[(2.7)(4)]{Saito1986}), and
these elements fill $H^3(L)$. On all of $H^3(L,\Q/\Z(2))$, we write $\inv_L$ for Kato's isomorphism. For
$\gamma\in\Br(L)$ and $a\in L^\times$, we write $\gamma\cup a$ for
$\gamma\cup\delta a$.

\subsection{Kato's integrality theorem}

We need the following results from \cite[\S\S7--9]{Kato1989}. They are stated
there for every excellent regular local ring whose residue field has a finite
$p$-basis, in any characteristic, and for every $q$. We state (c) only for
$\dim A=2$, the case we use. For a field $K_A$ of
characteristic $0$, Kato's group $H^q(K_A)$ is $H^q(K_A,\Q/\Z(q-1))$
\cite[(1.2)]{Kato1989}. For $q=2$, it is $\Br(K_A)$, and for $q=1$, it is the
group of characters of finite order. For a regular local ring $A'$ and a divisor
$D$ with normal crossings on $\Spec A'$, we write $\Omega^q_{A'}(\log D)$ for the
module of absolute differential forms with logarithmic poles along~$D$
\cite[\S7]{Kato1989}.

\begin{theorem}[Kato]\label{thm:kato-integrality}
Let $A$ be an excellent regular local ring with field of fractions $K_A$ and
residue field $k_A$ of characteristic $p$ with $[k_A:k_A^p]<\infty$. Let
$\pi_1,\dots,\pi_r$ be part of a regular system of parameters of $A$, let
$\mathfrak p_i=\pi_iA$, let $A_j=A/\mathfrak p_j$ with fraction field $K_j$, and
let $D_j$ be the divisor $\sum_{i\neq j}V(\pi_i)\cap V(\pi_j)$ on $\Spec A_j$.
Let $q\ge1$, let $\chi\in H^q(K_A,\Q/\Z(q-1))$ be unramified on
$\Spec A\setminus\bigcup_iV(\pi_i)$ in the sense of \cite[(1.5)]{Kato1989}, and
let $n_i=\sw_{\mathfrak p_i}(\chi)$.
\begin{enumerate}
\item \cite[Thm.~7.1]{Kato1989} Suppose $n_j\ge1$, and write
  $\rsw_{\mathfrak p_j}(\chi)=\bigl[\prod_i\pi_i^{n_i}\bigr]^{-1}
  \bigl(a+b\wedge \dlog[\pi_j]\bigr)$ with $a\in\Omega^q_{K_j}$ and
  $b\in\Omega^{q-1}_{K_j}$. Then $a\in\Omega^q_{A_j}(\log D_j)$ and
  $b\in\Omega^{q-1}_{A_j}(\log D_j)$.
\item \cite[(7.3.1), Prop.~7.3]{Kato1989} Suppose $n_j\ge1$, and write
  \[
    \rsw_{\mathfrak p_j}(\chi)=\Bigl[\prod_i\pi_i^{n_i}\Bigr]^{-1}\sum_{s}
    \omega_s\wedge \dlog[\pi_{s(1)}]\wedge\dots\wedge \dlog[\pi_{s(|s|)}],
  \]
  where $s$ runs over the subsets $\{s(1)<\dots<s(|s|)\}$ of $\{1,\dots,r\}$
  and $\omega_s\in\Omega^{q-|s|}_{A_j}$. Then the image of $\omega_s$ in
  $\Omega^{q-|s|}_{\bar A}$, where $\bar A=A/(\mathfrak p_1+\dots+\mathfrak p_r)$,
  depends neither on the choice of the family $(\omega_s)$ nor on the index $j$
  with $n_j\ge1$.
\item \cite[Prop.~7.3, Def.~7.4, Thm.~8.1]{Kato1989} Suppose that $\dim A=2$ and that
  $n_j\ge1$ for some $j$,
  and let the $\omega_s$ be as in \textup{(b)} for this $j$. Let $\xi$ be the
  generic point of the exceptional fiber of the blow-up of $\Spec A$ at its
  closed point. Then $\sw_\xi(\chi)\le\sum_in_i$. Equality holds if and only if
  the image of some $\omega_s$ in $\Omega^{q-|s|}_{k_A}$ is non-zero. In that
  case, $\rsw_\xi(\chi)$ is given by the expression in \textup{(b)}, with each
  $\omega_s$ replaced by its image in $\Omega^{q-|s|}_{k_A}$.
\item \cite[Thm.~9.1]{Kato1989} Suppose that $\dim A=2$. Let $\pi$ be part of a
  regular system of parameters of $A$, let $\mathfrak p=\pi A$,
  and let $\mathfrak p'$ be a prime of $A$ with $\dim A/\mathfrak p'=1$ and
  $\mathfrak p+\mathfrak p'=\mathfrak m_A$. Suppose that $\chi$ is unramified on
  $\Spec A\setminus V(\mathfrak p)$, and let $n=\sw_{\mathfrak p}(\chi)$. Then
  $\sw(\chi|_{\mathfrak p'})\le n$, where $\chi|_{\mathfrak p'}$ is the
  specialization of \cite[(1.6)]{Kato1989} and $\sw$ is taken with respect to
  the discrete valuation ring $A/\mathfrak p'$. Equality holds if and only if
  the condition of \textup{(c)} holds for $r=1$ and $\pi_1=\pi$.
\end{enumerate}
\end{theorem}

Kato's strong cleanness \cite[Def.~7.4]{Kato1989} asks for the condition of (c)
for every $j$ with $n_j\ge1$. In (d), no assumption is made on the characteristic of the residue field of
$A/\mathfrak p'$. The only characteristic hypothesis in \cite[Thm.~9.1]{Kato1989}
is $\operatorname{char}k_A=p$, and Kato's Swan conductor is defined for any
henselian discretely valued field \cite[Defs.~2.1, 2.3]{Kato1989}. Hence, (d)
applies when $\mathfrak p'$ is a horizontal prime, and then
$\chi|_{\mathfrak p'}$ is a character of the $p$-adic field
$\Frac(A/\mathfrak p')$.

\begin{lemma}\label{lem:kato-unramified}
Let $A$ be a regular local ring of dimension~$2$ and of mixed
characteristic $(0,p)$, and let $K_A=\Frac A$. Let
$\pi_1,\dots,\pi_r$, with $r\ge1$, be part of a regular system of parameters of
$A$, and let $\mathfrak p_i=\pi_iA$. Let $q\in\{1,2\}$ and
$\chi\in H^q(K_A,\Q/\Z(q-1))$. If $q=2$, suppose that every height-one prime of
$A$ containing $p$ is one of the $\mathfrak p_i$. Then $\chi$ is unramified on
$\Spec A\setminus\bigcup_iV(\pi_i)$ in the sense of \cite[(1.5)]{Kato1989} if
and only if $\chi$ is unramified at every height-one prime of $A$ other than the
$\mathfrak p_i$.
\end{lemma}

\begin{proof}
Kato's notion of an unramified class refers to every point of the scheme
\cite[(1.5)]{Kato1989}. Since $\dim A=2$ and $r\ge1$, the closed point lies in
$V(\pi_1)$. Hence, the points of $\Spec A\setminus\bigcup_iV(\pi_i)$ are the
generic point and the height-one primes $\mathfrak q$ that contain no $\pi_i$.
At the generic point, Kato's condition is empty. Let $\mathfrak q$ be such a
height-one prime. If $q=1$, Kato's lifting at $\mathfrak q$ is inflation from
$\kappa(\mathfrak q)$, whatever the characteristic of $\kappa(\mathfrak q)$
\cite[(1.4)]{Kato1989}. Its image consists of the unramified characters. Hence,
Kato's condition at $\mathfrak q$ says that $\chi$ is unramified at $\mathfrak q$
\cite[(1.5)]{Kato1989}. Let $q=2$. By hypothesis, $p\notin\mathfrak q$. Hence,
$\kappa(\mathfrak q)$ has characteristic~$0$, and Kato's
condition at $\mathfrak q$ is that the image of $\chi$ over the henselization lies
in the image of $H^2$ of the henselian discrete valuation ring
$A^h_{\mathfrak q}$, by \cite[(1.4)(*)]{Kato1989}. Every $n\ge1$ is invertible
in $A^h_{\mathfrak q}$, and $\Pic(A^h_{\mathfrak q})=0$. Hence, the Kummer
sequences identify $H^2(A^h_{\mathfrak q},\Q/\Z(1))$ with the torsion subgroup
of $H^2(A^h_{\mathfrak q},\mathbb G_m)$ \cite[Thm.~3.1]{GrothendieckBrauerII}.
Since $A^h_{\mathfrak q}$ is a henselian local ring, $H^2(A^h_{\mathfrak q},\mathbb G_m)=\Br(A^h_{\mathfrak q})$
\cite[Cor.~2.5]{GrothendieckBrauerII}, and this group is torsion, because it is
isomorphic to $\Br(\kappa(\mathfrak q))$ \cite[Cor.~6.2]{Grothendieck1966}.
Thus, $H^2(A^h_{\mathfrak q},\Q/\Z(1))=\Br(A^h_{\mathfrak q})$, compatibly with
the same identification for the fraction field of $A^h_{\mathfrak q}$. Hence, by
Lemma~\ref{lem:unramified-completion}(c) with $V=A_{\mathfrak q}$, Kato's
condition says that $\chi$ is unramified at $\mathfrak q$.
\end{proof}

We use Theorem~\ref{thm:kato-integrality} for $q=2$ and $A=R$, with $\pi_1=x$,
and with $\pi_2=y$ when $r=2$. At a closed point $Q$ of a model, we take $r=2$
when $\{y=0\}$ is a component of the closed fiber or of the ramification locus
of $\alpha$ through $Q$, and $r=1$ otherwise. Thus, $e_2=0$ if $r=1$.

\begin{corollary}\label{cor:kato-int}
Let $r\in\{1,2\}$, and assume that $e_2=0$ if $r=1$. Let
$\alpha\in\Br(\FQ)[p]$ be unramified at every height-one prime of $R$ other than
$(x)$ and, if $r=2$, $(y)$, and suppose that $e_1\ge1$ and $n_x=\sw_x(\alpha)\ge1$.
Let $n_y=\sw_y(\alpha)$, with $n_y=0$ if $r=1$ or if $\alpha$ is tame along~$y$,
and let $\theta_x$ be the refined Swan conductor of $\alpha$ on $F_x$ with respect
to the uniformizer $x$. Then
\begin{equation}\label{eq:kato-int}
  \bar y^{\,n_y}\theta_x\in\Omega^1_{R/x}(\log\bar y)=k[[\bar y]]\,
  \dlog\bar y\quad\text{if $r=2$,}\qquad
  \theta_x\in k[[\bar y]]\,d\bar y\quad\text{if $r=1$.}
\end{equation}
\end{corollary}

\begin{proof}
Let $\pi_1=x$, and $\pi_2=y$ if $r=2$. Since $R$ is a unique factorization
domain and $p=\varepsilon x^{e_1}y^{e_2}$, the height-one primes of $R$
containing $p$ are $(x)$ if $e_1\ge1$ and $(y)$ if $e_2\ge1$. Hence, every
height-one prime of $R$ containing $p$ is one of the $\mathfrak p_i$, and
Lemma~\ref{lem:kato-unramified} shows that $\alpha$ satisfies the hypothesis of
Theorem~\ref{thm:kato-integrality}.
The ring $R/x$ is a complete discrete valuation ring of characteristic $p$ with
residue field $k$ and uniformizer $\bar y$. Hence, $R/x=k[[\bar y]]$
\cite[Thm.~28.3(ii), Thm.~29.7]{Matsumura1989}, and $\Omega^1_{R/x}$ is free on
$d\bar y$ \cite[Lemma~7.2]{Kato1989}. Thus, $\Omega^2_{R/x}(\log\bar y)=0$, and
the form $a$ of Theorem~\ref{thm:kato-integrality}(a) vanishes. Comparing with
\eqref{eq:rsw} for the uniformizer $x$ of $F_x$ (Theorem~\ref{thm:kato-rsw})
gives $\theta_x=\bar y^{-n_y}\bar b$. Hence, Theorem~\ref{thm:kato-integrality}(a)
gives~\eqref{eq:kato-int}.
\end{proof}

Kato's proof of Theorem~\ref{thm:kato-integrality}(a) rests on \cite[Lemma~7.8]{Kato1989}, and his proof of (c)
rests on (a) and \cite[Lemma~8.2]{Kato1989}. Parts (b) and (d) presuppose (a).
Lemma~\ref{lem:kato-78} proves \cite[Lemma~7.8]{Kato1989}, and
Lemma~\ref{lem:kato-82} proves \cite[Lemma~8.2]{Kato1989} for the projective
line, which is the case $\dim A=2$ of (c).

\subsection{Saito's reciprocity law}

\begin{theorem}[Saito]\label{thm:saito}
Let $A$ be an excellent normal henselian local ring of dimension $2$, of mixed
characteristic $(0,p)$, with finite residue field. Let $K_A=\Frac A$, let $P$ be
the set of height-one primes of $A$, and for $\mathfrak p\in P$ let
$K_{\mathfrak p}$ be the fraction field of the henselization of $A$
at~$\mathfrak p$.
\begin{enumerate}
\item \cite[(0.3), (2.7)(4)]{Saito1986} Let $\mathfrak p\in P$, let
  $\omega\in\Br(K_{\mathfrak p})$ be unramified, and let
  $a\in K_{\mathfrak p}^\times$. Then
  $\inv_{K_{\mathfrak p}}(\omega\cup a)=v_{\mathfrak p}(a)\cdot
  \inv_{\kappa(\mathfrak p)}(\bar\omega)$.
\item \cite[(2.9)]{Saito1986} Let $\beta\in H^3(K_A,\Z/p(2))$, and let
  $\beta_{\mathfrak p}$ be its image in $H^3(K_{\mathfrak p},\Z/p(2))$. Then
  $\beta_{\mathfrak p}=0$ for all but finitely many $\mathfrak p\in P$, and
  $\sum_{\mathfrak p\in P}\inv_{K_{\mathfrak p}}(\beta_{\mathfrak p})=0$.
\end{enumerate}
\end{theorem}

Part (a) is Kato's local theorem as recorded by Saito. Part (b) is the
reciprocity law of Kato and Saito, in the form of \cite[(2.9)]{Saito1986}.
Saito states (b) for his
group $H^3(K_A)=\bigoplus_\ell\varinjlim_\nu H^3(K_A,\Z/\ell^\nu(2))$
\cite[(2.1)]{Saito1986}, and we apply it to the image of $\beta$ there. This is
compatible with our invariant maps, which are the restrictions of Kato's
isomorphisms to $H^3(\cdot,\Z/p(2))$. In (b), the sum runs over all height-one
primes, vertical and horizontal alike. By (a), a prime at which
$\beta=\omega\cup a$ with $\omega$ unramified and $a$ a unit contributes~$0$.

\begin{corollary}\label{cor:Br-R-zero}
Let $S$ be a complete regular local ring of dimension $2$, of mixed
characteristic $(0,p)$, with finite residue field $k_S$. Then $\Br(S)=0$, and
every $\gamma\in\Br(\Frac S)$ that is unramified at every height-one prime of
$S$ is zero.
\end{corollary}

\begin{proof}
Since $S$ is henselian and local, restriction to the closed point gives
$\Br(S)\cong\Br(k_S)$ \cite[Cor.~6.2]{Grothendieck1966}, and $\Br(k_S)=0$
because $k_S$ is finite. Since $S$ is a regular domain of dimension~$2$, purity
\cite[Prop.~7.4]{AuslanderGoldman1960} gives
$\Br(S)=\bigcap_{\mathfrak p}\Br(S_{\mathfrak p})$ inside $\Br(\Frac S)$, the
intersection running over the height-one primes of $S$. Hence,
$\gamma\in\Br(S)=0$.
\end{proof}

Corollary~\ref{cor:Br-R-zero} is the local counterpart of the fact, used by
Saltman \cite[Thm.~0.9]{Saltman2007}, that on a regular model splitting all
ramification splits the class (cf.~\cite[Lemma~10.6]{Saltman1999}).

\subsection{Specialization invariants}

Let $L$ be a two-dimensional local field of residue characteristic $p$, with
valuation $v_L$, valuation ring $\mathcal O_L$, and residue field $\kappa$, and
let $\alpha\in\Br(L)[p]$. Recall from Theorem~\ref{thm:kato-fil}(b) that
$\fil_0H^2(L)$ is the image of the injective map
\[
  \lambda_\pi\colon\Br(\kappa)[p]\oplus H^1(\kappa)\to\Br(L)[p],\qquad
  (a,b)\mapsto\iota(a)+(\iota(b),\pi),
\]
where $\pi$ is a uniformizer, $\iota(a)$ is the unramified class with
specialization $a$, and $\iota(b)$ is the unramified character lifting~$b$.

\begin{definition}\label{def:specialization}
Let $L$ and $\alpha$ be as above, and let $c\in L^\times$.
\begin{enumerate}
\item The element $c$ is \emph{tamely adapted to $\alpha$ on $L$} if
  $\alpha-(\psi,c)\in\fil_0H^2(L)$ for some $\psi\in H^1(L)$.
\item The \emph{specialization invariant} of $c$ is
  $d_L(c)=\inv_L(\alpha\cup c)\in\Z/p$.
\end{enumerate}
For $\alpha\in\Br(\FQ)[p]$ and $e_1\ge1$, we write $d_x(c)=d_{F_x}(c)$ for
$c\in F_x^\times$, computed for $\alpha_{F_x}$, and say that $c$ is tamely
adapted to $\alpha$ on $F_x$ if it is tamely adapted to $\alpha_{F_x}$. The
same applies to $y$ when $e_2\ge1$.
\end{definition}

\begin{lemma}\label{lem:specialization}
\begin{enumerate}
\item Let $L$ and $\alpha$ be as above, and let $c\in L^\times$ be tamely
  adapted to $\alpha$ on $L$, with $p\nmid v_L(c)$. Let $L_c=L(c^{1/p})$. Then
  $L_c/L$ is totally ramified of degree $p$, the class $\alpha_{L_c}$ is
  unramified, and
  \[
    d_L(c)=v_L(c)\cdot\inv_\kappa\bigl(\overline{\alpha_{L_c}}\bigr).
  \]
  Moreover, $c\in\Rad(\alpha,L)$ if and only if $d_L(c)=0$.
\item Suppose $e_1\ge1$. Let $\alpha\in\Br(\FQ)[p]$ be unramified at every
  height-one prime of $R$ other than $(x)$, and let $c=x^iv$ with
  $i\in\Z$ and $v\in R^\times$. Then $d_x(c)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (a), tame adaptedness lets us write $\alpha$ as $(\psi',c)$ plus an unramified
class $\beta'$. Over $L_c$, only $\beta'$ survives, and its specialization is
read off from $\inv_L(\alpha\cup c)=v_L(c)\inv_\kappa(\bar\beta')$.

(a) Let $i=v_L(c)$, choose $i'\in\Z$ with $ii'\equiv1\pmod p$, and fix a
uniformizer $\pi$ of $L$. Write $c=\pi^i\eta$ with $\eta\in\mathcal O_L^\times$.
Since $p\nmid i$, $c$ is not a $p$-th power, hence $T^p-c$ is irreducible and
$L_c$ is a field of degree $p$ over $L$. In $L_c$, the element $c$ has valuation
divisible by $p$. Hence, the ramification index of $L_c/L$ is $p$, and $L_c/L$ is
totally ramified. In particular, $L_c$ has residue field~$\kappa$.

By hypothesis, and by the description of $\fil_0$ recalled above,
$\alpha=(\psi,c)+\iota(a)+(\chi_0,\pi)$ with $\psi\in H^1(L)$,
$a\in\Br(\kappa)[p]$, and $\chi_0$ unramified. Since
$(\chi_0,c)=i(\chi_0,\pi)+(\chi_0,\eta)$, we get
$(\chi_0,\pi)=i'(\chi_0,c)-i'(\chi_0,\eta)$. Hence,
\[
  \alpha=(\psi',c)+\beta',\qquad \psi'=\psi+i'\chi_0,\quad
  \beta'=\iota(a)-i'(\chi_0,\eta).
\]
The class $(\chi_0,\eta)$ is that of a cyclic algebra built from an unramified
cyclic extension and a unit, which is an Azumaya algebra over $\mathcal O_L$.
Thus, $\beta'$ is unramified. Let $b=\bar\beta'\in\Br(\kappa)[p]$. Then
$\beta'=\iota(b)$, since an unramified class is determined by its specialization.

Over $L_c$, the element $c$ is a $p$-th power, hence $(\psi',c)_{L_c}=0$ and
$\alpha_{L_c}=\beta'_{L_c}$. This class is unramified, since
$\mathcal O_L\subset\mathcal O_{L_c}$, and its specialization is $b$, because
$L_c$ has residue field $\kappa$. Thus, $\overline{\alpha_{L_c}}=b$.

On the other hand, $(\psi',c)\cup c=\{\psi',c,c\}=0$, because $p$ is odd
(\S\ref{sec:kato}). Hence, $\alpha\cup c=\beta'\cup c$. Moreover,
$\beta'\cup c=i\{\iota(b),\pi\}+\{\iota(b),\eta\}$, and $\{\iota(b),\eta\}=0$
because $\eta$ is a unit (\S\ref{sec:kato}). By Definition~\ref{def:inv},
\[
  d_L(c)=\inv_L(\beta'\cup c)=v_L(c)\cdot\inv_\kappa(b)
  =v_L(c)\cdot\inv_\kappa\bigl(\overline{\alpha_{L_c}}\bigr).
\]
This is the displayed formula. For the last assertion, $c\notin L^{\times p}$,
hence $c\in\Rad(\alpha,L)$ means $\alpha_{L_c}=0$. By Lemma~\ref{lem:unramified-completion}(a) for
$\mathcal O_{L_c}$, the unramified class $\alpha_{L_c}$ is zero if and only if
$b=0$. Since $\inv_\kappa$ is injective and
$p\nmid v_L(c)$, this holds if and only if $d_L(c)=0$.

(b) Apply Theorem~\ref{thm:saito}(b) to $A=R$ and $\beta=\alpha\cup c$. Let
$\mathfrak q\ne(x)$ be a height-one prime of $R$. Then $\alpha$ is unramified at
$\mathfrak q$, and $c$ is a unit at $\mathfrak q$, because $R$ is a unique
factorization domain and $x\notin\mathfrak q$. By Theorem~\ref{thm:saito}(a), the
term at $\mathfrak q$ is $v_{\mathfrak q}(c)\cdot\inv\alpha(\mathfrak q)=0$.
Hence, the only remaining term, $\inv_{F_x}(\alpha\cup c)=d_x(c)$, vanishes.
\end{proof}

\subsection{Radical covers}

For a height-one prime $\mathfrak q$ of $R$, let $F_{\mathfrak q}$ be the
completion of $\FQ$ at $\mathfrak q$.

\begin{proposition}\label{prop:radical-covers}
Let $\alpha\in\Br(\FQ)[p]$, let $h\in\mathfrak m_R\setminus\mathfrak m_R^2$, let
$v\in R^\times$, and let $c=hv$. Then $c\in\Rad(\alpha,\FQ)$
if and only if $c\in\Rad(\alpha,F_{\mathfrak q})$ for every height-one prime
$\mathfrak q$ of $R$ at which $\alpha$ is ramified.
\end{proposition}

\begin{proof}
The cover $B=R[c^{1/p}]$ is again regular. Hence,
Corollary~\ref{cor:Br-R-zero} applies on $B$, and only the height-one primes of
$B$ need checking.

Let $B=R[T]/(T^p-c)$, and choose $h'$ with $\mathfrak m_R=(h,h')$. The ring $B$
is finite and free over $R$, and $B/\mathfrak m_RB=k[T]/(T^p)$ is local. Hence,
$B$ is local of dimension~$2$, with maximal ideal $(\mathfrak m_R,T)=(T,h')$,
because $h=v^{-1}T^p$. Thus, $B$ is a regular local ring, in particular
a domain. Its fraction field is $L=\FQ(c^{1/p})$, which has degree $p$ over
$\FQ$ since $v_h(c)=1$. Being regular, $B$ is normal, and hence it is the
integral closure of $R$ in $L$. It is complete, because it is finite over $R$,
and its residue field is $k$. It has mixed characteristic $(0,p)$.

Suppose first that $c\in\Rad(\alpha,F_{\mathfrak q})$ for every ramified
$\mathfrak q$. Let $\mathfrak P$ be a height-one prime of $B$, and let
$\mathfrak q=\mathfrak P\cap R$, a height-one prime of $R$. If $\alpha$ is
unramified at $\mathfrak q$, then $\alpha_L$ is unramified at $\mathfrak P$,
since $R_{\mathfrak q}\subset B_{\mathfrak P}$. If $\alpha$ is ramified at
$\mathfrak q$, then $c\notin F_{\mathfrak q}^{\times p}$ by hypothesis. Hence,
$L\otimes_{\FQ}F_{\mathfrak q}=F_{\mathfrak q}[T]/(T^p-c)$ is the field
$F_{\mathfrak q}(c^{1/p})$. Thus, $\mathfrak P$ is the only prime above
$\mathfrak q$, and the completion $L_{\mathfrak P}=F_{\mathfrak q}(c^{1/p})$
splits $\alpha$. Hence, $\alpha_L$ is unramified at $\mathfrak P$ in this case
too. By Corollary~\ref{cor:Br-R-zero}, applied to $S=B$, we get $\alpha_L=0$.
Since $c\notin\FQ^{\times p}$, this means $c\in\Rad(\alpha,\FQ)$.

Conversely, suppose $\alpha_L=0$, and let $\alpha$ be ramified at $\mathfrak q$.
Every field factor of $L\otimes_{\FQ}F_{\mathfrak q}$ splits $\alpha$. If $c$
were a $p$-th power in $F_{\mathfrak q}$, one factor would be $F_{\mathfrak q}$
itself. Then $\alpha_{F_{\mathfrak q}}=0$, and $\alpha$ would be unramified at
$\mathfrak q$. Hence, $c\notin F_{\mathfrak q}^{\times p}$, the algebra
$L\otimes_{\FQ}F_{\mathfrak q}$ is the field $F_{\mathfrak q}(c^{1/p})$, and
$c\in\Rad(\alpha,F_{\mathfrak q})$.
\end{proof}

Proposition~\ref{prop:radical-covers} is the analogue in degree $p$ of
\cite[Cor.~2.4, Prop.~3.5]{Saltman2007}. When $\alpha$ ramifies only along $h$,
it is \cite[Prop.~3.7]{LPS2014} together with Corollary~\ref{cor:Br-R-zero}.

\section{Clean models}\label{sec:clean}

In this section, we define cleanness, compare it with Kato's notions, show that blowing up non-clean closed points, in any order, produces a model on which $\alpha$ is clean at every closed point (Theorem~\ref{thm:cleaning}), and list the clean point types (Proposition~\ref{prop:clean-types}). Saltman classifies the closed points of a model by how they meet the ramification locus, for classes of period prime to $p$ \cite[\S2]{Saltman2007}. Our point types are defined by Kato's refined Swan conductor.

\subsection{Setting}\label{ssec:clean-setting}

Throughout this section, $F$ is a field of characteristic $0$, $\alpha\in\Br(F)[p]$, and $\Xc$ is one of the following.
\begin{enumerate}[label=\textup{(\arabic*)},labelindent=\parindent,leftmargin=*]
\item A regular model of a function field $F$ in one variable over a finite extension $K$ of $\Qp$ (Definition~\ref{def:curves}). Let $k_0=\Fq$ be the residue field of $\mathcal{O}_K$.
\item A regular scheme obtained from $\Spec R$ by finitely many blow-ups of closed points, where $R$ is a two-dimensional complete regular local ring of mixed characteristic $(0,p)$ with finite residue field $k_0$, and $F=\Frac R$.
\end{enumerate}
Case~(2) is used only in \S\ref{sec:thmC}.

In both cases, $\Xc$ is an excellent regular integral scheme of dimension two with function field $F$. Every closed point $Q$ of $\Xc$ has a finite residue field $\kappa(Q)$, and it lies on $V(p)$, because $\Xc$ is proper over $\Spec\mathcal{O}_K$, respectively over $\Spec R$, and a proper morphism maps closed points to closed points. Vertical and horizontal points of codimension one, and the union $H=H_\alpha$ of the horizontal curves along which $\alpha$ is ramified, are as in Definition~\ref{def:curves}(f), with $V(p)$ in place of $\Xc_s$. Set
\[
\cD=V(p)_{\mathrm{red}}\cup H .
\]
In case~(1), $V(p)_{\mathrm{red}}=(\Xc_s)_{\mathrm{red}}$. We assume that $\cD$ is a strict normal crossings divisor. In case~(1), such models exist by Lemma~\ref{lem:models}. Then $\alpha$ is unramified at every point of codimension one outside $\cD$, every component of $\cD$ is regular, at most two components of $\cD$ pass through a closed point, and every closed point lies on a vertical component. For a closed point $P$, set $\deg P=[\kappa(P):k_0]$. For a closed point $Q$, let $R_Q$ be the completion of $\cO_{\Xc,Q}$ and $F_Q=\Frac R_Q$.

\subsection{Point types and the Swan divisor}\label{ssec:clean-types}

\begin{definition}\label{def:point-types}
Let $Q$ be a closed point of $\Xc$. Then $Q$ is a \emph{smooth point} of $\cD$ if exactly one component of $\cD$ passes through $Q$, a \emph{horizontal crossing} if $Q$ lies on a vertical and on a horizontal component of $\cD$, and a \emph{node} if $Q$ lies on two vertical components. A horizontal crossing or a node is a \emph{two-branch point}. For a component $C$ of $\cD$, let $F_C$ be the completion of $F$ at the generic point of $C$, with residue field $\kappa(C)$, let $n_C=\sw(\alpha_{F_C})$, let $e_C=v_C(p)$, and let $e'_C=pe_C/(p-1)$. The \emph{level} of $C$ is the level of $\alpha_{F_C}$ (Definition~\ref{def:levels}), and $C$ is \emph{wild} if $n_C\ge1$.
\end{definition}

Let $C$ be a horizontal component. Then $C$ is not contained in $V(p)$. Thus, $p$ is invertible in the $\Zp$-algebra $\kappa(C)$, and hence $\kappa(C)$ has characteristic $0$. Hence, $n_C=0$ \cite[Cor.~2.5]{Kato1989}, and every wild component is vertical.

Fix a closed point $Q$ and a wild component $C=\{x=0\}$ through $Q$. Choose $y\in\cO_{\Xc,Q}$ such that $(x,y)$ is a regular system of parameters and, if $Q$ is a two-branch point, the other component of $\cD$ through $Q$ is $\{y=0\}$. Let $n_y$ be the Swan conductor along $\{y=0\}$ at a two-branch point, and $n_y=0$ at a smooth point. Set $k=\kappa(Q)$. The ring $\cO_{C,Q}=\cO_{\Xc,Q}/(x)$ is a discrete valuation ring with uniformizer $\bar y$, and $\Omega^1_{\cO_{C,Q}}$ is free on $d\bar y$ \cite[Lemma~7.2]{Kato1989}. Let $\theta_x\in\Omega^1_{\kappa(C)}$ be the refined Swan conductor of $\alpha_{F_C}$ with respect to the uniformizer $x$ (Theorem~\ref{thm:kato-rsw}, in the generality of \S\ref{ssec:kato-setting}). Let $F_x$ be the completion of $F_Q$ at $xR_Q$.

\begin{lemma}\label{lem:clean-local}
\begin{enumerate}
\item There is $g\in\cO_{C,Q}\smallsetminus\{0\}$ with
\begin{equation}\label{eq:clean-local}
\theta_x=\bar y^{-n_y}\,g\,\dlog\bar y\quad\text{(two-branch point)},\qquad
\theta_x=g\,d\bar y\quad\text{(smooth point)}.
\end{equation}
\item The residue field of $F_x$ is $k((\bar y))$, the extension $k((\bar y))/\kappa(C)$ is separable, and the image of $\theta_x$ in $\Omega^1_{k((\bar y))}$ is the refined Swan conductor of $\alpha_{F_x}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $A=\cO_{\Xc,Q}$, and let $\pi_1,\dots,\pi_r$ be the local equations of the components of $\cD$ through $Q$. The class $\alpha$ is unramified at every height-one prime of $A$ other than the $\pi_iA$, because $\alpha$ is unramified at every point of codimension one outside $\cD$. Since $V(p)_{\mathrm{red}}\subseteq\cD$, every height-one prime of $A$ containing $p$ is one of the $\pi_iA$. Hence, by Lemma~\ref{lem:kato-unramified}, Theorem~\ref{thm:kato-integrality}(a) applies to $A$ and $\pi_1,\dots,\pi_r$. As in the proof of Corollary~\ref{cor:kato-int}, it gives~\eqref{eq:clean-local} for some $g\in\cO_{C,Q}$. Here $g\neq0$ because $\theta_x\neq0$.

(b) The completion of $\cO_{C,Q}$ is $k[[\bar y]]$, and its fraction field $k((\bar y))$ is the residue field of $F_x$ (Lemma~\ref{lem:multiplicities}(d) in case~(1)). Since $\bar y$ is a $p$-basis of both $\kappa(C)$ and $k((\bar y))$, the extension $k((\bar y))/\kappa(C)$ is separable, and the image of $\theta_x$ in $\Omega^1_{k((\bar y))}$ is the refined Swan conductor of $\alpha_{F_x}$ \cite[Lemma~6.2]{Kato1989}.
\end{proof}

\begin{definition}\label{def:swan-divisor}
The \emph{Swan divisor} of $\alpha$ is $R_\alpha=\sum_Cn_C\,C$, the sum over the components of $\cD$. For a wild component $C$, set
\[
\cL_C=\Omega^1_C(\log\cD_C)\otimes\cO_{\Xc}(R_\alpha)|_C,
\]
where $\cD_C$ is the reduced divisor of the points where $C$ meets the other components of $\cD$. The \emph{refined Swan conductor of $\alpha$ along $C$} is the rational section $\theta_C=\theta_x\otimes x^{-n_C}$ of $\cL_C$, for any uniformizer $x$ of $F_C$. For a closed point $Q\in C$, let $z_C(Q)=\ord_Q\theta_C$, and set
\[
Z_C=\sum_{P\in C}z_C(P)\deg P,
\]
the sum over the closed points of $C$.
\end{definition}

\begin{lemma}\label{lem:thetaC}
Let $C$ be a wild component of $\cD$.
\begin{enumerate}
\item The section $\theta_C$ does not depend on the choice of $x$, and it is a regular section of $\cL_C$. For a closed point $Q\in C$, with $x$, $y$, and $g$ as in Lemma~\ref{lem:clean-local}, $z_C(Q)=\ord_{\bar y}g\ge0$. The number $Z_C$ is a finite non-negative integer.
\item If $C$ is proper over $k_0$, then $Z_C=\deg\cL_C$, the degree taken over $k_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $x$ is replaced by $\eta x$ with $\eta$ a unit of the valuation ring of $F_C$, then $\theta_x$ is replaced by $\bar\eta^{n_C}\theta_x$ (Lemma~\ref{lem:rsw-unit}), and $x^{-n_C}$ by $\eta^{-n_C}x^{-n_C}$. Hence, $\theta_C$ does not depend on $x$. Near a closed point $Q\in C$, with $x$ and $y$ as above, the sheaf $\Omega^1_C(\log\cD_C)$ has the basis $\dlog\bar y$ at a two-branch point and $d\bar y$ at a smooth point, and $\cO_\Xc(R_\alpha)|_C$ has the basis $x^{-n_C}y^{-n_y}$. By~\eqref{eq:clean-local},
\[
\theta_C=g\cdot\bigl(\dlog\bar y\otimes x^{-n_C}y^{-n_y}\bigr)\quad\text{or}\quad\theta_C=g\cdot\bigl(d\bar y\otimes x^{-n_C}\bigr).
\]
Thus, $\theta_C$ is a regular section of the invertible sheaf $\cL_C$, and $z_C(Q)=\ord_{\bar y}g\ge0$. Since $\theta_C\neq0$ and $C$ is an integral noetherian scheme of dimension one, $\theta_C$ vanishes at only finitely many closed points. Hence, $Z_C$ is a finite non-negative integer.

(b) If $C$ is proper over $k_0$, then $Z_C=\deg\cL_C$, the degree taken over $k_0$, because $\theta_C$ is a non-zero regular section of $\cL_C$.
\end{proof}

\begin{definition}\label{def:clean}
The class $\alpha$ is \emph{clean} at a closed point $Q$ if $z_C(Q)=0$ for every wild component $C$ of $\cD$ through $Q$.
\end{definition}

In the local forms~\eqref{eq:clean-local}, cleanness at $Q$ says that $g(Q)\neq0$ for every wild component through $Q$. A point on no wild component is clean. The set of non-clean points is finite, by Lemma~\ref{lem:thetaC}(a), because $\cD$ has finitely many components.

\subsection{Comparison with Kato's notions}\label{ssec:clean-kato}

Kato calls a class \emph{strongly clean} with respect to a regular local ring $A$ and a family $(\pi_i)$ of elements of a regular system of parameters if a certain coefficient of its refined Swan conductor along each $\pi_iA$ does not vanish at the closed point \cite[Def.~7.4]{Kato1989}. In \cite{Kato1994}, he calls a triple $(X,U,\chi)$ \emph{clean} at a point $Q$ if the stalk at $Q$ of the refined Swan conductor $\rsw(\chi)$, a global section of an invertible sheaf on $\operatorname{Supp}\sw(\chi)$ when $\chi\in H^2$, is a generator \cite[(3.4.3)]{Kato1994}. Strongly clean implies clean \cite[p.~770]{Kato1994}. We apply the first notion to $A=\cO_{\Xc,Q}$ with the family of local equations of the components of $\cD$ through $Q$. The class $\alpha$ is unramified on $\Spec A$ outside these components, by Lemma~\ref{lem:kato-unramified}, because $\alpha$ is unramified outside $\cD$ and $V(p)_{\mathrm{red}}\subseteq\cD$. For the second notion, let $U=\Xc\smallsetminus\cD$. Then $(\Xc,U)$ is a regular scheme with a strict normal crossings divisor, Kato's RN pair \cite[(2.1)]{Kato1994}, and $\alpha$ is unramified on $U$.

\begin{lemma}\label{lem:kato-compare}
Let $Q$ be a closed point of $\Xc$.
\begin{enumerate}
\item If $Q$ is a two-branch point, then $\alpha$ is clean at $Q$ if and only if $\alpha$ is strongly clean with respect to $\cO_{\Xc,Q}$ and the local equations of the components of $\cD$ through $Q$. If both components through $Q$ are wild, then $z_{C_1}(Q)=0$ if and only if $z_{C_2}(Q)=0$.
\item If $Q$ is a smooth point of $\cD$ on a wild component $C$, then $\alpha$ is not strongly clean with respect to $\cO_{\Xc,Q}$ and a local equation of $C$.
\item In case \textup{(1)}, $\alpha$ is clean at $Q$ if and only if $(\Xc,U,\alpha)$ is clean at $Q$ in the sense of \cite[(3.4.3)]{Kato1994}.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $A=\cO_{\Xc,Q}$, let $\pi_1,\dots,\pi_r$ be the local equations of the components of $\cD$ through $Q$, and write $R_j=A/\pi_jA$. Since $k=\kappa(Q)$ is finite, $\Omega^1_k=\Omega^2_k=0$. If $n_{\pi_j}\ge1$, then $\pi_jA$ is vertical, $R_j$ has characteristic $p$, and $\Omega^1_{R_j}$ is free of rank one by \cite[Lemma~7.2]{Kato1989}. Hence, $\Omega^2_{R_j}=0$.

(a) Let $\pi_1=x$ and $\pi_2=y$, and assume $n_x:=n_{\{x=0\}}\ge1$. By \cite[(7.3.1)]{Kato1989},
\[
\rsw_{(x)}(\alpha)=[x^{n_x}y^{n_y}]^{-1}\bigl(\omega_\emptyset+\omega_1\wedge\dlog[x]+\omega_2\wedge\dlog[y]+\omega_{12}\,\dlog[x]\wedge\dlog[y]\bigr),
\]
with $\omega_s\in\Omega^{2-|s|}_{R_1}$. Here $\omega_\emptyset=0$ and $\omega_2\wedge\dlog\bar y=0$, because both lie in $\Omega^2_{\kappa(C)}=0$. Comparing with~\eqref{eq:rsw} and~\eqref{eq:clean-local} gives $\bar y^{n_y}\theta_x=\omega_1-\omega_{12}\dlog\bar y$. Since $\omega_1\in R_1\,d\bar y=\bar yR_1\dlog\bar y$, we get $g(Q)=-\omega_{12}(Q)$. The images of $\omega_\emptyset$, $\omega_1$, and $\omega_2$ in $\Omega^{\ge1}_k=0$ vanish. Thus, the condition of \cite[Def.~7.4]{Kato1989} for $j=1$ reads $\omega_{12}(Q)\neq0$, that is, $z_{\{x=0\}}(Q)=0$. If $n_y\ge1$ as well, the same computation on $R_2$ gives $\bar x^{n_x}\theta_y=\omega'_2+\omega'_{12}\dlog\bar x$, hence $g_y(Q)=\omega'_{12}(Q)$, where the $\omega'_s$ are the forms of \cite[(7.3.1)]{Kato1989} for $j=2$. By \cite[Prop.~7.3]{Kato1989}, the images of $\omega_{12}$ and $\omega'_{12}$ in $A/(x,y)=k$ agree. Therefore, $g_x(Q)=-g_y(Q)$, which proves the second assertion. Strong cleanness asks for $\omega_{12}(Q)\neq0$ for every $j$ with $n_{\pi_j}\ge1$, and cleanness asks for $z_C(Q)=0$ for every wild $C$ through $Q$. By the computation above, both conditions say $\omega_{12}(Q)\neq0$, and both hold if no branch is wild.

(b) Here $r=1$ and $\pi_1=x$. The forms $\omega_\emptyset\in\Omega^2_{R_1}$ and $\omega_1\in\Omega^1_{R_1}$ have zero image in $\Omega^2_k$ and $\Omega^1_k$. Hence, the condition of \cite[Def.~7.4]{Kato1989} fails.

(c) Let $E=\operatorname{Supp}\sw(\alpha)$, the union of the wild components. It is of finite type over the perfect field $\Fq$, hence it satisfies Kato's conditions (P) and (Q) \cite[(2.3)]{Kato1994}. Let $\omega^1=\Omega^1_{\Xc}(\log\cD)$ and $\omega^2=\bigwedge^2\omega^1$ be Kato's sheaves of logarithmic differentials \cite[(2.2)]{Kato1994}. If $Q\notin E$, both notions hold at $Q$. Let $Q\in E$, and let $C=\{x=0\}$ be a wild component through $Q$, with $y$ as above. By \cite[(2.6)]{Kato1994}, applied with the field $\Fq$, the restriction $\omega^1|_E$ is free near $Q$ with basis $\dlog x,\dlog y$ at a two-branch point, and $\dlog x,dy$ at a smooth point. Hence, $\omega^2(\sw)|_E:=\cO_\Xc(R_\alpha)\otimes\omega^2|_E$ is invertible near $Q$, with basis
\[
b_Q=x^{-n_C}y^{-n_y}\otimes\dlog x\wedge\dlog y,\quad\text{respectively}\quad b_Q=x^{-n_C}\otimes\dlog x\wedge dy .
\]
Kato's $\rsw(\alpha)$ is the global section of $\omega^2(\sw)|_E$ whose stalk at the generic point of each wild component $C'$ is $\pi^{-n_{C'}}\otimes\vartheta\wedge\dlog\pi$, where $\pi$ is a uniformizer of $F_{C'}$ and $\vartheta\in\Omega^1_{\kappa(C')}$ is the form of \cite[(3.3.5)]{Kato1994}, viewed in $\omega^1\otimes\kappa(C')$ through $d\bar f\mapsto df$ \cite[(3.4.2)]{Kato1994}. For $q=2$, the form $\vartheta$ is the refined Swan conductor $\theta_\pi$ of Theorem~\ref{thm:kato-rsw}, by Theorem~\ref{thm:kato-rsw}(c) and the uniqueness in \cite[(3.3.5)]{Kato1994}. Write $\rsw(\alpha)=w\,b_Q$ near $Q$, with $w\in\cO_{E,Q}$. Then $(\Xc,U,\alpha)$ is clean at $Q$ if and only if $w\in\cO_{E,Q}^\times$, that is, $w(Q)\neq0$. Restrict to $C$, and compare at its generic point using~\eqref{eq:clean-local}. At a two-branch point,
\[
x^{-n_C}\otimes\theta_x\wedge\dlog x=x^{-n_C}\otimes\bar y^{-n_y}g\,\dlog y\wedge\dlog x=-g\,b_Q,
\]
and at a smooth point $x^{-n_C}\otimes g\,dy\wedge\dlog x=-g\,b_Q$. Hence, $w|_C=-g$ in $\cO_{C,Q}$, and $w(Q)=-g(Q)$. Thus, Kato's cleanness at $Q$ is equivalent to $z_C(Q)=0$, for any one wild component $C$ through $Q$. If two wild components pass through $Q$, then $z_{C_1}(Q)=0$ if and only if $z_{C_2}(Q)=0$, by~(a). Hence, Kato's cleanness at $Q$ is equivalent to Definition~\ref{def:clean}.
\end{proof}

In case~(1), condition (Q) of \cite{Kato1994} holds, as in the proof of~(c). Hence, \cite[Thm.~4.1]{Kato1994}, together with Lemma~\ref{lem:kato-compare}(c), also gives a model on which $\alpha$ is clean at every closed point. Kato's proof \cite[(3.4.2), Lemma~4.6]{Kato1994} rests on \cite[Prop.~7.3, Thm.~8.1]{Kato1989}, hence on the two lemmas of Kato proved in \S\ref{ssec:kato-further}. Theorem~\ref{thm:cleaning} adds that blowing up non-clean closed points terminates in any order, with an explicit bound on the number of steps. Its proof also applies in case~(2), and in characteristic $p$ on models with wild horizontal curves (Theorems~\ref{thm:local-cleaning} and~\ref{thm:charp-cleaning}), where condition (Q) can fail.

\subsection{Blowing up a closed point}\label{ssec:clean-blowup}

Let $Q$ be a closed point, let $\beta\colon\Xc'\to\Xc$ be the blow-up of $Q$, and let $E=\beta^{-1}(Q)$. Set $d=\deg Q$. Then $E\cong\PP^1_{\kappa(Q)}$, and $\cO_{\Xc'}(E)|_E\cong\cO_E(-1)$ \cite[Thm.~8.1.19(b),(c)]{Liu2002}, since $\omega_{E/\Xc'}=\cO_{\Xc'}(E)|_E$ for the Cartier divisor $E$ \cite[Lemma~9.1.36]{Liu2002}. Let $(x,y)$ be a regular system of parameters at $Q$ such that $\cD$ is $\{x=0\}$ or $\{xy=0\}$ near $Q$. The blow-up is covered near $E$ by the spectra of $\cO_{\Xc,Q}[y/x]$ and $\cO_{\Xc,Q}[x/y]$. On the second chart, $x_1=x/y$ and $y$ are regular parameters at the point $x_1=y=0$, the curve $E$ is $\{y=0\}$, and the strict transform $C'$ of $C=\{x=0\}$ is $\{x_1=0\}$. The first chart is symmetric. Hence, every component $C$ of $\cD$ through $Q$ satisfies $\beta^*C=C'+E$, the strict transform $C'$ meets $E$ transversally in one point $Q'_C$ with $\kappa(Q'_C)=\kappa(Q)$, and $C'\to C$ is an isomorphism. Moreover, $\cD'=\beta^{-1}(\cD)_{\mathrm{red}}$ is again a strict normal crossings divisor, with components $E$ and the strict transforms $C'$, and $\Xc'$ is again as in~(1) or~(2). Since $F_{C'}=F_C$, we have $n_{C'}=n_C$, and the horizontal components of $\cD'$ are the strict transforms of those of $\cD$. By \cite[Thm.~8.1]{Kato1989}, applied to $\cO_{\Xc,Q}$ and the local equations of the components of $\cD$ through $Q$, we may define $\delta\ge0$ by
\[
n_E=\sum_{C\ni Q}n_C-\delta .
\]
The local rings of $\Xc'$ at points off $E$ are those of $\Xc$. Hence, cleanness at points off $E$ is unchanged.

\begin{lemma}\label{lem:blowup}
In this setting, the following hold.
\begin{enumerate}
\item One has $\delta=0$ if and only if $\alpha$ is strongly clean with respect to $\cO_{\Xc,Q}$ and the local equations of the components of $\cD$ through $Q$. If $Q$ is a two-branch point, then $\delta=0$ if and only if $\alpha$ is clean at $Q$. If $Q$ is a smooth point on a wild component, then $\delta\ge1$.
\item Let $C$ be a wild component through $Q$. Then $z_{C'}(P')=z_C(\beta(P'))$ for every closed point $P'\neq Q'_C$ of $C'$, and
\[
z_{C'}(Q'_C)=\begin{cases}z_C(Q)-\delta&\text{if $Q$ is a two-branch point,}\\ z_C(Q)+1-\delta&\text{if $Q$ is a smooth point.}\end{cases}
\]
\item If $E$ is wild, then $Z_E=\delta d$ if $Q$ is a two-branch point, and $Z_E=(\delta-1)d$ if $Q$ is a smooth point.
\item Let $Q$ be a smooth point on a wild component $C$. If $\alpha$ is clean at $Q$, then $\delta=1$ and $\alpha$ is clean at $Q'_C$. If $\alpha$ is not clean at $Q$ and $E$ is wild, then $\delta\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertion is \cite[Thm.~8.1]{Kato1989}. The others follow from Lemma~\ref{lem:kato-compare}(a) and~(b).

(b) Away from $Q'_C$, the isomorphism $C'\cong C$ identifies the local data of~\eqref{eq:clean-local}, hence $z_{C'}(P')=z_C(\beta(P'))$. At $Q'_C$, use the parameters $x_1=x/y$ and $y$ of the second chart. Here $C'=\{x_1=0\}$, the other component of $\cD'$ through $Q'_C$ is $E=\{y=0\}$, and $\bar y$ is a uniformizer of $\cO_{C',Q'_C}=\cO_{C,Q}$. Since $y$ is a unit in the valuation ring of $F_{C'}=F_C$, the uniformizer $x_1=y^{-1}x$ gives $\theta_{x_1}=\bar y^{-n_C}\theta_x$ (Lemma~\ref{lem:rsw-unit}). If $Q$ is a two-branch point, then $\theta_x=\bar y^{-n_y}g\dlog\bar y$ and $n_E=n_C+n_y-\delta$, hence
\[
\theta_{x_1}=\bar y^{-n_E}\bigl(\bar y^{-\delta}g\bigr)\dlog\bar y .
\]
If $Q$ is a smooth point, then $\theta_x=g\,d\bar y=\bar yg\dlog\bar y$ and $n_E=n_C-\delta$, hence $\theta_{x_1}=\bar y^{-n_E}(\bar y^{1-\delta}g)\dlog\bar y$. By~\eqref{eq:clean-local} at the two-branch point $Q'_C$, $z_{C'}(Q'_C)$ is the order of $\bar y^{-\delta}g$, respectively $\bar y^{1-\delta}g$.

(c) Let $R'_\alpha$ be the Swan divisor on $\Xc'$. Since every component $C$ through $Q$ satisfies $\beta^*C=C'+E$ and $n_{C'}=n_C$, we have $R'_\alpha=\beta^*R_\alpha-\delta E$. The sheaf $\cO_\Xc(R_\alpha)$ is trivial near $Q$, hence $\beta^*\cO_\Xc(R_\alpha)$ is trivial near $E$, and $\deg_{\kappa(Q)}\cO_{\Xc'}(R'_\alpha)|_E=-\delta\deg_{\kappa(Q)}\cO_E(-1)=\delta$. The divisor $\cD'_E$ consists of the points $Q'_C$, one for each component $C$ of $\cD$ through $Q$, each of degree one over $\kappa(Q)$. Since $\deg_{\kappa(Q)}\Omega^1_E=-2$, we get $\deg_{\kappa(Q)}\cL_E=-2+2+\delta$ at a two-branch point and $-2+1+\delta$ at a smooth point. Since $E$ is proper over $\kappa(Q)$, $Z_E=d\deg_{\kappa(Q)}\cL_E$.

(d) By (a), $\delta\ge1$. By (b), $0\le z_{C'}(Q'_C)=z_C(Q)+1-\delta$. If $\alpha$ is clean at $Q$, then $z_C(Q)=0$, hence $\delta=1$ and $z_{C'}(Q'_C)=0$. The other component through $Q'_C$ is $E$. If $E$ is wild, then $Z_E=0$ by (c), hence $z_E(Q'_C)=0$. Thus, $\alpha$ is clean at $Q'_C$. Now let $\alpha$ be non-clean at $Q$, let $E$ be wild, and suppose $\delta=1$. Then $Z_E=0$ by (c), hence $z_E(Q'_C)=0$. By Lemma~\ref{lem:kato-compare}(a) at $Q'_C$, $z_{C'}(Q'_C)=0$. But (b) gives $z_{C'}(Q'_C)=z_C(Q)\ge1$, a contradiction. Hence, $\delta\ge2$.
\end{proof}

\subsection{Cleaning}\label{ssec:clean-cleaning}

\begin{theorem}\label{thm:cleaning}
Let $K$ be a finite extension of $\Qp$, let $F$ be a function field in one variable over $K$, and let $\alpha\in\Br(F)[p]$. There is a regular model of $F$ over $\mathcal{O}_K$ on which $\cD$ is a strict normal crossings divisor and $\alpha$ is clean at every closed point. It is obtained from any such model by blowing up non-clean closed points, in any order.
\end{theorem}

\begin{proof}
Every non-clean point is a zero of some $\theta_C$. The total number of zeros, weighted by $n_C+1$, is a non-negative integer $\Phi$. A blow-up of a non-clean point moves the zeros of the branches onto the exceptional curve $E$, but $E$ carries a smaller weight. Hence, $\Phi$ drops, except in one case, where the number $N$ of non-clean smooth points drops instead.

By Lemma~\ref{lem:models}, a model as in case~(1) exists. We prove the second assertion for any $\Xc$ as in~(1) or~(2). Set
\[
\Phi=\sum_{C\ \text{wild}}(n_C+1)\,Z_C,\qquad N=\sum_{P}\deg P,
\]
where the second sum runs over the smooth points $P$ of $\cD$ at which $\alpha$ is not clean. Both are non-negative integers. Every non-clean point is a zero of $\theta_C$ for some wild $C$. Hence, $\Phi=0$ if and only if $\alpha$ is clean at every closed point.

Let $Q$ be a non-clean point, and blow it up as in \S\ref{ssec:clean-blowup}. Let $\Phi'$ and $N'$ be the new invariants, and set $\Delta\Phi=\Phi'-\Phi$ and $\Delta N=N'-N$. By Lemma~\ref{lem:blowup}(a), $\delta\ge1$. Only the wild components through $Q$ and the new curve $E$ contribute to $\Delta\Phi$, since every other wild component misses $E$ and keeps its zeros. Each component through $Q$ keeps its conductor. Let $n_1$, and $n_2$ if there are two, be the conductors of the wild components through $Q$. By Lemma~\ref{lem:blowup}(b) and~(c), there are the following cases.
\begin{enumerate}[label=\textup{(\roman*)},labelindent=\parindent,leftmargin=*]
\item $Q$ is a two-branch point with both branches wild, and $E$ is wild. Then
$\Delta\Phi=-(n_1+1)\delta d-(n_2+1)\delta d+(n_1+n_2-\delta+1)\delta d=-\delta(\delta+1)d$.
\item $Q$ is a two-branch point with one wild branch, and $E$ is wild. Then $\Delta\Phi=-(n_1+1)\delta d+(n_1-\delta+1)\delta d=-\delta^2d$.
\item $Q$ is a two-branch point, and $E$ is tame. Then $\Delta\Phi=-\sum(n_i+1)\delta d<0$, the sum over the wild branches.
\item $Q$ is a smooth point, and $E$ is wild. Then $\Delta\Phi=-(n_1+1)(\delta-1)d+(n_1-\delta+1)(\delta-1)d=-\delta(\delta-1)d\le-2d$, by Lemma~\ref{lem:blowup}(d).
\item $Q$ is a smooth point, and $E$ is tame. Then $\delta=n_1$, and $\Delta\Phi=-(n_1+1)(n_1-1)d$.
\end{enumerate}

Next, we bound $\Delta N$. The non-clean smooth points of $\cD'$ that are not smooth points of $\cD$ lie on $E\smallsetminus\{Q'_C\}$. If $E$ is tame, there are none. If $E$ is wild, their total degree is at most $Z_E$. In cases (i) and (ii), $Z_E=\delta d\le-\Delta\Phi$, by Lemma~\ref{lem:blowup}(c). In case (iv), $Z_E=(\delta-1)d\le-\Delta\Phi$. In cases (iii) and (v), $E$ is tame, hence $\Delta N\le0$. Thus, $\Delta N\le-\Delta\Phi$ whenever $\Delta\Phi<0$. Moreover, $\Delta\Phi=0$ happens only in case (v) with $n_1=1$. There, the non-clean smooth point $Q$ disappears, $Q'_C$ is a two-branch point, and the other points of the tame curve $E$ lie on no wild component. Thus, $\Delta N=-d$.

Set $S=2\Phi+N$. If $\Delta\Phi<0$, then $\Delta S\le2\Delta\Phi-\Delta\Phi=\Delta\Phi\le-1$. If $\Delta\Phi=0$, then $\Delta S=-d\le-1$. Hence, every blow-up of a non-clean point lowers the non-negative integer $S$. Thus, in any order, at most $2\Phi_0+N_0$ such blow-ups are possible, where $\Phi_0$ and $N_0$ are the invariants of the starting model. Every intermediate scheme is again as in~(1) or~(2), with $\cD$ a strict normal crossings divisor. The process stops only when no non-clean point is left.
\end{proof}

In case~(2), the proof gives Theorem~\ref{thm:local-cleaning}. The blow-ups of Theorem~\ref{thm:cleaning} do the work of Saltman's preliminary blow-ups \cite[Thm.~2.6, Prop.~3.8]{Saltman2007}.

\subsection{The clean point types}\label{ssec:clean-list}

We write $\Cart$ for the Cartier operator of \S\ref{ssec:kato-setting} on $\kappa=k((\bar y))$, with $k$ finite. Every $\theta\in\Omega^1_\kappa$ can be written as $\theta=\sum_mb_m\bar y^m\dlog\bar y$, with $b_m\in k$ and $b_m=0$ for $m\ll0$.

\begin{lemma}\label{lem:cartier-series}
Let $\theta=\sum_mb_m\bar y^m\dlog\bar y\in\Omega^1_\kappa$, with $b_m\in k$ and $b_m=0$ for $m\ll0$. Then
\[
\Cart(\theta)=\sum_m b_{pm}^{1/p}\,\bar y^m\dlog\bar y .
\]
\end{lemma}

\begin{proof}
Set $h_j=\sum_l b_{pl+j}^{1/p}\bar y^l$. Then $\theta=\sum_{j=0}^{p-1}h_j^p\bar y^j\dlog\bar y$. For $j\neq0$, the term $h_j^p\bar y^j\dlog\bar y=d(h_j^p\bar y^j/j)$ is exact, hence killed by $\Cart$, and $\Cart(h_0^p\dlog\bar y)=h_0\dlog\bar y$.
\end{proof}

\begin{lemma}\label{lem:zeta-criterion}
Let $B$ be a complete normal local domain of characteristic $0$ whose residue
field has characteristic $p$, with fraction field $M$. Then $\zeta_p\in M$ if
and only if $-p\in M^{\times(p-1)}$.
\end{lemma}

\begin{proof}
Roots in $M$ of monic polynomials over $B$ lie in $B$, and
$B$ is henselian. Let $\Phi(X):=\sum_{i=1}^{p}\binom{p}{i}X^{i-1}$, so that
$\Phi(\xi-1)=0$ for every primitive $p$-th root of unity $\xi$. Suppose that
$\zeta\in M$ is a primitive $p$-th root of unity, and set $\lambda:=\zeta-1$.
Then $\zeta\in B$, and $\lambda$ lies in the maximal ideal, since the residue
of $\zeta$ is a $p$-th root of unity in characteristic $p$. From
$\Phi(\lambda)=0$ we get
$\lambda^{p-1}=-p\bigl(1+\sum_{i=2}^{p-1}p^{-1}\binom{p}{i}\lambda^{i-1}\bigr)$.
The factor in parentheses is a unit with residue $1$, hence a $(p-1)$-th power
by Hensel's lemma. Thus, $-p\in M^{\times(p-1)}$. Conversely, let $c\in M$ with
$c^{p-1}=-p$. Then $c\in B$, and $c$ lies in the maximal ideal. Moreover,
$-p^{-1}\Phi(cY)=Y^{p-1}-1-\sum_{i=2}^{p-1}p^{-1}\binom{p}{i}c^{i-1}Y^{i-1}$,
whose reduction is $Y^{p-1}-1$. This has the simple root $1$, and Hensel's lemma
gives $Y_0\in B$ with $\Phi(cY_0)=0$. Then $1+cY_0$ is a primitive $p$-th root
of unity in $M$.
\end{proof}

At a two-branch point $Q$, with $x$ and $y$ as in \S\ref{ssec:clean-types}, the ring $R_Q$ is regular, hence a unique factorization domain \cite[Thm.~20.3]{Matsumura1989}, and, since $V(p)_{\mathrm{red}}\subseteq\cD$,
\[
p=\varepsilon x^{e_1}y^{e_2},\qquad\varepsilon\in R_Q^\times,
\]
where $e_1=v_x(p)$, $e_2=v_y(p)$, and $e_2=0$ at a horizontal crossing (Lemma~\ref{lem:multiplicities}(b) in case~(1)). Set $n_1=n_{\{x=0\}}$ and $n_2=n_{\{y=0\}}$. For a top-level branch $\{x=0\}$ with $\zeta_p\in F_Q$, we write $\partial_x\alpha\in k((\bar y))^\times/k((\bar y))^{\times p}$ for the top-level residue of $\alpha_{F_x}$ (Definition~\ref{def:top-residue}). Its $\bar y$-adic valuation $v_{\bar y}(\partial_x\alpha)$ is well defined modulo $p$.

\begin{proposition}\label{prop:clean-types}
Let $\alpha$ be clean at a closed point $Q$. Then exactly one of the following holds.
\begin{enumerate}
\item No wild component of $\cD$ passes through $Q$.
\item $Q$ is a smooth point of $\cD$ on a wild component.
\item $Q$ is a horizontal crossing, and its vertical branch is either generic, or top with $\zeta_p\in F_Q$.
\item $Q$ is a node with one wild and one tame branch, and the wild branch is generic.
\item $Q$ is a node with two wild branches, at least one of which is generic.
\item $Q$ is a node with two top branches, $\zeta_p\in F_Q$, $p\nmid v_{\bar y}(\partial_x\alpha)$, and $p\nmid v_{\bar x}(\partial_y\alpha)$.
\end{enumerate}
Conversely, if $Q$ is a node with two top branches, $\zeta_p\in F_Q$, and $p\nmid v_{\bar y}(\partial_x\alpha)$, then $\alpha$ is clean at $Q$.
\end{proposition}

\begin{proof}
Cleanness concerns one coefficient of $\theta_x$, the coefficient $g(Q)$ of $\bar y^{-n_2}\dlog\bar y$. Kato's description of the graded pieces constrains $\theta_x$ further: at a fierce level it is exact, and at the top level it satisfies the Cartier equation. Comparing a single coefficient then decides cleanness.

Step 1. We first show that, at a two-branch point $Q$, $\zeta_p\in F_Q$ if and only if $(p-1)$ divides $e_1$ and $e_2$ and $-\bar\varepsilon(Q)\in k^{\times(p-1)}$. By Lemma~\ref{lem:zeta-criterion}, applied to $B=R_Q$, $\zeta_p\in F_Q$ if and only if $-p$ is a $(p-1)$-th power in $F_Q$. If $-p=\rho^{p-1}$ with $\rho\in F_Q$, then $\rho\in R_Q$, because $R_Q$ is normal. Unique factorization gives $\rho=wx^ay^b$ with $w\in R_Q^\times$, $(p-1)a=e_1$, $(p-1)b=e_2$, and $w^{p-1}=-\varepsilon$. Reducing modulo the maximal ideal gives $-\bar\varepsilon(Q)\in k^{\times(p-1)}$. Conversely, if $-\bar\varepsilon(Q)=\mu^{p-1}$ with $\mu\in k^\times$, then Hensel's lemma gives $w\in R_Q^\times$ with $w^{p-1}=-\varepsilon$, since $p-1$ is prime to $p$, and $\rho=wx^{e_1/(p-1)}y^{e_2/(p-1)}$ satisfies $\rho^{p-1}=-p$.

Step 2. Let $\{x=0\}$ be a wild branch through $Q$, let $\{y=0\}$ be the other branch at a two-branch point, and write $\theta_x=\sum_mb_m\bar y^m\dlog\bar y$ in $\Omega^1_{k((\bar y))}$. By~\eqref{eq:clean-local}, $b_m=0$ for $m<-n_2$, and $b_{-n_2}=g(Q)\neq0$ by cleanness. Let $a_0=px^{-e_1}=\varepsilon y^{e_2}$, so that $\bar a_0=\bar\varepsilon\,\bar y^{e_2}$ in Theorem~\ref{thm:kato-fil}(e).

Let $\{x=0\}$ be fierce, and suppose $n_2=0$, that is, the other branch is tame or horizontal. By Theorem~\ref{thm:kato-fil}(d), $\theta_x=dB$ for some $B=\sum_mc_m\bar y^m\in\kappa$. Then $\theta_x=\sum_mmc_m\bar y^m\dlog\bar y$, whose coefficient at $m=0$ is $0$. Hence, $b_0=0$, a contradiction. Thus, a fierce branch through a clean two-branch point meets a wild branch.

Step 3. Let $\{x=0\}$ be top, that is, $n_1=e'_1$, and suppose that $n_2=0$. By Theorem~\ref{thm:kato-fil}(e), $\Cart(\theta_x)+\bar a_0\theta_x=0$. By Lemma~\ref{lem:cartier-series}, the coefficient of $\bar y^0\dlog\bar y$ gives
\[
b_0^{1/p}+\bar\varepsilon(Q)\,b_0=0\quad\text{if }e_2=0,\qquad b_0^{1/p}=0\quad\text{if }e_2\ge1 .
\]
If $Q$ is a node, then $e_2\ge1$, hence $b_0=0$, a contradiction. Thus, a top branch at a clean node meets a wild branch. If $Q$ is a horizontal crossing, then $e_2=0$, and $\mu=b_0^{1/p}\neq0$ satisfies $\mu^{p-1}=-\bar\varepsilon(Q)^{-1}$. Hence, $-\bar\varepsilon(Q)\in k^{\times(p-1)}$. Since $e'_1$ is an integer, $(p-1)$ divides $e_1$, and $\zeta_p\in F_Q$ by Step~1.

Step 4. Let $Q$ be a node with both branches wild and $p\mid n_1$, $p\mid n_2$. Suppose that $\{x=0\}$ is fierce. As in Step~2, $\theta_x=\sum_mmc_m\bar y^m\dlog\bar y$, whose coefficient at $m=-n_2$ is $-n_2c_{-n_2}=0$, because $p\mid n_2$. Hence, $b_{-n_2}=0$, a contradiction. By symmetry, both branches are top, that is, $n_1=e'_1$ and $n_2=e'_2$, and $(p-1)$ divides $e_1$ and $e_2$. Since $e_2-e'_2=-e'_2/p$, the coefficient of $\bar y^{-e'_2/p}\dlog\bar y$ in the Cartier equation gives $b_{-e'_2}^{1/p}+\bar\varepsilon(Q)b_{-e'_2}=0$, because $\bar a_0\theta_x$ has no terms of lower degree. As in Step~3, $b_{-e'_2}\neq0$ forces $-\bar\varepsilon(Q)\in k^{\times(p-1)}$, and $\zeta_p\in F_Q$ by Step~1.

Step 5. It remains to compute $g(Q)$ when both branches are top and $\zeta=\zeta_p\in F_Q$. Then $\zeta\in R_Q$, because $R_Q$ is normal, and $\zeta-1$ lies in the maximal ideal, because its residue is $0$. Since $\sum_{i=1}^{p}\binom{p}{i}(\zeta-1)^{i-1}=0$, we get $(\zeta-1)^{p-1}=-p\lambda_0$ with $\lambda_0=1+\sum_{i=2}^{p-1}p^{-1}\binom{p}{i}(\zeta-1)^{i-1}\in R_Q^\times$. Unique factorization gives $\zeta-1=\eta\,x^{e_1/(p-1)}y^{e_2/(p-1)}$ with $\eta\in R_Q^\times$. Kato's constant on $F_x$ (Lemma~\ref{lem:symbol-calculus}(d)) is
\[
c_x=x^{e'_1}(\zeta-1)^{-p}=\eta^{-p}y^{-e'_2},\qquad \bar c_x=\bar\eta^{-p}\,\bar y^{-e'_2}.
\]
By Definition~\ref{def:top-residue}, $\alpha\equiv(r,x)_\zeta$ modulo $\fil_{e'_1-1}$, where $r$ is a unit of the valuation ring of $F_x$ lifting a representative $\bar r$ of $\partial_x\alpha$. By Lemma~\ref{lem:top-residue-rsw}, $\theta_x=\bar c_x\,\dlog\bar r$. Write $\bar r=\bar y^{\nu_1}h$ with $h\in k[[\bar y]]^\times$. Then
\[
\theta_x=\bar\eta^{-p}\bar y^{-e'_2}\Bigl(\nu_1+\frac{\bar y h'}{h}\Bigr)\dlog\bar y ,\qquad g(Q)=\bar\eta(Q)^{-p}\,\nu_1 .
\]
Hence, $z_{\{x=0\}}(Q)=0$ if and only if $p\nmid \nu_1=v_{\bar y}(\partial_x\alpha)$. In the same way, $z_{\{y=0\}}(Q)=0$ if and only if $p\nmid v_{\bar x}(\partial_y\alpha)$.

Step 6. If no wild branch passes through $Q$, we are in (a). If $Q$ is a smooth point on a wild component, we are in (b). At a horizontal crossing with wild vertical branch, the branch is not fierce, and if it is top, then $\zeta_p\in F_Q$. This is (c). At a node with exactly one wild branch, that branch is neither fierce nor top, which is (d). At a node with two wild branches, either one of them is generic, which is (e), or $p$ divides $n_1$ and $n_2$, and then both are top, $\zeta_p\in F_Q$, and Step~5 gives (f). The six cases are mutually exclusive. For the converse, $p\nmid v_{\bar y}(\partial_x\alpha)$ gives $z_{\{x=0\}}(Q)=0$, and Lemma~\ref{lem:kato-compare}(a) gives $z_{\{y=0\}}(Q)=0$.
\end{proof}

If $\zeta_p\in K$ in case~(1), then $(p-1)$ divides $e_K$, hence every $e_C$, and the top level is possible on every vertical component. The class $\alpha_0$ of Example~\ref{ex:running}(a) is clean at its node $Q$, by the converse in Proposition~\ref{prop:clean-types}, since $\zeta_p\in K$ and $\partial_x\alpha_0=\bar y$. By Lemma~\ref{lem:blowup}(a), the exceptional curve $E$ of the blow-up of $Q$ has $n_E=n_1+n_2=2p$. Since $p=-(xy)^{p-1}$, also $e_E=2(p-1)$. Thus, $n_E=e'_E$, and $E$ is top again.

\subsection{Wild--wild nodes}\label{ssec:clean-wildwild}

Clean wild--wild nodes do not disappear under blowing up: over such a node, every node of the chain of exceptional curves is again a clean wild--wild node with the same determinant $n_1e_2-n_2e_1$, by the next proposition.

Let $Q=C_1\cap C_2$ be a node, with $C_1=\{x=0\}$ and $C_2=\{y=0\}$, at which both branches are wild and $\alpha$ is clean. Let $n_i=n_{C_i}$, $e_i=e_{C_i}$, and $\Lambda=n_1e_2-n_2e_1$. Let $\Xc_N\to\cdots\to\Xc_0=\Xc$ be a sequence of blow-ups, each centered at a closed point lying over $Q$.

\begin{proposition}\label{prop:wildwild-survive}
In this setting, the strict transforms of $C_1$ and $C_2$ in $\Xc_N$ are joined by a chain $C_1=E_0,E_1,\dots,E_r,E_{r+1}=C_2$, where $E_1,\dots,E_r$ are components of $\cD_N$ lying over $Q$, with $E_j$ meeting $E_{j+1}$ in a point $P_j$, and there are $w_j=(a_j,b_j)\in\Z_{\ge0}^2$ with $w_0=(1,0)$, $w_{r+1}=(0,1)$, and $a_jb_{j+1}-b_ja_{j+1}=1$ for $0\le j\le r$, such that the following hold.
\begin{enumerate}
\item For every $j$, $(n_{E_j},e_{E_j})=a_j(n_1,e_1)+b_j(n_2,e_2)$.
\item Every $P_j$ is a node at which both branches are wild and $\alpha$ is clean, and $n_{E_j}e_{E_{j+1}}-n_{E_{j+1}}e_{E_j}=\Lambda$.
\item If $n_1=e'_1$ and $n_2=e'_2$, then $n_{E_j}=e'_{E_j}$ for every $j$.
\item The class $\alpha$ is clean at every closed point of $\Xc_N$ lying over $Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
At a clean wild--wild node, $\delta=0$. Hence, $n$ and $e$ add on the new curve, and $\theta_E$ has no zeros. Thus, the new nodes are clean, and the pairs $(n,e)$ add along the chain.

Step 1. If $\alpha$ is clean at a closed point $P$, then $\alpha$ is clean at every closed point of the blow-up of $P$ lying over $P$. Indeed, let $E$ be the exceptional curve. If $P$ is a two-branch point, then $\delta=0$ by Lemma~\ref{lem:blowup}(a), hence $z_{C'}(Q'_C)=0$ for every wild branch $C$ by Lemma~\ref{lem:blowup}(b), and $Z_E=0$ if $E$ is wild by Lemma~\ref{lem:blowup}(c). If $P$ is a smooth point on a wild component $C$, then $\delta=1$ and $\alpha$ is clean at $Q'_C$ by Lemma~\ref{lem:blowup}(d), and $Z_E=0$ if $E$ is wild by Lemma~\ref{lem:blowup}(c). In both cases, $\theta_E$ has no zeros if $E$ is wild, and the only other components of $\cD'$ through points of $E$ are the strict transforms of the branches through $P$. Thus, $\alpha$ is clean at every point of $E$.

If $P$ lies on no wild component, then $n_E=-\delta\le0$, hence $n_E=0$, and no point of $E$ lies on a wild component.

Step 2. We prove (a)--(d) by induction on $N$. For $N=0$, take $r=0$ and $P_0=Q$. Assume (a)--(d) for $\Xc_N$, and let $P$ be the center of the next blow-up, with exceptional curve $E$. Points of $\Xc_N$ other than $P$ keep their local rings, their branches, and their data. Hence, it suffices to look over $P$.

Suppose first that $P=P_j$ for some $j$. By (b), $\alpha$ is clean at $P_j$, and both branches are wild. By Lemma~\ref{lem:blowup}(a), $\delta=0$, hence $n_E=n_{E_j}+n_{E_{j+1}}$. Let $s,t$ be local equations of $E_j$ and $E_{j+1}$ at $P_j$. These are the only vertical components through $P_j$, hence $p=\varepsilon' s^{e_{E_j}}t^{e_{E_{j+1}}}$ with $\varepsilon'$ a unit, by unique factorization. In the chart $s=s_1t$, the curve $E$ is $\{t=0\}$, and $p=\varepsilon's_1^{e_{E_j}}t^{e_{E_j}+e_{E_{j+1}}}$. Hence, $e_E=e_{E_j}+e_{E_{j+1}}$. Insert $E$ between $E_j$ and $E_{j+1}$ with $w=w_j+w_{j+1}$. Then $\det(w_j,w)=\det(w,w_{j+1})=1$, and (a) holds for $E$. The determinant in (b) is bilinear, and at consecutive curves of the chain it equals $\det(w_j,w_{j+1})\cdot\Lambda$. Hence, it is again $\Lambda$ at the two new nodes. Since $n_E\ge2$, the curve $E$ is wild. By Step~1, $\alpha$ is clean at every point of $E$. Hence, the two new nodes $E'_j\cap E$ and $E\cap E'_{j+1}$ are nodes with both branches wild at which $\alpha$ is clean, and (b) and (d) hold. Part (c) follows from (a), because $e'$ is linear in $e$.

Suppose next that $P$ is not one of $P_0,\dots,P_r$. By (d), $\alpha$ is clean at $P$, hence by Step~1 it is clean at every point over $P$. The chain, the points $P_j$, and their local rings are unchanged. Hence, (a)--(d) persist.
\end{proof}

\section{Points with at most one wild branch}\label{sec:onewild}

This section finds radicals at every clean point except the vertical nodes with two wild branches, which are treated in \S\ref{sec:wildwild}. These are the points at which $\alpha$ is tame on every vertical branch, the smooth points of a wild component, the horizontal crossings, and the vertical nodes at which $\alpha$ is generic along one branch and tame along the other. Together with \S\ref{sec:wildwild}, this proves Theorem~\ref{thm:localcyc}.

Every proof builds a radical $c$ in two stages. First, $c$ is made to split $\alpha$ over each branch field. This is a computation on complete discretely valued fields, in which the leading term of $\alpha$ is removed one Swan level at a time. Second, the obstruction that remains at the closed point is removed. For the radicals of this section, the cover is regular, and nothing remains (Proposition~\ref{prop:radical-covers}). Two kinds of moves drive the first stage. The radical is multiplied by a \emph{digit}, that is, an element $1+x^lW$ with $l\ge1$ and $W\in R$, and a character $\vartheta_f$ of Proposition~\ref{prop:prescribed-rsw}, which has a prescribed refined Swan conductor, is added to the character. Proposition~\ref{prop:cascade} combines them into one induction, which is also used in \S\ref{sec:wildwild}. Points at which $\alpha$ is tame on every vertical branch need no induction. There, Saito's reciprocity law forces $\alpha$ to be a sum of two unramified symbols (Theorem~\ref{thm:tame-points}).

\subsection{Conventions}\label{ssec:onewild-conventions}

Throughout this section, $R$ is a complete regular local ring of dimension $2$, of mixed characteristic $(0,p)$, with $p$ odd and finite residue field $k$, and $F=\Frac R$, the field written $\FQ$ in \S\ref{sec:rings}. We fix a regular system of parameters $(x,y)$ of $R$ with
\[
p=\varepsilon x^{e_1}y^{e_2},\qquad \varepsilon\in R^\times,\ e_1\ge1,\ e_2\ge0 .
\]
When $R=R_Q$ is the completed local ring at a closed point $Q$ of a scheme $\Xc$ as in \S\ref{ssec:clean-setting}, with $\{x=0\}$ a vertical component of $\cD$, this is the normal form of Lemma~\ref{lem:multiplicities}(b) in case~(1), and it holds in case~(2) because $R_Q$ is factorial and $V(p)_{\mathrm{red}}\subseteq\cD$. Set $e_i'=pe_i/(p-1)$, so that $e_2'=0$ if $e_2=0$. We say that a class or a character is \emph{unramified off $xy$} if it is unramified at every height-one prime of $R$ other than $(x)$ and $(y)$, and similarly \emph{unramified off $x$}. For $L\supseteq F$ and $\alpha\in\Br(F)[p]$, we write $\Rad(\alpha,L)$ for $\Rad(\alpha_L,L)$ (Definition~\ref{def:spl}(d)).

Let $D$ be one of the divisors $\{x=0\}$ and $\{xy=0\}$ of $\Spec R$, with $D=\{xy=0\}$ if $e_2\ge1$. As in Definition~\ref{def:point-types}, the closed point of $\Spec R$ is a \emph{smooth point} of $D$ if $D=\{x=0\}$, a \emph{horizontal crossing} if $D=\{xy=0\}$ and $e_2=0$, and a \emph{vertical node} if $e_2\ge1$. If $e_2=0$, the residue field of $F_y$ has characteristic $0$, and we call every class tame along $y$.

Cleanness of a class $\alpha\in\Br(F)[p]$ at the closed point is Definition~\ref{def:clean} with $D$ in place of the divisor of a model, in the local form given by Theorem~\ref{thm:kato-integrality}(a). If $\alpha$ is wild along $x$, then $\theta_x=f\,d\bar y$ with $f\in k[[\bar y]]$ at a smooth point, and $\theta_x=\bar y^{-n_y}g\,\dlog\bar y$ with $g\in k[[\bar y]]$ at a two-branch point, where $n_y=\sw_y(\alpha)$ if $e_2\ge1$ and $n_y=0$ otherwise. Then $\alpha$ is clean if $f(0)\ne0$, respectively $g(0)\ne0$, for each of $x$ and $y$ along which $\alpha$ is wild. Lemma~\ref{lem:localcyc-model} compares this notion with cleanness at a closed point of a model.

Let $F_x$ and $F_y$ be the completions of $F$ at $(x)$ and $(y)$. The residue field of $F_x$ is $\kappa_x=k((\bar y))$, where $\bar y$ is the image of $y$ in $R/x=k[[\bar y]]$. The residue field of $F_y$ is $\kappa_y=\Frac(R/y)$. If $e_2\ge1$, then $\kappa_y=k((\bar x))$. If $e_2=0$, then $R/y$ is a complete discrete valuation ring of characteristic $0$ with uniformizer $\bar x$ and residue field $k$, and $\kappa_y$ is a $p$-adic field. In both cases, $\kappa_y$ is a local field with uniformizer $\bar x$ and residue field $k$. For $h\in R$, we write $\bar h_y$ for the image of $h$ in $R/y$.

\begin{lemma}\label{lem:clean-R}
Let $\alpha\in\Br(F)[p]$ be unramified at every height-one prime of $R$ that is not the generic point of a component of $D$. Then Lemma~\ref{lem:kato-compare}(a) and Proposition~\ref{prop:clean-types} hold for $\alpha$ at the closed point of $\Spec R$, with $D$ and its components in place of $\cD$ and its components through $Q$, with $R$ in place of $\cO_{\Xc,Q}$ and of $R_Q$, and with $F$ in place of $F_Q$.
\end{lemma}

\begin{proof}
We check that every input of the two proofs holds for $R$, $x$, and $y$. The ring $R$ is complete, hence excellent, and it is regular, hence factorial \cite[Thm.~20.3]{Matsumura1989}. Its residue field $k$ is finite, hence $\Omega^1_k=\Omega^2_k=0$, and $p=\varepsilon x^{e_1}y^{e_2}$ by our convention. The height-one primes of $R$ containing $p$ are $(x)$ and, if $e_2\ge1$, $(y)$. These are generic points of components of $D$. Hence, by Lemma~\ref{lem:kato-unramified}, $\alpha$ is unramified on $\Spec R\smallsetminus D$ in the sense of \cite[(1.5)]{Kato1989}. A branch along which $\alpha$ is wild has residue field of characteristic $p$. Hence, it is $\{x=0\}$, with $R/x=k[[\bar y]]$, or it is $\{y=0\}$ and $e_2\ge1$, with $R/y=k[[\bar x]]$. The local forms~\eqref{eq:clean-local} are replaced by the forms of $\theta_x$ and $\theta_y$ given above, which come from Theorem~\ref{thm:kato-integrality}(a). Lemma~\ref{lem:zeta-criterion} applies to $B=R$, and Theorems~\ref{thm:kato-rsw} and~\ref{thm:kato-fil}, Lemma~\ref{lem:cartier-series}, Definition~\ref{def:top-residue}, and Lemma~\ref{lem:symbol-calculus}(d) apply to $F_x$, and to $F_y$ if $e_2\ge1$, which are two-dimensional local fields. Apart from these inputs, the proofs of Lemma~\ref{lem:kato-compare}(a) and Proposition~\ref{prop:clean-types} use the model only through the local equations of the components of $\cD$ through $Q$. Hence, they apply with $x$ and $y$ in place of these equations.
\end{proof}

By Hensel's lemma, there is a unique finite étale local $R$-algebra whose residue field is the extension $k'$ of $k$ of degree $p$. Its fraction field is a cyclic extension of $F$ of degree $p$, with Galois group $\Gal(k'/k)$. We let $\chiun\in\Hq1F$ be the character of this extension that sends the Frobenius of $k'/k$ to $1$. Its restrictions to $F_x$ and $F_y$ are unramified, and their residue characters generate the group of unramified characters of $\kappa_x$ and of $\kappa_y$, respectively.

For $n\ge1$ and $\gamma\in\fil_n\Hq2{F_x}$, the \emph{level-$n$ datum} $\theta_{\gamma,n}\in\Omegaone{\kappa_x}$ is the form $\theta$ of Theorem~\ref{thm:kato-rsw}(b). It vanishes exactly when $\gamma\in\fil_{n-1}$, and it equals $\theta_\gamma$ when $\sw\gamma=n$. We set $\fil_m=\fil_0$ for $m<0$. Data are normalized as in Lemma~\ref{lem:symbol-calculus}(b), (c). Thus, if $\psi\in\fil_n\Hq1{F_x}$ has Kato pair $(\omega_\psi,f_\psi)$, then $n\omega_\psi+df_\psi=0$, and for $i\in\Z$, $\xi\in \cO_{F_x}^\times$, $1\le l<n$, and $W\in \cO_{F_x}$, we have
\begin{equation*}
\theta_{(\psi,x^i\xi),n}=-i\,\omega_\psi+f_\psi\,\dlog\bar\xi,\qquad
\theta_{(\psi,1+x^lW),n-l}=f_\psi\,d\bar W-l\bar W\omega_\psi. \tag{$\ast$}
\end{equation*}
Moreover, $(\psi,1+x^nW)\in\fil_0\Hq2{F_x}$ by Theorem~\ref{thm:kato-rsw}(c) and Theorem~\ref{thm:kato-fil}(b), and $(\psi,1+x^lW)=0$ for $l>n$. For $\mu\in\Z$, we set
\[
\Omega_\mu=\bar y^{\mu}k[[\bar y]]\,\dlog\bar y\ \subset\ \Omegaone{\kappa_x}.
\]
Finally, $\Cart$ denotes the Cartier operator on $\Omegaone{\kappa_x}$. Since $k$ is perfect, $\Cart(a\bar y^s\,\dlog\bar y)=a^{1/p}\bar y^{s/p}\,\dlog\bar y$ if $p\mid s$, and $\Cart(a\bar y^s\,\dlog\bar y)=0$ otherwise.

\begin{lemma}\label{lem:AH}
Let $N\ge1$, and let $\eta\in\Omega_N$ satisfy $\Cart(\eta)=\eta$. Then $\eta=\dlog\bar\nu$ for some $\bar\nu\in1+\bar y^Nk[[\bar y]]$.
\end{lemma}

\begin{proof}
Write $\eta=\sum_{s\ge N}a_s\bar y^s\,\dlog\bar y$, and set $a_s=0$ for $s<N$. The condition $\Cart(\eta)=\eta$ says that $a_{ps}=a_s^p$ for all $s\ge1$. Hence, $\eta=\sum_{p\nmid s,\ s\ge N}\sum_{r\ge0}a_s^{p^r}\bar y^{sp^r}\dlog\bar y$. Let $E(T)=\exp\bigl(\sum_{r\ge0}T^{p^r}/p^r\bigr)$ be the Artin--Hasse exponential. It lies in $\Z_{(p)}[[T]]$ and satisfies $T E'(T)/E(T)=\sum_{r\ge0}T^{p^r}$. Thus, its reduction $\bar E\in\Fp[[T]]$ satisfies $\dlog\bar E(\lambda\bar y^s)=s\sum_{r\ge0}\lambda^{p^r}\bar y^{sp^r}\dlog\bar y$ for $\lambda\in k$. Since $s^{p^r}=s$ in $\Fp$, the convergent product $\bar\nu=\prod_{p\nmid s,\ s\ge N}\bar E(s^{-1}a_s\bar y^s)$ satisfies $\dlog\bar\nu=\eta$, and $\bar\nu\in1+\bar y^Nk[[\bar y]]$.
\end{proof}

\subsection{Tame points}

For degrees prime to $p$, Saltman described a Brauer class locally at curve points and at nodes of a model \cite{Saltman1997}, and \cite[Thm.~2.1]{Saltman2007} gives the precise statement. Theorem~\ref{thm:tame-points} is the analogue in degree $p$. Saltman's argument uses Kummer theory with the degree invertible on the model, and we use Saito's reciprocity law instead. No cleanness is assumed, and $e_1,e_2$ are arbitrary.

\begin{theorem}\label{thm:tame-points}
Let $\alpha\in\Br(F)[p]$ be unramified off $xy$ and tame along $x$.
\begin{enumerate}
\item If $e_2=0$, then $\alpha=a\,(\chiun,x)+b\,(\chiun,y)$ for some $a,b\in\Fp$, and $b=0$ if $\alpha$ is unramified along $y$.
\item If $e_2\ge1$ and $\alpha$ is tame along $y$, then $\alpha=a\,(\chiun,x)+b\,(\chiun,y)$ for some $a,b\in\Fp$.
\end{enumerate}
\end{theorem}

\begin{proof}
We prove (a) and (b) together. On each branch, a tame class is determined by a residue character and an unramified part. Saito's reciprocity law, tested against units of $R$ that are principal units on one branch, shows that both residue characters are unramified. Tested against $x$ and $y$, it then kills the unramified parts of $\alpha-a(\chiun,x)-b(\chiun,y)$. A class that is unramified everywhere vanishes.

We begin with the decomposition on each branch. Let $z\in\{x,y\}$, and let $z'$ be the other parameter. By Theorem~\ref{thm:kato-fil} (for residue characteristic $p$), and by the split exact residue sequence over a complete discretely valued field whose residue characteristic is not $p$ \cite[Cor.~6.8.8]{GilleSzamuely2017} (for $F_y$ when $e_2=0$), there are $\psi_z\in\Hq1{\kappa_z}$ and $\alpha_z\in\Br(\kappa_z)[p]$ with
\[
\alpha_{F_z}=(\tilde\psi_z,z)+\tilde\alpha_z,
\]
where $\tilde\psi_z$ is the unramified lift of $\psi_z$ and $\tilde\alpha_z$ is the unramified lift of $\alpha_z$. Here $z'$ is a unit of $F_z$ whose residue $\bar z'$ is a uniformizer of the local field $\kappa_z$. For every unit $g$ of $F_z$, we have
\[
\inv_{F_z}(\alpha\cup g)=-\psi_z(\Art\bar g),\qquad \inv_{F_z}(\alpha\cup z)=\inv_{\kappa_z}(\alpha_z),
\]
by Lemma~\ref{lem:tame-classes}(b), which also covers the $p$-adic residue field $\kappa_y$.

Next, we isolate the two branch terms. For $g\in F^\times$, Saito's reciprocity law (Theorem~\ref{thm:saito}(b)) gives $\sum_{\mathfrak p}\inv_{F_{\mathfrak p}}(\alpha\cup g)=0$, the sum running over the height-one primes of $R$. If $g\in R^\times$ or $g\in\{x,y\}$, then at every $\mathfrak p\ne(x),(y)$ the class $\alpha$ is unramified and $g$ is a unit, hence the term at $\mathfrak p$ vanishes by Theorem~\ref{thm:saito}(a). Thus, only the terms at $(x)$ and $(y)$ survive.

We show that $\psi_x$ and $\psi_y$ are unramified. Let $c\in R$ and $i\ge1$, and let $g=1+cy^i$. Then $g\in R^\times$, and $g$ is a principal unit of $F_y$. If $e_2\ge1$, then $\alpha$ is tame along $y$, and Lemma~\ref{lem:tame-classes}(a) gives $\alpha\cup g=0$ in $\Hq3{F_y}$. If $e_2=0$, the residue field of $F_y$ has characteristic $0$, hence $g$ is a $p$-th power in $F_y$ by Hensel's lemma, and again $\alpha\cup g=0$. Reciprocity thus gives $\psi_x(\Art(1+\bar c\bar y^i))=0$. Every element of $1+\bar yk[[\bar y]]$ is a convergent product $\prod_{i\ge1}(1+c_i\bar y^i)$ with $c_i\in k$. Hence, $\psi_x\circ\Art$ kills the principal units of $\kappa_x$. It also kills $k^\times$, whose order is prime to $p$. Hence, $\psi_x\circ\Art$ kills $\cO_{\kappa_x}^\times$, and $\psi_x$ is unramified by local class field theory. The same argument with $g=1+cx^i$, which is a principal unit of $F_x$, shows that $\psi_y\circ\Art$ kills every $1+\bar c\bar x^i$. These elements, for $c\in R$ and $i\ge1$, topologically generate the principal units of $\kappa_y$, because $\bar x$ is a uniformizer of $\kappa_y$ with residue field $k$. Hence, $\psi_y$ is unramified as well. Thus, $\psi_x=a\,\chiun|_{\kappa_x}$ and $\psi_y=b\,\chiun|_{\kappa_y}$ for some $a,b\in\Fp$.

Finally, set $\alpha'=\alpha-a(\chiun,x)-b(\chiun,y)$. On $F_x$, the class $(\chiun,y)$ is unramified, because $y$ is a unit there, and $(\chiun,x)=(\tilde\psi,x)$ with $\psi=\chiun|_{\kappa_x}$. Hence, $\alpha'_{F_x}=\bigl(\widetilde{\psi_x-a\chiun|_{\kappa_x}},x\bigr)+(\text{unramified})$ is unramified. Symmetrically, $\alpha'_{F_y}$ is unramified. Thus, $\alpha'$ is unramified off $xy$, and $\alpha'_{F_x}=\tilde\beta_x$ and $\alpha'_{F_y}=\tilde\beta_y$ for some $\beta_z\in\Br(\kappa_z)[p]$. Apply reciprocity to $\alpha'\cup y$. At $(x)$, the element $y$ is a unit and the term vanishes. At $(y)$, the term is $\inv(\beta_y)$. Hence, $\inv(\beta_y)=0$, and $\beta_y=0$ because $\inv$ is injective on $\Br(\kappa_y)$. Symmetrically, $\alpha'\cup x$ gives $\beta_x=0$. Hence, $\alpha'$ is unramified at every height-one prime of $R$, and $\alpha'=0$ by Corollary~\ref{cor:Br-R-zero}.

If $\alpha$ is unramified along $y$, then $\psi_y=0$, hence $b=0$.
\end{proof}

\subsection{Characters with prescribed refined Swan conductor}

Fix $\zeta=\zeta_p$, and identify $\mu_p$ with $\Z/p$ by $\zeta\mapsto1$, as in Definition~\ref{def:spl}. Since $\prod_{a=1}^{p-1}(1-\zeta^a)=p$ and $(p-1)!\equiv-1\pmod p$, we have $-p/(\zeta-1)^{p-1}\equiv1\pmod{\zeta-1}$. By Hensel's lemma, it has a $(p-1)$-th root congruent to $1$. Let $\pi_\zeta\in\Qp(\zeta)$ be $\zeta-1$ times this root. Thus,
\[
\pi_\zeta^{p-1}=-p,\qquad \pi_\zeta\equiv\zeta-1\pmod{(\zeta-1)^2},\qquad \Qp(\pi_\zeta)=\Qp(\zeta).
\]
Let $F'=F(\zeta)$, let $\Delta=\Gal(F'/F)$, and let $\chi_{\mathrm{cyc}}\colon\Delta\to\Fpx$ be the cyclotomic character. For $c\in F'^\times$, set $c^{e_{\mathrm{cyc}}}=\prod_{\sigma\in\Delta}\sigma(c)^{N_\sigma}$, where $N_\sigma\in\Z$ and $N_\sigma\equiv|\Delta|^{-1}\chi_{\mathrm{cyc}}(\sigma)^{-1}\pmod p$.

\begin{lemma}\label{lem:ecyc}
Let $c\in F'^\times$. Then there is a unique $\vartheta\in\Hq1F$ with $\res_{F'/F}\vartheta=\kum(c^{e_{\mathrm{cyc}}})$.
\end{lemma}

\begin{proof}
For $\tau\in\Delta$, we have $\tau\cdot\kum(c)=\chi_{\mathrm{cyc}}(\tau)^{-1}\kum(\tau c)$, and $\chi_{\mathrm{cyc}}(\tau)^{-1}N_\sigma\equiv N_{\tau\sigma}\pmod p$. Hence, $\tau\cdot\kum(c^{e_{\mathrm{cyc}}})=\sum_\sigma N_{\tau\sigma}\kum(\tau\sigma c)=\kum(c^{e_{\mathrm{cyc}}})$, and the class $\kum(c^{e_{\mathrm{cyc}}})$ is $\Delta$-invariant. Since $|\Delta|$ divides $p-1$, the inflation--restriction sequence shows that restriction $\Hq1F\to\Hq1{F'}^{\Delta}$ is bijective.
\end{proof}

For $f\in F$ with $\pi_\zeta f\ne1$, we let $\vartheta_f\in\Hq1F$ be the character of Lemma~\ref{lem:ecyc} with $c=1-\pi_\zeta f$. Thus,
\[
\res_{F'/F}\vartheta_f=\kum\bigl((1-\pi_\zeta f)^{e_{\mathrm{cyc}}}\bigr).
\]
If $\zeta\in F$, then $\vartheta_f=\kum(1-\pi_\zeta f)$, and $F(\vartheta_f)=F(\varrho)$ with $(1+(\zeta-1)\varrho)^p=1-\pi_\zeta f$. A generator of the Galois group then acts by $\varrho\mapsto\zeta\varrho+1$. These are the mixed-characteristic Artin--Schreier extensions of Saltman \cite{Saltman2021}. If $\zeta\in F$ and $e_2=0$, we set $w:=\pi_\zeta x^{-e_1/(p-1)}\in F$.

\begin{lemma}\label{lem:index-unramified}
Let $E$ be a field of characteristic $0$ with a discrete valuation $v$, let $L/E$ be a finite extension with $[L:E]<p$, and let $\chi\in\Hq1E$. If $\res_{L/E}\chi$ is unramified at every extension of $v$ to $L$, then $\chi$ is unramified at $v$.
\end{lemma}

\begin{proof}
Let $I$ be an inertia group of $E$ at $v$. Then $I\cap G_L$ is an inertia group of $L$ at an extension of $v$, hence $\chi$ vanishes on $I\cap G_L$. The index of $I\cap G_L$ in $I$ is at most $[L:E]<p$. Since $[I:\ker(\chi|_I)]$ divides $[I:I\cap G_L]$, it is prime to $p$, hence equal to $1$. Thus, $\chi$ is unramified at $v$.
\end{proof}

\begin{proposition}\label{prop:prescribed-rsw}
\begin{enumerate}
\item Let $a,b\in\Z$ with $a<e_1'$ and $b\le e_2'$, let $Z\in R$, and let $f=p\,x^{-a}y^{-b}Z$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\vartheta_f$ is unramified at every height-one prime of $R$ that does not contain $p$.
\item If $a\le0$, then $\vartheta_f$ is unramified along $x$. If $a\ge1$, then $\vartheta_f\in\fil_a\Hq1{F_x}$, with Kato pair $(-d\bar Z^{(x)},\,a\bar Z^{(x)})$, where $\bar Z^{(x)}\in\kappa_x$ is the residue of $y^{-b}Z$.
\item Suppose $e_2\ge1$ and $b<e_2'$. If $b\le0$, then $\vartheta_f$ is unramified along $y$. If $b\ge1$, then $\vartheta_f\in\fil_b\Hq1{F_y}$, with Kato pair $(-d\bar Z^{(y)},\,b\bar Z^{(y)})$, where $\bar Z^{(y)}\in\kappa_y$ is the residue of $x^{-a}Z$.
\end{enumerate}
\item Suppose that $(p-1)\mid e_1$, and let $\bar a_0\in\kappa_x$ be the residue of $a_0=p\,x^{-e_1}=\varepsilon y^{e_2}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\mu\in\Z$ with $\mu+e_2'>0$, and let $\theta\in\Omega_\mu$ satisfy $\Cart(\theta)+\bar a_0\theta=0$. Then there is $\psi\in\Hq1F$, unramified off $xy$, with $\psi\in\fil_{e_1'}\Hq1{F_x}$ and Kato pair $(-\theta,0)$ there, such that $\psi$ is unramified along $y$ if $e_2=0$, and $\sw_{F_y}\psi\le\max(-\mu,0)$ if $e_2\ge1$.
\item Suppose $e_2=0$ and $\zeta_p\in F$. Then $w\in R^\times$, and the character $\kum(x)$ is unramified off $x$, with Kato pair $(0,-\bar w^{-p})$ at level $e_1'$ on $F_x$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
Unramifiedness off the branches holds because $\pi_\zeta f$ lies in the Jacobson radical of the integral closure of $R$ in $F'$. The Kato pair on $F_x$ is computed in three steps. Over $L'=F_x(\zeta)$, the Kummer class of $1-\pi_\zeta f$ has a pair given by Lemma~\ref{lem:symbol-calculus}(d). The projector $e_{\mathrm{cyc}}$ changes it only at higher Kummer levels. Finally, the pair is transported from $L'$ to $F_x$ by Lemma~\ref{lem:base-change}. For (b), one realizes the target by the Kummer class of a unit when $\zeta\in F$, and descends from a tame regular cover otherwise.

We prove (a)(i). Let $R'$ be the integral closure of $R$ in $F'$. It is finite over $R$, because $R$ is complete and hence excellent, and its maximal ideals lie over $\mathfrak m_R$. We have
\[
(\pi_\zeta f)^{p-1}=-p^p x^{-a(p-1)}y^{-b(p-1)}Z^{p-1}=-\varepsilon^p x^{(p-1)(e_1'-a)}y^{(p-1)(e_2'-b)}Z^{p-1}.
\]
Both exponents are non-negative and the first is positive. Hence, $(\pi_\zeta f)^{p-1}\in\mathfrak m_R$. Thus, $\pi_\zeta f$ is integral over $R$, hence it lies in $R'$, and it lies in every maximal ideal of $R'$. Hence, $1-\sigma(\pi_\zeta)f\in R'^\times$ for every $\sigma\in\Delta$, and $(1-\pi_\zeta f)^{e_{\mathrm{cyc}}}\in R'^\times$. Let $\mathfrak p$ be a height-one prime of $R$ with $p\notin\mathfrak p$. At every prime of $R'$ above $\mathfrak p$, the residue characteristic is $0$, and the Kummer class of a unit is unramified. Thus, $\res_{F'/F}\vartheta_f$ is unramified above $\mathfrak p$, and $\vartheta_f$ is unramified at $\mathfrak p$ by Lemma~\ref{lem:index-unramified}.

We turn to (a)(ii). Let $L=F_x$ and let $L'=L(\zeta)$, inside a separable closure. Fix an $F$-embedding $F'\to L'$. Then $\res_{L'/L}(\vartheta_f|_L)=\kum((1-\pi_\zeta f)^{e_{\mathrm{cyc}}})$ in $\Hq1{L'}$. Let $t=e(L'/L)$, which divides $p-1$. Let $\kappa'$ be the residue field of $L'$, which is separable over $\kappa_x$ of degree dividing $p-1$. Hence, $\Omegaone{\kappa_x}\otimes_{\kappa_x}\kappa'=\Omegaone{\kappa'}$. Let $\pi'$ be a uniformizer of $L'$, let $v_{L'}$ be its normalized valuation, and write $x=\pi'^tw'$ with $w'\in \cO_{L'}^\times$. Then $v_{L'}(\zeta-1)=te_1/(p-1)$, and $e'_{L'}:=pv_{L'}(\zeta-1)=te_1'$ is an integer divisible by $p$. The element $Z^{(x)}:=y^{-b}Z$ lies in $\cO_L$, since $y$ is a unit of $F_x$. Write $n=a$ and $f=p\,x^{-n}Z^{(x)}$.

If $n\le0$, then $v_{L'}(\pi_\zeta f)\ge t(e_1'-n)\ge e'_{L'}$. Every $\sigma(\pi_\zeta)f$ has the same valuation. Hence, $(1-\pi_\zeta f)^{e_{\mathrm{cyc}}}$ lies in $U^{(e'_{L'})}_{L'}=1+(\zeta-1)^p\cO_{L'}$. For $\beta\in \cO_{L'}$, substituting $X=1+(\zeta-1)S$ in $X^p=1+(\zeta-1)^p\beta$ and dividing by $(\zeta-1)^p$ gives a monic polynomial in $S$ that is congruent to $S^p-S-\beta$ modulo the maximal ideal. Indeed, the coefficient of $S^k$ for $1\le k\le p-1$ is $\binom pk(\zeta-1)^{k-p}$, of valuation $(k-1)v_{L'}(\zeta-1)$, and $p/(\zeta-1)^{p-1}\equiv-1$. Hence, the Kummer class of $1+(\zeta-1)^p\beta$ is unramified, and $\vartheta_f$ is unramified along $x$ by Lemma~\ref{lem:index-unramified}, applied to $L'/L$.

Now let $1\le n<e_1'$. Set $i=te_1'-tn$. Then $1\le i<te_1'$, and $p\mid i$ if and only if $p\mid n$. We have
\[
v_{L'}(\pi_\zeta f)=\tfrac{te_1}{p-1}+te_1-tn+v_{L'}(Z^{(x)})\ \ge\ i.
\]

First, we compare with $\kum(1-\pi_\zeta f)$. For $\sigma\in\Delta$, the quotient $\sigma(\pi_\zeta)/\pi_\zeta$ is a $(p-1)$-th root of unity in $\Zp$, congruent to $\chi_{\mathrm{cyc}}(\sigma)$ modulo $\zeta-1$, because $\sigma(\zeta-1)\equiv\chi_{\mathrm{cyc}}(\sigma)(\zeta-1)$ modulo $(\zeta-1)^2$. Let $r\in\{1,\dots,p-1\}$ represent $\chi_{\mathrm{cyc}}(\sigma)$. Then $(1-\pi_\zeta f)^r$ and $1-\sigma(\pi_\zeta)f$ differ by terms of valuation at least $\min(2i,\,i+v_{L'}(p))\ge i+1$. Hence, $1-\sigma(\pi_\zeta)f\in(1-\pi_\zeta f)^{\chi_{\mathrm{cyc}}(\sigma)}U^{(i+1)}_{L'}L'^{\times p}$. Since $\sum_\sigma\chi_{\mathrm{cyc}}(\sigma)N_\sigma\equiv1\pmod p$, we get
\[
\res_{L'/L}\vartheta_f\in\kum(1-\pi_\zeta f)+\kum\bigl(U^{(i+1)}_{L'}\bigr).
\]

Second, we compute the pair over $L'$. Set $c_{L'}=\pi'^{te_1'}(\zeta-1)^{-p}$, and write $1-\pi_\zeta f=1+\pi'^iz$ with $z=-\pi_\zeta f/\pi'^i\in \cO_{L'}$. By Lemma~\ref{lem:symbol-calculus}(d)(ii), (iii), applied to $L'$ with uniformizer $\pi'$ and Kummer level $i$, the class $\kum(1+\pi'^iz)$ lies in $\fil_{tn}\Hq1{L'}$ with Kato pair $(-\bar c_{L'}\,d\bar z,\ tn\,\bar c_{L'}\bar z)$ at level $tn$. If $p\mid n$, the second entry is $0$, as Lemma~\ref{lem:symbol-calculus}(d)(iii) states. By the same lemma at Kummer level $i+1$, and by Theorem~\ref{thm:kato-fil}(a), (b) and the computation above if $i+1=te_1'$, we have $\kum(U^{(i+1)}_{L'})\subset\fil_{tn-1}\Hq1{L'}$. Hence, $\res_{L'/L}\vartheta_f\in\fil_{tn}\Hq1{L'}$ with Kato pair
\[
(\omega',f')=(-\bar c_{L'}\,d\bar z,\ tn\,\bar c_{L'}\bar z).
\]
Moreover, $c_{L'}$ is the $p$-th power of $\pi'^{v_{L'}(\zeta-1)}/(\zeta-1)$, hence $\bar c_{L'}\in\kappa'^p$ and $d\bar c_{L'}=0$.

Third, we transport the pair to $L$. Lemma~\ref{lem:base-change} applies to $L'/L$, which has ramification index $t$ prime to $p$ and separable residue extension. Since $\sw(\res_{L'/L}\vartheta_f)\le tn$, Lemma~\ref{lem:base-change}(a), (b) give $\sw(\vartheta_f)\le n$. Let $(\omega_\vartheta,f_\vartheta)$ be the Kato pair of $\vartheta_f$ at level $n$ with respect to $x$. If $\sw(\vartheta_f)=n$, Lemma~\ref{lem:base-change}(c) gives
\[
\bar w'^n\omega'=\omega_\vartheta+f_\vartheta\,\dlog\bar w',\qquad \bar w'^nf'=t\,f_\vartheta.
\]
If $\sw(\vartheta_f)<n$, then $(\omega_\vartheta,f_\vartheta)=0$, and $\sw(\res_{L'/L}\vartheta_f)<tn$ by Lemma~\ref{lem:base-change}(a), (b), hence $(\omega',f')=0$. Thus, the displayed identities hold in both cases. Hence, $f_\vartheta=n\,\bar c_{L'}\,\bar w'^n\bar z$ and $\omega_\vartheta=-\bar c_{L'}\bigl(\bar w'^nd\bar z+n\bar w'^n\bar z\,\dlog\bar w'\bigr)=-d(\bar c_{L'}\bar w'^n\bar z)$, using $d\bar c_{L'}=0$. Finally, since $\pi'^{tn}w'^n=x^n$ and $-p\pi_\zeta=\pi_\zeta^p$,
\[
c_{L'}\,w'^nz=-\pi_\zeta\,p\,Z^{(x)}(\zeta-1)^{-p}=Z^{(x)}\Bigl(\frac{\pi_\zeta}{\zeta-1}\Bigr)^p,
\]
whose residue is $\bar Z^{(x)}$, because $\pi_\zeta/(\zeta-1)\equiv1$. Thus, $(\omega_\vartheta,f_\vartheta)=(-d\bar Z^{(x)},\,n\bar Z^{(x)})$. This proves (a)(ii).

Part (a)(iii) is (a)(ii) with the roles of $x$ and $y$ exchanged, applied to $F_y$ with uniformizer $y$ and $Z^{(y)}=x^{-a}Z$, which lies in $\cO_{F_y}$.

We prove (b)(ii). Since $\zeta\in F$, also $\pi_\zeta\in F$. Now $w^{p-1}=-p\,x^{-e_1}=-\varepsilon$, hence $w$ is integral over $R$, and $w\in R^\times$ because $R$ is normal. At every height-one prime other than $(x)$, the element $x$ is a unit and $p$ is invertible, hence $\kum(x)$ is unramified there. On $F_x$, we have $c_x:=x^{e_1'}(\zeta-1)^{-p}=\bigl(\pi_\zeta/((\zeta-1)w)\bigr)^p$, hence $\bar c_x=\bar w^{-p}$. By Lemma~\ref{lem:symbol-calculus}(d)(i), $\kum(x)$ has Kato pair $(0,-\bar c_x)$ at level $e_1'$.

We prove (b)(i) when $\zeta\in F$. Since $R$ is factorial and $\pi_\zeta\in F$ has $\pi_\zeta^{p-1}=-\varepsilon x^{e_1}y^{e_2}$, both $e_1$ and $e_2$ are divisible by $p-1$. Set $w=\pi_\zeta x^{-e_1/(p-1)}y^{-e_2/(p-1)}$. As above, $w\in R^\times$ and $w^{p-1}=-\varepsilon$. On $F_x$, the element $c_x=x^{e_1'}(\zeta-1)^{-p}$ equals $(\pi_\zeta/(\zeta-1))^pw^{-p}y^{-e_2'}$, hence $\bar c_x=\bar w^{-p}\bar y^{-e_2'}$. Here $e_2'$ is an integer, and $N:=\mu+e_2'\ge1$. Let $\eta=\bar w^p\bar y^{e_2'}\theta=\bar c_x^{-1}\theta\in\Omega_N$. Since $\bar a_0=\bar\varepsilon\bar y^{e_2}$, $\bar w^{p-1}=-\bar\varepsilon$, and $\eta=(\bar w\bar y^{e_2/(p-1)})^p\theta$,
\[
\Cart(\eta)=\bar w\,\bar y^{e_2/(p-1)}\Cart(\theta)=-\bar w\,\bar y^{e_2/(p-1)}\bar\varepsilon\,\bar y^{e_2}\theta=\bar w^p\bar y^{e_2'}\theta=\eta.
\]
By Lemma~\ref{lem:AH}, $\eta=\dlog\bar\nu$ with $\bar\nu=1+\bar y^N\bar h$, $\bar h\in k[[\bar y]]$. Lift $\bar h$ to $h\in R$, and set $\nu=1+y^Nh\in R^\times$ and $\psi=\kum(\nu)$. At every height-one prime other than $(x),(y)$, the element $\nu$ is a unit and $p$ is invertible, hence $\psi$ is unramified there. On $F_x$, by Lemma~\ref{lem:symbol-calculus}(d)(i), $\psi$ has Kato pair $(-\bar c_x\,\dlog\bar\nu,0)=(-\bar c_x\eta,0)=(-\theta,0)$ at level $e_1'$. If $e_2=0$, then $\nu$ is a unit at $(y)$ and $p\notin(y)$, hence $\psi$ is unramified along $y$. If $e_2\ge1$, then $\nu\in U^{(N)}_{F_y}$. If $\mu<0$, then $N<e_2'$, and $\psi\in\fil_{e_2'-N}\Hq1{F_y}=\fil_{-\mu}\Hq1{F_y}$ by Lemma~\ref{lem:symbol-calculus}(d)(ii), (iii), applied on $F_y$ at Kummer level $N$. If $\mu\ge0$, then $\psi$ is unramified along $y$ by the computation in the proof of (a)(ii).

We prove (b)(i) in general. Let $g_2=\gcd(e_2,p-1)$ (thus $g_2=p-1$ if $e_2=0$), let $d'=(p-1)/g_2$ and $e_2=g_2e_2''$, and choose integers $s_1,s_2$ with $s_1d'+s_2e_2''=1$ (with $s_2=0$ if $e_2=0$). The ring $R[\tau]/(\tau^{g_2}+\varepsilon)$ is finite étale over $R$, because $g_2$ divides $p-1$. Let $R_1$ be one of its local factors. Since $R$ is henselian, $R_1$ is a local finite étale $R$-algebra. It is complete and regular with parameters $(x,y)$ and residue field a finite extension $k_1$ of $k$. Set $R_2=R_1[\varsigma]/(\varsigma^{d'}-\tau^{s_2}y)$. Then $R_2$ is local with maximal ideal $(x,\varsigma)$. Since $\varsigma^{d'}-\tau^{s_2}y$ is Eisenstein at the prime $(y)$ of the factorial ring $R_1$, $R_2$ is a domain, finite over $R_1$, hence complete, regular, and local of dimension $2$.

Let $F_2=\Frac R_2$. Then $(\varsigma^{e_2''}\tau^{s_1})^{p-1}=-\varepsilon y^{e_2}$, and $x^{e_1}$ is a $(p-1)$-th power. Hence, $-p$ is a $(p-1)$-th power in $F_2$, and $\zeta\in F_2$. The extension $F_2/F$ is Galois, since every conjugate of $\tau$ and of $\varsigma$ differs from it by a root of unity of order dividing $p-1$, and these lie in $\Zp\subset R$. Its degree $D$ divides $p-1$.

The rings $R_2/xR_2\cong k_1[[\bar\varsigma]]$ and $R_2/\varsigma R_2\cong R_1/y$ are domains. Hence, there is a unique prime of $R_2$ above $(x)$ and a unique one above $(y)$, and every $\sigma\in\Gal(F_2/F)$ fixes both. The completion $\tilde F_x$ of $F_2$ at $xR_2$ has uniformizer $x$ and residue field $\tilde\kappa=k_1((\bar\varsigma))$, separable over $\kappa_x$, with $\bar y=\bar\tau^{-s_2}\bar\varsigma^{d'}$. The completion $\tilde F_\varsigma$ at $\varsigma R_2$ is tame over $F_y$ of ramification index $d'$.

Write $p=\varepsilon_2x^{e_1}\varsigma^{d'e_2}$ with $\varepsilon_2\in R_2^\times$. Let $\tilde\theta$ be the image of $\theta$ in $\Omegaone{\tilde\kappa}$. The Cartier operator commutes with separable extensions, hence $\Cart(\tilde\theta)+\bar a_0\tilde\theta=0$. Also, $\tilde\theta\in\bar\varsigma^{d'\mu}k_1[[\bar\varsigma]]\,\dlog\bar\varsigma$, because $\bar y^{\mu}$ and $\bar\varsigma^{d'\mu}$ differ by a unit and $\dlog\bar y=d'\,\dlog\bar\varsigma$. For $R_2$, the exponent of $\varsigma$ in $p$ is $d'e_2$, and $d'e_2'+d'\mu=pe_2''+d'\mu>0$ is an integer. By the case already proved, applied to $R_2$ with parameters $(x,\varsigma)$ and with $d'\mu$ in place of $\mu$, there is $\psi'\in\Hq1{F_2}$, unramified off $x\varsigma$, with Kato pair $(-\tilde\theta,0)$ on $\tilde F_x$, with $\sw_{\tilde F_\varsigma}\psi'\le\max(-d'\mu,0)$ if $e_2\ge1$, and unramified along $\varsigma$ if $e_2=0$.

Set $\psi=D^{-1}\cor_{F_2/F}\psi'$. Then $\res_{F_2/F}\psi=D^{-1}\sum_\sigma\sigma\psi'$, the sum running over $\Gal(F_2/F)$. Each $\sigma\psi'$ is unramified at every prime of $R_2$ not above $(x),(y)$, because $\sigma$ permutes these primes. By Lemma~\ref{lem:index-unramified}, $\psi$ is unramified off $xy$.

Each $\sigma$ extends to an automorphism of $\tilde F_x$ fixing $x$, and transport of structure gives $\sigma\psi'$ the Kato pair $(-\sigma(\tilde\theta),0)$ on $\tilde F_x$. Here $\sigma(\tilde\theta)=\tilde\theta$, because $\sigma$ is the identity on the closure $F_x$ of $F$ in $\tilde F_x$, and $\tilde\theta$ is the image of a form on the residue field $\kappa_x$ of $F_x$. Hence, $\res\psi$ has pair $(-\tilde\theta,0)$ on $\tilde F_x$. Now $\psi\in\fil_{e_1'}\Hq1{F_x}$ by Theorem~\ref{thm:kato-fil}(a). Since $\tilde F_x/F_x$ has ramification index $1$, uniformizer $x$, and separable residue extension, the pair of $\res\psi$ at level $e_1'$ is the image of the pair of $\psi$. Indeed, this is Lemma~\ref{lem:base-change}(c) if $\sw_{F_x}\psi=e_1'$, and otherwise both pairs vanish by Lemma~\ref{lem:base-change}(a), (b). Since $\Omegaone{\kappa_x}\to\Omegaone{\tilde\kappa}$ is injective, $\psi$ has pair $(-\theta,0)$ on $F_x$.

Similarly, $\res\psi$ has Swan conductor at most $\max(-d'\mu,0)$ on $\tilde F_\varsigma$, and Lemma~\ref{lem:base-change}(a), (b), applied with ramification index $d'$ (the residue extension $\kappa(\varsigma R_2)/\kappa_y$ is separable), give $\sw_{F_y}\psi\le\max(-\mu,0)$. If $e_2=0$, then $\psi$ is unramified along $y$ by Lemma~\ref{lem:index-unramified}.
\end{proof}

\subsection{The cascade}

Let $c=x^i\xi$ on $F_x$, with $\xi\in \cO_{F_x}^\times$. By ($\ast$), changing the character in $(\psi,c)$ by a character with Kato pair $(-dZ,mZ)$ at level $m$ changes the level-$m$ datum by $i\,dZ+mZ\,\dlog\bar\xi$, and changing $c$ by a digit $1+x^lW$ changes it by $f_\psi\,d\bar W-l\bar W\omega_\psi$.

\begin{lemma}\label{lem:digit}
Let $n\ge1$ and $\psi\in\fil_n\Hq1{F_x}$, with Kato pair $(\omega_\psi,f_\psi)$. Let $1\le l<n$, set $m=n-l$, let $W\in \cO_{F_x}$, and let $E=\theta_{(\psi,1+x^lW),m}$.
\begin{enumerate}
\item Let $i\in\Z$ with $p\nmid i$, let $\xi\in \cO_{F_x}^\times$, and set $\theta=-i\omega_\psi+f_\psi\,\dlog\bar\xi$. Then $E=-\dfrac mi\,\bar W\theta+\dfrac1i\bigl(i\,dZ+mZ\,\dlog\bar\xi\bigr)$ with $Z=\bar Wf_\psi$.
\item If $l\equiv n\pmod p$, then $E=d(\bar Wf_\psi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By ($\ast$), $E=f_\psi\,d\bar W-l\bar W\omega_\psi$, and $n\omega_\psi=-df_\psi$.

(a) We compute
\[
E+\frac mi\bar W\theta=f_\psi\,d\bar W-(l+m)\bar W\omega_\psi+\frac mi\bar Wf_\psi\,\dlog\bar\xi
=f_\psi\,d\bar W+\bar W\,df_\psi+\frac mi\,Z\,\dlog\bar\xi,
\]
which is $\frac1i(i\,dZ+mZ\,\dlog\bar\xi)$.

(b) If $p\nmid n$, then $l\omega_\psi=(l/n)n\omega_\psi=-df_\psi$ in $\Omegaone{\kappa_x}$, since $l/n\equiv1\pmod p$. Hence, $E=f_\psi\,d\bar W+\bar W\,df_\psi$. If $p\mid n$, then $p\mid l$ and $df_\psi=-n\omega_\psi=0$. Hence, $E=f_\psi\,d\bar W=d(\bar Wf_\psi)$.
\end{proof}

The cascade runs in one of two situations.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item In the one-branch situation, $e_2=0$, and all classes and characters considered are unramified off $x$. Set $M=0$ and $\mu=1$.
\item In the two-branch situation, we fix an integer $M\ge0$, with $M<e_2'$ if $e_2\ge1$ and $M=0$ if $e_2=0$. Set $\mu=-M$.
\end{itemize}
A character $\psi\in\Hq1F$, or a class $\gamma\in\Br(F)[p]$, is \emph{$M$-admissible} if it is unramified off $x$ in the one-branch situation. In the two-branch situation, it must be unramified off $xy$, and, if $e_2\ge1$, have Swan conductor at most $M$ on $F_y$. In addition, an admissible character must be unramified along $y$ if $e_2=0$. We write \emph{admissible} for $M$-admissible. Admissible characters form a group, and so do admissible classes.

\begin{lemma}\label{lem:admissible}
Assume the one-branch or the two-branch situation.
\begin{enumerate}[label=\textup{(A\arabic*)},ref=A\arabic*,labelindent=\parindent,leftmargin=*]
\item Let $\gamma$ and $\psi$ be admissible, and let $c=x^iy^jv$ with $v\in R^\times$, where $j=0$ in the one-branch situation. Then $\gamma-(\psi,c)$ is admissible.
\item Let $\gamma$ be admissible with $\gamma\in\fil_m\Hq2{F_x}$, $m\ge1$. Then $\theta_{\gamma,m}\in\Omega_\mu$.
\item Let $1\le m<e_1'$ and $Z\in\bar y^{-M}k[[\bar y]]$. Then there is an admissible $\psi\in\fil_m\Hq1{F_x}$ with Kato pair $(-dZ,mZ)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(A1) The class $(\psi,c)$ is unramified wherever $\psi$ is unramified and $c$ is a unit. On $F_y$, $(\psi,c)$ lies in $\fil_M$ by ($\ast$) applied on $F_y$, or by Theorem~\ref{thm:kato-fil}(b) if $M=0$. Hence, $(\psi,c)$ is admissible, and so is $\gamma-(\psi,c)$.

(A2) This is Kato's integrality theorem (Theorem~\ref{thm:kato-integrality}), which applies by Lemma~\ref{lem:kato-unramified}. In the one-branch situation, it gives $\theta_{\gamma,m}\in k[[\bar y]]\,d\bar y=\Omega_1$. In the two-branch situation, it gives $\theta_{\gamma,m}\in\bar y^{-n_y}k[[\bar y]]\,\dlog\bar y$ with $n_y=\sw_{F_y}\gamma\le M$, and $n_y=0$ if $e_2=0$.

(A3) Lift $\bar y^MZ$ to $\tilde Z\in R$, and take $\psi=\vartheta_f$ with $f=p\,x^{-m}y^{-M}\tilde Z$ (Proposition~\ref{prop:prescribed-rsw}(a)).
\end{proof}

Saltman's unpublished notes on the $p$-torsion of the Brauer group of a complete discretely valued field $K$ with $\zeta_p\in K$ and residue field $\kappa$ satisfying $[\kappa:\kappa^p]=p$, recorded by Lieblich, Parimala, and Suresh, show that the $p$-th root of a suitable uniformizer of $K$ makes any class of order $p$ unramified \cite[\S2, Prop.~2.8]{LPS2014}. Proposition~\ref{prop:cascade} and Theorem~\ref{thm:smooth-points} are a two-dimensional version without roots of unity, and the proof follows the same induction on levels \cite[Lemmas~2.5--2.7]{LPS2014}.

\begin{proposition}\label{prop:cascade}
Assume the one-branch or the two-branch situation. Let $\gamma\in\Br(F)[p]$ be $M$-admissible, with $n:=\sw_{F_x}\gamma\ge1$ and $\theta_{\gamma,n}\in\bar y^{\mu}k[[\bar y]]^\times \dlog\bar y$. Let $i,j\in\Z$, with $j=0$ in the one-branch situation, and assume one of the following.
\begin{enumerate}
\item $p\nmid i$. If $p\nmid n<e_1'$, then $i\mu+nj\not\equiv0\pmod p$. If $n=e_1'$, then $\mu+e_2'>0$.
\item The two-branch situation holds with $M=0$, $i=0$, and $p\nmid j$. Moreover, either $p\nmid n<e_1'$, or $n=e_1'$, $e_2=0$, and $\zeta_p\in F$.
\end{enumerate}
Then there are an $M$-admissible $\psi\in\Hq1F$ with $\psi\in\fil_n\Hq1{F_x}$ and a unit $v\in R^\times$ such that
\[
\gamma-(\psi,x^iy^jv)\in\fil_0\Hq2{F_x}.
\]
\end{proposition}

\begin{proof}
First choose the residue $\bar v$ and a character $\psi_n$ so that $(\psi_n,c)$ has the same level-$n$ datum $\theta$ as $\gamma$. Then descend one level at a time. In case (a), at a level $m$ with $p\nmid m$, a character from Lemma~\ref{lem:admissible}(A3) changes the datum by $i\,dZ+mZ\,\dlog\bar\xi_x$, which reaches every monomial $\bar y^s\,\dlog\bar y$ with $is+mj\not\equiv0\pmod p$. By Lemma~\ref{lem:digit}(a), a digit changes the datum by a multiple of $\theta$, up to a term of this form, and the leading coefficient of $\theta$ is non-zero. Hence, digits reach the remaining monomials. At a level $m$ with $p\mid m$, the datum is exact, and characters suffice. In case (b), characters reach every monomial when $p\nmid m$, and digits handle $p\mid m$.

Write $\theta_{\gamma,n}=\bar y^\mu g\,\dlog\bar y$ with $g\in k[[\bar y]]^\times$. For $v\in R^\times$, let $c=x^iy^jv$, and set $\xi_x=y^jv\in \cO_{F_x}^\times$, with residue $\bar\xi_x=\bar y^j\bar v\in\kappa_x^\times$, so that $c=x^i\xi_x$ on $F_x$. For $1\le m<e_1'$ and $Z\in\kappa_x$, set
\[
D_m(Z)=i\,dZ+mZ\,\dlog\bar\xi_x .
\]
By ($\ast$), $D_m(Z)$ is the level-$m$ datum of $(\psi,c)$ for every $\psi\in\fil_m\Hq1{F_x}$ with Kato pair $(-dZ,mZ)$. We write $\mathcal Z=\bar y^{-M}k[[\bar y]]$, and we use the following decomposition. If $B\in\kappa_x$ and $dB\in\Omega_\mu$, then $B=B_++B_0$ with $B_+\in\bar y^\mu k[[\bar y]]$ and $B_0\in\kappa_x^p$. Indeed, writing $B=\sum B_s\bar y^s$, we have $dB=\sum sB_s\bar y^s\,\dlog\bar y$, hence $B_s=0$ for $s<\mu$ with $p\nmid s$, and the finitely many terms with $s<\mu$ and $p\mid s$ form a $p$-th power.

Step 1. We begin with the leading level $n$. We find $v$ and an admissible $\psi_n\in\fil_n\Hq1{F_x}$, with Kato pair $(\omega_n,f_n)$, such that $\theta_{(\psi_n,c),n}=\theta_{\gamma,n}$, and such that $f_n\in\bar y^\mu k[[\bar y]]$ in case (a) and $f_n\in k[[\bar y]]^\times$ in case (b). Then $\gamma-(\psi_n,c)\in\fil_{n-1}$. There are five cases.

Case (a), $p\nmid n<e_1'$. Choose $\lambda\in\Z$ with $i\lambda\equiv n\pmod p$, and set $\rho=j\lambda+\mu$. Then $p\nmid\lambda$ and $i\rho\equiv nj+i\mu\not\equiv0\pmod p$. In characteristic $p$, $D_n(Z)=i\bar\xi_x^{-\lambda}d(\bar\xi_x^\lambda Z)$. Let $\bar v=(g/g(0))^{-1/\lambda}\in1+\bar yk[[\bar y]]$, defined by the binomial series, and let $v\in R^\times$ be a lift. Set $Z_n=\frac{g(0)}{i\rho}\bar y^\mu\bar v^{-\lambda}\in\bar y^\mu k[[\bar y]]$. Then $\bar\xi_x^\lambda Z_n=\frac{g(0)}{i\rho}\bar y^\rho$, and
\[
D_n(Z_n)=i\,\bar\xi_x^{-\lambda}\cdot\frac{g(0)}{i}\bar y^{\rho}\,\dlog\bar y=g(0)\,\bar y^{\mu}\bar v^{-\lambda}\,\dlog\bar y=\theta_{\gamma,n}.
\]
Take $\psi_n$ from Lemma~\ref{lem:admissible}(A3) with $Z=Z_n$. Then $f_n=nZ_n$.

Case (a), $p\mid n<e_1'$. By Theorem~\ref{thm:kato-fil}, $\theta_{\gamma,n}=dB$ for some $B\in\kappa_x$. Write $B=B_++B_0$ as above. Take $v=1$, and take $\psi_n$ from Lemma~\ref{lem:admissible}(A3) with $Z=B_+/i$. Its Kato pair is $(-dZ,0)$, and $D_n(Z)=dB_+=\theta_{\gamma,n}$. Here $f_n=0$.

Case (a), $n=e_1'$. By Theorem~\ref{thm:kato-fil}, $\Cart(\theta_{\gamma,n})+\bar a_0\theta_{\gamma,n}=0$, and $\theta_{\gamma,n}\in\Omega_\mu$ with $\mu+e_2'>0$. Apply Proposition~\ref{prop:prescribed-rsw}(b)(i) to $\theta_{\gamma,n}/i$. It gives $\psi_n$ with Kato pair $(-\theta_{\gamma,n}/i,0)$, and $\psi_n$ is admissible, because $\max(-\mu,0)=M$ in the two-branch situation, and $e_2=0$ in the one-branch situation. Take $v=1$. Then $\theta_{(\psi_n,c),n}=-i\omega_n=\theta_{\gamma,n}$, and $f_n=0$.

Case (b), $p\nmid n<e_1'$. Here $\mu=0$. Take $v=1$, so that $\bar\xi_x=\bar y^j$, and set $f_n=\theta_{\gamma,n}/(j\,\dlog\bar y)=g/j\in k[[\bar y]]^\times$. Take $\psi_n$ from Lemma~\ref{lem:admissible}(A3) with $Z=f_n/n$. Then $\theta_{(\psi_n,c),n}=f_n\,\dlog\bar y^j=\theta_{\gamma,n}$.

Case (b), $n=e_1'$, $e_2=0$, and $\zeta_p\in F$. Let $w$ be as in Proposition~\ref{prop:prescribed-rsw}(b)(ii). Here $\bar a_0=\bar\varepsilon=-\bar w^{p-1}$. Let $\eta=\bar w^p\theta_{\gamma,n}=\sum_{s\ge0}\eta_s\bar y^s\,\dlog\bar y$. Then $\Cart(\eta)=\bar w\,\Cart(\theta_{\gamma,n})=-\bar w\bar a_0\theta_{\gamma,n}=\eta$. In particular, $\eta_0^{1/p}=\eta_0$, hence $\eta_0\in\Fp$, and $\eta_0=\bar w(0)^pg(0)\ne0$. The form $\eta-\eta_0\,\dlog\bar y$ lies in $\Omega_1$ and is fixed by $\Cart$. By Lemma~\ref{lem:AH}, it equals $\dlog\bar\nu_1$ with $\bar\nu_1\in1+\bar yk[[\bar y]]$. Choose $r\in\Z$ with $rj\equiv-\eta_0\pmod p$. Then $p\nmid r$. Let $\bar v=\bar\nu_1^{-1/r}$, let $v\in R^\times$ be a lift, and let $\psi_n=r\,\kum(x)$. By Proposition~\ref{prop:prescribed-rsw}(b)(ii), $\psi_n$ is unramified off $x$ and has Kato pair $(0,-r\bar w^{-p})$. Hence,
\[
\theta_{(\psi_n,c),n}=-r\bar w^{-p}\dlog(\bar y^j\bar v)=\bar w^{-p}\bigl(\eta_0\,\dlog\bar y+\dlog\bar\nu_1\bigr)=\theta_{\gamma,n},
\]
and $f_n=-r\bar w^{-p}\in k[[\bar y]]^\times$.

In every case, set $\theta=\theta_{(\psi_n,c),n}=\theta_{\gamma,n}$. If $v'\in R^\times$ and $v'\equiv v\pmod{xR}$, then $\theta_{(\psi_n,x^iy^jv'),n}=\theta$ by ($\ast$).

Step 2. We treat one level. Let $1\le m<n$ and $l=n-m$. Let $v'\in R^\times$ with $v'\equiv v\pmod{xR}$, let $c'=x^iy^jv'$, and let $\gamma'$ be admissible with $\gamma'\in\fil_m\Hq2{F_x}$. We find an admissible $\psi_m\in\fil_m\Hq1{F_x}$ and $W\in R$ with
\[
\gamma'-(\psi_m,c')-(\psi_n,1+x^lW)\in\fil_{m-1}\Hq2{F_x}.
\]
All three terms lie in $\fil_m$, by ($\ast$). Hence, it suffices to arrange that $\theta':=\theta_{\gamma',m}$ equals $D_m(Z)+E$, where $(-dZ,mZ)$ is the Kato pair of $\psi_m$ and $E=\theta_{(\psi_n,1+x^lW),m}$. Here $\theta'\in\Omega_\mu$ by Lemma~\ref{lem:admissible}(A2), and $c'$ and $c$ have the same residue $\bar\xi_x$, since $v'\equiv v\pmod{xR}$. There are four cases.

Case (a), $p\nmid m$. By Lemma~\ref{lem:digit}(a), $E=-\frac mi\bar W\theta+\frac1iD_m(\bar Wf_n)$. Hence, it suffices to find $\bar W\in k[[\bar y]]$ and $Y\in\bar y^\mu k[[\bar y]]$ with
\[
\theta'=D_m(Y)-\frac mi\,\bar W\theta,
\]
and then to set $Z=Y-\frac1i\bar Wf_n$, which lies in $\mathcal Z$ because $\mu\ge-M$ and $f_n\in\bar y^\mu k[[\bar y]]$. Both terms are $k$-linear in $(\bar W,Y)$, since $da=0$ for $a\in k$. For $s\ge\mu$,
\[
D_m(\bar y^s)=(is+mj)\,\bar y^s\,\dlog\bar y+m\bar y^s\,\dlog\bar v,\qquad -\frac mi\,\bar y^{s-\mu}\theta=-\frac mi\,g(0)\,\bar y^s\,\dlog\bar y+(\text{higher order}),
\]
and $\dlog\bar v\in\Omega_1$. If $is+mj\not\equiv0\pmod p$, the first map has a non-zero leading coefficient at $\bar y^s$. Otherwise, the second does, because $p\nmid m$, $p\nmid i$, and $g(0)\ne0$. Hence, we may kill the coefficients of $\theta'$ one at a time, in increasing order of $s$. The resulting series converge in $k[[\bar y]]$ and $\bar y^\mu k[[\bar y]]$. Lift $\bar W$ to $W\in R$, and take $\psi_m$ from Lemma~\ref{lem:admissible}(A3).

Case (a), $p\mid m$. Then $m<e_1'$, and $\theta'=dB$ by Theorem~\ref{thm:kato-fil}. Write $B=B_++B_0$, and take $W=0$ and $\psi_m$ from Lemma~\ref{lem:admissible}(A3) with $Z=B_+/i$. Its Kato pair is $(-dZ,0)$, and $D_m(Z)=dB_+=\theta'$.

Case (b), $p\nmid m$. Take $W=0$. Since $\dlog\bar\xi_x=j\,\dlog\bar y+\dlog\bar v$ with $p\nmid j$ and $\dlog\bar v\in\Omega_1$, the map $Z\mapsto D_m(Z)=mZ\,\dlog\bar\xi_x$ is a bijection $k[[\bar y]]\to\Omega_0$. Take $Z$ with $D_m(Z)=\theta'$, and $\psi_m$ from Lemma~\ref{lem:admissible}(A3).

Case (b), $p\mid m$. Take $\psi_m=0$. Here $l\equiv n\pmod p$, hence $E=d(\bar Wf_n)$ by Lemma~\ref{lem:digit}(b). By Theorem~\ref{thm:kato-fil}, $\theta'=dB$, and we write $B=B_++B_0$ with $B_+\in k[[\bar y]]$. Set $\bar W=B_+/f_n\in k[[\bar y]]$, which is possible because $f_n$ is a unit, and lift it to $W\in R$. Then $E=dB_+=\theta'$.

Step 3. We iterate. Set $\psi^{(n)}=\psi_n$ and $v_n=v$. Suppose that for some $1\le m<n$ we have an admissible $\psi^{(m+1)}=\psi_n+\sum_{m<m'<n}\psi_{m'}$ with $\psi_{m'}\in\fil_{m'}$, and $v_{m+1}\equiv v\pmod{xR}$, with
\[
\gamma_m:=\gamma-(\psi^{(m+1)},x^iy^jv_{m+1})\in\fil_m\Hq2{F_x}.
\]
For $m=n-1$, this was shown in Step 1. Throughout the iteration, every $\psi^{(m+1)}$ is admissible and lies in $\fil_n\Hq1{F_x}$, being a sum of admissible characters in $\fil_n$, and every $\gamma_m$ is admissible by Lemma~\ref{lem:admissible}(A1). Apply Step 2 to $\gamma'=\gamma_m$ and $v'=v_{m+1}$. Set $\psi^{(m)}=\psi^{(m+1)}+\psi_m$ and $v_m=v_{m+1}(1+x^lW)$. Then
\[
\gamma-(\psi^{(m)},x^iy^jv_m)=\bigl[\gamma_m-(\psi_m,c_{m+1})-(\psi_n,1+x^lW)\bigr]-\sum_{m<m'<n}(\psi_{m'},1+x^lW)-(\psi_m,1+x^lW),
\]
where $c_{m+1}=x^iy^jv_{m+1}$. The bracket lies in $\fil_{m-1}$. By ($\ast$), $(\psi_{m'},1+x^lW)$ lies in $\fil_{\max(m'-l,0)}$, and $m'-l<m$. Similarly, $(\psi_m,1+x^lW)\in\fil_{\max(m-l,0)}\subset\fil_{m-1}$. Hence, the left side lies in $\fil_{m-1}$. After the step $m=1$, the character $\psi=\psi^{(1)}$ and the unit $v_1$ have the required property, and $\psi\in\fil_n\Hq1{F_x}$.
\end{proof}

Proposition~\ref{prop:cascade} and its proof also apply with the roles of $x$ and $y$, and of $e_1$ and $e_2$, exchanged. In particular, case~(a) then applies in the two-branch situation with $M=n_1$, the Swan conductor along $x$, provided that $n_1<e_1'$.

\subsection{Smooth points and horizontal crossings}

\begin{theorem}\label{thm:smooth-points}
Assume that $e_2=0$ and $D=\{x=0\}$, and let $\alpha\in\Br(F)[p]$ be unramified off $x$.
\begin{enumerate}
\item If $\alpha$ is tame along $x$, then $x\in\Rad(\alpha,F)$.
\item If $\alpha$ is wild along $x$ and clean at the closed point of $\Spec R$, then $x v\in\Rad(\alpha,F)$ for some $v\in R^\times$.
\end{enumerate}
\end{theorem}

\begin{proof}
Here $p=\varepsilon x^{e_1}$. The element $xv$ is not a $p$-th power for any $v\in R^\times$, since $xv$ has $x$-adic valuation $1$.

(a) By Theorem~\ref{thm:tame-points}(a), $\alpha=a(\chiun,x)$ for some $a\in\Fp$, because $\alpha$ is unramified along $y$. Over $F(x^{1/p})$, this equals $pa(\chiun,x^{1/p})=0$.

(b) Let $n=\sw_{F_x}\alpha\ge1$. Since $\alpha$ is clean (\S\ref{ssec:onewild-conventions}), $\theta_{\alpha,n}=h\,d\bar y$ with $h\in k[[\bar y]]$ and $h(0)\ne0$, that is, $\theta_{\alpha,n}\in\bar y\,k[[\bar y]]^\times \dlog\bar y$. We are in the one-branch situation with $\mu=1$, and $\alpha$ is admissible. Apply Proposition~\ref{prop:cascade}, case (a), with $i=1$ and $j=0$. Its conditions hold, because $i\mu+nj=1$ and $\mu+e_2'=1$. We obtain $\psi\in\Hq1{F}$, unramified off $x$, and $v\in R^\times$ with $\alpha-(\psi,xv)\in\fil_0\Hq2{F_x}$. Thus, $xv$ is tamely adapted on $F_x$ (Definition~\ref{def:specialization}). Since $xv$ has $x$-adic valuation $1$ and the closed point is a smooth point of $D$, Lemma~\ref{lem:specialization}(a), (b) give $xv\in\Rad(\alpha,F_x)$. Since $x$ is a regular parameter and $\alpha$ ramifies at most along $x$, Proposition~\ref{prop:radical-covers} gives $xv\in\Rad(\alpha,F)$.
\end{proof}

\begin{lemma}\label{lem:horizontal}
Let $\alpha\in\Br(F)[p]$ be unramified off $xy$, and tame along $y$ if $e_2\ge1$. Let $\varphi\in\Hq1{\kappa_y}$ be the residue character of $\alpha$ along $y$. Let $n\ge1$, and let $\psi\in\Hq1F$ be unramified off $x$, with $\psi\in\fil_n\Hq1{F_x}$ and Kato pair $(\omega_\psi,f_\psi)$ there, where $f_\psi\in k[[\bar y]]$ and $f_\psi(0)\ne0$. Let $v\in R^\times$ with $\alpha-(\psi,yv)\in\fil_0\Hq2{F_x}$. Then $\sw\varphi=n$, and there is $W\in R$ with $yv(1+x^nW)\in\Rad(\alpha,F)$.
\end{lemma}

\begin{proof}
Theorem~\ref{thm:tame-points} writes the tame remainder as $a(\chiun,x)+b(\chiun,y)$, and $yv$ splits $\alpha$ on both branches exactly when $a=0$. The coefficient $a$ is an affine function of $\inv(\varphi,\bar v_y)$. Kato's specialization theorem shows that $\varphi$ has Swan conductor $n$, hence a digit $1+x^nW$ moves $\inv(\varphi,\bar v_y)$ to any value, without disturbing the rest.

We first compute the tame remainder. Let $\alpha'=\alpha-(\psi,yv)$. Since $\psi$ and $\alpha$ are unramified off $xy$ and $yv$ is a unit there, $\alpha'$ is unramified off $xy$. It is tame along $x$ by hypothesis. On $F_y$, the character $\psi$ is unramified, hence $(\psi,yv)$ is tame by Theorem~\ref{thm:kato-fil}, and hence $\alpha'$ is tame along $y$. By Theorem~\ref{thm:tame-points}(a), (b), $\alpha'=a(\chiun,x)+b(\chiun,y)$ with $a,b\in\Fp$. Set $\psi'=\psi+b\chiun$. Then
\[
\alpha=(\psi',yv)+a(\chiun,x)-b(\chiun,v).
\]

Both branch conditions amount to $a=0$. Let $L=F_x((yv)^{1/p})$ and $L'=F_y((yv)^{1/p})$. Over both fields, $(\psi',yv)$ vanishes, and $(\chiun,v)$ is unramified with specialization $(\chiun,\bar v)$, respectively $(\chiun,\bar v_y)$, which is $0$ because $\bar v$ is a unit. Hence, $\alpha_L=a(\chiun,x)_L$ and $\alpha_{L'}=a(\chiun,x)_{L'}$. Since $\bar y\bar v\notin\kappa_x^p$, the extension $L/F_x$ has ramification index $1$, uniformizer $x$, and residue field $\kappa_x^{1/p}=k((\bar y^{1/p}))$, whose constant field is $k$. Hence, $\chiun|_L\ne0$ and $(\chiun,x)_L\ne0$. The extension $L'/F_y$ is totally ramified with residue field $\kappa_y$, and $(\chiun,x)$ is unramified with specialization $(\chiun,\bar x)$, whose invariant $\nu_0$ is non-zero, since $\bar x$ is a uniformizer of $\kappa_y$. Hence, $(\chiun,x)_{L'}\ne0$. Thus, $\alpha_L=0$ if and only if $a=0$, if and only if $\alpha_{L'}=0$. By Proposition~\ref{prop:radical-covers}, applied with the regular parameter $y$, we get $yv\in\Rad(\alpha,F)$ if and only if $a=0$.

Next, we compute $a$. The character $\psi'$ is unramified along $y$, with residue character $\varphi_1$, say. On $F_y$, we get $\alpha_{F_y}=(\tilde\varphi_1,y)+\tilde\beta_0$ with
\[
\beta_0=(\varphi_1,\bar v_y)+a(\chiun,\bar x)-b(\chiun,\bar v_y)\in\Br(\kappa_y)[p].
\]
By uniqueness of the decomposition of a tame class (Theorem~\ref{thm:kato-fil}, and \cite[Cor.~6.8.8]{GilleSzamuely2017} if $e_2=0$), $\varphi_1=\varphi$, and $\tau_0:=\inv\beta_0$ depends only on $\alpha$ and $y$. Since $\inv(\chiun,\bar v_y)=0$, we obtain
\[
\nu_0\,a=\tau_0-\inv(\varphi,\bar v_y). \tag{$\ast\ast$}
\]

We show that $\sw\varphi=n$. The character $\psi'$ is unramified off $x$. Hence, by Lemma~\ref{lem:kato-unramified} with $q=1$, it is unramified on $\Spec R\smallsetminus V(x)$ in the sense of \cite[(1.5)]{Kato1989}, and Theorem~\ref{thm:kato-integrality} applies to $\psi'$ with $r=1$ and $\pi_1=x$. Its Kato pair at level $n$ on $F_x$ is that of $\psi$, because $\chiun\in\fil_0$ and $n\ge1$. Since $f_\psi\ne0$, we have $\sw_{F_x}\psi'=n$. Since $f_\psi(0)\ne0$, the character $\psi'$ is strongly clean with respect to $R$ and $x$ \cite[Def.~7.4]{Kato1989}. By Theorem~\ref{thm:kato-integrality}(d), applied with $A=R$, $\mathfrak p=(x)$, and $\mathfrak p'=(y)$, the residue character $\varphi$ of $\psi'$ along $y$ has Swan conductor exactly $n$. This holds also when $e_2=0$, since Kato's theorem places no condition on the characteristic of $\Frac(A/\mathfrak p')$.

Finally, we tune $v$. Since $\sw\varphi=n\ge1$, the Kato pair of $\varphi$ at level $n$ is $(0,f_\varphi)$ with $0\ne f_\varphi\in k$, because $\Omegaone k=0$. For $h\in R$ with residue $\bar h\in k$, formula (6.3.1) of \cite{Kato1989} over $\kappa_y$ gives $(\varphi,1+\bar x^n\bar h)=\lambda_{\bar x}(0,\bar hf_\varphi)$, whose invariant is $\pm\Tr_{k/\Fp}(\bar hf_\varphi)$. As $\bar h$ runs over $k$, this runs over $\Fp$. Choose $W\in R$ with
\[
\inv(\varphi,1+\bar x^n\bar W_y)=\tau_0-\inv(\varphi,\bar v_y),
\]
and set $v'=v(1+x^nW)$. By ($\ast$), $(\psi,1+x^nW)\in\fil_0\Hq2{F_x}$, hence $\alpha-(\psi,yv')\in\fil_0\Hq2{F_x}$. The three computations above apply to $v'$, with the same $\varphi$ and $\tau_0$, and give a coefficient $a'$ with $\nu_0a'=\tau_0-\inv(\varphi,\bar v'_y)=0$. Hence, $a'=0$, and $yv'\in\Rad(\alpha,F)$.
\end{proof}

By Proposition~\ref{prop:clean-types}(c) and~(d), which apply by Lemma~\ref{lem:clean-R}, a clean point has no fierce branch meeting a tame branch or a horizontal curve, and no top branch meeting a tame vertical branch.

\begin{theorem}\label{thm:crossings}
Let $D=\{xy=0\}$, and let $\alpha\in\Br(F)[p]$ be unramified off $xy$ and clean at the closed point of $\Spec R$.
\begin{enumerate}
\item If $e_2=0$ and $\alpha$ is wild along $x$, then $yv\in\Rad(\alpha,F)$ for some $v\in R^\times$.
\item If $e_2\ge1$, and $\alpha$ is tame along $y$ and generic along $x$, then $yv\in\Rad(\alpha,F)$ for some $v\in R^\times$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $n=\sw_{F_x}\alpha\ge1$. If $e_1'$ is an integer, it is divisible by $p$.

(a) Here $e_2=0$. By Proposition~\ref{prop:clean-types}(c), which applies by Lemma~\ref{lem:clean-R}, the branch $\{x=0\}$ is not fierce, and if it is top, then $\zeta_p\in F$. Hence, either $p\nmid n<e_1'$, or $n=e_1'$ and $\zeta_p\in F$. Since $\alpha$ is clean and $\alpha$ is tame along $y$, the definition of cleanness in \S\ref{ssec:onewild-conventions} gives $\theta_{\alpha,n}=g\,\dlog\bar y$ with $g\in k[[\bar y]]$ and $g(0)\ne0$. We are in the two-branch situation with $M=0$ and $\mu=0$, and $\alpha$ is admissible. Proposition~\ref{prop:cascade}, case (b), with $j=1$, gives $\psi\in\Hq1{F}$, unramified off $x$, with $\psi\in\fil_n\Hq1{F_x}$, and $v\in R^\times$ with $\alpha-(\psi,yv)\in\fil_0\Hq2{F_x}$. Since $n\ge1$, the level-$n$ data of $\alpha$ and of $(\psi,yv)$ agree. By ($\ast$), $f_\psi\,\dlog(\bar y\bar v)=g\,\dlog\bar y$. Since $\dlog(\bar y\bar v)=h\,\dlog\bar y$ with $h\in1+\bar yk[[\bar y]]$, $f_\psi=g/h$ is a unit of $k[[\bar y]]$. Lemma~\ref{lem:horizontal} now gives $W\in R$ with $yv(1+x^nW)\in\Rad(\alpha,F)$.

(b) Here $p\nmid n$, hence $n<e_1'$, and $e_2\ge1$. Since $\alpha$ is tame along $y$, it is admissible in the two-branch situation with $M=0$. Cleanness gives $\theta_{\alpha,n}=g\,\dlog\bar y$ with $g(0)\ne0$, as in (a). As in (a), Proposition~\ref{prop:cascade}(b) with $j=1$ gives $\psi$ and $v$, $f_\psi$ is a unit of $k[[\bar y]]$, and Lemma~\ref{lem:horizontal} gives the radical.
\end{proof}

\section{Wild--wild nodes and local cyclicity}\label{sec:wildwild}

This section proves Theorem~\ref{thm:localcyc}: a class that is clean at a
closed point is cyclic over the fraction field of the completed local ring at
that point. The clean points at which at most one branch is wild are treated
in \S\ref{sec:onewild}. Here we treat the vertical nodes at which $\alpha$ is wild
along both branches. By Proposition~\ref{prop:wildwild-survive}, such nodes
cannot be removed by blowing up, since every node of the exceptional chain over
one of them is again a clean wild--wild node. We treat them in
Theorem~\ref{thm:nodes-generic} when one of the two Swan conductors is prime to $p$, and in Theorem~\ref{thm:toptop} when both
are divisible by $p$. By Proposition~\ref{prop:clean-types}(f) and Lemma~\ref{lem:clean-R}, the second case
occurs only at top--top nodes. Theorem~\ref{thm:localcyc} then combines these results with those of \S\ref{sec:onewild}. Every result of this section
is a statement about a single complete regular local ring of dimension $2$. The
prime $p$ is odd.

We construct a radical $c=x^iy^jv$, with $v\in R^\times$ and $p\nmid ij$, and a
character $\psi$ with $\alpha=\symb{\psi}{c}$. We first clear the branch
$\{y=0\}$ by the cascade of Proposition~\ref{prop:cascade} with the roles of $x$
and $y$ exchanged (Lemma~\ref{lem:clear-y}). Kato's integrality theorem then
makes the remaining data on $\{x=0\}$ integral, and this branch is cleared
without disturbing the first (Lemma~\ref{lem:integrality-x}). Then
$\alpha-\symb{\psi}{c}$ is tame along both branches, and a cup product
computation leaves a single obstruction in $\Fp$, which a correction of $c$ at
the corner removes (Lemma~\ref{lem:corner} and
Theorem~\ref{thm:nodes-generic}). When $p$ divides both Swan conductors, this
argument does not apply. In that case, $\zeta_p\in F$ by
Proposition~\ref{prop:clean-types}(f) and Lemma~\ref{lem:clean-R}, and $\alpha$ is a single symbol
(Theorem~\ref{thm:toptop}).

\subsection{Setting and tools}\label{ssec:wildwild-setting}

Until the end of the proof of Theorem~\ref{thm:toptop}, $R$ is a complete
regular local ring of dimension $2$, of mixed characteristic $(0,p)$, with $p$
odd and finite residue field $k$, and $F=\Frac R$. We fix a regular system of
parameters $x,y$ of $R$ with
\[
  p=\varepsilon x^{e_1}y^{e_2},\qquad \varepsilon\in R^\times,\quad e_1,e_2\ge1,
\]
and set $e'_i=pe_i/(p-1)$. At a vertical node $Q$ of a model, the ring
$R=R_Q$ has this form by Lemma~\ref{lem:multiplicities}. The ring $R$ is
factorial. The branch field $F_x$ has uniformizer $x$ and residue field
$\kappa_x=k((\yb))$, and $F_y$ has uniformizer $y$ and residue field
$\kappa_y=k((\xb))$. We always compute data on $F_x$ with respect to $x$, and
on $F_y$ with respect to $y$. A class or character is \emph{unramified off
$xy$} if it is unramified at every height-one prime of $R$ other than $(x)$ and
$(y)$. Let $\chiun\in H^1(F)$ be the character of the finite étale local
$R$-algebra whose residue field is the extension of degree $p$ of $k$, as in
\S\ref{sec:onewild}. Its restrictions to $F_x$ and $F_y$ are unramified,
with non-trivial residue characters. Let $Q$ be the closed point of $\Spec R$, and for $W\in R$ let $W(Q)\in k$ be its residue.

We write $\sw_x$ and $\sw_y$ for Swan conductors on $F_x$ and on $F_y$. Let
$\alpha\in\Br(F)[p]$ be unramified off $xy$, and let $n_1=\sw_x(\alpha)$ and
$n_2=\sw_y(\alpha)$. In Theorems~\ref{thm:nodes-generic}
and~\ref{thm:toptop}, both are at least $1$, and $\alpha$ is clean at the closed
point of $\Spec R$. By Theorem~\ref{thm:kato-integrality}(a), which applies by
Lemma~\ref{lem:kato-unramified}, and the local form of cleanness in
\S\ref{ssec:onewild-conventions}, this means that
\[
  \theta_x=\yb^{-n_2}g\dlog\yb,\qquad \theta_y=\xb^{-n_1}g'\dlog\xb,\qquad
  g\in k[[\yb]],\ g'\in k[[\xb]],\ g(0)\ne0,\ g'(0)\ne0 .
\]
A class or character is \emph{tame along $x$} if it lies in $\fil_0$ on $F_x$,
and likewise for $y$. As in \S\ref{sec:kato}, $\theta_{\beta,m}$ denotes
the datum at level $m$ of a class $\beta\in\fil_m$, and $(\omega_\psi,f_\psi)$
denotes the Kato pair at level $n$ of a character $\psi\in\fil_nH^1$
(Theorem~\ref{thm:kato-rsw}). The datum and the pair are additive, and they
vanish exactly on $\fil_{m-1}$, respectively $\fil_{n-1}$. We set
$\fil_m=\fil_0$ for $m<0$.

\begin{lemma}\label{lem:wildwild-tools}
The following hold on $F_x$. The same statements hold on $F_y$ with $x$ and $y$ exchanged.
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=2.8em]
\item\label{T:symb} Let $\psi\in\fil_mH^1(F_x)$ with $m\ge1$, and let $c=x^i\xi$
  with $\xi\in\mathcal O_{F_x}^\times$. Then $\symb{\psi}{c}\in\fil_m$ and
  $\theta_{\symb{\psi}{c},m}=-i\,\omega_\psi+f_\psi\dlog\bar\xi$. If $p\nmid m$ and $r\in\Z$ satisfies
  $ir\equiv m\pmod p$, then
  \[
    \theta_{\symb{\psi}{c},m}=\tfrac{i}{m}\,df_\psi+f_\psi\dlog\bar\xi
    =\tfrac{i}{m}\,\bar\xi^{-r}d\bigl(\bar\xi^{\,r}f_\psi\bigr).
  \]
  If $\psi\in H^1(F_x)$ is unramified, then $\symb{\psi}{c}$ is tame for every $c\in F_x^\times$.
\item\label{T:digit} Let $\psi\in\fil_nH^1(F_x)$ with $n\ge1$, let $l\ge1$, and
  let $T\in\mathcal O_{F_x}$. Then $\symb{\psi}{1+x^lT}\in\fil_{n-l}$. If
  $1\le l<n$, its datum at level $n-l$ is $f_\psi\,d\bar T-l\bar T\omega_\psi$. If $l=n$, it is tame and equals
  $\lambda_x([\bar T\omega_\psi],[\bar Tf_\psi])$. If $l>n$, it vanishes.
\item\label{T:char} Let $1\le a'<e'_1$ and $Z\in R$, and let $\bar Z$ be the
  image of $Z$ in $R/x=k[[\yb]]$. Then there is a character $\vartheta\in H^1(F)$,
  unramified at every height-one prime of $R$ other than $(x)$, with
  $\vartheta\in\fil_{a'}H^1(F_x)$ and Kato pair $(-d\bar Z,a'\bar Z)$ at level
  $a'$.
\item\label{T:lemma83} Let $\psi\in\fil_nH^1(F_x)$, let $c=x^i\xi$ as in
  \ref{T:symb} with $p\nmid i$, and set
  $\theta_n:=\theta_{\symb{\psi}{c},n}=-i\omega_\psi+f_\psi\dlog\bar\xi$. For
  $1\le l<n$, $m=n-l$, and $T\in\mathcal O_{F_x}$, the datum $E$ of
  $\symb{\psi}{1+x^lT}$ at level $m$ satisfies
  \[
    E=-\tfrac{m}{i}\,\bar T\theta_n+\tfrac1i\,D_m\bigl(\bar Tf_\psi\bigr),
    \qquad D_m(Z):=i\,dZ+mZ\dlog\bar\xi.
  \]
  Moreover, $D_m(Z)$ is the datum at
  level $m$ of $\symb{\vartheta}{c}$ for every $\vartheta\in\fil_mH^1(F_x)$ with Kato
  pair $(-dZ,mZ)$. If $p\nmid m$ and $ir\equiv m\pmod p$, then
  $\bar\xi^{\,r}D_m(Z)=i\,d(\bar\xi^{\,r}Z)$.
\item\label{T:int} Let $q\in\{1,2\}$, let $m\ge1$, and let $\chi\in H^q(F)$ be
  unramified off $xy$, with $\chi\in\fil_mH^q(F_x)$ and $\sw_y(\chi)\le m_2$. If
  $q=2$, then $\theta_{\chi,m}\in\yb^{-m_2}k[[\yb]]\dlog\yb$. If $q=1$, then the
  Kato pair $(\omega_\chi,f_\chi)$ of $\chi$ at level $m$ on $F_x$ satisfies
  $f_\chi\in\yb^{-m_2}k[[\yb]]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We argue on $F_x$. The argument on $F_y$ is the same.

\ref{T:symb} The first assertion is Lemma~\ref{lem:symbol-calculus}(c). If $p\nmid m$, then $m\omega_\psi+df_\psi=0$ gives the first equality of the display. The second holds because $d(\bar\xi^{\,r}f_\psi)=\bar\xi^{\,r}(df_\psi+rf_\psi\dlog\bar\xi)$ and $ir/m=1$ in $\Fp$. The last assertion is Theorem~\ref{thm:kato-fil}(b).

\ref{T:digit} The datum for $1\le l<n$ is Lemma~\ref{lem:symbol-calculus}(b). The case $l=n$ is Theorem~\ref{thm:kato-rsw}(c), and the case $l>n$ is Lemma~\ref{lem:symbol-calculus}(e).

\ref{T:char} This is Proposition~\ref{prop:prescribed-rsw}(a) with $(a,b)=(a',0)$.
  Indeed, the only height-one primes of $R$ containing $p$ are $(x)$ and $(y)$,
  and $\vartheta$ is unramified along $y$ because $b=0$.

\ref{T:lemma83} The formula for $E$ is Lemma~\ref{lem:digit}(a). By \ref{T:symb}, $D_m(Z)$ is the datum at level $m$ of $\symb{\vartheta}{c}$ for every $\vartheta$ as stated. The last identity holds because $i\,d(\bar\xi^{\,r}Z)=\bar\xi^{\,r}(i\,dZ+irZ\dlog\bar\xi)$ and $ir\equiv m\pmod p$.

\ref{T:int} If $\sw_x(\chi)<m$, the datum, respectively the Kato pair, at level
  $m$ vanishes. Otherwise, $\sw_x(\chi)=m$, and both assertions are Theorem~\ref{thm:kato-integrality}(a)
  with $(\pi_1,\pi_2)=(x,y)$, which applies by Lemma~\ref{lem:kato-unramified},
  compared with~\eqref{eq:rsw}.
\end{proof}

Let $\kappa=k((u))$, where $k$ is a perfect field, and let $N\in\Z$. For $\nu=\sum_{a\ge N}\nu_au^a\dlog u$, we call the coefficients $\nu_a$ with $p\mid a$ \emph{resonant}.

\begin{lemma}\label{lem:laurent-forms}
Let $k$, $\kappa$, and $N$ be as above.
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=2.8em]
\item\label{E:exact} Let $\nu=\sum_{a\ge N}\nu_au^a\dlog u$. Then
  $\nu\in d\bigl(u^Nk[[u]]\bigr)$ if and only if all resonant coefficients of
  $\nu$ vanish. Moreover, if $b\in\kappa$ and $db\in u^Nk[[u]]\dlog u$, then
  $b\in\kappa^p+u^Nk[[u]]$.
\item\label{E:dlog} Let $N\ge1$ and $r\in\kappa^\times$ with
  $\dlog r\in u^Nk[[u]]\dlog u$. Then $r\in\kappa^{\times p}\cdot(1+u^Nk[[u]])$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $b=\sum_ab_au^a$, we have $db=\sum_a ab_au^a\dlog u$. Hence, the image of $d$
has no resonant coefficients. Conversely, if $\nu$ has none, then
$\nu=d\bigl(\sum_{p\nmid a}\nu_au^a/a\bigr)$ with primitive in $u^Nk[[u]]$. If
$db\in u^Nk[[u]]\dlog u$, then $b_a=0$ for $a<N$ and $p\nmid a$. The sum of the
terms $b_au^a$ with $a<N$ and $p\mid a$ is
$\bigl(\sum b_a^{1/p}u^{a/p}\bigr)^p\in\kappa^p$, since $k$ is perfect. This
proves \ref{E:exact}. For \ref{E:dlog}, write $r=u^mh$ with
$h\in k[[u]]^\times$. The coefficient of $u^0\dlog u$ in $\dlog r$ is $m$, hence
$p\mid m$ and $u^m\in\kappa^{\times p}$. Also, $h(0)\in k^\times=k^{\times p}$.
Suppose that $h/h(0)=1+au^\mu+\cdots$ with $a\ne0$ and $1\le\mu<N$. If
$p\nmid\mu$, the coefficient of $u^\mu\dlog u$ in $\dlog h$ is $\mu a\ne0$, a
contradiction. Hence, $p\mid\mu$, and $h(1+a^{1/p}u^{\mu/p})^{-p}$ has the same
$\dlog$ and a larger $\mu$. Since $\mu$ increases and $\mu<N$, after finitely
many such steps $h/h(0)$ becomes an element of $1+u^Nk[[u]]$, and the product
of the corrections is a $p$-th power in $k[[u]]^\times$. This proves
\ref{E:dlog}.
\end{proof}

\subsection{Nodes with \texorpdfstring{$p\nmid n_1$}{p not dividing n1}}\label{ssec:wildwild-generic}

In Lemmas~\ref{lem:clear-y}--\ref{lem:corner} and
Theorem~\ref{thm:nodes-generic}, $\alpha$ is clean with $n_1,n_2\ge1$ and
$p\nmid n_1$. We fix integers $i,j$ with $1\le i,j\le p-1$ and
$in_2\not\equiv jn_1\pmod p$. For $v\in R^\times$, we write $c=x^iy^jv$ and
\[
  \xi_x:=y^jv,\quad \bar\xi_x=\yb^{\,j}\,\overline{v}_x\in\kappa_x,
\]
where $\overline v_x=v\bmod x$. Thus, $c=x^i\xi_x$ on $F_x$.

\begin{lemma}\label{lem:clear-y}
There are $v_Y\in R^\times$ and $\psi_Y\in H^1(F)$ with the following
properties.
\begin{enumerate}
\item $\psi_Y$ is unramified off $xy$, $\psi_Y\in\fil_{n_1}H^1(F_x)$, and
  $\psi_Y\in\fil_{n_2}H^1(F_y)$.
\item $\gamma_Y:=\alpha-\symb{\psi_Y}{x^iy^jv_Y}$ is tame along $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
We apply case (a) of Proposition~\ref{prop:cascade}, with the roles of $x$ and
$y$, and of $e_1$ and $e_2$, exchanged, in the two-branch situation with
$M=n_1$, to the class $\gamma=\alpha$. In the exchanged statement, $y$ is the
uniformizer whose exponent in $x^iy^jv$ is $j$, and $x$ is the other parameter,
with exponent $i$. We check its hypotheses. First, $e_1\ge1$ and
$0\le M=n_1<e'_1$, because $p\nmid n_1$ and $e'_1$ is divisible by $p$ when it
is an integer. Second, $\alpha$ is unramified off $xy$ and
$\sw_x(\alpha)=n_1=M$, hence $\alpha$ is $M$-admissible. Third,
$n:=\sw_y(\alpha)=n_2\ge1$, and by cleanness
$\theta_y=\xb^{-n_1}g'\dlog\xb$ lies in $\xb^{\mu}k[[\xb]]^\times\dlog\xb$ with
$\mu=-M=-n_1$. Fourth, $p\nmid j$. If $p\nmid n_2<e'_2$, the remaining condition
of case (a) reads $j\mu+n_2i=in_2-jn_1\not\equiv0\pmod p$, which holds by the
choice of $i$ and $j$. If $n_2=e'_2$, it reads $\mu+e'_1=e'_1-n_1>0$, which
holds. If $p\mid n_2<e'_2$, there is no further condition.

Proposition~\ref{prop:cascade} gives an $M$-admissible character
$\psi_Y\in\fil_{n_2}H^1(F_y)$ and a unit $v_Y\in R^\times$ with
$\alpha-\symb{\psi_Y}{x^iy^jv_Y}\in\fil_0H^2(F_y)$. In the exchanged two-branch
situation, $M$-admissibility of $\psi_Y$ means that $\psi_Y$ is unramified off
$xy$ and has Swan conductor at most $n_1$ on $F_x$. This proves (a) and (b).
\end{proof}

\begin{lemma}\label{lem:integrality-x}
\leavevmode
\begin{enumerate}
\item Let $m\ge1$, and let $\gamma\in\Br(F)[p]$ be unramified off $xy$ and tame
  along $y$, with $\gamma\in\fil_mH^2(F_x)$. Then $\theta_{\gamma,m}\in k[[\yb]]\dlog\yb$. If
  moreover $p\mid m<e'_1$, then $\theta_{\gamma,m}=db$ with $b\in k[[\yb]]$.
\item Let $v_Y$ and $\psi_Y$ be as in Lemma~\ref{lem:clear-y}. There are
  $w\in1+y^{n_2}R$ and $\psi_X\in H^1(F)$ such that $\psi_X$ is unramified at
  every height-one prime of $R$ other than $(x)$, $\psi_X\in\fil_{n_1}H^1(F_x)$,
  and $\alpha-\symb{\psi_Y+\psi_X}{x^iy^jv_Yw}$ is tame along $x$ and along $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertion is \ref{T:int} with $m_2=0$. If $\theta_{\gamma,m}=0$,
take $b=0$. Otherwise, $\sw_x(\gamma)=m$, and by
Theorem~\ref{thm:kato-fil}(d), if $p\mid m<e'_1$, then $\theta_{\gamma,m}=db$
with $b\in\kappa_x$. By \ref{E:exact} with $N=0$, we may take $b\in k[[\yb]]$.

(b) We clear $F_x$ level by level, from $n_1$ down to $1$, using the characters
of \ref{T:char}, which are unramified along $y$, and digits in $1+y^{n_2}R$. By
(a), the data never have poles, and these corrections suffice. The pivot at
each level is $g(0)\ne0$.

Throughout, $\psi=\psi_Y+\psi_X$ with $\psi_X$ unramified away from $(x)$ and in
$\fil_{n_1}H^1(F_x)$, $w\in1+y^{n_2}R$, $v=v_Yw$, $c=x^iy^jv$, and
$\gamma=\alpha-\symb{\psi}{c}$. Then $\gamma$ is unramified off $xy$, and it is
tame along $y$. Indeed, $\gamma=\gamma_Y-\symb{\psi_X}{c}-\symb{\psi_Y}{w}$. The
second term is tame along $y$ by \ref{T:symb}, since $\psi_X$ is unramified
along $y$. The third is tame along $y$ by \ref{T:digit} with $l=n_2$, since
$\psi_Y\in\fil_{n_2}$ on $F_y$. Thus, (a) applies to $\gamma$ at every level.
Also, $\sw_x(\gamma)\le n_1$ by \ref{T:symb}.

Let $(\omega_Y,f_Y)$ be the Kato pair of $\psi_Y$ at level $n_1$ on $F_x$, let
$c_Y=x^iy^jv_Y$, and let $\theta_Y:=\theta_{\symb{\psi_Y}{c_Y},n_1}$. By
\ref{T:int} for $q=1$, $f_Y\in\yb^{-n_2}k[[\yb]]$. Write $f_Y=\yb^{-n_2}\varphi$
with $\varphi\in k[[\yb]]$. The datum of $\gamma_Y$ at level $n_1$ is
$\theta_x-\theta_Y$, which lies in $k[[\yb]]\dlog\yb$ by (a). Since
$n_2\ge1$, the coefficient of $\yb^{-n_2}\dlog\yb$ in $\theta_Y$ is therefore
$g(0)$. By \ref{T:symb}, $\theta_Y=\frac{i}{n_1}df_Y+f_Y\dlog\bar\xi_x$, whose
coefficient of $\yb^{-n_2}\dlog\yb$ is $\varphi(0)(j-in_2/n_1)$. Hence,
$\varphi(0)(j-in_2/n_1)=g(0)$, and in particular $\varphi(0)\ne0$.

Step 1. We treat the level $n_1$. Let $\eta:=\theta_x-\theta_Y$, let
$\bar\xi=\bar\xi_x=\yb^j\overline{v_Y}_x$ for $c_Y$, and let
$r\in\{1,\dots,p-1\}$ with $ir\equiv n_1\pmod p$. For $h\in k[[\yb]]$, set
$\bar w=1+\yb^{n_2}h$ and
\[
  \Psi(h):=(\bar\xi\bar w)^r\bigl(\eta-f_Y\dlog\bar w\bigr)
  =\yb^{jr}\,\overline{v_Y}_x^{\,r}\Bigl((1+\yb^{n_2}h)^r\eta
  -\varphi\,(n_2h+\yb h')(1+\yb^{n_2}h)^{r-1}\dlog\yb\Bigr).
\]
Thus, $\Psi(h)\in\yb^{jr}k[[\yb]]\dlog\yb$. Write $h=\sum_{a\ge0}h_a\yb^a$. The
coefficient of $\yb^{jr+a}\dlog\yb$ in $\Psi(h)$ equals
$-\overline{v_Y}_x(0)^r\varphi(0)(n_2+a)h_a$ plus a polynomial in
$h_0,\dots,h_{a-1}$, because every other occurrence of $h$ carries a factor
$\yb^{n_2}$ with $n_2\ge1$. If $p\mid jr+a$, then
$n_2+a\equiv n_2-jn_1/i\pmod p$, and the pivot at $a$ is
$-\overline{v_Y}_x(0)^r\varphi(0)(n_2+a)=(n_1/i)\,\overline{v_Y}_x(0)^rg(0)\ne0$.
Hence, we may set $h_a=0$ when $p\nmid jr+a$ and solve recursively for $h_a$ when
$p\mid jr+a$, so that $\Psi(h)$ has no resonant coefficients. By \ref{E:exact},
$\Psi(h)=dP_0$ with $P_0\in\yb^{jr}k[[\yb]]$.

Let
$\bar Z=i^{-1}(\bar\xi\bar w)^{-r}P_0\in k[[\yb]]$, let $w_0\in1+y^{n_2}R$ lift
$\bar w$, and let $\vartheta_0$ be the character of \ref{T:char} with $a'=n_1$ and
$Z\in R$ lifting $\bar Z$. It has Kato pair $(-d\bar Z,n_1\bar Z)$ at level
$n_1$ on $F_x$. The pair of $\psi_Y+\vartheta_0$ at level $n_1$ has second entry
$\tilde f=f_Y+(n_1/i)(\bar\xi\bar w)^{-r}P_0$. By \ref{T:symb}, the datum of
$\symb{\psi_Y+\vartheta_0}{c_Yw_0}$ at level $n_1$ is
\[
  \tfrac{i}{n_1}(\bar\xi\bar w)^{-r}d\bigl((\bar\xi\bar w)^r\tilde f\bigr)
  =\tfrac{i}{n_1}(\bar\xi\bar w)^{-r}d\bigl((\bar\xi\bar w)^rf_Y\bigr)
  +(\bar\xi\bar w)^{-r}\Psi(h)
  =\bigl(\theta_Y+f_Y\dlog\bar w\bigr)+\bigl(\eta-f_Y\dlog\bar w\bigr)=\theta_x .
\]
Hence, with $\psi_X=\vartheta_0$ and $w=w_0$, the class $\gamma$ lies in
$\fil_{n_1-1}$ on $F_x$. Let $\psi_{n_1}=\psi_Y+\vartheta_0$, and let $(\omega_{n_1},f_{n_1})$
be its pair at level $n_1$ on $F_x$. Then $f_{n_1}=\tilde f\in\yb^{-n_2}k[[\yb]]$,
and $\theta_{\symb{\psi_{n_1}}{c},n_1}=\theta_x$ for every $c=x^iy^jv_Yw$ with
$w\equiv w_0\pmod x$, because $\bar\xi_x$ depends only on $v\bmod x$.

Step 2. We treat the levels $m<n_1$. We prove by descending induction on
$m\in\{0,\dots,n_1-1\}$ that there are $\psi_X$ and $w$ as above with
$\psi_X-\vartheta_0\in\fil_{n_1-1}H^1(F_x)$, $w\equiv w_0\pmod x$, and
$\gamma\in\fil_m$ on $F_x$. The case $m=n_1-1$ was just proved, and the case
$m=0$ is (b). Let $1\le m\le n_1-1$, let $l=n_1-m$, and let
$\eta_m:=\theta_{\gamma,m}$, which lies in $k[[\yb]]\dlog\yb$ by (a). Let
$T\in y^{n_2}R$, let $\vartheta$ be the character of \ref{T:char} with $a'=m$ and
parameter $Z\in R$, and replace $\psi_X$ by $\psi_X+\vartheta$ and $w$ by
$w(1+x^lT)$. The new class is
\[
  \gamma'=\gamma-\symb{\vartheta}{c}-\symb{\psi}{1+x^lT}-\symb{\vartheta}{1+x^lT}.
\]
On $F_x$, the last term lies in $\fil_{m-l}\subset\fil_{m-1}$ by
\ref{T:digit}. Write $\psi=\psi_{n_1}+\psi'$ with $\psi'=\psi_X-\vartheta_0$ in
$\fil_{n_1-1}$. Then $\symb{\psi'}{1+x^lT}\in\fil_{m-1}$ by \ref{T:digit}.
Hence, by \ref{T:lemma83} applied to $\psi_{n_1}$ with $n=n_1$ and $\theta_{n_1}=\theta_x$, and by
\ref{T:symb} applied to $\vartheta$, the datum of $\gamma'$ at level $m$ is
\[
  \eta_m+\tfrac mi\,\bar T\theta_x-D_m\bigl(\tfrac1i\bar Tf_{n_1}+\bar Z\bigr),
  \qquad D_m(Z)=i\,dZ+mZ\dlog\bar\xi_x,
\]
where $\bar T=T\bmod x\in\yb^{n_2}k[[\yb]]$ and $\bar Z=Z\bmod x$.

If $p\nmid m$, let $r\in\{1,\dots,p-1\}$ with $ir\equiv m\pmod p$, and write
$\bar T=\yb^{n_2}\sum_a\tau_a\yb^a$. Then
$\bar\xi_x^{\,r}\bar T\theta_x=\yb^{jr}\,\overline v_x^{\,r}g\sum_a\tau_a\yb^a\dlog\yb$,
where $\overline v_x$ is the residue of the current $v$. Hence, the coefficient
of $\yb^{jr+a}\dlog\yb$ in
$\nu:=\bar\xi_x^{\,r}(\eta_m+\frac mi\bar T\theta_x)\in\yb^{jr}k[[\yb]]\dlog\yb$
is $\frac mi\overline v_x(0)^rg(0)\tau_a$ plus terms involving only $\eta_m$ and
the $\tau_{a'}$ with $a'<a$. Since $p\nmid m$ and $g(0)\ne0$, we may set
$\tau_a=0$ when $p\nmid jr+a$ and solve for $\tau_a$ recursively when
$p\mid jr+a$, so that $\nu$ has no resonant coefficients. By \ref{E:exact},
$\nu=dP$ with $P\in\yb^{jr}k[[\yb]]$. Let
$\bar Z=i^{-1}\bar\xi_x^{-r}P-i^{-1}\bar Tf_{n_1}$. It lies in $k[[\yb]]$, because
$\bar\xi_x^{-r}P\in k[[\yb]]$ and $\bar Tf_{n_1}\in k[[\yb]]$. Since
$\bar\xi_x^{\,r}D_m(Z)=i\,d(\bar\xi_x^{\,r}Z)$, the new datum is
$\bar\xi_x^{-r}(\nu-dP)=0$.

If $p\mid m$, take $T=0$. By (a), $\eta_m=db$ with $b\in k[[\yb]]$, since
$m<n_1<e'_1$. Here $n_1<e'_1$ because $p\nmid n_1$ and $e'_1$ is divisible by
$p$ when it is an integer. Let $\bar Z=b/i$. Then the new datum is $\eta_m-i\,d\bar Z=0$.

In both cases, $\gamma'\in\fil_{m-1}$ on $F_x$ by Theorem~\ref{thm:kato-rsw}(b).
Since $1+x^lT\equiv1\pmod x$, the residue $\bar\xi_x$ does not change. The new
$\psi_X$ is unramified away from $(x)$, it differs from $\vartheta_0$ by an element
of $\fil_{n_1-1}$, and $w(1+x^lT)\in1+y^{n_2}R$ is congruent to $w_0$ modulo
$x$. This completes the induction.
\end{proof}

Recall the specialization invariant $d_x(c)=\inv_{F_x}(\alpha\cup c)$
of Definition~\ref{def:specialization}.

\begin{lemma}\label{lem:corner}
Let $c=x^iy^jv$ with $v\in R^\times$, and let $\psi\in H^1(F)$ with
$\psi\in\fil_{n_1}H^1(F_x)\cap\fil_{n_2}H^1(F_y)$. Assume that
$\alpha-\symb{\psi}{c}$ is tame along $x$ and along $y$. Let $W\in R$ and
$U=1+x^{n_1}y^{n_2}W$. Then the following hold.
\begin{enumerate}
\item $\alpha-\symb{\psi}{cU}$ is tame along $x$ and along $y$.
\item There is a sign $\sigma_0\in\{\pm1\}$, independent of $W$, $v$, and
  $\psi$, such that
  \[
    d_x(cU)=d_x(c)+\sigma_0\Tr_{k/\Fp}\bigl(W(Q)\,g(0)\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
On $F_x$, the corner digit $U$ is a digit at level $n_1$. Hence, by
\ref{T:digit}, $\symb{\psi}{U}$ is tame, and Schmid's formula computes its
effect on $d_x$.

(a) We have $\alpha-\symb{\psi}{cU}=(\alpha-\symb{\psi}{c})-\symb{\psi}{U}$. On
$F_x$, $U=1+x^{n_1}T$ with $T=y^{n_2}W\in\mathcal O_{F_x}$, and
$\psi\in\fil_{n_1}$. Hence, $\symb{\psi}{U}$ is tame by \ref{T:digit} with
$l=n_1$. The same argument applies on $F_y$, with $l=n_2$.

(b) Let $\beta:=\alpha-\symb{\psi}{c}$, which is tame on $F_x$. Then
\[
  d_x(cU)-d_x(c)=\inv_{F_x}(\alpha\cup U)
  =\inv_{F_x}\bigl(\psi\cup\delta c\cup\delta U\bigr)+\inv_{F_x}(\beta\cup U),
\]
where $\delta$ is the Kummer map. The last term vanishes by
Lemma~\ref{lem:tame-classes}(a), since $U\in1+x\mathcal O_{F_x}$. By
anti-symmetry, $\psi\cup\delta c\cup\delta U=-\symb{\psi}{U}\cup\delta c$. Let
$(\omega_\psi,f_\psi)$ be the pair of $\psi$ at level $n_1$ on $F_x$, let
$\overline W=W\bmod x$, and let $\bar T=\yb^{n_2}\overline W$. By
\ref{T:digit},
$\symb{\psi}{U}=\lambda_x([\bar T\omega_\psi],[\bar Tf_\psi])
=\iota[\bar T\omega_\psi]+\{\iota[\bar Tf_\psi],x\}$. Write $c=x^i\xi_x$. Using
$\iota(a)\cup\delta\xi_x=\iota(a\cup\delta\bar\xi_x)\in\iota(H^3_p(\kappa_x))=0$,
$\{\cdot,x,x\}=0$, and anti-symmetry, we get
\[
  \symb{\psi}{U}\cup\delta c=i\{\iota[\bar T\omega_\psi],x\}
  -\{\iota[\bar Tf_\psi\dlog\bar\xi_x],x\}=-\bigl\{\iota[\bar T\theta_{n_1}],x\bigr\},
\]
where $\theta_{n_1}=-i\omega_\psi+f_\psi\dlog\bar\xi_x$ is the datum of
$\symb{\psi}{c}$ at level $n_1$. Since $\beta$ is tame and $n_1\ge1$,
$\theta_{n_1}=\theta_x$. By Definition~\ref{def:inv},
\[
  d_x(cU)-d_x(c)=\inv_{\kappa_x}[\bar T\theta_x]
  =\inv_{\kappa_x}\bigl[\overline Wg\dlog\yb\bigr].
\]
By Schmid's formula \cite[Ch.~XIV, \S5, Prop.~15 and Cor.]{Serre1979}, the
invariant of the class $[h\dlog\yb]=\{[h),\yb\}$ in $\Br(k((\yb)))[p]$ is
$\sigma_0\Tr_{k/\Fp}\Res(h\dlog\yb)$ for a universal sign $\sigma_0$. For
$h=\overline Wg\in k[[\yb]]$, the residue is $W(Q)g(0)$.
\end{proof}

\begin{theorem}\label{thm:nodes-generic}
Assume that $\alpha$ is clean at the closed point of $\Spec R$ and wild along $x$
and along $y$, with $p\nmid n_1$. Let $i,j\in\Z$ with $p\nmid ij$ and
$in_2\not\equiv jn_1\pmod p$. Then there is $v\in R^\times$ with
$x^iy^jv\in\Rad(\alpha,F)$.
\end{theorem}

\begin{proof}
Multiplying $c$ by the $p$-th power of a monomial in $x$ and $y$ does not change the field $F(c^{1/p})$.
Hence, we may assume $1\le i,j\le p-1$. Let $v_Y,\psi_Y$ be as in
Lemma~\ref{lem:clear-y}, and $w,\psi_X$ as in
Lemma~\ref{lem:integrality-x}(b). Set $\psi=\psi_Y+\psi_X$ and
$c=x^iy^jv_Yw$. Then $\alpha-\symb{\psi}{c}$ is tame along $x$ and along $y$.
Moreover, $\psi\in\fil_{n_1}H^1(F_x)$, and $\psi\in\fil_{n_2}H^1(F_y)$, since
$\psi_X$ is unramified along $y$. By Lemma~\ref{lem:clear-y}(a) and
Lemma~\ref{lem:integrality-x}(b), $\psi$ is unramified off $xy$. Choose $W\in R$
with $\sigma_0\Tr_{k/\Fp}(W(Q)g(0))=-d_x(c)$. This is possible because
$g(0)\ne0$ and the trace $k\to\Fp$ is onto. Let $U=1+x^{n_1}y^{n_2}W$,
$v'=v_YwU\in R^\times$, and $c'=cU=x^iy^jv'$. By Lemma~\ref{lem:corner}, the
class
\[
  \gamma':=\alpha-\symb{\psi}{c'}
\]
is tame along $x$ and along $y$, and $d_x(c')=0$.

Next, we identify $\gamma'$. Let $\mathfrak q\ne(x),(y)$ be a height-one prime
of $R$. Then $\psi$ is unramified at $\mathfrak q$, and $c'$ is a unit of
$R_{\mathfrak q}$, because $R$ is factorial. Hence, $\symb{\psi}{c'}$ is the
class of a cyclic Azumaya algebra over $R_{\mathfrak q}$, and it is unramified
at $\mathfrak q$. Since $\alpha$ is unramified off $xy$, so is $\gamma'$. By
Theorem~\ref{thm:tame-points}(b), there are $a,b\in\Fp$ with
\[
  \gamma'=a\symb{\chiun}{x}+b\symb{\chiun}{y}.
\]

We now compute $\alpha\cup c'$. For $f_1,f_2\in F^\times$ and $\chi\in H^1(F)$,
write $\{\chi,f_1,f_2\}=\chi\cup\delta f_1\cup\delta f_2\in H^3(F,\Z/p(2))$, as
in \S\ref{sec:kato}. This symbol is anti-symmetric in $f_1,f_2$, and
$\{\chi,f_1,f_1\}=\{\chi,f_1,-1\}=0$ because $p$ is odd. Hence,
$\symb{\psi}{c'}\cup\delta c'=\{\psi,c',c'\}=0$, and
$\alpha\cup\delta c'=\gamma'\cup\delta c'$. The class $\symb{\chiun}{v'}$ is that
of a cyclic Azumaya algebra over $R$, hence it vanishes by
Corollary~\ref{cor:Br-R-zero}. Thus,
$\{\chiun,x,v'\}=-\symb{\chiun}{v'}\cup\delta x=0$, and likewise
$\{\chiun,y,v'\}=0$. Expanding $\delta c'=i\,\delta x+j\,\delta y+\delta v'$, we
get $\{\chiun,x,c'\}=j\{\chiun,x,y\}$ and $\{\chiun,y,c'\}=-i\{\chiun,x,y\}$.
Thus,
\[
  \alpha\cup\delta c'=(aj-bi)\,\{\chiun,x,y\}\qquad\text{in }H^3(F,\Z/p(2)).
\]
Set $\rho_x=\inv_{F_x}\{\chiun,x,y\}$. Applying $\inv_{F_x}$ gives
$d_x(c')=(aj-bi)\,\rho_x$.

We show that $\rho_x\ne0$. On $F_x$, the element $y$ is a unit, hence
$\symb{\chiun}{y}$ is unramified. Since an unramified class is determined by its
specialization, $\symb{\chiun}{y}=\iota\symb{\bar\chi}{\yb}$, where $\bar\chi$
is the residue character of $\chiun$ on $F_x$. By anti-symmetry and
Definition~\ref{def:inv},
$\rho_x=-\inv_{F_x}\{\iota\symb{\bar\chi}{\yb},x\}
=-\inv_{\kappa_x}\symb{\bar\chi}{\yb}$. The character $\bar\chi$ is non-trivial
and unramified, and $\yb$ is a uniformizer of $\kappa_x$. Every norm from the
unramified extension of degree $p$ of $\kappa_x$ has valuation divisible by $p$.
Hence, $\yb$ is not a norm, and $\symb{\bar\chi}{\yb}\ne0$. Since
$\inv_{\kappa_x}$ is injective on $\Br(\kappa_x)[p]$, we get
$\rho_x\ne0$.

Since $d_x(c')=0$ and $\rho_x\ne0$, we get $aj=bi$ in $\Fp$. Since
$\symb{\chiun}{v'}=0$,
\[
  \tfrac ai\symb{\chiun}{c'}=a\symb{\chiun}{x}+\tfrac{aj}{i}\symb{\chiun}{y}
  =a\symb{\chiun}{x}+b\symb{\chiun}{y}=\gamma' .
\]
Hence, $\alpha=\symb{\psi+\frac ai\chiun}{c'}$. Since the $x$-adic valuation $i$
of $c'$ is prime to $p$, the element $c'$ is not a $p$-th power, the extension $F(c'^{1/p})/F$ has
degree $p$, and it splits $\alpha$. Thus, $c'=x^iy^jv'\in\Rad(\alpha,F)$.
\end{proof}

If $p\nmid n_2$, exactly one ratio $i:j$ is excluded in
Theorem~\ref{thm:nodes-generic}. For comparison, at a chilly node in Saltman's
setting of degree $\ell\ne p$, exactly one ratio of exponents works
\cite[Prop.~2.7]{Saltman2007}.

\subsection{Top--top nodes}\label{ssec:wildwild-toptop}

When $p$ divides both $n_1$ and $n_2$, the proof of
Theorem~\ref{thm:nodes-generic} does not apply. Every exponent pair lies on the
excluded line $in_2\equiv jn_1$, and the coefficients by which it divides
vanish. By Proposition~\ref{prop:clean-types}(f) and Lemma~\ref{lem:clean-R}, however, such a clean node is
top--top, and $\zeta:=\zeta_p\in F$. Write
$(a_1,a_2)_\zeta=\symb{\kum(a_1)}{a_2}$ (Definition~\ref{def:levels}). The
leading term on each branch is a symbol $(r,\pi)_\zeta$. The symbol $(G,xv)_\zeta$ with
$G=y^b\cdot(\text{unit})$ and $p\nmid b$ has non-zero leading coefficient $b$ on
both branches. Thus, one division by $b$, or by a unit, finishes each level, and
$\alpha$ is a single symbol. The model case is the class $(y,x)_\zeta$ of
Example~\ref{ex:running}(a), with $G=y$ and $v=1$.

\begin{lemma}\label{lem:toptop-zeta}
Assume $\zeta\in F$. Then $\zeta\in R$, the integers $e_1$ and $e_2$ are divisible by $p-1$, and $e'_1,e'_2\in p\Z$. Moreover, there is $\eta\in R^\times$ with $\zeta-1=\eta\,x^{e_1/(p-1)}y^{e_2/(p-1)}$, and the constants $c_x=x^{e'_1}(\zeta-1)^{-p}$ and $c_y=y^{e'_2}(\zeta-1)^{-p}$ of Lemma~\ref{lem:symbol-calculus}(d) on $F_x$ and on $F_y$ are
\[
  c_x=\eta^{-p}y^{-e'_2},\qquad c_y=\eta^{-p}x^{-e'_1}.
\]
\end{lemma}

\begin{proof}
The element $\zeta$ is integral over $R$, and $R$ is normal, hence $\zeta\in R$. We have $(\zeta-1)^{p-1}\in-p\,(1+(\zeta-1)\Zp[\zeta])$. Since $(\zeta-1)^{p-1}\in pR$, the element $\zeta-1$ lies in the maximal ideal of $R$, hence $1+(\zeta-1)\Zp[\zeta]\subset R^\times$, and $(\zeta-1)^{p-1}=-\varepsilon\varepsilon' x^{e_1}y^{e_2}$ for some $\varepsilon'\in R^\times$. Since $R$ is factorial and $x$ and $y$ are non-associate primes, $p-1$ divides $e_1$ and $e_2$, and $\zeta-1=\eta\,x^{e_1/(p-1)}y^{e_2/(p-1)}$ with $\eta\in R^\times$. Finally, $e'_i=p\,e_i/(p-1)\in p\Z$. Raising $\zeta-1=\eta\,x^{e_1/(p-1)}y^{e_2/(p-1)}$ to the $p$-th power gives $(\zeta-1)^p=\eta^px^{e'_1}y^{e'_2}$, which gives the values of $c_x$ and $c_y$.
\end{proof}

From here to the end of the proof of Theorem~\ref{thm:toptop}, assume
$\zeta\in F$, and let $\eta$, $c_x$, and $c_y$ be as in
Lemma~\ref{lem:toptop-zeta}. Let $\bar\eta_x=\eta\bmod x$ and
$\bar\eta_y=\eta\bmod y$. Thus, the residues of $c_x$ and $c_y$ are
$\bar c_x=\bar\eta_x^{-p}\,\yb^{-e'_2}$ and $\bar c_y=\bar\eta_y^{-p}\,\xb^{-e'_1}$.
Recall that Kummer level $l$ is Swan level $e'-l$ (\S\ref{sec:kato}).

\begin{lemma}\label{lem:kummer-integrality}
Assume $\zeta\in F$. Let $\gamma\in\Br(F)[p]$ be unramified off $xy$, let
$0\le l_2\le e'_2$ with $\gamma\in\fil_{e'_2-l_2}H^2(F_y)$, let $0\le l<e'_1$,
and set $n=e'_1-l$. Assume $\gamma\in\fil_nH^2(F_x)$. Then there is
$\bar a\in k[[\yb]]$ such that the datum $\theta_{\gamma,n}$ on $F_x$ is
\begin{enumerate}
\item $\bar c_x\dlog(1+\yb^{l_2}\bar a)$, if $l=0$ and $l_2\ge1$,
\item $n\,\bar c_x\,\yb^{l_2}\bar a\dlog\yb$, if $p\nmid l$,
\item $\bar c_x\,d(\yb^{l_2}\bar a)$, if $p\mid l$ and $l>0$.
\end{enumerate}
The same holds with $x$ and $y$ exchanged.
\end{lemma}

\begin{proof}
If $\gamma\in\fil_{n-1}$ on $F_x$, take $\bar a=0$. Otherwise,
$\sw_x(\gamma)=n\ge1$, and \ref{T:int} gives
$\theta:=\theta_{\gamma,n}\in\yb^{-(e'_2-l_2)}k[[\yb]]\dlog\yb$. Hence,
$\theta/\bar c_x\in\bar\eta_x^{\,p}\yb^{l_2}k[[\yb]]\dlog\yb
=\yb^{l_2}k[[\yb]]\dlog\yb$.

(b) Here $n\equiv-l\not\equiv0\pmod p$. Let
$\bar a=\yb^{-l_2}\theta/(n\bar c_x\dlog\yb)$, which lies in $k[[\yb]]$.

(c) By Theorem~\ref{thm:kato-fil}(d), $\theta=db$ for some $b\in\kappa_x$.
Since $p\mid e'_2$, the element
$\bar c_x=(\bar\eta_x^{-1}\yb^{-e'_2/p})^p$ is a $p$-th power. Thus,
$\theta/\bar c_x=d(b/\bar c_x)$ lies in $\yb^{l_2}k[[\yb]]\dlog\yb$. By
\ref{E:exact}, $b/\bar c_x\in\kappa_x^p+\yb^{l_2}k[[\yb]]$. Write
$b/\bar c_x=b_1^p+\yb^{l_2}\bar a$. Then $\theta=\bar c_x\,d(\yb^{l_2}\bar a)$.

(a) By Definition~\ref{def:top-residue} and Lemma~\ref{lem:top-residue-rsw},
$\theta=\bar c_x\dlog\bar r$ for some $\bar r\in\kappa_x^\times$. Then
$\dlog\bar r\in\yb^{l_2}k[[\yb]]\dlog\yb$, and \ref{E:dlog} gives
$\bar r\in\kappa_x^{\times p}(1+\yb^{l_2}k[[\yb]])$. Since $p$-th powers have
zero $\dlog$, we may replace $\bar r$ by its factor $1+\yb^{l_2}\bar a$.

The exchanged statement has the same proof, with $\bar c_y$.
\end{proof}

By Lemma~\ref{lem:symbol-calculus}(d), the forms (a), (b), and (c) are the data
at level $n$ of $(1+y^{l_2}a,x)_\zeta$, $(1+x^ly^{l_2}a,y)_\zeta$, and
$(1+x^ly^{l_2}a,x)_\zeta$ for $a\in R$ lifting $\bar a$.

\begin{theorem}\label{thm:toptop}
Assume that $\alpha$ is clean at the closed point of $\Spec R$ and top along $x$
and along $y$. Then $\zeta=\zeta_p\in F$, and there are $b\in\Z$ with $p\nmid b$,
$G\in y^bR^\times$, and $v\in R^\times$ such that $\alpha=(G,xv)_\zeta$.
Moreover, $\kum(xv)\in\Spl(\alpha,F)$ and $xv\in\Rad(\alpha,F)$.
\end{theorem}

\begin{proof}
We build $G$ and $v$ by global moves, so that every remainder
$\gamma=\alpha-(G,xv)_\zeta$ stays unramified off $xy$ and
Lemma~\ref{lem:kummer-integrality} applies to it. First, $(y^b,xv)_\zeta$
matches the leading term on $F_y$. Then we clear $F_y$ level by level, then
$F_x$ with moves congruent to $1$ modulo $y^{e'_2}$, which keep $F_y$ tame. What
is left is tame on both branches, and two unramified moves remove it.

By Proposition~\ref{prop:clean-types}(f), which applies by Lemma~\ref{lem:clean-R}, $\zeta\in F$, and $p\nmid \nu_2$, where
$\nu_2\in\Z$ and $h_2\in k[[\xb]]^\times$ satisfy
$\partial_y\alpha\equiv\xb^{\nu_2}h_2$ modulo $\kappa_y^{\times p}$.

Throughout the proof, $G=y^bg_G$ with $g_G\in R^\times$ and
$g_G\equiv1\pmod y$, and $v\in R^\times$ with $v\equiv v_0\pmod y$ for a fixed
$v_0$ chosen below. Set $\gamma=\alpha-(G,xv)_\zeta$. All entries are units of
$R[1/xy]$, hence $\gamma$ is unramified off $xy$. On $F_y$, $xv$ is a unit with
residue $\xb\,\overline v_y$, where $\overline v_y=v_0\bmod y$. On $F_x$, $G$ is
a unit with residue $\overline G_x=\yb^b\,\overline g_x$, where
$\overline g_x\in k[[\yb]]^\times$, and
$\dlog\overline G_x=(b+\yb\,\overline g_x'/\overline g_x)\dlog\yb$. Since
$p\nmid b$, the factor $b+\yb\,\overline g_x'/\overline g_x$ is a unit of
$k[[\yb]]$.

Step 1. We start with the top level on $F_y$. Let $b\equiv-\nu_2\pmod p$, choose
$b^*\in\Z$ with $bb^*\equiv1\pmod p$, let $v_0\in R^\times$ lift
$h_2^{-b^*}$, and start with $G=y^b$ and $v=v_0$. Then
$(G,xv)_\zeta=b(y,xv)_\zeta=-b(xv,y)_\zeta$. By
Lemma~\ref{lem:symbol-calculus}(d)(i), its datum at level $e'_2$ on $F_y$ is
$-b\,\bar c_y\dlog(\xb h_2^{-b^*})=\bar c_y\dlog(\xb^{\nu_2}h_2)$, since
$-b\equiv \nu_2$, $-b(-b^*)\equiv1$, and $\bar c_y\dlog\kappa_y^{\times p}=0$.
This is $\theta_y$. Hence, $\gamma\in\fil_{e'_2-1}H^2(F_y)$.

Step 2. We clear $F_y$. Suppose $\gamma\in\fil_nH^2(F_y)$ with $n=e'_2-l$ and
$1\le l<e'_2$. By Lemma~\ref{lem:kummer-integrality} with $x$ and $y$ exchanged
and with the trivial bound $\gamma\in\fil_{e'_1}H^2(F_x)$, there is
$\bar a\in k[[\xb]]$ with $\theta_{\gamma,n}=n\bar c_y\bar a\dlog\xb$ if
$p\nmid l$, and $\theta_{\gamma,n}=\bar c_y\,d\bar a$ if $p\mid l$.

If $p\nmid l$, replace $G$ by $G(1+y^lz)$ with $z\in R$. This subtracts
$(1+y^lz,xv)_\zeta$ from $\gamma$, whose datum at level $n$ on $F_y$ is
$n\bar c_y\bar z\dlog(\xb\overline v_y)
=n\bar c_y\bar z\,(1+\xb\overline v_y'/\overline v_y)\dlog\xb$ by
Lemma~\ref{lem:symbol-calculus}(d)(ii). Take $z$ lifting
$\bar a/(1+\xb\overline v_y'/\overline v_y)\in k[[\xb]]$.

If $p\mid l$, replace $v$ by $v(1+y^lT)$ with $T\in R$. This adds
$(1+y^lT,G)_\zeta=b(1+y^lT,y)_\zeta+(1+y^lT,g_G)_\zeta$ to $\gamma$. By
Lemma~\ref{lem:symbol-calculus}(d)(iii), the first term has datum
$b\bar c_y\,d\bar T$ at level $n$. By Lemma~\ref{lem:symbol-calculus}(d)(iii)
and (a), $\kum(1+y^lT)$ has pair $(-\bar c_y d\bar T,0)$, hence the second term
has datum $0$. Take $T$ lifting $-\bar a/b\in k[[\xb]]$.

In both cases, the new $\gamma$ has datum $0$ at level $n$, hence lies in
$\fil_{n-1}$ on $F_y$. The moves are congruent to $1$ modulo $y$, hence the
conditions on $G$ and $v$ are kept. After the levels $l=1,\dots,e'_2-1$, the
class $\gamma$ is tame along $y$.

Step 3. We clear $F_x$. Every move below multiplies $G$ or $v$ by an element of
$1+y^{e'_2}R$. It changes $\gamma$ by a symbol $(1+y^{e'_2}w,\cdot)_\zeta$ or
$(\cdot,1+y^{e'_2}w)_\zeta$, which lies in $\fil^{e'_2}=\fil_0$ on $F_y$
(Definition~\ref{def:levels} and the paragraph after it). Hence, $\gamma$ stays
tame along $y$, and Lemma~\ref{lem:kummer-integrality} applies with
$l_2=e'_2$. Suppose $\gamma\in\fil_nH^2(F_x)$ with $n=e'_1-l$ and
$0\le l<e'_1$, and let $\bar a\in k[[\yb]]$ be as in
Lemma~\ref{lem:kummer-integrality}.

If $l=0$, replace $G$ by $G(1+y^{e'_2}z)$ with $z\in R$ lifting $\bar a$. This
subtracts $(1+y^{e'_2}z,x)_\zeta+(1+y^{e'_2}z,v)_\zeta$. On $F_x$, the element
$1+y^{e'_2}z$ is a unit with residue $1+\yb^{e'_2}\bar a$. By
Lemma~\ref{lem:symbol-calculus}(d)(i), the first term has datum
$\bar c_x\dlog(1+\yb^{e'_2}\bar a)$, and by
Lemma~\ref{lem:symbol-calculus}(d)(i) and (a), the second has datum $0$.

If $p\nmid l$, replace $v$ by $v(1+x^ly^{e'_2}T)$ with $T\in R$. This adds
$(1+x^ly^{e'_2}T,G)_\zeta$, whose datum at level $n$ is
$n\bar c_x\yb^{e'_2}\bar T\dlog\overline G_x$ by
Lemma~\ref{lem:symbol-calculus}(d)(ii). Take $T$ lifting
$-\bar a/(b+\yb\,\overline g_x'/\overline g_x)\in k[[\yb]]$.

If $p\mid l$ and $l>0$, replace $G$ by $G(1+x^ly^{e'_2}z)$ with $z\in R$
lifting $\bar a$. This subtracts
$(1+x^ly^{e'_2}z,x)_\zeta+(1+x^ly^{e'_2}z,v)_\zeta$, with data
$\bar c_xd(\yb^{e'_2}\bar a)$ and $0$, by
Lemma~\ref{lem:symbol-calculus}(d)(iii) and (a).

In each case, the new $\gamma$ has datum $0$ at level $n$ on $F_x$. The moves
at Kummer level $l>0$ lie in $\fil^l=\fil_n$ on $F_x$, hence do not disturb
higher levels. The moves are congruent to $1$ modulo $y$, hence the conditions
on $G$ and $v$ are kept. After $l=0,\dots,e'_1-1$, the class
$\beta:=\alpha-(G,xv)_\zeta$ is tame along $x$ and along $y$, and unramified off
$xy$.

Step 4. We remove $\beta$. By Theorem~\ref{thm:tame-points}(b),
$\beta=a_1\symb{\chiun}{x}+a_2\symb{\chiun}{y}$ with $a_1,a_2\in\Fp$. The
extension $F(\chiun)$ is the fraction field of a finite étale $R$-algebra.
Since $\zeta\in F$, it equals $F(\varrho^{1/p})$ for some $\varrho\in F^\times$.
Since this extension is unramified at every height-one prime of $R$, $p$ divides
$\operatorname{ord}_{\mathfrak q}(\varrho)$ for every such prime $\mathfrak q$, and since $R$ is
factorial, we may take $\varrho\in R^\times$. Thus, $\chiun=r\kum(\varrho)$ for
some $r\in\Fpx$, and $\symb{\chiun}{f}=r(\varrho,f)_\zeta$. For $w\in R^\times$,
the class $\symb{\chiun}{w}$ is that of a cyclic Azumaya algebra over $R$, hence
it vanishes by Corollary~\ref{cor:Br-R-zero}. Thus, $(\varrho,w)_\zeta=0$. Also,
$(\varrho,\varrho)_\zeta=(\varrho,-1)_\zeta=0$. Let $s_1,s_2\in\Z$, and set
$G'=G\varrho^{s_1}$ and $v'=v\varrho^{s_2}$. Then
\[
  (G',xv')_\zeta=(G,xv)_\zeta+s_1(\varrho,x)_\zeta-s_2b\,(\varrho,y)_\zeta ,
\]
since $(\varrho,xv)_\zeta=(\varrho,x)_\zeta$ and
$(G,\varrho)_\zeta=-b(\varrho,y)_\zeta-(\varrho,g_G)_\zeta=-b(\varrho,y)_\zeta$.
Choose $s_1\equiv ra_1$ and $s_2\equiv-ra_2/b$ modulo $p$, which is possible
because $p\nmid b$. Then $(G',xv')_\zeta=\alpha$, with $G'\in y^bR^\times$ and
$v'\in R^\times$.

Finally,
\[
  \alpha=(G',xv')_\zeta=-(xv',G')_\zeta=-\symb{\kum(xv')}{G'}.
\]
This class vanishes over $F(\kum(xv'))=F((xv')^{1/p})$. Since $xv'$ has
$x$-adic valuation $1$, it is not a $p$-th power. Hence, $\kum(xv')\in\Spl(\alpha,F)$ and
$xv'\in\Rad(\alpha,F)$.
\end{proof}

\subsection{Local cyclicity}\label{ssec:wildwild-localcyc}

We now drop the assumption $e_2\ge1$. Let $R$ be a complete regular local ring
of dimension $2$, of mixed characteristic $(0,p)$, with $p$ odd and finite
residue field $k$, and let $F=\Frac R$. Let $x,y$ be a regular system of
parameters of $R$ with $p=\varepsilon x^{e_1}y^{e_2}$, where
$\varepsilon\in R^\times$, $e_1\ge1$, and $e_2\ge0$. Let $D$, the point types, and cleanness at the closed point of $\Spec R$ be as
in \S\ref{ssec:onewild-conventions}. Let $\alpha\in\Br(F)[p]$ be unramified at
every height-one prime of $R$ that is not the generic point of a component of
$D$.

\begin{theorem}\label{thm:localcyc}
Let $R$, $F$, $x$, $y$, $D$, and $\alpha$ be as above, and assume that $\alpha$
is clean at the closed point of $\Spec R$. Then $\alpha$ is cyclic, and one of
the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\alpha=0$.
\item $\alpha=\symb{\chiun}{x^ay^b}$ for some $a,b\in\Z$.
\item $x^iy^jv\in\Rad(\alpha,F)$ for some $v\in R^\times$ and some $i,j\in\Z$
  not both divisible by $p$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first show that one of (i)--(iii) holds.

If $\alpha$ is unramified at every height-one prime of $R$, then $\alpha=0$ by
Corollary~\ref{cor:Br-R-zero}, and (i) holds.

Suppose that $\alpha$ is tame along $x$, and along $y$ if $e_2\ge1$. If
$e_2=0$, Theorem~\ref{thm:tame-points}(a) gives
$\alpha=a\symb{\chiun}{x}+b\symb{\chiun}{y}$ with $a,b\in\Fp$, and $b=0$ if
$\alpha$ is unramified along $y$. If $e_2\ge1$,
Theorem~\ref{thm:tame-points}(b) gives the same form. In both cases,
$\alpha=\symb{\chiun}{x^ay^b}$, and (ii) holds.

Otherwise, $\alpha$ is wild along $x$ or along $y$, and the latter is possible
only if $e_2\ge1$. We show that (iii) holds.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item At a smooth point, $\alpha$ is wild along $x$ and unramified along $y$.
  Theorem~\ref{thm:smooth-points}(b) gives $xv\in\Rad(\alpha,F)$ for some
  $v\in R^\times$.
\item At a horizontal crossing, $\alpha$ is wild along $x$.
  Theorem~\ref{thm:crossings}(a) gives $yv\in\Rad(\alpha,F)$ for some
  $v\in R^\times$.
\item At a vertical node with exactly one wild branch, label the branches so
  that $\alpha$ is wild along $x$ and tame along $y$. By
  Proposition~\ref{prop:clean-types}(d) and Lemma~\ref{lem:clean-R}, the level of $x$ is generic.
  Theorem~\ref{thm:crossings}(b) gives
  $yv\in\Rad(\alpha,F)$ for some $v\in R^\times$.
\item At a vertical node with both branches wild and one Swan conductor prime to
  $p$, label the branches so that $p\nmid n_1$. Let $j=1$, and let $i=1$ if
  $n_2\not\equiv n_1\pmod p$ and $i=2$ otherwise. In the second case,
  $2n_2\equiv n_1\equiv n_2$ would give $p\mid n_2$ and then $p\mid n_1$. Hence,
  $p\nmid ij$ and $in_2\not\equiv jn_1\pmod p$, and
  Theorem~\ref{thm:nodes-generic} gives $x^iyv\in\Rad(\alpha,F)$ for some
  $v\in R^\times$.
\item At a vertical node with both branches wild and $p$ dividing $n_1$ and
  $n_2$, both branches are top by Proposition~\ref{prop:clean-types}(f) and
  Lemma~\ref{lem:clean-R}.
  Theorem~\ref{thm:toptop} gives $xv\in\Rad(\alpha,F)$ for some
  $v\in R^\times$.
\end{itemize}
In each case, the radical has the form $x^iy^jv$ with $v\in R^\times$ and $i,j$
not both divisible by $p$, after undoing the relabeling.

It remains to show that $\alpha$ is cyclic. In case (i), $0\in\Spl(\alpha,F)$.
In case (ii), $\chiun$ restricts to $0$ on $F(\chiun)$, hence $\alpha$ vanishes
there, and $\chiun\in\Spl(\alpha,F)$. In case (iii), $\Rad(\alpha,F)$ is
non-empty, and $\alpha$ is cyclic by Lemma~\ref{lem:albert}(d).
\end{proof}

\begin{lemma}\label{lem:localcyc-model}
Let $\Xc$, its function field $F$, $\alpha\in\Br(F)[p]$, and $\cD$ be as in \S\ref{ssec:clean-setting}. Let $Q$ be a closed point of $\Xc$, and let $D$ be the germ of $\cD$ at $Q$. Then $R_Q$ has a regular system of parameters $x,y$ in $\mathcal O_{\Xc,Q}$ such that $R_Q$, $x$, $y$, and $D$ are as in the first paragraph of \S\ref{ssec:wildwild-localcyc}, and $\alpha_{F_Q}$ is unramified at every height-one prime of $R_Q$ that is not the
generic point of a component of $D$. Moreover, $\alpha$ is clean at
$Q$ if and only if $\alpha_{F_Q}$ is clean at the closed point of $\Spec R_Q$.
\end{lemma}

\begin{proof}
Since $\cD$ is a strict normal crossings divisor and $Q$ lies on a vertical component, there is a regular system of parameters $x,y$ of $\mathcal O_{\Xc,Q}$ such that $\{x=0\}$ is a vertical component and $D$ is $\{x=0\}$ or $\{xy=0\}$. In case~(1), this is Lemma~\ref{lem:multiplicities}(a), and its proof applies in case~(2). Then $x,y$ is a regular system of parameters of $R_Q$, and $p=\varepsilon x^{e_1}y^{e_2}$ with $\varepsilon\in R_Q^\times$, $e_1\ge1$, and $e_2\ge0$ (\S\ref{ssec:onewild-conventions}). If $e_2\ge1$, then $\{y=0\}$ lies in $V(p)_{\mathrm{red}}\subseteq\cD$, hence $D=\{xy=0\}$. Thus, $R_Q$, $x$, $y$, and $D$ are as in the first paragraph of \S\ref{ssec:wildwild-localcyc}.

Let $A=\mathcal O_{\Xc,Q}[1/x]$ if $D=\{x=0\}$, and $A=\mathcal O_{\Xc,Q}[1/xy]$ if $D=\{xy=0\}$. The ring $A$ is a regular domain of dimension at most two, and its height-one primes are the points of codimension one of $\Spec\mathcal O_{\Xc,Q}$ outside $\cD$. Since $\alpha$ is unramified at these points, $\alpha$ lies in $\Br(A)$ \cite[Prop.~7.4]{AuslanderGoldman1960}. Let $\mathfrak P$ be a height-one prime of $R_Q$ that is not the generic point of a component of $D$. Then $\mathfrak P$ contains none of the elements inverted in $A$, hence $A$ maps to the localization of $R_Q$ at $\mathfrak P$, and $\alpha_{F_Q}$ is unramified at $\mathfrak P$.

By Lemma~\ref{lem:clean-local}(b), applied to each wild component of $\cD$ through $Q$, $\alpha$ is clean at $Q$ if and only if $\alpha_{F_Q}$ is clean at the closed point of $\Spec R_Q$ (\S\ref{ssec:onewild-conventions}).
\end{proof}

\section{Chain connectivity: proof of Theorem~\ref{thm:D}(a)}\label{sec:chain}

In this section, we prove Theorem~\ref{thm:D}(a). It gives condition~\hyp{Branches} of Theorem~\ref{thm:lgp}. The section uses only \S\ref{sec:prelim} and the results of \S\ref{sec:kato}.

\subsection{Setting and strategy}\label{ssec:chain-setting}

Throughout this section, $p$ is an odd prime and $L$ is a two-dimensional local field (Definition~\ref{def:2dlf}). Thus, $L$ is complete for a discrete valuation, of characteristic $0$, and its residue field is $\kappa = k((u))$ with $k$ a finite field of characteristic $p$. We use the notation of \S\ref{sec:kato}: $\OL$, a fixed uniformizer $\pi$, $e = v_L(p)$, $e' = pe/(p-1)$, $\fil_n$, $\gr_n$, $\sw$, Kato pairs $(\omega_\chi, f_\chi)$, and data $\theta_{\beta, n}$ (Theorem~\ref{thm:kato-rsw}). For $y \in L^\times$, we write $y = \pi^{\mu} w$ with $w \in \OL^\times$, and we call $(\mu \bmod p,\ \bar w \bmod \kappa^{\times p})$ the \emph{shape} of $y$. We use freely that $[\kappa:\kappa^p] = p$, $\Omega^1_\kappa = \kappa\,du$, $\Omega^2_\kappa = 0$, $\ker(d) = \kappa^p$, that $\dlog \colon \kappa^\times/\kappa^{\times p} \to \Omega^1_\kappa$ is injective, and that $du/u \notin d\kappa$, since exact forms have residue $0$.

For $\chi \in \Hone{L}$, let $N_\chi := N_{L(\chi)/L}(L(\chi)^\times) \subseteq L^\times$, so that $N_0 = L^\times$, and recall the sets $\Ann(c)$ of \S\ref{sec:prelim}. By Lemma~\ref{lem:albert}(b), $(\varphi, c) = 0$ if and only if $c \in N_\varphi$. We use the slots of Definition~\ref{def:linked}(d). By Lemma~\ref{lem:albert}(a), every non-zero $\chi \in \Spl(\alpha, L)$ has a slot, and the slots of $\chi$ form a coset $bN_\chi$. Let $\alpha = (\chi, b)$ and $\psi \in \Spl(\alpha, L)$. By Lemma~\ref{lem:G-subgroup}(a), $\chi$ and $\psi$ are linked if and only if
\begin{equation}\label{eq:chain-norm}
  b \in N_\chi N_{\chi - \psi}.
\end{equation}
We use the changes of slot and of character of Definition~\ref{def:linked}(d). A change of slot replaces a slot $b$ of $\chi$ by $b\nu$ with $\nu \in N_\chi$. A change of character replaces $\chi$ by $\chi + \varphi$ with $\varphi \in \Ann(b)$. Then $(\chi + \varphi, b) = \alpha$, hence $\chi + \varphi \in \Spl(\alpha, L)$ is linked to $\chi$ by the common slot $b$.

Let $\alpha \in \Br(L)[p]$. For $\chi, \psi \in \Spl(\alpha, L)$, write $\chi \sim \psi$ if there are $\chi = \chi_0, \chi_1, \dots, \chi_r = \psi$ in $\Spl(\alpha, L)$ and $m_1, \dots, m_r \in \Fpx$ such that $\chi_{i-1}$ is linked to $m_i\chi_i$ for each $i$. Theorem~\ref{thm:D}(a) says that $\sim$ has one class.

\begin{lemma}\label{lem:sim-equiv}
Let $\alpha \in \Br(L)[p]$. Then $\sim$ is an equivalence relation on $\Spl(\alpha, L)$, and $\chi \sim m\chi$ for every $\chi \in \Spl(\alpha, L)$ and every $m \in \Fpx$.
\end{lemma}

\begin{proof}
Every $\chi \in \Spl(\alpha, L)$ is linked to itself, by a slot if $\chi \neq 0$, and by the slot $1$ if $\chi = 0$, in which case $\alpha = 0$. If $\alpha = (\chi, c) = (m\psi, c)$ and $mm' \equiv 1 \pmod p$, then $\alpha = (m'\chi, c^m) = (\psi, c^m)$, hence $\psi$ is linked to $m'\chi$. Thus, $\sim$ is symmetric, and it is an equivalence relation, since transitivity is concatenation. Since $\chi$ is linked to $m'(m\chi)$, we have $\chi \sim m\chi$ for every $m \in \Fpx$.
\end{proof}

Two linearly independent splitting characters whose difference is unramified are linked (Proposition~\ref{prop:unramified-differences}). The proof of Theorem~\ref{thm:D}(a) therefore moves $\psi$, one linked step at a time, until the leading ramification datum of $\chi - \psi$ disappears, level by level. Every step is a change of slot or a change of character by an explicit annihilator (Lemma~\ref{lem:annihilators}). At the Swan level of $\alpha$, the possible moves form a connectivity problem on the projective space $\PP(\kappa/\kappa^p)$, which we solve in Theorem~\ref{thm:nottingham}. At the lower levels, a dimension count suffices. The following example, in equal characteristic, shows that one step is not enough, even up to $\Fpx$.

For a field $M$ of characteristic $p$, we use the Artin--Schreier characters $[a) \in \Hone{M}$ and the classes $[a, b) = ([a), b)$ of Definition~\ref{def:spl}(e).

\begin{example}\label{ex:one-step}
Let $\kappa = k((u))$, $M = \kappa((t))$, and
\[
  \chi = [1/t), \qquad \psi = [u/t), \qquad \alpha = [1/t,\ 1 - u^2).
\]
Then $\chi, \psi \in \Spl(\alpha, M)$, and $\chi$ is not linked to $m\psi$ for any $m \in \Fpx$. Let
\[
  g_1 = \frac{-u^2}{1 - u^2}, \qquad g_2 = \frac{-u^2}{1 - u}.
\]
Then $\chi$ is linked to $[g_1/t)$, $[g_1/t)$ is linked to $[g_2/t)$, and $[g_2/t)$ is linked to $\tfrac12\psi$.
\end{example}

\begin{proof}[Verification]
We use the description $H^2_p(M) = \Omega^1_M/(dM + \AS\Omega^1_M)$, $[a, b) \mapsto a\dlog b$, where $\AS(a\dlog b) = (a^p - a)\dlog b$, and $H^3_p(M) = \Omega^2_M/(d\Omega^1_M + \AS\Omega^2_M)$ \cite[(1.3)]{Kato1989}. Set $P := 1 - u^2$.

We first construct the chain. Let $g \in \kappa^\times$, $\mu \in \Z$, and $w \in \kappa^\times$. Since $(g/t)\,dt/t = dg/t - d(g/t)$, we have $[g/t, t^\mu w) = (\mu\,dg + g\dlog w)/t$ modulo exact forms. Let $g \neq g'$ in $\kappa^\times$, and set $\delta = g - g'$ and $w = \delta^{-\mu}$. Then $\mu\,dg + g\dlog w = \mu\delta\,d(g/\delta)$, and the same holds with $g'$ in place of $g$, because the difference is $\mu(d\delta - \delta\dlog\delta) = 0$. Hence, if $\mu\delta\,d(g/\delta) = \dlog P$, then $[g/t)$ and $[g'/t)$ are linked by the common slot $t^\mu\delta^{-\mu}$, and both split $\alpha$. Let $g_0 = 1$ and $g_3 = u/2$. A direct computation gives the following.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
  \item For $(g, g') = (g_0, g_1)$, $\delta = 1/P$, $g/\delta = P$, and $\delta\,d(g/\delta) = \dlog P$, hence $\mu = 1$.
  \item For $(g, g') = (g_1, g_2)$, $\delta = u^3/P$, $g/\delta = -1/u$, and $\delta\,d(g/\delta) = -\tfrac12\dlog P$, hence $\mu = -2$.
  \item For $(g, g') = (g_2, g_3)$, $\delta = -u(1+u)/(2(1-u))$, $g/\delta = 2u/(1+u)$, and $\delta\,d(g/\delta) = \tfrac12\dlog P$, hence $\mu = 2$.
\end{itemize}
Since $p$ is odd, $\mu \not\equiv 0$ in each case. This proves the chain, and in particular $\chi, \tfrac12\psi \in \Spl(\alpha, M)$. Hence, $\psi \in \Spl(\alpha, M)$.

It remains to show that no single step suffices. Let $\rho(\eta) := \Tr_{k/\Fp}\Res_u\Res_t(\eta)$ for $\eta \in \Omega^2_M$. Let $\Phi(a\dlog b\wedge\dlog c)=a^p\dlog b\wedge\dlog c$, so that $\AS=\Phi-1$ on $\Omega^2_M$. Then $\rho$ kills $d\Omega^1_M$, and it kills $\AS\Omega^2_M$ because $\Res_u\Res_t(\Phi\eta) = (\Res_u\Res_t\eta)^p$ and $\Tr_{k/\Fp}(x^p - x) = 0$. Hence, $\rho$ is defined on $H^3_p(M)$. For $g, h' \in \kappa$ and $y = t^n w(1 + O(t))$ with $w \in \kappa^\times$, expanding in $t$ gives
\[
  \rho\bigl((g/t)\dlog y \wedge \dlog(1 + h't)\bigr) = \pm\Tr_{k/\Fp}\Res_u\bigl(h'(n\,dg + g\dlog w)\bigr),
\]
with a sign independent of the data. The pairing $(h', \eta) \mapsto \Tr\Res_u(h'\eta)$ on $\kappa \times \Omega^1_\kappa$ is non-degenerate. Suppose that $\alpha = (\chi, y) = (m\psi, y)$ for some $m \in \Fpx$ and $y \in M^\times$. Pairing $\alpha = (\chi, y)$ and $([(1 - mu)/t), y) = 0$ with every $1 + h't$ gives $\dlog w = \dlog P$ and $n\,d(1 - mu) + (1 - mu)\dlog w = 0$. Hence, $\dlog P = nm\,du/(1 - mu)$. Comparing the coefficients of $u^0\,du$ gives $n \equiv 0 \pmod p$, and then $\dlog P = 0$. This is false, because $P \notin \kappa^p$.
\end{proof}

\subsection{Unramified differences and tame classes}\label{ssec:chain-unr}

We recall the shape of cyclic extensions of degree $p$ of $L$ (Definition~\ref{def:types}). For $\chi \in \Hone{L}$, let $\kappa_\chi$ be the residue field of $L(\chi)$.

\begin{lemma}\label{lem:cyclic-norms}
Let $\chi \in \Hone{L}$ be non-zero.
\begin{enumerate}
  \item If $L(\chi)/L$ is totally ramified, then $N_\chi$ contains an element of valuation $1$.
  \item If $L(\chi)/L$ is fierce, then every element of $\kappa^\times$ is the residue of the norm of a unit of $L(\chi)$.
  \item If $\chi$ is unramified, then
  \begin{equation}\label{eq:chain-unr}
    L^\times/N_\chi \cong \Z/p \oplus \kappa^\times/N_{\kappa_\chi/\kappa}(\kappa_\chi^\times) \cong (\Z/p)^2, \qquad y \mapsto \bigl(v_L(y),\ \overline{y\pi^{-v_L(y)}}\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The norm of a uniformizer of $L(\chi)$ has valuation $1$.

(b) The ring $\mathcal{O}_{L(\chi)}$ is free over $\OL$ with residue field $\kappa_\chi = \kappa^{1/p}$. Hence, the residue of $N_{L(\chi)/L}(z)$ is $\bar z^p$ for $z \in \mathcal{O}_{L(\chi)}^\times$, and every element of $\kappa^\times$ is the residue of the norm of a unit.

(c) This follows from \cite[Ch.~V, \S2, Prop.~3]{Serre1979} and local class field theory for $\kappa$ \cite[Ch.~XIII, \S4]{Serre1979}.
\end{proof}

\begin{proposition}\label{prop:unramified-differences}
Let $\alpha \in \Br(L)[p]$, and let $\chi, \psi \in \Spl(\alpha, L)$ be linearly independent over $\Fp$. Assume that a non-zero element of $\Fp\chi + \Fp\psi$ is unramified. Then $\chi$ is linked to $m\psi$ for some $m \in \Fpx$. If that element lies in $\Fpx\chi \cup \Fpx\psi \cup \Fpx(\chi - \psi)$, then $\chi$ and $\psi$ are linked.
\end{proposition}

\begin{proof}
By~\eqref{eq:chain-norm}, linking asks that a slot lie in a product of two norm groups, one of which is $N_\tau$ with $\tau$ unramified. We find a subgroup that contains $N_\tau$ with index $p$ and contains the slot and the other norm group, and we show that the other norm group is not contained in $N_\tau$. Hence, this subgroup is the product.

Let $\tau \in \Hone{L}$ be unramified and non-zero, and let $\rho \in \Hone{L}$ be non-zero with $\tau \notin \Fp\rho$. Set $H_\rho := \{y \in L^\times : (\tau, y)_{L(\rho)} = 0\}$. We claim that
\begin{enumerate}[label=\textup{(\roman*)},labelindent=\parindent,leftmargin=*]
  \item $H_\rho$ contains $N_\tau$ with index $p$, and
  \item $N_\rho \not\subseteq N_\tau$.
\end{enumerate}
Clearly, $N_\tau \subseteq H_\rho$. By~\eqref{eq:chain-unr}, for (i) it suffices to show that $H_\rho$ is the kernel of a non-zero functional on $L^\times/N_\tau \cong (\Z/p)^2$. Let $L_\rho := L(\rho)$. The restriction $\tau_\rho$ of $\tau$ to $L_\rho$ is unramified and non-zero, since $\tau \notin \Fp\rho$. We consider the three types of $L_\rho/L$.

Suppose first that $L_\rho/L$ is totally ramified, and write $\pi = \pi_\rho^pw_\rho$ with $\pi_\rho$ a uniformizer of $L_\rho$ and $w_\rho$ a unit. For $y = \pi^\mu w$, we get $(\tau_\rho, y) = (\tau_\rho, \pi_\rho^{p\mu}) + (\tau_\rho, w_\rho^\mu w)$, and the first term vanishes. Since $\kappa_\rho = \kappa$, the second term is the lift of $(\bar\tau, \bar w_\rho^\mu\bar w) \in \Br(\kappa)[p]$ \cite[(1.4)]{Kato1989}. Thus, $H_\rho$ is the kernel of $(\mu, \bar w) \mapsto \inv_\kappa(\bar\tau, \bar w_\rho^\mu\bar w)$. This functional is non-zero on units, by local class field theory for $\kappa$.

Suppose next that $L_\rho/L$ is fierce or unramified. Then $\pi$ is a uniformizer of $L_\rho$, and $\bar\tau$ restricts to a non-zero character of $\kappa_\rho$. In the fierce case, this holds because $\kappa_\rho/\kappa$ is purely inseparable, hence restriction of characters is injective. In the unramified case, it holds because $\tau_\rho \neq 0$. For $y = \pi^\mu w$, we have $(\tau_\rho, y) = \mu(\tau_\rho, \pi) + (\tau_\rho, w)$. The class $(\tau_\rho, w)$ is the lift of the restriction of $(\bar\tau, \bar w)$ to $\kappa_\rho$ \cite[(1.4)]{Kato1989}, which is $0$. Indeed, in the fierce case $\bar w$ is a $p$-th power in $\kappa_\rho = \kappa^{1/p}$, and in the unramified case restriction multiplies invariants by $[\kappa_\rho:\kappa] = p$ \cite[Ch.~XIII, \S3, Prop.~7]{Serre1979}. The class $(\tau_\rho, \pi)$ is non-zero, by the injectivity of $\lambda_\pi$ \cite[(1.4)]{Kato1989}. Hence, $H_\rho = \{y : p \mid v_L(y)\}$. This proves (i).

For (ii), if $\rho$ is totally ramified, then $N_\rho$ contains an element of valuation $1$ (Lemma~\ref{lem:cyclic-norms}(a)), which is not in $N_\tau$. If $\rho$ is fierce, then the residues of unit norms fill $\kappa^\times$ (Lemma~\ref{lem:cyclic-norms}(b)), while $N(\kappa_\tau^\times) \neq \kappa^\times$. If $\rho$ is unramified, then $\bar\rho \notin \Fp\bar\tau$, and local class field theory for $\kappa$ gives $N(\kappa_\rho^\times) \neq N(\kappa_\tau^\times)$. Since both have index $p$ in $\kappa^\times$, neither contains the other. In all three cases, (ii) follows from~\eqref{eq:chain-unr}.

Set $\eta := \chi - \psi$. Since $\chi$ and $\psi$ are independent, no two of $\chi$, $\psi$, and $\eta$ are proportional, and all three are non-zero.

Suppose first that $\eta$ is unramified. Write $\alpha = (\chi, b)$. By~\eqref{eq:chain-norm}, we must show $b \in N_\chi N_\eta$. Over $L(\psi)$, we have $\chi = \eta$, hence $0 = \alpha_{L(\psi)} = (\eta, b)_{L(\psi)}$. Thus, $b \in H_\psi$, in the notation of (i) with $\tau = \eta$ and $\rho = \psi$. For $\nu \in N_\chi$, we have $(\eta, \nu)_{L(\psi)} = (\chi, \nu)_{L(\psi)} = 0$. Hence, $N_\chi \subseteq H_\psi$. Also, $N_\eta \subseteq H_\psi$. By (ii), $N_\chi \not\subseteq N_\eta$, hence $N_\eta \subsetneq N_\chi N_\eta \subseteq H_\psi$. Since $H_\psi/N_\eta$ has order $p$, $H_\psi = N_\chi N_\eta$, and $b \in N_\chi N_\eta$.

Suppose next that $\psi$ is unramified. Write $\alpha = (\psi, c)$. By~\eqref{eq:chain-norm} with the roles of $\chi$ and $\psi$ exchanged, we must show $c \in N_\psi N_\eta$. Since $\alpha_{L(\chi)} = 0$, we have $c \in H_\chi$, with $\tau = \psi$ and $\rho = \chi$. Over $L(\chi)$, we have $\eta = -\psi$. Hence, $N_\eta \subseteq H_\chi$. By (ii), $N_\eta \not\subseteq N_\psi$. As in the first case, $H_\chi = N_\psi N_\eta \ni c$. If $\chi$ is unramified, the same argument applies with $\chi$ and $\psi$ exchanged, since linking is symmetric.

In general, let $\lambda\chi + \lambda'\psi$ be unramified and non-zero, with $\lambda, \lambda' \in \Fp$. If $\lambda = 0$ or $\lambda' = 0$, then $\psi$ or $\chi$ is unramified, and we are in one of the cases above. Otherwise, set $m := -\lambda'/\lambda \in \Fpx$. Then $\chi - m\psi$ is unramified, and $\chi$ and $m\psi$ are independent elements of $\Spl(\alpha, L)$. The first case shows that $\chi$ is linked to $m\psi$. If the element lies in $\Fpx(\chi - \psi)$, then $m = 1$.
\end{proof}

\begin{proposition}\label{prop:tame-chain}
Let $\alpha \in \fil_0\Br(L)[p]$. There is a non-zero unramified $\chi_0 \in \Spl(\alpha, L)$, and every $\chi \in \Spl(\alpha, L)$ is linked to $m\chi_0$ for some $m \in \Fpx$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:kato-fil}(b), $\alpha = \iota(\beta) + (\tau, \pi)$ with $\beta \in \Br(\kappa)[p]$ and $\tau$ unramified. If $\tau \neq 0$, local class field theory for $\kappa$ gives $\bar w \in \kappa^\times$ with $(\bar\tau, \bar w) = \beta$. For a unit lift $w$, we have $\iota(\beta) = (\tau, w)$ \cite[(1.4)]{Kato1989}. Hence, $\alpha = (\tau, \pi w)$, and we set $\chi_0 := \tau$. If $\tau = 0$, choose any non-zero unramified $\chi_0$ and $\bar w$ with $(\bar\chi_0, \bar w) = \beta$. Then $\alpha = (\chi_0, w)$. In both cases, $\chi_0 \in \Spl(\alpha, L)$.

Let $\chi \in \Spl(\alpha, L)$. If $\chi$ and $\chi_0$ are independent, Proposition~\ref{prop:unramified-differences}, applied with the unramified element $\chi_0$, shows that they are linked. If $\chi = m\chi_0$ with $m \in \Fpx$, then $\chi$ is linked to itself, that is, to $m\chi_0$. If $\chi = 0$, then $\alpha = 0$, and $\chi$ is linked to every element of $\Spl(\alpha, L) = \Hone{L}$ by the slot $1$.
\end{proof}

\subsection{Explicit annihilators}\label{ssec:chain-ann}

The changes of character in the proof of Theorem~\ref{thm:D}(a) are all of the following kind. If $\zeta_p \in L$, we use the Kummer character $\kum(a)$ and the symbol $(a, b)_\zeta$ of Definition~\ref{def:levels}. We call $y \in L^\times$ \emph{non-degenerate} if $y \notin (1 + \pi\OL)L^{\times p}$, that is, if $p \nmid v_L(y)$ or the residue of $y\pi^{-v_L(y)}$ is not in $\kappa^p$.

\begin{lemma}\label{lem:annihilators}
\begin{enumerate}
  \item Let $M$ be a field of characteristic different from $p$ containing a primitive $p$-th root of unity $\zeta$, and let $b, h \in M^\times$ and $q \in \Z$ with $p \nmid q$ and $b^qh^p \neq 1$. Then $\kum(1 - b^qh^p) \in \Ann(b)$.
  \item Assume $\zeta_p \in L$. Let $y \in L^\times$ be non-degenerate, let $1 \leq \ell < e'$, and let $\varphi \in \fil_\ell\Hone{L}$ with $(\varphi, y) \in \fil_{\ell-1}\Br(L)$. Then there is $\varphi_1 \in \Ann(y) \cap \fil_\ell\Hone{L}$ with $\varphi - \varphi_1 \in \fil_{\ell-1}\Hone{L}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Set $x := 1 - b^qh^p$. In $K_2(M)$, Steinberg's relation gives $0 = \{b^qh^p, x\} = q\{b, x\} + p\{h, x\}$. Since $p \nmid q$, $\{b, x\} \in pK_2(M)$. Hence, $(\kum(x), b) = 0$ in $\Br(M)[p]$, by the norm residue map with $\Z/p(1) \cong \Z/p$ via $\zeta$.

(b) Set $i := e' - \ell$, hence $1 \leq i < e'$ and $i \equiv -\ell \pmod p$. Write $y = \pi^\mu w$. By \cite[Prop.~4.1(6)]{Kato1989} with $q = 1$, $\varphi \equiv \kum(1 + \pi^ix)$ modulo $\fil_{\ell-1}$ for some $x \in \OL$. Let $\bar c \in \kappa^{\times p}$ be as in Lemma~\ref{lem:symbol-calculus}(d). For $z \in \OL$, the Kato pair of $\kum(1 + \pi^iz)$ at level $\ell$ depends only on $\bar z$, and additively, by Lemma~\ref{lem:symbol-calculus}(d). Thus, it vanishes if $\bar z = 0$. Hence, $\varphi_1 = 0$ works if $\bar x = 0$, and we assume $\bar x \neq 0$.

Suppose first that $p \nmid i$. By Lemma~\ref{lem:symbol-calculus}(c) and (d)(ii), the datum of $(\kum(1 + \pi^ix), y)$ at level $\ell$ is $\ell\bar c\bar x\dlog\bar w + \mu\bar c\,d\bar x$. It vanishes by hypothesis. If $\mu \equiv 0$, then $\bar w \notin \kappa^p$, hence $\dlog\bar w \neq 0$ and $\bar x = 0$, which we excluded. Thus, $\mu \not\equiv 0$. Let $q \in \{1, \dots, p-1\}$ with $q\mu \equiv i \pmod p$. Then $q \equiv -\ell/\mu$, and the vanishing reads $d(\bar x\bar w^{-q}) = 0$, that is, $\bar x = -\bar w^q\bar h_0^p$ for some $\bar h_0 \in \kappa^\times$. Lift $\bar h_0$ to $h_0 \in \OL$, and set $h := \pi^{(i - q\mu)/p}h_0$. Then $1 - y^qh^p = 1 - \pi^iw^qh_0^p \equiv 1 + \pi^ix$ modulo $1 + \pi^{i+1}\OL$. By (a), $\varphi_1 := \kum(1 - y^qh^p) \in \Ann(y)$, and $\varphi - \varphi_1 \in \fil_{\ell-1}$.

Suppose next that $p \mid i$. By Lemma~\ref{lem:symbol-calculus}(c) and (d)(iii), the datum of $(\kum(1 + \pi^ix), y)$ at level $\ell$ is $\mu\bar c\,d\bar x$. If $\mu \not\equiv 0$, then $d\bar x = 0$, the Kato pair of $\kum(1 + \pi^ix)$ vanishes, and $\varphi_1 = 0$ works. If $\mu \equiv 0$, then $\bar w \notin \kappa^p$, hence $1, \bar w, \dots, \bar w^{p-1}$ is a basis of $\kappa$ over $\kappa^p$. Write $\bar x = \sum_{q=0}^{p-1}\bar w^q\bar a_q^p$ with $\bar a_q \in \kappa$, lift $\bar a_q$ to $a_q \in \OL$, and set $h_q := -\pi^{(i - q\mu)/p}a_q$. By (a), $\varphi_1 := \sum\kum(1 - y^qh_q^p) \in \Ann(y)$, the sum running over the $q \in \{1, \dots, p-1\}$ with $\bar a_q \neq 0$. Since $1 - y^qh_q^p \equiv 1 + \pi^iw^qa_q^p$ modulo $1 + \pi^{i+1}\OL$, the Kato pair of $\varphi_1$ at level $\ell$ is that of $\kum(1 + \pi^ix')$, where $\bar x' = \bar x - \bar a_0^p$. It equals that of $\kum(1 + \pi^ix)$, because $d(\bar a_0^p) = 0$. Hence, $\varphi - \varphi_1 \in \fil_{\ell-1}$ by Theorem~\ref{thm:kato-rsw}(a).
\end{proof}

\subsection{Connectivity of \texorpdfstring{$\PP(\kappa/\kappa^p)$}{P(kappa/kappa\^p)}}\label{ssec:chain-nottingham}

Let $W := \kappa/\kappa^p$, a vector space of dimension $p - 1$ over the complete field $\kappa^p = k((u^p))$, with basis the classes of $u, \dots, u^{p-1}$. For $z \in \kappa \smallsetminus \kappa^p$, let $[z] \in \PP(W)$ be its class. If $z \notin \kappa^p$, $c \in \kappa^p$, and $1 \leq j \leq p - 1$, then $(z + c)^j \notin \kappa^p$, since $j$ is prime to $p$.

\begin{theorem}\label{thm:nottingham}
The equivalence relation $\sim_{\PP}$ on $\PP(\kappa/\kappa^p)$ generated by $[z] \sim_{\PP} [(z + c)^j]$, for $c \in \kappa^p$ and $1 \leq j \leq p - 1$, has exactly one class.
\end{theorem}

\begin{proof}
Near the point $[u]$, explicit chains of moves with small parameters fill an open set, by the inverse function theorem. The automorphisms of $k[[u]]$ that preserve the class of $[u]$ then form an open subgroup. A commutator computation in the Nottingham group shows that this subgroup is everything. Finally, every point is equivalent to the class of a uniformizer.

Let $C_0$ be the class of $[u]$.

Step 1. We show that every point is equivalent to $[u_1]$ for a uniformizer $u_1$ of $\kappa$. Let $z \in \kappa \smallsetminus \kappa^p$, and write $z = \sum_{r=0}^{p-1} f_ru^r$ with $f_r \in \kappa^p$. Replacing $z$ by $z - f_0$ does not change $[z]$. The non-zero terms $f_ru^r$ with $r \geq 1$ have valuations in distinct classes modulo $p$. Hence, $v(z) \equiv i_0 \not\equiv 0 \pmod p$. Choose $1 \leq j \leq p-1$ with $ji_0 \equiv 1 \pmod p$. Then $v(z^j) \equiv 1$. Write $z^j = \sum_r g_ru^r$ with $g_r \in \kappa^p$. The minimum of the $v(g_ru^r)$ is attained only at $r = 1$, hence $v(z^j - g_0) = v(z^j)$. Since $p \mid v(z^j) - 1$, the element $u_1 := (z^j - g_0)u^{1 - v(z^j)}$ is a uniformizer, and $[z] \sim_{\PP} [z^j] = [u_1]$.

Step 2. We show that $C_0$ contains a neighborhood of $[u]$. Let $q \in \{2, \dots, p-1\}$ be a primitive root modulo $p$ (for $p = 3$, $q = 2$). For $c = (c_1, \dots, c_{p-1}) \in (\kappa^p)^{p-1}$, define $y_0 := u$ and $y_l := (y_{l-1} + c_l)^q$ for $1 \leq l \leq p-1$. For $\lambda \in \kappa^p$, let $E(c, \lambda) \in W$ be the class of $\lambda y_{p-1}$. In the basis $u, \dots, u^{p-1}$ of $W$, the coordinates of $E$ are polynomials over $\kappa^p$ in $(c, \lambda)$. At $c = 0$, we have $y_l = u^{q^l}$, and by the chain rule
\[
  \frac{\partial y_{p-1}}{\partial c_l}\Big|_{c=0} = q^{p-l}u^{q^{p-1} - q^{l-1}}, \qquad \frac{\partial (\lambda y_{p-1})}{\partial\lambda}\Big|_{c = 0} = u^{q^{p-1}}.
\]
Write $u^N = u^{p\lfloor N/p\rfloor}u^{N \bmod p}$. The exponents are $q^{p-1} - q^{l-1} \equiv 1 - q^{l-1}$ for $1 \leq l \leq p-1$, and $q^{p-1} \equiv 1$. The column for $l = 1$ lies in $\kappa^p$ and vanishes in $W$. The residues $1 - q^{m}$ for $1 \leq m \leq p-2$ are the elements of $\Fp \smallsetminus \{0, 1\}$, and together with $1$ they exhaust $\Fpx$. Hence, the remaining $p - 1$ columns are non-zero multiples of distinct basis vectors, and the differential of $E$ at $(0, 1)$ is surjective.

Since $\kappa^p$ is a complete valued field, the inverse function theorem in the form of the submersion theorem \cite[Part~II, Ch.~III, \S\S9--10]{Serre1992} shows that $E$ maps every neighborhood of $(0, 1)$ onto a neighborhood of $E(0, 1)$. This is the class of $u^{q^{p-1}} = u^{p\cdot(q^{p-1}-1)/p}\,u$, hence $[E(0,1)] = [u]$. For $(c, \lambda)$ close to $(0, 1)$, each $y_l$ is close to $u^{q^l} \notin \kappa^p$, hence it is not in $\kappa^p$, and $\lambda \neq 0$. Hence, $[u] \sim_{\PP} [y_1] \sim_{\PP} \dots \sim_{\PP} [y_{p-1}] = [\lambda y_{p-1}]$. Since $W \smallsetminus 0 \to \PP(W)$ is open, $C_0$ contains a neighborhood of $[u]$.

Step 3. Let $A$ be the group of continuous $k$-automorphisms of $k[[u]]$. An element $\phi \in A$ is determined by $\phi(u) = a_1u + a_2u^2 + \cdots$ with $a_1 \in k^\times$, and every such series occurs. Each $\phi$ extends to an automorphism of $\kappa$ that maps $\kappa^p$ onto itself and $(z + c)^j$ to $(\phi z + \phi c)^j$. Hence, $\phi$ acts on $\PP(W)$ and permutes the classes of $\sim_{\PP}$, and $\phi(C_0)$ is the class of $[\phi(u)]$. Thus,
\[
  H := \{\phi \in A : [\phi(u)] \in C_0\} = \{\phi \in A : \phi(C_0) = C_0\}
\]
is a subgroup of $A$. If $\phi(u) \equiv u \pmod{u^{N+1}}$ with $N$ large, then the class of $\phi(u) - u$ in $W$ is small. Hence, $[\phi(u)]$ lies in the neighborhood of $[u]$ found in Step~2, and $H$ contains $A_N := \{\phi : \phi(u) \equiv u \bmod u^{N+1}\}$ for some $N$. Also, $u \mapsto au$ lies in $H$ for $a \in k^\times$.

Step 4. Let $\mathcal{N} := \{\phi : \phi(u) \equiv u \bmod u^2\}$, the Nottingham group of $k$. For $\phi \in \mathcal{N}$ with $\phi(u) \equiv u + au^{i+1} \pmod{u^{i+2}}$, we say that $\phi$ has \emph{depth} $\geq i$ with \emph{coefficient} $a$. Let $\Lambda_i \subseteq k$ be the set of coefficients at depth $i$ of elements of $H \cap \mathcal{N}$ of depth $\geq i$. Composition adds coefficients at a fixed depth, hence $\Lambda_i$ is an additive subgroup. Write $f \circ g$ for the substitution of $g$ into $f$. If $f$ and $g$ have depths $\geq i$ and $\geq j$ with coefficients $a$ and $b$, then
\[
  f \circ g - g \circ f \equiv (i - j)ab\,u^{i+j+1} \pmod{u^{i+j+2}},
\]
by expanding $f(g(u)) = g + ag^{i+1} + \cdots$ and $g(f(u)) = f + bf^{j+1} + \cdots$. Writing $f \circ g = h \circ (g \circ f)$, the element $h = f\circ g\circ f^{-1}\circ g^{-1}$ therefore has depth $\geq i + j$ with coefficient $(i - j)ab$. Since $H$ is a group, $h \in H$ when $f, g \in H$.

For $\beta \in k^\times$, set $\gamma := 1/(2\beta) \in k \subset \kappa^p$. Then $u + \beta u^2 = \beta(u + \gamma)^2 - \beta\gamma^2$, hence $[u + \beta u^2] = [(u + \gamma)^2] \sim_{\PP} [u]$. This uses $2 \leq p - 1$. Hence, $u \mapsto u + \beta u^2$ lies in $H$, and $\Lambda_1 = k$. For $c \in k$, we have $(u + cu^2) \circ (u - cu^2) = u - 2c^2u^3 + c^3u^4$. Every element of the finite field $k$ is a sum of two squares, and $2$ is invertible. Hence, $\Lambda_2 = k$.

Let $i \geq 3$. If $i \not\equiv 2 \pmod p$, commutators of depth-$1$ elements with a depth-$(i-1)$ element of non-zero coefficient give $\Lambda_i \supseteq (2 - i)\,k\,\Lambda_{i-1} = k$. If $i \equiv 2 \pmod p$, then $i \geq p + 2$, and commutators of depth-$2$ elements with a depth-$(i-2)$ element give $\Lambda_i \supseteq (4 - i)\,k\,\Lambda_{i-2} = 2k = k$. By induction, $\Lambda_i = k$ for all $i \geq 1$.

Step 5. Let $\phi \in \mathcal{N}$. Choose $\eta_1 \in H \cap \mathcal{N}$ with the same depth-$1$ coefficient as $\phi$. Then $\eta_1^{-1} \circ \phi$ has depth $\geq 2$. Repeating this $N$ times gives $\eta \in H$ with $\eta^{-1} \circ \phi \in A_N \subseteq H$. Hence, $\mathcal{N} \subseteq H$. Since $A$ is generated by $\mathcal{N}$ and the maps $u \mapsto au$, we get $H = A$.

Step 6. Every uniformizer $u_1$ of $\kappa$ lies in $u\,k[[u]] \smallsetminus u^2k[[u]]$, hence $u_1 = \phi(u)$ for some $\phi \in A = H$. Hence, $[u_1] \in C_0$. By Step~1, $C_0 = \PP(W)$.
\end{proof}

\subsection{Kummer coordinates and norms}\label{ssec:chain-kummer}

In Lemmas~\ref{lem:leading}--\ref{lem:lower2}, we assume $\zeta := \zeta_p \in L$, and Lemma~\ref{lem:descent} removes this assumption. Then $(p-1) \mid e$, $e'$ is an integer, and $p \mid e'$. We identify $L^\times/L^{\times p}$ with $\Hone{L}$ by $a \mapsto \kum(a)$. For $i \geq 1$, set $U^i := 1 + \pi^i\OL$. By \cite[Prop.~4.1(6)]{Kato1989} with $q = 1$, for $1 \leq i \leq e'$,
\begin{equation}\label{eq:chain-kum}
  \kum(a) \in \fil_{e'-i}\Hone{L} \iff a \in U^iL^{\times p}.
\end{equation}
For $a \notin L^{\times p}$, we call $e' - \sw(\kum a)$ the \emph{Kummer level} of $a$. Thus, it is $0$ if and only if $a \notin U^1L^{\times p}$. Let $\bar c \in \kappa^{\times p}$ be the constant of Lemma~\ref{lem:symbol-calculus}(d).

\begin{lemma}\label{lem:chain-K}
Assume $\zeta := \zeta_p \in L$. Let $y = \pi^\mu w$ with $\mu \in \Z$ and $w \in \OL^\times$, let $x, T \in \OL$, let $1 \leq i < e'$, let $n := e' - i$, and let $1 \leq l < n$. Then
\begin{equation*}\label{eq:chain-K}\tag{K}
\begin{aligned}
  \theta_{(1+\pi^ix,\, y)_\zeta,\, n} &= \bar c\,(\mu\,d\bar x - i\,\bar x\dlog\bar w) && \text{if } p \nmid i,\\
  \theta_{(1+\pi^ix,\, y)_\zeta,\, n} &= \mu\,\bar c\,d\bar x && \text{if } p \mid i,\\
  \theta_{(1+\pi^ix,\, 1 + \pi^lT)_\zeta,\, n - l} &= -\bar c\,(i\,\bar x\,d\bar T - l\,\bar T\,d\bar x).
\end{aligned}
\end{equation*}
Let $a = \pi^\sigma r$ with $\sigma \in \Z$ and $r \in \OL^\times$, and let $1 \leq l < e'$. Then
\begin{equation*}\label{eq:chain-K0}\tag{K$_0$}
  \theta_{(a,\, y)_\zeta,\, e'} = \bar c\,\dlog(\bar r^{\mu}\bar w^{-\sigma}), \qquad \theta_{(r,\, 1+\pi^lT)_\zeta,\, e'-l} = l\,\bar c\,\bar T\dlog\bar r.
\end{equation*}
Finally, $(b, U^i)_\zeta \subseteq \fil_{e'-i}\Br(L)$ for every $b \in L^\times$ and every $1 \leq i < e'$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:symbol-calculus}(d)(ii), (iii), the character $\kum(1 + \pi^ix)$ lies in $\fil_n\Hone{L}$, with Kato pair $(-\bar c\,d\bar x,\ n\bar c\bar x)$ at level $n$ if $p \nmid i$, and $(-\bar c\,d\bar x, 0)$ if $p \mid i$. Since $p \mid e'$, we have $n \equiv -i \pmod p$. Hence, Lemma~\ref{lem:symbol-calculus}(c) gives the first two lines of~\eqref{eq:chain-K}, and Lemma~\ref{lem:symbol-calculus}(b) gives the third. If $p \mid i$, the third line holds because $i\,\bar x\,d\bar T = 0$.

By Lemma~\ref{lem:symbol-calculus}(d)(i), the characters $\kum(r)$ and $\kum(a) = \sigma\kum(\pi) + \kum(r)$ have Kato pairs $(-\bar c\dlog\bar r, 0)$ and $(-\bar c\dlog\bar r,\ -\sigma\bar c)$ at level $e'$. Hence, Lemma~\ref{lem:symbol-calculus}(c) and (b) give~\eqref{eq:chain-K0}.

Finally, let $b \in L^\times$ and $z \in \OL$. By Lemma~\ref{lem:symbol-calculus}(d)(ii), (iii) and (c), the class $(1 + \pi^iz, b)_\zeta$ lies in $\fil_{e'-i}$. Since $(a_1, a_2)_\zeta$ is the cup product $\delta a_1 \cup \delta a_2$ under $\mu_p \cong \Z/p$, we have $(b, 1 + \pi^iz)_\zeta = -(1 + \pi^iz, b)_\zeta$.
\end{proof}

We use repeatedly that $(a, b)_\zeta$ is bilinear and that, for $\beta \in \fil_n\Br(L)$, $\beta \in \fil_{n-1}$ if and only if $\theta_{\beta, n} = 0$ (Theorem~\ref{thm:kato-rsw}(b)).

\begin{proposition}\label{prop:kummer-norms}
Assume $\zeta_p \in L$.
\begin{enumerate}
  \item Let $b = 1 + \pi^{i_0}x$ with $x \in \OL^\times$, $1 \leq i_0 < e'$, and $p \nmid i_0$. Set $n := e' - i_0$ and $L_b := L(b^{1/p})$, and let $a' \in \Z$ with $a'i_0 \equiv 1 \pmod p$. Then $L_b/L$ is totally ramified. For $1 \leq r < n$ and $z \in \OL$, the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item $\bar z \in \bar x^{a'r}\kappa^p$,
    \item $(b, 1 + \pi^rz)_\zeta \in \fil_{n - r - 1}\Br(L)$,
    \item there is $\nu \in N_{L_b/L}(L_b^\times)$ with $\nu \equiv 1 + \pi^rz \pmod{U^{r+1}L^{\times p}}$.
  \end{enumerate}
  \item Let $x \in \OL^\times$ with $\bar x \notin \kappa^p$, let $s_0 \geq 0$ with $ps_0 < e'$, and let $b = x$ if $s_0 = 0$ and $b = 1 + \pi^{ps_0}x$ if $s_0 \geq 1$. Set $n := e' - ps_0$ and $L_b := L(b^{1/p})$. Then $L_b/L$ is fierce, and every element of $\kappa^\times$ is the residue of the norm of a unit of $L_b$. For $1 \leq t < n/p$ and $z \in \OL$, there is $\nu \in N_{L_b/L}(L_b^\times)$ with $\nu \equiv 1 + \pi^{pt}z \pmod{U^{pt+1}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $\eta$ close to $0$ in $L_b$, the leading term of $N(1 + \eta) - 1$ is the norm of $\eta$, because the other elementary symmetric functions are traces, and traces have large valuation. The norm of a power of a uniformizer, or of a unit, is then explicit.

Let $G = \Gal(L_b/L)$, of order $p$. For $\eta \in L_b$, we have $N(1 + \eta) = \sum_{j=0}^p e_j(\eta)$, where $e_j$ is the $j$-th elementary symmetric function of the conjugates of $\eta$. For $0 < j < p$, $G$ acts freely on the $j$-element subsets of $G$, since $p$ is prime. Hence, $e_j(\eta)$ is a sum of traces $\Tr_{L_b/L}\bigl(\prod_{\sigma \in S}\sigma\eta\bigr)$, one for each $G$-orbit of $j$-subsets $S$.

(a) Let $\beta^p = b$ and $\gamma := \beta - 1$. Normalize the valuation $v'$ of $L_b$ by $v'(\pi) = p$. From $\gamma^p + \sum_{j=1}^{p-1}\binom pj\gamma^j = \pi^{i_0}x$, we get $v'(\gamma) = i_0$. Indeed, if $v'(\gamma) \geq e'$, the left side would have valuation $\geq pe' > pi_0$, and if $v'(\gamma) < e'$, the term $\gamma^p$ dominates, since $v'(\binom pj) = pe$. As $p \nmid i_0$, $L_b/L$ is totally ramified, and $\pi_b := \gamma^{a'}\pi^{(1 - a'i_0)/p}$ is a uniformizer of $L_b$.

For a generator $\sigma$ of $G$, we have $\sigma\beta = \zeta^{j}\beta$ with $p \nmid j$, hence $v'(\sigma\gamma - \gamma) = v'(\zeta - 1) = e'$ and $v'(\sigma\gamma/\gamma - 1) = n$. Since $p \nmid a'$, also $v'(\sigma\pi_b/\pi_b - 1) = n$. Hence, the ramification break of $L_b/L$ is $n$, the different has valuation $D = (p-1)(n+1)$, and $\Tr(\pi_b^M\mathcal{O}_{L_b}) = \pi^{\lfloor (M + D)/p\rfloor}\OL$ for $M \geq 0$ \cite[Ch.~V, \S3, Lemmas~3 and~4]{Serre1979}. Finally, $N(\gamma) = \prod_{j}(\zeta^j\beta - 1) = b - 1 = \pi^{i_0}x$, since $p$ is odd. Hence, $N(\pi_b) = \pi x^{a'}$.

(iii)$\Rightarrow$(ii). We have $(b, \nu)_\zeta = 0$. Since $\nu^{-1}(1 + \pi^rz) \in U^{r+1}L^{\times p}$, we get $(b, 1 + \pi^rz)_\zeta \in (b, U^{r+1})_\zeta \subseteq \fil_{n-r-1}$, by Lemma~\ref{lem:symbol-calculus}(b), (e), and, for the symbols $(b, 1 + \pi^nT)_\zeta$ when $r + 1 = n$, by Theorem~\ref{thm:kato-rsw}(c).

(ii)$\Leftrightarrow$(i). By~\eqref{eq:chain-K}, the datum of $(b, 1 + \pi^rz)_\zeta$ at level $n - r$ is
\[
  -\bar c(i_0\bar x\,d\bar z - r\bar z\,d\bar x) = -\bar c\,i_0\,\bar x^{1+a'r}\,d(\bar z\bar x^{-a'r}),
\]
because $r \equiv a'ri_0 \pmod p$. It vanishes if and only if $\bar z\bar x^{-a'r} \in \kappa^p$.

(i)$\Rightarrow$(iii). Write $\bar z = \bar x^{a'r}\bar h^p$, and lift $\bar h$ to $h \in \OL$. Let $\eta := \pi_b^rh$. For $0 < j < p$, each product of $j$ conjugates of $\eta$ has valuation $\geq jr \geq r$, hence $e_j(\eta) \in \pi^{\lfloor (r + D)/p\rfloor}\OL$. Since $r + D - p(r+1) = (p-1)(n - r) - 1 \geq 0$, we get $e_j(\eta) \in \pi^{r+1}\OL$. Hence, $N(1 + \eta) \equiv 1 + N(\eta) = 1 + \pi^rx^{a'r}h^p \pmod{U^{r+1}}$, using $N(\pi_b) = \pi x^{a'}$ and $N(h) = h^p$. Since $x^{a'r}h^p \equiv z \pmod \pi$, $\nu := N(1 + \eta)$ works.

(b) Let $\beta^p = b$, and set $\xi := \beta$ if $s_0 = 0$ and $\xi := (\beta - 1)/\pi^{s_0}$ if $s_0 \geq 1$. Then $\xi$ is a root of
\[
  f(X) = X^p - x \quad (s_0 = 0), \qquad f(X) = X^p + \sum_{j=1}^{p-1}\binom pj\pi^{(j-p)s_0}X^j - x \quad (s_0 \geq 1).
\]
The coefficients $\binom pj\pi^{(j-p)s_0}$ have valuation $e - (p - j)s_0 \geq e - (p-1)s_0 > 0$, since $ps_0 < e'$. Hence, $f \in \OL[X]$ and $\bar f = X^p - \bar x$, which is irreducible over $\kappa$. Therefore, $f$ is irreducible, $L_b = L(\xi)$ has ramification index $1$ and residue field $\kappa(\bar x^{1/p})$, hence $L_b/L$ is fierce, and $\mathcal{O}_{L_b} = \OL[\xi]$. The residue of $N(z)$ is $\bar z^p$ for $z \in \mathcal{O}_{L_b}$, and $\kappa(\bar x^{1/p})^p = \kappa^p(\bar x) = \kappa$. This proves the claim on unit norms.

Next, $v_{L_b}(f'(\xi)) = e - (p-1)s_0 =: D$, because the term $p\pi^{(1-p)s_0}$ dominates (and $f'(\xi) = p\xi^{p-1}$ if $s_0 = 0$). We have $D = (p-1)n/p$. By Euler's lemma \cite[Ch.~III, \S6, Lemma~2]{Serre1979}, $\Tr(f'(\xi)^{-1}\mathcal{O}_{L_b}) \subseteq \OL$. Since $L_b/L$ has ramification index $1$, $\pi^D\mathcal{O}_{L_b} = f'(\xi)\mathcal{O}_{L_b}$, and hence $\Tr(\mathcal{O}_{L_b}) \subseteq \pi^D\OL$. Let $1 \leq t < n/p$, choose $z' \in \mathcal{O}_{L_b}$ with $\bar z'^p = \bar z$, and set $\eta := \pi^tz'$. Then $e_j(\eta) \in \pi^{jt + D}\OL \subseteq \pi^{t + D}\OL$ for $0 < j < p$, and $t + D > pt$ because $t < n/p$. Hence, $N(1 + \eta) \equiv 1 + \pi^{pt}N(z') \equiv 1 + \pi^{pt}z \pmod{U^{pt+1}}$.
\end{proof}

\subsection{The leading level}\label{ssec:chain-leading}

\begin{lemma}\label{lem:leading}
Assume $\zeta_p \in L$. Let $\alpha \in \Br(L)[p]$ with $n := \sw(\alpha) \geq 1$ and $p \nmid n$. Let $\chi, \psi \in \Spl(\alpha, L)$ with $\sw(\chi) = \sw(\psi) = n$. Then there are $\chi' \in \Spl(\alpha, L)$ with $\chi \sim \chi'$ and $m \in \Fpx$ with $\chi' - m\psi \in \fil_{n-1}\Hone{L}$.
\end{lemma}

\begin{proof}
The leading datum of a splitting character determines an $\Fp$-line $\langle G\rangle$ in $\kappa^\times/\kappa^{\times p}$. Changes of slot followed by changes of character move this line exactly along the edges $\langle Y\rangle \to \langle Y + z\rangle$, $z \in \kappa^p$. Theorem~\ref{thm:nottingham} says that these edges connect all lines.

Set $\theta := \theta_{\alpha, n} \neq 0$. For $\varphi \in \fil_n\Hone{L}$, we have $\omega_\varphi = -df_\varphi/n$ (Theorem~\ref{thm:kato-rsw}(a)), and $\varphi \mapsto f_\varphi$ induces an isomorphism $\gr_n\Hone{L} \cong \kappa$ (Theorem~\ref{thm:kato-fil}(c)). Let $n' \in \Z$ with $nn' \equiv 1 \pmod p$.

We first describe the slots. Let $\chi \in \Spl(\alpha, L)$ with $\sw(\chi) = n$, and set $f := f_\chi \in \kappa^\times$. Write $\chi = \kum(a)$. By~\eqref{eq:chain-kum}, $a \in U^{e'-n}L^{\times p}$, and $p \nmid e' - n$. By Proposition~\ref{prop:kummer-norms}(a), $L(\chi)/L$ is totally ramified, hence $N_\chi$ contains an element of valuation $1$. Hence, $\chi$ has slots $y$ with $v_L(y)$ in every class modulo $p$. Let $y = \pi^\mu w$ be a slot. By Lemma~\ref{lem:symbol-calculus}(c), $\alpha = (\chi, y)$ gives
\begin{equation*}\label{eq:chain-lead}\tag{L}
  f\dlog\bar w + \tfrac{\mu}{n}\,df = \theta.
\end{equation*}
Taking $\mu \equiv 0$, we obtain $G_\chi \in \kappa^\times$, well defined modulo $\kappa^{\times p}$, with $f\dlog G_\chi = \theta$. Then $G_\chi \notin \kappa^p$, since $\theta \neq 0$. For a slot of shape $(\mu, \bar w)$, \eqref{eq:chain-lead} gives $\dlog\bar w = \dlog G_\chi - \tfrac\mu n\dlog f$. Thus, $\bar w \equiv G_\chi f^{-n'\mu}$ modulo $\kappa^{\times p}$. Let $\Lambda(\chi) := \langle G_\chi\rangle$ be the $\Fp$-line spanned by $G_\chi$ in $\kappa^\times/\kappa^{\times p}$. Replacing $\chi$ by $m\chi$ replaces $f$ by $mf$ and $G_\chi$ by $G_\chi^{m'}$, where $mm' \equiv 1$. Hence, $\Lambda(m\chi) = \Lambda(\chi)$.

If $\Lambda(\chi) = \Lambda(\psi)$, write $G_\psi \equiv G_\chi^m$ with $m \in \Fpx$. Then $f_\chi\dlog G_\chi = \theta = mf_\psi\dlog G_\chi$, hence $f_\chi = mf_\psi$ and $\chi - m\psi \in \fil_{n-1}$. We refer to this as the case of equal lines.

Next, we describe the moves. Let $\chi$ be as above, $G := G_\chi$, and $f := f_\chi$. Let $q \in \{1, \dots, p-1\}$ and $z \in \kappa^p$. We show that there is $\chi_1 \in \Spl(\alpha, L)$ linked to $\chi$ with $\sw(\chi_1) = n$ and $\Lambda(\chi_1) = \langle G^{-q} + z\rangle$. If $z = 0$, take $\chi_1 = \chi$. Otherwise, choose $\mu \in \Z$ with $\mu \equiv -n/q \pmod p$, and a slot $y = \pi^\mu w$ of $\chi$. Then $y$ is non-degenerate. For $\varphi \in \fil_n\Hone{L}$ with $f_\varphi = g$, Lemma~\ref{lem:symbol-calculus}(c) gives $\theta_{(\varphi, y), n} = g\dlog\bar w + \tfrac\mu n dg$. Since $n/\mu \equiv -q \pmod p$, this equals $\tfrac{\mu}{n}\bar w^{q}d(g\bar w^{-q})$. Hence, $(\varphi, y) \in \fil_{n-1}$ if and only if $g \in \bar w^{q}\kappa^p$.

Now $\bar w^q \equiv G^qf^{-n'q\mu} \equiv G^qf$, because $n'q\mu \equiv -1$. Set $g := fG^qz$, and choose $\varphi$ with $f_\varphi = g$ (Theorem~\ref{thm:kato-fil}(c)). Since $p \nmid n$ and $n \leq e'$, we have $n < e'$. By Lemma~\ref{lem:annihilators}(b), there is $\varphi_1 \in \Ann(y)$ with $f_{\varphi_1} = g$. Set $\chi_1 := \chi + \varphi_1$. Then $(\chi_1, y) = (\chi, y) = \alpha$, hence $\chi_1 \in \Spl(\alpha, L)$ is linked to $\chi$, and $f_{\chi_1} = f(1 + G^qz)$. This is non-zero, since $G^q \notin \kappa^p$. Hence, $\sw(\chi_1) = n$. Let $G_1 := G_{\chi_1}$. From $f_{\chi_1}\dlog G_1 = \theta = f\dlog G$,
\[
  q\dlog G_1 = \frac{q\dlog G}{1 + G^qz} = \dlog\frac{G^q}{1 + G^qz},
\]
where the last equality uses $dz = 0$. Since $\dlog$ is injective on $\kappa^\times/\kappa^{\times p}$, $G_1^q \equiv G^q/(1 + G^qz)$. Hence, $\Lambda(\chi_1) = \langle (1 + G^qz)/G^q\rangle = \langle G^{-q} + z\rangle$.

These moves give edges. Let $Y \in \kappa^\times$ with $\langle Y\rangle = \Lambda(\chi)$ and $Y \notin \kappa^p$, and let $z \in \kappa^p$. Then $\chi$ is linked to some $\chi_1$ as above with $\Lambda(\chi_1) = \langle Y + z\rangle$. Indeed, $Y \equiv G^{j}$ modulo $\kappa^{\times p}$ for some $j \in \Fpx$. Let $q \in \{1, \dots, p-1\}$ with $q \equiv -j$, and write $Y = G^{-q}\epsilon^p$ with $\epsilon \in \kappa^\times$. The move with $(q, \epsilon^{-p}z)$ gives $\Lambda(\chi_1) = \langle G^{-q} + \epsilon^{-p}z\rangle = \langle\epsilon^{-p}(Y + z)\rangle = \langle Y + z\rangle$.

Finally, we join the lines by paths. For $z \in \kappa \smallsetminus \kappa^p$, let $\Phi[z]$ be the set of lines $\langle z'\rangle$ with $z' \in \kappa \smallsetminus \kappa^p$ and $[z'] = [z]$ in $\PP(\kappa/\kappa^p)$. Every line in $\Phi[z]$ has the form $\langle z + c\rangle$ with $c \in \kappa^p$, since $z' = \lambda z + c'$ with $\lambda \in \kappa^{\times p}$ and $c' \in \kappa^p$ gives $\langle z'\rangle = \langle z + c'/\lambda\rangle$. Hence, any two lines in $\Phi[z]$ are joined by one edge. If $[w] = [(z + c)^j]$ with $c \in \kappa^p$ and $1 \leq j \leq p-1$, then $\langle z + c\rangle = \langle (z + c)^j\rangle$ lies in $\Phi[z] \cap \Phi[w]$.

Now let $\chi$ and $\psi$ be as in the statement. By Theorem~\ref{thm:nottingham}, there is a sequence $[G_\chi] = [z_0], [z_1], \dots, [z_r] = [G_\psi]$ in which consecutive terms are related by a generating relation of $\sim_{\PP}$, in one direction or the other. Hence, $\Phi[z_{l-1}] \cap \Phi[z_l] \neq \emptyset$ for each $l$. Since $\Lambda(\chi) \in \Phi[G_\chi]$ and $\Lambda(\psi) \in \Phi[G_\psi]$, there is a finite sequence of edges from $\Lambda(\chi)$ to $\Lambda(\psi)$. Applying the edges successively, we obtain a chain $\chi = \chi_0, \chi_1, \dots, \chi_t$ of linked characters in $\Spl(\alpha, L)$ of Swan conductor $n$ with $\Lambda(\chi_t) = \Lambda(\psi)$. By the case of equal lines, $\chi_t - m\psi \in \fil_{n-1}$ for some $m \in \Fpx$. Set $\chi' := \chi_t$.
\end{proof}

\subsection{Lower levels}\label{ssec:chain-lower}

When $\zeta_p \in L$ and $\sw(\chi) = e'$, we say that $\chi$ is of \emph{unit type} if $\chi = \kum(r)$ with $r \in \OL^\times$. If $1 \leq \sw(\chi) < e'$, then $\chi = \kum(a)$ with $a \in U^1$ by~\eqref{eq:chain-kum}, and we also say that $\chi$ is of unit type.

\begin{lemma}\label{lem:lower}
Assume $\zeta_p \in L$. Let $\alpha \in \Br(L)[p]$ with $n := \sw(\alpha) \geq 1$.
\begin{enumerate}
  \item Every $\chi \in \Spl(\alpha, L)$ satisfies $\sw(\chi) \geq n$, and $\chi \sim \chi'$ for some $\chi' \in \Spl(\alpha, L)$ with $\sw(\chi') = n$.
  \item Assume $p \nmid n$. Let $\chi, \psi \in \Spl(\alpha, L)$ with $\sw(\chi) = \sw(\psi) = n$ and $1 \leq \ell := \sw(\chi - \psi) < n$. Then there is $\psi' \in \Spl(\alpha, L)$ with $\psi' \approx \psi$ and $\sw(\chi - \psi') < \ell$. Moreover, $\psi'$ is obtained from $\psi$ by finitely many changes of slot and changes of character (Definition~\ref{def:linked}(d)).
\end{enumerate}
\end{lemma}

\begin{proof}
In (a), the leading term of $\chi$ above the level of $\alpha$ is killed by a change of character from Lemma~\ref{lem:annihilators}, after a change of slot has made the slot non-degenerate. In (b), the changes of character from the slots of $\psi$ reach a hyperplane of leading terms at level $\ell$, and a dimension count shows that every leading term of $\chi - \psi$ lies in it.

Set $i_0 := e' - n$. Since $\alpha \neq 0$, every $\chi \in \Spl(\alpha, L)$ is non-zero and has a slot $y$. Hence, $\alpha = (\chi, y) \in \fil_{\sw(\chi)}$ by Lemma~\ref{lem:symbol-calculus}(c), or by Theorem~\ref{thm:kato-fil}(b) if $\chi$ is unramified, and $\sw(\chi) \geq n$.

(a) Let $\chi = \kum(a)$ with $\sw(\chi) > n$, and let $i < i_0$ be the Kummer level of $a$. It suffices to find $\chi' \in \Spl(\alpha, L)$, linked to $\chi$, with $\sw(\chi') < \sw(\chi)$. Iterating then reaches Swan conductor $n$. Let $y = \pi^\mu w$ be a slot of $\chi$. Since $\alpha \in \fil_{e' - i - 1}$, the datum of $(a, y)_\zeta$ at level $e' - i$ vanishes.

Suppose first that $i \geq 1$ and $p \nmid i$. Write $a = 1 + \pi^ix$ with $x \in \OL^\times$. If $\mu \equiv 0$, replace $y$ by $y\nu$, where $\nu \in N_\chi$ has valuation $1$ (Proposition~\ref{prop:kummer-norms}(a)). Then $y$ is non-degenerate.

Suppose next that $i \geq 1$ and $p \mid i$. Write $a = 1 + \pi^ix$ with $\bar x \notin \kappa^p$. By~\eqref{eq:chain-K}, the datum is $\mu\bar c\,d\bar x$, hence $\mu \equiv 0$. By Proposition~\ref{prop:kummer-norms}(b), there is $\nu \in N_\chi$ that is a unit with any prescribed residue. Replacing $y$ by $y\nu$, we may assume that $\bar w \notin \kappa^p$. Then $y$ is non-degenerate.

In both cases, $(\chi, y) \in \fil_{e'-i-1}$, and Lemma~\ref{lem:annihilators}(b) gives $\varphi_1 \in \Ann(y)$ with $\chi - \varphi_1 \in \fil_{e'-i-1}$. Then $\chi' := \chi - \varphi_1$ satisfies $(\chi', y) = \alpha$, hence it is linked to $\chi$, and $\sw(\chi') < \sw(\chi)$.

Suppose finally that $i = 0$. Then $i_0 \geq 1$. Write $a = \pi^\sigma r$ with $r \in \OL^\times$. By~\eqref{eq:chain-K0}, $\bar r^\mu \equiv \bar w^\sigma$ modulo $\kappa^{\times p}$. If $\sigma \not\equiv 0$, then $L(\chi)/L$ is totally ramified, and $N_\chi \ni N(a^{1/p}) = a$ has valuation $\sigma$. Hence, we may choose the slot $y$ with $\mu \not\equiv 0$. Let $t \in \Z$ with $t\mu \equiv \sigma \pmod p$. Then $ay^{-t}$ has valuation divisible by $p$, and its residue class $\bar r\bar w^{-t}$ satisfies $(\bar r\bar w^{-t})^\mu \in \kappa^{\times p}$, hence it lies in $\kappa^{\times p}$. Hence, $ay^{-t} \in U^1L^{\times p}$. Since $(y, y)_\zeta = (y, -1)_\zeta = 0$, we have $\kum(y^{-t}) \in \Ann(y)$, and $\chi' := \kum(ay^{-t})$ is linked to $\chi$ with $\sw(\chi') < e'$.

If $\sigma \equiv 0$, we may take $a = r$, and then $\bar r \notin \kappa^p$. Hence, $\bar r^\mu \in \kappa^{\times p}$ forces $\mu \equiv 0$. By Proposition~\ref{prop:kummer-norms}(b), we may change the slot so that $y = w$ with $\bar w \notin \kappa^p$. By Proposition~\ref{prop:kummer-norms}(b) applied to $w$, there is $\nu \in N_{L(w^{1/p})/L}(L(w^{1/p})^\times)$ with $\bar\nu = \bar r^{-1}$. Then $(\nu, w)_\zeta = 0$, hence $\kum(\nu) \in \Ann(y)$, and $\chi' := \kum(r\nu)$ is linked to $\chi$. Since $\overline{r\nu} = 1$, we get $\sw(\chi') < e'$.

(b) Let $j := e' - \ell$, hence $i_0 < j < e'$. Write $\psi = \kum(b)$ with $b = 1 + \pi^{i_0}x$, $x \in \OL^\times$, and $g := \bar x$. Write $\chi = \kum(a)$ with $a = b\delta$ and $\delta = 1 + \pi^j\gamma_0$, $\gamma_0 \in \OL$. Set $\theta := \theta_{\alpha, n}$.

We first determine the slot shapes. By Proposition~\ref{prop:kummer-norms}(a), $\psi$ and $\chi$ have slots of every valuation modulo $p$. If $y = \pi^\mu w$ is a slot of $\psi$ or of $\chi$, then~\eqref{eq:chain-K} gives $\bar c(\mu\,dg - i_0g\dlog\bar w) = \theta$, since $a \equiv b \bmod U^{i_0+1}$. Taking $\mu \equiv 0$ defines $G \in \kappa^\times$, unique modulo $\kappa^{\times p}$, with $-i_0\bar cg\dlog G = \theta$. Then $G \notin \kappa^p$. For general $\mu$, we get $\dlog\bar w = \dlog G + \tfrac{\mu}{i_0}\dlog g$, hence $\bar w \equiv w_\mu := Gg^{\mu a'}$ modulo $\kappa^{\times p}$, where $a'i_0 \equiv 1 \pmod p$. This residue class is the same for $\chi$ and $\psi$, and for every character in $\Spl(\alpha, L)$ that agrees with $\psi$ modulo $U^{i_0+1}$.

Suppose that $p \mid j$. Let $y_0$ be a slot of $\psi$ of valuation divisible by $p$. Its residue $w_0 \equiv G$ is not in $\kappa^p$, hence $y_0$ is non-degenerate. By~\eqref{eq:chain-K}, $(\kum(\delta), y_0)$ has datum $0$ at level $\ell$. Lemma~\ref{lem:annihilators}(b) gives $\varphi_1 \in \Ann(y_0)$ with $\kum(\delta) - \varphi_1 \in \fil_{\ell-1}$. Then $\psi' := \psi + \varphi_1$ is linked to $\psi$, hence $\psi' \approx \psi$, and $\chi - \psi' = \kum(\delta) - \varphi_1 \in \fil_{\ell-1}$.

Suppose that $p \nmid j$. We first find the leading terms that changes of character can reach. For $\mu \in \Fpx$, let $s_\mu \in \{1, \dots, p-1\}$ with $s_\mu\mu \equiv j$. Let $V_j := \sum_{\mu \in \Fpx} w_\mu^{s_\mu}\kappa^p \subseteq \kappa$. Since $w_\mu^{s_\mu} \equiv G^{s_\mu}g^{ja'}$ modulo $\kappa^{\times p}$ and $s_\mu$ runs over $\{1, \dots, p-1\}$,
\[
  V_j = g^{ja'}\bigl(G\kappa^p + G^2\kappa^p + \dots + G^{p-1}\kappa^p\bigr),
\]
a $\kappa^p$-subspace of dimension $p - 1$, since $1, G, \dots, G^{p-1}$ is a basis of $\kappa$ over $\kappa^p$.

Let $h \in V_j$, and write $h = \sum_\mu h_\mu$ with $h_\mu \in w_\mu^{s_\mu}\kappa^p$. We claim that there is $\psi' = \kum(b')$ with $\psi \approx \psi'$ and $b' \equiv b(1 + \pi^j\tilde h) \bmod U^{j+1}L^{\times p}$, for any lift $\tilde h$ of $h$. Indeed, let $y_\mu$ be a slot of $\psi$ of valuation $\equiv \mu$. By~\eqref{eq:chain-K}, the datum of $(1 + \pi^j\tilde h_\mu, y_\mu)_\zeta$ at level $\ell$ is $\bar c\mu\,w_\mu^{s_\mu}d(h_\mu w_\mu^{-s_\mu}) = 0$. By Lemma~\ref{lem:annihilators}(b), there is $\varphi_\mu \in \Ann(y_\mu)$ with $\varphi_\mu \equiv \kum(1 + \pi^j\tilde h_\mu)$ modulo $\fil_{\ell-1}$. Then $\psi + \varphi_\mu$ is linked to $\psi$, agrees with $\psi$ modulo $U^{j}$, and hence has slots of every valuation with the residues $w_{\mu'}$. Applying this for each $\mu$ in turn, each time with a slot of the current character of valuation $\equiv\mu$, whose residue is $\equiv w_\mu$ because the current character agrees with $\psi$ modulo $U^j$, gives the claim. Each step is a change of character.

Next, we show that $\bar\gamma_0 \in V_j$. Fix $\mu \in \Fpx$, a slot $y = \pi^\mu w$ of $\psi$, and a slot $y'$ of $\chi$ of valuation $\equiv \mu$. Their residues agree modulo $\kappa^{\times p}$, hence after multiplying $y'$ by a $p$-th power we may write $y' = y\eta$ with $\eta \in U^1$. From $(a, y')_\zeta = \alpha = (b, y)_\zeta$ and $a = b\delta$,
\begin{equation*}\label{eq:chain-three}\tag{$\ddagger$}
  (b, \eta)_\zeta + (\delta, y)_\zeta + (\delta, \eta)_\zeta = 0.
\end{equation*}
Here $(\delta, y)_\zeta \in \fil_\ell$ and $(\delta, \eta)_\zeta \in \fil_{\ell-1}$, by Lemma~\ref{lem:symbol-calculus}(b), (c), (e) and Theorem~\ref{thm:kato-rsw}(c). Let $r_0 := j - i_0 = n - \ell$.

Suppose that $\eta \in U^r$ with $1 \leq r < r_0$, and write $\eta \equiv 1 + \pi^rz \bmod U^{r+1}$. By~\eqref{eq:chain-three}, $(b, \eta)_\zeta \in \fil_\ell \subseteq \fil_{n-r-1}$. Since $(b, U^{r+1})_\zeta \subseteq \fil_{n-r-1}$ (Lemma~\ref{lem:symbol-calculus}(b), (e), and Theorem~\ref{thm:kato-rsw}(c) if $r + 1 = n$), also $(b, 1 + \pi^rz)_\zeta \in \fil_{n-r-1}$. By Proposition~\ref{prop:kummer-norms}(a), applied to $b$ and then to $a$ (both have leading coefficient $g$), there is $\nu \in N_\chi$ with $\nu \equiv 1 + \pi^rz$ modulo $U^{r+1}L^{\times p}$. Replacing $y'$ by $y'\nu^{-1}$ and adjusting by a $p$-th power, we get $\eta \in U^{r+1}$. After finitely many steps, $\eta \in U^{r_0}$. Write $\eta \equiv 1 + \pi^{r_0}z$. Comparing the data at level $\ell$ in~\eqref{eq:chain-three}, using~\eqref{eq:chain-K}, gives
\[
  \bar c\,(\mu\,d\bar\gamma_0 - j\,\bar\gamma_0\dlog\bar w) = \bar c\,(i_0\,g\,d\bar z - r_0\,\bar z\,dg).
\]
Let $t \in \Z$ with $t \equiv r_0a' \pmod p$. The left side is $\bar c\mu\bar w^{s_\mu}d(\bar\gamma_0\bar w^{-s_\mu})$, and the right side is $\bar c\,i_0\,g^{1+t}d(\bar zg^{-t})$. Hence, $d(\bar\gamma_0\bar w^{-s_\mu}) \in \vartheta\,d\kappa$, where $\vartheta := g^{1+t}\bar w^{-s_\mu}$. Since $1 + t \equiv ja'$ and $\bar w^{-s_\mu} \equiv G^{-s_\mu}g^{-ja'}$, we get $\vartheta \equiv G^{-s_\mu}$ modulo $\kappa^{\times p}$, hence $\vartheta \notin \kappa^p$.

Let $A_\mu := \{z \in \kappa : d(z\bar w^{-s_\mu}) \in \vartheta\,d\kappa\}$, a $\kappa^p$-subspace containing $\bar\gamma_0$. The set $\{\lambda \in \kappa : \lambda\,d\kappa \subseteq d\kappa\}$ is a subring of $\kappa$ containing $\kappa^p$, hence a field, hence $\kappa^p$ or $\kappa$ because $[\kappa:\kappa^p] = p$. It is not $\kappa$, since $\kappa\,d\kappa = \Omega^1_\kappa \neq d\kappa$. Hence, $\vartheta\,d\kappa \neq d\kappa$. These are two hyperplanes in the $p$-dimensional $\kappa^p$-space $\Omega^1_\kappa$, hence $\vartheta\,d\kappa \cap d\kappa$ has dimension $p - 2$. Since $d \colon \kappa \to d\kappa$ has kernel $\kappa^p$, $\dim_{\kappa^p} A_\mu = p - 1$.

The argument above applies to any pair of characters in $\Spl(\alpha, L)$ that agree modulo $U^j$, in particular to $\psi'$ and $\psi$ from the claim above. Hence, $V_j \subseteq A_\mu$. Both have dimension $p - 1$, hence $V_j = A_\mu \ni \bar\gamma_0$. By the claim above with $h := \bar\gamma_0$, there is $\psi' \approx \psi$ with $a/b' \in U^{j+1}L^{\times p}$, that is, $\sw(\chi - \psi') < \ell$.
\end{proof}

\begin{lemma}\label{lem:lower2}
Assume $\zeta_p \in L$. Let $\alpha \in \Br(L)[p]$ with $n := \sw(\alpha) \geq 1$ and $p \mid n$.
\begin{enumerate}
  \item Let $\chi, \psi \in \Spl(\alpha, L)$ with $\sw(\chi) = \sw(\psi) = n$. Then there are $\chi', \psi' \in \Spl(\alpha, L)$ of unit type with $\chi \sim \chi'$, $\psi \sim \psi'$, and $\chi' - m\psi' \in \fil_{n-1}\Hone{L}$ for some $m \in \Fpx$.
  \item Let $\chi, \psi \in \Spl(\alpha, L)$ with $\sw(\chi) = \sw(\psi) = n$, with $\psi$ of unit type, and with $1 \leq \ell := \sw(\chi - \psi) < n$. Then $p \nmid \ell$, and there is $\psi' \in \Spl(\alpha, L)$ of unit type with $\psi' \approx \psi$ and $\sw(\chi - \psi') < \ell$. Moreover, $\psi'$ is obtained from $\psi$ by finitely many changes of slot and changes of character.
\end{enumerate}
\end{lemma}

\begin{proof}
At a fierce or top level, the leading datum of a splitting character is forced up to a scalar, hence no connectivity argument is needed. Below it, the slots of a fierce character have every residue, which gives every leading term at the levels prime to $p$. At the levels divisible by $p$, the fierce norms of Proposition~\ref{prop:kummer-norms}(b) show that no leading term can occur at all.

Set $i_0 := e' - n$, hence $p \mid i_0$, and $\theta := \theta_{\alpha, n} \neq 0$. A character $\kum(b)$ of unit type with $\sw = n$ can be written with $b = 1 + \pi^{i_0}x$ if $i_0 \geq 1$, and $b = x$ if $i_0 = 0$, where $x \in \OL^\times$ and $\bar x \notin \kappa^p$. Indeed, for $i_0 \geq 1$ the Kato pair $(-\bar c\,d\bar x, 0)$ is non-zero, and for $i_0 = 0$ this is the definition of Kummer level $0$.

(a) We first reduce to unit type. Let $\chi = \kum(a)$, $a = \pi^\sigma r$. If $\sigma \not\equiv 0$, then $i_0 = 0$, $L(\chi)/L$ is totally ramified, and $N_\chi \ni a$. Hence, $\chi$ has a slot $y$ with $v_L(y) = \mu \not\equiv 0$. With $t\mu \equiv \sigma$, the character $\chi' := \kum(ay^{-t})$ is linked to $\chi$ by the slot $y$, since $\kum(y^{-t}) \in \Ann(y)$, and it is of unit type. Moreover, $\sw(\chi') = n$, because every element of $\Spl(\alpha, L)$ has Swan conductor at least $n$ (proof of Lemma~\ref{lem:lower}) and at most $e' = n$. The same applies to $\psi$.

Now let $\chi = \kum(a)$ be of unit type, written as above with $x$, and let $y = \pi^\mu w$ be a slot. By~\eqref{eq:chain-K} (if $i_0 \geq 1$) or~\eqref{eq:chain-K0} (if $i_0 = 0$), $\theta = \mu\bar c\,d\bar x$, respectively $\theta = \mu\bar c\dlog\bar x$. Hence, $\mu \not\equiv 0$, and $d\bar x = \theta/(\mu\bar c)$, respectively $\dlog\bar x = \theta/(\mu\bar c)$. Let $\psi = \kum(b)$ be of unit type with slot valuation $\mu'$, and write $x_a$ and $x_b$ for the elements $x$ attached to $a$ and to $b$. The same computation gives $d\bar x_a = m\,d\bar x_b$, respectively $\dlog\bar x_a = m\dlog\bar x_b$, with $m := \mu'/\mu$. Hence, $\chi - m\psi \in \fil_{n-1}$. For $i_0 \geq 1$, this follows from Theorem~\ref{thm:kato-rsw}(a), and for $i_0 = 0$ from $a b^{-m} \in U^1L^{\times p}$. We call this computation the leading data.

(b) Write $\psi = \kum(b)$ with $b$ as above, and $\chi = \kum(a)$ with $a = b\delta$, $\delta = 1 + \pi^j\gamma_0$, and $j := e' - \ell$, hence $i_0 < j < e'$. By the leading data, all slots of $\psi$ have valuation congruent to one $\mu \not\equiv 0$. By Proposition~\ref{prop:kummer-norms}(b), applied with $s_0 = i_0/p$, $\psi$ has slots with every residue in $\kappa^\times$. The same holds for $\chi$, since $a \equiv b$ modulo $U^{i_0+1}$, hence $a$ has the same shape.

We show that $p \mid j$ does not occur. Suppose $p \mid j$. Choose slots $y = \pi^\mu w$ of $\psi$ and $y'$ of $\chi$ with the same valuation modulo $p$ and the same residue. Adjusting by a $p$-th power, $y' = y\eta$ with $\eta \in U^1$, and~\eqref{eq:chain-three} holds. Let $r_0 := j - i_0$, hence $p \mid r_0$.

Suppose that $\eta \in U^r$ with $1 \leq r < r_0$, and $\eta \equiv 1 + \pi^rz$. As in the proof of Lemma~\ref{lem:lower}(b), $(b, 1 + \pi^rz)_\zeta \in \fil_{n-r-1}$. If $p \nmid r$, its datum at level $n - r$ is $r\bar c\,\bar z\,d\bar x$ (if $i_0 \geq 1$) or $r\bar c\,\bar z\dlog\bar x$ (if $i_0 = 0$), by~\eqref{eq:chain-K} and~\eqref{eq:chain-K0}. Since $\bar x \notin \kappa^p$, this forces $\bar z = 0$, that is, $\eta \in U^{r+1}$. If $p \mid r$, then $r < n$, and Proposition~\ref{prop:kummer-norms}(b), applied to $a$ with $t = r/p < n/p$, gives $\nu \in N_\chi$ with $\nu \equiv 1 + \pi^rz \bmod U^{r+1}$. Replacing $y'$ by $y'\nu^{-1}$ gives $\eta \in U^{r+1}$. After finitely many steps, $\eta \in U^{r_0}$.

Since $\eta \in U^{r_0}$, the datum of $(b, \eta)_\zeta$ at level $n - r_0 = \ell$ vanishes by~\eqref{eq:chain-K} and~\eqref{eq:chain-K0}, because $p$ divides $i_0$ and $r_0$. Also, $(\delta, \eta)_\zeta \in \fil_{\ell-1}$. By~\eqref{eq:chain-three}, $(\delta, y)_\zeta \in \fil_{\ell-1}$. By~\eqref{eq:chain-K}, its datum is $\mu\bar c\,d\bar\gamma_0$, hence $\bar\gamma_0 \in \kappa^p$. Then $\kum(\delta)$ has Kato pair $0$ at level $\ell$, hence $\sw(\chi - \psi) < \ell$, a contradiction.

Thus, $p \nmid j$. If $\bar\gamma_0 = 0$, there is nothing to do. Otherwise, let $q \in \{1, \dots, p-1\}$ with $q\mu \equiv j$, and $q'$ with $qq' \equiv 1 \pmod p$. Choose a slot $y = \pi^{\mu''}w$ of $\psi$ with $\bar w = \bar\gamma_0^{q'}$. Then $\bar w^{q} \in \bar\gamma_0\kappa^{\times p}$. By~\eqref{eq:chain-K}, the datum of $(\delta, y)_\zeta$ at level $\ell$ is $\bar c\mu\bar w^{q}d(\bar\gamma_0\bar w^{-q}) = 0$. Since $\mu \not\equiv 0$, $y$ is non-degenerate. Lemma~\ref{lem:annihilators}(b) gives $\varphi_1 \in \Ann(y)$ with $\kum(\delta) - \varphi_1 \in \fil_{\ell-1}$. Then $\psi' := \psi + \varphi_1$ is linked to $\psi$, hence $\psi' \approx \psi$. Moreover, $\psi'$ is of unit type, and $\chi - \psi' \in \fil_{\ell-1}$.
\end{proof}

\subsection{Descent from \texorpdfstring{$L(\zeta_p)$}{L(zeta\_p)}}\label{ssec:chain-descent}

Let $L' := L(\zeta_p)$, $\Delta := \Gal(L'/L)$, and $m_0 := |\Delta|$. Let $d$ be the ramification index of $L'/L$, let $\kappa'$ be the residue field of $L'$, and write $\pi = \pi'^d w_\pi$ with $\pi'$ a uniformizer of $L'$ and $w_\pi \in \mathcal{O}_{L'}^\times$. We say that $\chi \in \Hone{L}$ with $\sw(\chi) \geq 1$ is of \emph{unit type} if $\chi_{L'}$ is.

\begin{lemma}\label{lem:descent-field}
The integer $m_0$ divides $p - 1$, and $p \nmid m_0d$. The extension $\kappa'/\kappa$ is separable, and $L'$ is a two-dimensional local field with $e'_{L'} = de'$. Every $\chi \in \Hone{L}$ with $1 \leq \sw(\chi) < e'$ is of unit type.
\end{lemma}

\begin{proof}
The cyclotomic character embeds $\Delta$ into $\Fpx$, hence $m_0 \mid p - 1$. The integers $d$ and $[\kappa':\kappa]$ divide $[L':L] = m_0$, hence they are prime to $p$, and $\kappa'/\kappa$ is separable. The field $L'$ is complete for a discrete valuation, and so is the finite extension $\kappa'$ of $\kappa = k((u))$, whose residue field $k'$ is finite \cite[Ch.~II, \S2, Prop.~3 and Cor.~1]{Serre1979}. Hence, $\kappa' \cong k'((u'))$ for a uniformizer $u'$ \cite[Ch.~II, \S4, Thm.~2]{Serre1979}, and $L'$ is a two-dimensional local field. Since $v_{L'}(p) = de$, we have $e'_{L'} = de'$. Thus, Lemma~\ref{lem:base-change} applies to $L'/L$. Let $\chi \in \Hone{L}$ with $1 \leq \sw(\chi) < e'$. By Lemma~\ref{lem:base-change}(b), $1 \leq \sw(\chi_{L'}) = d\sw(\chi) < e'_{L'}$. Since $\zeta_p \in L'$, the character $\chi_{L'}$ is of unit type (\S\ref{ssec:chain-lower}), hence so is $\chi$.
\end{proof}

\begin{lemma}\label{lem:descent}
Lemma~\ref{lem:annihilators}\textup{(b)}, Lemma~\ref{lem:leading}, Lemma~\ref{lem:lower}, and Lemma~\ref{lem:lower2} hold without the assumption $\zeta_p \in L$.
\end{lemma}

\begin{proof}
Every statement about restrictions of $L$-objects to $L'$ follows from the case $\zeta_p \in L'$ already proved. The only new point is that every change of slot and every change of character used in the proofs must be defined over $L$. Changes of character are averaged over $\Delta$, which respects the filtrations because $p \nmid m_0$. Changes of slot are made over $L$ itself, because $L(\chi)/L$ has the same type as $L'(\chi)/L'$ (see (D4) below).

We may assume $\zeta_p \notin L$.

Step 1. We use the following facts.
\begin{enumerate}[label=\textup{(D\arabic*)},ref=D\arabic*,labelindent=\parindent,leftmargin=*]
\item Restriction $\Hone{L} \to \Hone{L'}$ is injective with image the $\Delta$-invariants, and $\Br(L)[p] \to \Br(L')[p]$ is injective, because $p \nmid m_0$ (Lemma~\ref{lem:descent-field}). Let $e_\Delta := m_0^{-1}\sum_{\sigma \in \Delta}\sigma$ act on $\Hone{L'}$. Since $\Delta$ preserves the valuation of $L'$, it preserves Kato's filtration, and so does $e_\Delta$. By Lemma~\ref{lem:base-change}, for $\chi \in \Hone{L}$ or $\chi \in \Br(L)[p]$, we have $\sw(\chi_{L'}) = d\sw(\chi)$. Hence, $\chi \in \fil_M$ if and only if $\chi_{L'} \in \fil_{dM}$, if and only if $\chi_{L'} \in \fil_{dM + d - 1}$.
\item Let $y_1, \dots, y_r \in L^\times$, $M \geq 1$, $\chi_0 \in \Hone{L}$, and $\varphi'_l \in \Ann_{L'}(y_l) \cap \fil_{dM}$ with $\sw(\chi_{0,L'} - \sum_l\varphi'_l) < dM$. Then there are $\varphi_l \in \Ann_L(y_l) \cap \fil_M$ with $\sw(\chi_0 - \sum_l\varphi_l) < M$. Indeed, for $\sigma \in \Delta$, we have $(\sigma\varphi'_l, y_l) = \sigma_*(\varphi'_l, \sigma^{-1}y_l) = 0$, hence $e_\Delta\varphi'_l \in \Ann_{L'}(y_l)$. By (D1), $e_\Delta\varphi'_l = (\varphi_l)_{L'}$ for some $\varphi_l \in \fil_M\Hone{L}$, and $(\varphi_l, y_l) = 0$ by injectivity on $\Br$. Finally, $(\chi_0 - \sum_l\varphi_l)_{L'} = e_\Delta(\chi_{0,L'} - \sum_l\varphi'_l)$ has Swan conductor $< dM$, hence $\sw(\chi_0 - \sum_l\varphi_l) < M$ by (D1).
\item For $y = \pi^\mu w \in L^\times$ with $w \in \OL^\times$, we have $y = \pi'^{d\mu}w_\pi^\mu w$. Thus, the shape of $y$ over $L'$ is $(d\mu,\ \bar w_\pi^\mu\bar w)$. Two elements of $L^\times$ have the same shape over $L$ if and only if they have the same shape over $L'$. Indeed, $p \nmid d$, the factor $\bar w_\pi^\mu$ depends on $\mu \bmod p$ only up to $\kappa'^{\times p}$, and an element of $\kappa$ that is a $p$-th power in $\kappa'$ is a $p$-th power in $\kappa$, because $\kappa'/\kappa$ is separable. In particular, $y$ is non-degenerate over $L$ if and only if it is non-degenerate over $L'$. Next, since $\zeta_p \notin L$, the cyclotomic character $\chi_{\mathrm{cyc}} \colon \Delta \to \Fpx$ is non-trivial. For $\chi \in \Hone{L}$, write $\chi_{L'} = \kum(a)$. Then $\sigma(a) \equiv a^{\chi_{\mathrm{cyc}}(\sigma)}$ modulo $L'^{\times p}$, hence $v_{L'}(a)(\chi_{\mathrm{cyc}}(\sigma) - 1) \equiv 0 \pmod p$. Hence, $p \mid v_{L'}(a)$, and every $\chi \in \Hone{L}$ with $\sw(\chi) = e'$ is of unit type.
\item Let $\chi \in \Hone{L}$ with $\sw(\chi) \geq 1$. If $p \nmid \sw(\chi)$, then $L(\chi)/L$ is totally ramified, hence $\chi$ has slots of every valuation modulo $p$ (Lemma~\ref{lem:cyclic-norms}(a)). If $p \mid \sw(\chi)$, then $L(\chi)/L$ is fierce, hence $\chi$ has slots with every unit residue in $\kappa^\times$, within each valuation class that occurs. Indeed, by (D1), the Kummer level of $\chi_{L'}$ is $de' - d\sw(\chi)$, which is prime to $p$ exactly when $\sw(\chi)$ is. In the first case, $L'(\chi)/L'$ is totally ramified by Proposition~\ref{prop:kummer-norms}(a), hence $p$ divides $e(L(\chi)/L)$. In the second case, $\chi_{L'}$ is of unit type by (D3) if $\sw(\chi) = e'$, and $L'(\chi)/L'$ is fierce by Proposition~\ref{prop:kummer-norms}(b). Then $e(L(\chi)/L)$ divides $d$, hence it is $1$. The residue extension of $L(\chi)/L$ has degree $p$, and its separable part embeds into $\kappa'$, whose degree over $\kappa$ is prime to $p$. Hence, it is purely inseparable, $L(\chi)/L$ is fierce, and the claim follows from Lemma~\ref{lem:cyclic-norms}(b).
\end{enumerate}

Step 2. We prove Lemma~\ref{lem:annihilators}(b) over $L$. Let $y$, $\ell$, and $\varphi$ be as there. By (D1) and (D3), Lemma~\ref{lem:annihilators}(b) over $L'$ applies to $\varphi_{L'}$, $y$, and the level $d\ell$, since $1 \leq d\ell < de' = e'_{L'}$ and $(\varphi, y)_{L'} \in \fil_{d\ell - 1}$. It gives $\varphi' \in \Ann_{L'}(y) \cap \fil_{d\ell}$ with $\sw(\varphi_{L'} - \varphi') < d\ell$. By (D2), there is $\varphi_1 \in \Ann_L(y) \cap \fil_\ell$ with $\varphi - \varphi_1 \in \fil_{\ell-1}$.

We also record the following fact. Let $\varphi \in \fil_\ell\Hone{L}$ and $y \in L^\times$ with $(\varphi, y) \in \fil_{\ell-1}$. If $y'' \in L^\times$ has the same shape as $y$, then $(\varphi, y'') \in \fil_{\ell-1}$. Indeed, $y''/y \in (1 + \pi\OL)L^{\times p}$, and $(\varphi, 1 + \pi\OL) \subseteq \fil_{\ell-1}$ by Lemma~\ref{lem:symbol-calculus}(b), or by Theorem~\ref{thm:kato-rsw}(c) if $\ell = 1$.

Step 3. The proof of Lemma~\ref{lem:leading} works over $L$ without change. It uses $\zeta_p \in L$ only through Lemma~\ref{lem:annihilators}(b), now available, and through the existence of slots of every valuation, which is (D4).

Step 4. The statements of Lemmas~\ref{lem:lower} and~\ref{lem:lower2} concern Swan conductors over $L$. By (D1), they follow from the same statements for the restrictions $\alpha_{L'}$, $\chi_{L'}$, and $\psi_{L'}$, with $n$ and $\ell$ replaced by $dn$ and $d\ell$, provided that the characters produced are restrictions of characters of $L$ linked over $L$. We run the proofs over $L'$, where $\zeta_p \in L'$, and check this for each move. Over $L'$, the integer $de' - d\ell$ plays the role of $j$ in the proofs of Lemmas~\ref{lem:lower}(b) and~\ref{lem:lower2}(b). It is divisible by $p$ if and only if $p \mid \ell$, because $p \mid de'$ and $p \nmid d$. All other steps are statements about pairs of characters in $\Spl(\alpha_{L'}, L')$, and their proofs over $L'$ apply without change. These include the dimension count in the proof of Lemma~\ref{lem:lower}(b), the leading data in Lemma~\ref{lem:lower2}(a), and the exclusion of the case $p \mid \ell$ in Lemma~\ref{lem:lower2}(b). The changes of slot inside those arguments may use norms from $L'(\chi_{L'})$, since no character is produced there.

Step 5. In Lemma~\ref{lem:lower}(a), the case $i = 0$ with $\sigma \not\equiv 0$ does not occur, by (D3). In the cases $i \geq 1$, we choose the slot $y$ to be a slot over $L$, non-degenerate by (D4) and (D3), and the change of character from Lemma~\ref{lem:annihilators}(b) over $L$ has target $\chi$ itself. In the case $i = 0$ with $\sigma \equiv 0$, every slot of $\chi_{L'}$ has valuation divisible by $p$, by~\eqref{eq:chain-K0}. Since $p \nmid d$, every $L$-slot of $\chi$ has $L$-valuation divisible by $p$, and (D4) gives an $L$-slot $y = w$ with $\bar w \notin \kappa^p$. Over $L'$, Proposition~\ref{prop:kummer-norms}(b) gives $\nu' \in N_{L'(w^{1/p})/L'}(L'(w^{1/p})^\times)$ with $\kum(r\nu')$ of Swan conductor $< de'$. Then $\varphi' := -\kum(\nu') \in \Ann_{L'}(y)$, and (D2) with $\chi_0 = \chi$ and $M = e'$ gives the required $\varphi \in \Ann_L(y)$.

Step 6. In Lemma~\ref{lem:lower}(b), the case $p \mid \ell$ uses one $L$-slot $y_0$ of valuation divisible by $p$, which exists by (D4) and is non-degenerate by (D3). Its target is $\chi - \psi$, a character of $L$. In the case $p \nmid \ell$, the space $V_j$ over $L'$ is spanned by the lines of slots of every valuation class modulo $p$. By (D4), these may be taken to be $L$-slots $y_\mu$, $\mu \in \Fpx$, since $p \nmid d$. The dimension count over $L'$ shows that $(\chi - \psi)_{L'} \equiv \sum_\mu\varphi'_\mu$ modulo $\fil_{d\ell - 1}$ with $\varphi'_\mu \in \Ann_{L'}(y_\mu) \cap \fil_{d\ell}$. By (D2), $\chi - \psi \equiv \sum_\mu\varphi_\mu$ modulo $\fil_{\ell-1}$ with $\varphi_\mu \in \Ann_L(y_\mu) \cap \fil_\ell$.

We now change $\psi$ one $\mu$ at a time. The character $\psi_1 := \psi + \varphi_{\mu_1}$ is linked to $\psi$ by the slot $y_{\mu_1}$, hence $\psi_1 \in \Spl(\alpha, L)$. By (D4), $\psi_1$ has an $L$-slot $y''_{\mu_2}$ whose $L$-valuation is congruent to that of $y_{\mu_2}$ modulo $p$. Since $\psi_1 \equiv \psi$ modulo $\fil_\ell$ and $\ell < n$, the two characters have the same leading data. Hence, the slots $y''_{\mu_2}$ and $y_{\mu_2}$ have the same shape over $L'$ (by the slot shapes in the proof of Lemma~\ref{lem:lower}(b)), hence over $L$ by (D3). Moreover, $y''_{\mu_2}$ is non-degenerate, since $\mu_2 \not\equiv 0$. By the fact recorded in Step~2, $(\varphi_{\mu_2}, y''_{\mu_2}) \in \fil_{\ell-1}$. Hence, Lemma~\ref{lem:annihilators}(b) over $L$ gives $\varphi''_{\mu_2} \in \Ann_L(y''_{\mu_2})$ with $\varphi''_{\mu_2} \equiv \varphi_{\mu_2}$ modulo $\fil_{\ell-1}$. Continuing, we reach $\psi' \approx \psi$ with $\chi - \psi' \in \fil_{\ell-1}$.

Step 7. In Lemma~\ref{lem:lower2}(a), the step to unit type is not needed, by (D3), and the leading data are a statement over $L'$.

In Lemma~\ref{lem:lower2}(b), we have $p \nmid d\ell$ by the same lemma over $L'$, hence $p \nmid \ell$. The leading data over $L'$ and $p \nmid d$ show that all $L$-slots of $\psi$ have $L$-valuation in one class $\mu \not\equiv 0$ modulo $p$. Let $q \in \{1, \dots, p-1\}$ with $q\,d\mu \equiv de' - d\ell \pmod p$, and let $\bar\gamma_0 \in \kappa'$ be the leading coefficient of $(\chi - \psi)_{L'}$, as in the proof of Lemma~\ref{lem:lower2}(b) over $L'$. Since $\kappa'/\kappa$ is separable, $\kappa' = \kappa\cdot\kappa'^p$. Every element of $\kappa^\times$ is $\bar w^q$ times a $p$-th power for some $\bar w \in \kappa^\times$, since $p \nmid q$. Hence, $\kappa = \sum_{\bar w \in \kappa^\times}\bar w^q\kappa^p$, and $\kappa' = \sum_{\bar w \in \kappa^\times}\bar w^q\kappa'^p$. Write $\bar\gamma_0 = \bar w_\pi^{q\mu}\sum_l c'_l$ with $c'_l \in \bar w_l^q\kappa'^p$ and finitely many $\bar w_l \in \kappa^\times$. By (D4), $\psi$ has $L$-slots $y_l$ of $L$-valuation $\equiv \mu$ and $L$-residue $\bar w_l$. By (D3), the $L'$-residue of $y_l$ is $\bar w_\pi^{\mu}\bar w_l$ modulo $\kappa'^{\times p}$. Hence, $c_l := \bar w_\pi^{q\mu}c'_l$ lies in $(\bar w_\pi^\mu\bar w_l)^q\kappa'^p$, and the computation in the proof of Lemma~\ref{lem:lower2}(b) shows that the datum of $(1 + \pi'^{de' - d\ell}\tilde c_l, y_l)_\zeta$ at level $d\ell$ vanishes, for any lift $\tilde c_l$ of $c_l$. Lemma~\ref{lem:annihilators}(b) over $L'$ gives $\varphi'_l \in \Ann_{L'}(y_l) \cap \fil_{d\ell}$ with $\varphi'_l \equiv \kum(1 + \pi'^{de' - d\ell}\tilde c_l)$ modulo $\fil_{d\ell - 1}$. Hence, $(\chi - \psi)_{L'} \equiv \sum_l\varphi'_l$ modulo $\fil_{d\ell - 1}$.

We then proceed one slot at a time exactly as for Lemma~\ref{lem:lower}(b), using (D4) to find, at each stage, an $L$-slot of the same shape as $y_l$. In Lemmas~\ref{lem:lower}(b) and~\ref{lem:lower2}(b), every character produced arises from the previous one by a change of character over $L$, as checked above. Hence, these lemmas hold over $L$ in the form stated.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(a)]
Let $L$ be a two-dimensional local field, let $\alpha \in \Br(L)[p]$, and let $\chi, \psi \in \Spl(\alpha, L)$. We show that $\chi \sim \psi$, which is the assertion. By Lemma~\ref{lem:descent}, we may use Lemmas~\ref{lem:annihilators}(b), \ref{lem:leading}, \ref{lem:lower}, and~\ref{lem:lower2} whether or not $\zeta_p \in L$.

If $\alpha = 0$, then $(\chi, 1) = 0 = (\psi, 1)$, hence $\chi$ and $\psi$ are linked. If $\alpha \neq 0$ and $\sw(\alpha) = 0$, then Proposition~\ref{prop:tame-chain} gives $\chi \sim \chi_0$ and $\psi \sim \chi_0$, hence $\chi \sim \psi$.

Let $n := \sw(\alpha) \geq 1$. By Lemma~\ref{lem:lower}(a), $\chi \sim \chi_1$ and $\psi \sim \psi_1$ with $\sw(\chi_1) = \sw(\psi_1) = n$. If $p \nmid n$, Lemma~\ref{lem:leading} gives $\chi_1 \sim \chi_2$ and $m \in \Fpx$ with $\chi_2 - m\psi_1 \in \fil_{n-1}$. Set $\psi_2 := m\psi_1$, so that $\psi_2 \sim \psi_1$ by Lemma~\ref{lem:sim-equiv}. If $p \mid n$, Lemma~\ref{lem:lower2}(a) gives $\chi_2 \sim \chi_1$ and $\psi'_2 \sim \psi_1$, of unit type, with $\chi_2 - m\psi'_2 \in \fil_{n-1}$. Set $\psi_2 := m\psi'_2$, which is again of unit type. In both cases, $\sw(\chi_2) = \sw(\psi_2) = n$ and $\sw(\chi_2 - \psi_2) < n$.

Now suppose that $\psi_r \sim \psi$ satisfies $\sw(\psi_r) = n$, is of unit type if $p \mid n$, and satisfies $1 \leq \sw(\chi_2 - \psi_r) < n$. Lemma~\ref{lem:lower}(b) (if $p \nmid n$) or Lemma~\ref{lem:lower2}(b) (if $p \mid n$) gives $\psi_{r+1} \sim \psi_r$ with the same properties and $\sw(\chi_2 - \psi_{r+1}) < \sw(\chi_2 - \psi_r)$. Here $\sw(\psi_{r+1}) = n$, since $\psi_{r+1} - \chi_2 \in \fil_{n-1}$. After finitely many steps, we reach $\psi_R \sim \psi$ with $\sw(\chi_2 - \psi_R) = 0$. By Theorem~\ref{thm:kato-fil}(b), $\chi_2 - \psi_R$ is unramified.

If $\chi_2 = \psi_R$, we are done. If $\chi_2$ and $\psi_R$ are linearly independent, Proposition~\ref{prop:unramified-differences} applies with the unramified element $\chi_2 - \psi_R$, and $\chi_2$ is linked to $\psi_R$. Otherwise, $\psi_R = m\chi_2$ with $m \in \Fpx$, and $\chi_2 \sim \psi_R$. In all cases, $\chi \sim \chi_2 \sim \psi_R \sim \psi$.
\end{proof}

\begin{remark}\label{rem:chain-inputs}
No step of this section uses $p \geq 5$. For $p = 3$, the space $\PP(\kappa/\kappa^3)$ in Theorem~\ref{thm:nottingham} is a projective line, and its proof applies with $q = 2$. The perfectness of $k$ gives $[\kappa:\kappa^p] = p$ and $k^\times = k^{\times p}$. Beyond perfectness, the finiteness of $k$ enters only through local class field theory for $\kappa$ in Lemma~\ref{lem:cyclic-norms}(c) and Propositions~\ref{prop:unramified-differences} and~\ref{prop:tame-chain}, and through sums of two squares in $k$ in the proof of Theorem~\ref{thm:nottingham}.
\end{remark}

\section{Flexibility and loops: proof of Theorem~\ref{thm:D}(b)}\label{sec:flex}

We compute the group $G(\alpha,L)$ of \S\ref{sec:prelim} for every cyclic
class $\alpha$ over a two-dimensional local field $L$, which proves Theorem~\ref{thm:D}(b), and we show that on a
model on which $\alpha$ is clean at every closed point, every cycle of the
reduction graph passes through a branch at which $\alpha$ is flexible. This is
condition \hyp{Loops} of Theorem~\ref{thm:lgp}. The proof of
Theorem~\ref{thm:A} uses this section only through
Lemma~\ref{lem:zeta-flexible} and Theorem~\ref{thm:norigid}, and it uses
Theorem~\ref{thm:norigid} only for curves whose reduction graph has cycles and
only when $\zeta_p\notin K$.

Lemma~\ref{lem:zeta-flexible} gives a criterion for exact chains of length two
over any field, and it settles the case $\zeta_p\in L$. Tame classes are
treated in Proposition~\ref{prop:tame-flexible}. For a wild class whose Swan
conductor $s$ is prime to $p$, the leading terms of the splitting characters of
Swan conductor $s$ form the vertices of a graph on $\kappa^\times/\kappa^{\times
p}$, and exact links move along its edges (Proposition~\ref{prop:steinberg}).
The scalars that can be reached around closed paths in this graph form all of
$\Fpx$ (Theorem~\ref{thm:Hp}). Fierce classes below the top level are reduced
to this case by passing through a splitting character of larger Swan conductor
(Proposition~\ref{prop:below-top}). At the top level without $\zeta_p$, the
valuation of a slot modulo $p$ is an invariant of exact links, and the class is
rigid (Proposition~\ref{prop:rigid}). \S\ref{ssec:flex-loops} combines
Theorem~\ref{thm:D}(b) with the list of clean point types.

Throughout, $p$ is an odd prime, and $p=3$ is allowed.

\subsection{Exact chains}\label{ssec:flex-exact}

Let $L$ be a field of characteristic different from $p$, and let
$\alpha\in\Br(L)[p]$. We use the symbols $(\chi,c)$, the sets
$\Spl(\alpha,L)$ and $\Ann(c)$, the norm groups $N_\chi$, and the exact chains
and the relation $\approx$, the slots, and the changes of character of
\S\ref{sec:prelim}. Two characters with a common slot are
linked, and we also say that they are joined by an \emph{exact link}. A change
of character $\chi\mapsto\chi+\varphi$, with $\varphi\in\Ann(b)$ for a slot $b$
of $\chi$, gives an exact link with slot $b$.

By Definition~\ref{def:exact}, $G_\chi(\alpha,L)$ is the set of
$m\in\Fpx$ with $\chi\approx m\chi$. When $L$ is a two-dimensional local field
and $\Spl(\alpha,L)\neq\emptyset$, $\Spl(\alpha,L)$ is chain-connected by
Theorem~\ref{thm:D}(a), and $G_\chi(\alpha,L)$ is the group $G(\alpha,L)$ of
\S\ref{sec:prelim}, independent of $\chi$ (Lemma~\ref{lem:G-subgroup}(f)).

\begin{lemma}\label{lem:zeta-flexible}
Let $L$ be a field of characteristic different from $p$, let
$\alpha\in\Br(L)[p]$ be non-zero, and let $b$ be a slot of
$\chi\in\Spl(\alpha,L)$.
\begin{enumerate}
\item Suppose that there are $\eta\in H^1(L)$ and $c\in L^\times$ with
  \[
  (\eta,b)=0,\qquad (\chi,c)=0,\qquad (\eta,c)=\alpha.
  \]
  Then, for every $m\in\Fpx$, the character $\chi+\eta$ lies in
  $\Spl(\alpha,L)$ and has a common slot with $\chi$ and a common slot with
  $m\chi$.
\item If $\zeta_p\in L$, then the hypothesis of \textup{(a)} holds for every
  non-zero $\chi\in\Spl(\alpha,L)$ and every slot $b$ of $\chi$, and
  $\chi\approx m\chi$ for every $\chi\in\Spl(\alpha,L)$ and every $m\in\Fpx$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Set $\varphi:=\chi+\eta$. Since $(\eta,b)=0$, we have
$(\varphi,b)=\alpha$. Thus, $\varphi\in\Spl(\alpha,L)$, and $b$ is a common slot
of $\chi$ and $\varphi$. Let $m\in\Fpx$, let $m'$ be an integer with
$mm'\equiv1\pmod p$, and set $c':=b^{m'}c^{1-m'}$. Then
\[
(m\chi,c')=mm'(\chi,b)+m(1-m')(\chi,c)=\alpha,
\]
and
\[
(\varphi,c')=m'(\chi,b)+(1-m')(\chi,c)+m'(\eta,b)+(1-m')(\eta,c)
=m'\alpha+(1-m')\alpha=\alpha.
\]
Hence, $c'$ is a common slot of $\varphi$ and $m\chi$.

(b) Fix a primitive $p$-th root of unity $\zeta$, and write
$(a_1,a_2)_\zeta=(\kum(a_1),a_2)$ as in \S\ref{sec:kato}. This is the cup
product $\delta a_1\cup\delta a_2$ under $\mu_p\cong\Z/p$, hence it is
bilinear and $(a_1,a_2)_\zeta=-(a_2,a_1)_\zeta$. For $a\in L^\times$, the
element $-a$ is a norm from $L(a^{1/p})$, since $p$ is odd, hence $(a,-a)_\zeta=0$.
Moreover, $(a,-1)_\zeta=0$, since $-1=(-1)^p$. Hence, $(a,a)_\zeta=0$.

Since $\alpha\neq0$, we have $\chi\neq0$. Write $\chi=\kum(a)$, so that
$\alpha=(a,b)_\zeta$. Set $\eta:=-\kum(b)$ and $c:=a$. Then
$(\eta,b)=-(b,b)_\zeta=0$, $(\chi,c)=(a,a)_\zeta=0$, and
$(\eta,c)=-(b,a)_\zeta=(a,b)_\zeta=\alpha$. By (a), $\chi\approx m\chi$ for
every $m$, through the chain
$\kum(a),\ \kum(a/b),\ \kum(a^m)$ with slots $b$ and $b^{m'}a^{1-m'}$.
\end{proof}

If $\alpha=0$, then every two characters are linked by the slot $1$, and again
$\chi\approx m\chi$. Thus, by Lemma~\ref{lem:zeta-flexible}(b), every cyclic
class in $\Br(L)[p]$ is flexible when $\zeta_p\in L$.

\subsection{Tame classes}\label{ssec:flex-tame}

From now on until \S\ref{ssec:flex-loops}, $L$ is a two-dimensional local field
with residue field $\kappa=k((u))$, and we use the notation of
\S\ref{sec:kato}: the valuation ring $\OL$, a uniformizer $\pi$, $e=v_L(p)$,
$e'=pe/(p-1)$, Kato's filtrations $\fil_n$, the Swan conductor $\sw$, the Kato
pair $(\omega_\psi,f_\psi)$ of $\psi\in\fil_nH^1(L)$ at level $n$, the datum
$\theta_{\beta,n}$ of $\beta\in\fil_nH^2(L)$ at level $n$, and the refined Swan
conductor $\theta_\alpha=\theta_{\alpha,\sw(\alpha)}$ of a wild class $\alpha$
(Theorem~\ref{thm:kato-rsw}). By the uniqueness in
Theorem~\ref{thm:kato-rsw}, Kato pairs and data are additive. We write $\iota$
for Kato's canonical lifting and $\lambda_\pi(a,b)=\iota(a)+(\iota(b),\pi)$ for
$a\in\Br(\kappa)[p]$ and $b\in H^1(\kappa,\Z/p)$, and $\inv_\kappa$ is
normalized as in \S\ref{ssec:kato-inv}, so that
$\inv_\kappa(\bar\psi,x)=\bar\psi(\Art_\kappa x)$.

\begin{proposition}\label{prop:2dlf-cyclic}
Let $L$ be a two-dimensional local field. Then every class in $\Br(L)[p]$ is
cyclic.
\end{proposition}

\begin{proof}
Let $\beta\in\Br(L)[p]$. The index of $\beta$ divides $p$
\cite[Thm.~2.3, Prop.~5.2]{Chipchakov2022}. If it is $1$, then
$0\in\Spl(\beta,L)$. Otherwise, $\beta$ is the class of a central division
algebra $D$ of degree $p$ over $L$. Since $k$ is perfect, the residue field
$\kappa=k((u))$ of $L$ satisfies $\kappa^p=k((u^p))$. Hence,
$1,u,\dots,u^{p-1}$ is a basis of $\kappa$ over $\kappa^p$, and
$[\kappa:\kappa^p]=p$. By Lemma~\ref{lem:dvf-cyclic}, $D$ is cyclic. Hence, $\beta$ is
cyclic, by Lemma~\ref{lem:albert}(c).
\end{proof}

In particular, the hypothesis in Theorem~\ref{thm:D}(b) that $\alpha$ is cyclic
holds for every $\alpha\in\Br(L)[p]$.

\begin{proposition}\label{prop:tame-flexible}
Let $\alpha\in\Br(L)[p]$ be tame and cyclic. Then $\alpha$ is flexible.
\end{proposition}

\begin{proof}
We may assume that $\alpha\neq0$. In both cases below, we find
$\chi\in\Spl(\alpha,L)$, a slot $b$ of $\chi$, and $\eta$, $c$ as in
Lemma~\ref{lem:zeta-flexible}(a). Then $\chi\approx m\chi$ for every
$m\in\Fpx$, and $G(\alpha,L)=\Fpx$.

By Theorem~\ref{thm:kato-fil}(b), $\alpha=\lambda_\pi(\beta,\bar\tau)$ with
$\beta\in\Br(\kappa)[p]$ and $\bar\tau\in H^1(\kappa,\Z/p)$. We use the
following consequence of local class field theory for $\kappa$. Let
$\bar\chi_1,\bar\chi_2\in H^1(\kappa,\Z/p)$ be linearly independent over
$\Fp$. Then $M:=\kappa(\bar\chi_1,\bar\chi_2)$ is abelian over $\kappa$ with
group $(\Z/p)^2$, and the reciprocity map induces an isomorphism
$\kappa^\times/N_{M/\kappa}(M^\times)\cong\Gal(M/\kappa)$
\cite[Ch.~XIII, \S4, Cor.\ to Prop.~8]{Serre1979}. Hence, the map
\begin{equation}\label{eq:flex-two-chars}
\kappa^\times\to(\Z/p)^2,\qquad x\mapsto\bigl(\inv_\kappa(\bar\chi_1,x),\
\inv_\kappa(\bar\chi_2,x)\bigr),
\end{equation}
is surjective. Also, $H^1(\kappa,\Z/p)\cong\kappa/\{x^p-x:x\in\kappa\}$ is
infinite, since the classes of the elements $u^{-i}$ with $i\ge1$ and $p\nmid i$
are linearly independent.

Suppose first that $\bar\tau=0$, so that $\alpha=\iota(\beta)$ with
$\beta\neq0$. Choose linearly independent $\bar\chi,\bar\theta\in
H^1(\kappa,\Z/p)$. By~\eqref{eq:flex-two-chars}, there are
$\bar b,\bar c\in\kappa^\times$ with
\[
(\bar\chi,\bar b)=\beta,\quad (\bar\theta,\bar b)=0,\quad (\bar\chi,\bar c)=0,
\quad (\bar\theta,\bar c)=\beta.
\]
Let $b,c\in\OL^\times$ lift $\bar b,\bar c$, and set $\chi:=\iota(\bar\chi)$ and
$\eta:=\iota(\bar\theta)$. By the defining property of $\iota$
\cite[(1.4)]{Kato1989}, $(\iota(\bar\psi),x)=\iota((\bar\psi,\bar x))$ for
$\bar\psi\in H^1(\kappa,\Z/p)$ and $x\in\OL^\times$. Hence,
$(\chi,b)=\alpha$, $(\eta,b)=0$, $(\chi,c)=0$, and $(\eta,c)=\alpha$.

Suppose now that $\bar\tau\neq0$. By~\eqref{eq:flex-two-chars}, there is
$\bar w\in\kappa^\times$ with $(\bar\tau,\bar w)=\beta$. Let
$w\in\OL^\times$ lift $\bar w$, and set $\tau:=\iota(\bar\tau)$,
an unramified character. Then $\iota(\beta)=(\tau,w)$, and hence
$\alpha=(\tau,\pi w)$. We replace $\pi$ by the uniformizer
$\pi w$ and use it for all Kato pairs and data below. Thus,
$\alpha=(\tau,\pi)$, so that $\tau\in\Spl(\alpha,L)$ with slot $b:=\pi$.

Since $e\ge1$, we have $e'=pe/(p-1)>1$. Hence, $\gr_1H^1(L)\cong\kappa$ by
Theorem~\ref{thm:kato-fil}(c), through $\psi\mapsto f_\psi$. For
$\psi\in\fil_1H^1(L)$, Theorem~\ref{thm:kato-rsw}(a) gives
$\omega_\psi=-df_\psi$. Let $A$ be the group of $\psi\in\fil_1H^1(L)$ with
$f_\psi\in\kappa^p$. It contains $\fil_0H^1(L)$, and $\psi\mapsto f_\psi$
induces an isomorphism $A/\fil_0H^1(L)\cong\kappa^p$. Let $\psi\in A$. By
Lemma~\ref{lem:symbol-calculus}(c) with $y=\pi$,
$\theta_{(\psi,\pi),1}=-\omega_\psi=df_\psi=0$. Hence,
$(\psi,\pi)\in\fil_0H^2(L)$, and by Theorem~\ref{thm:kato-fil}(b) and the
injectivity of $\lambda_\pi$, there are unique $\Phi(\psi)\in\Br(\kappa)[p]$
and $\bar c_\psi\in H^1(\kappa,\Z/p)$ with
$(\psi,\pi)=\lambda_\pi(\Phi(\psi),\bar c_\psi)$. The map $\Phi\colon
A\to\Br(\kappa)[p]$ is a homomorphism. It vanishes on $\fil_0H^1(L)$, because
$(\iota(\bar c),\pi)=\lambda_\pi(0,\bar c)$. Hence, $\Phi$ induces a homomorphism
from the infinite group $\kappa^p$ to the group $\Br(\kappa)[p]$ of order $p$.
Its kernel contains some $g\neq0$. Choose $\psi_0\in A$ with $f_{\psi_0}=g$,
and set $\eta:=\psi_0-\iota(\bar c_{\psi_0})$. Then $(\eta,\pi)=0$ and
$f_\eta=g$, hence $\omega_\eta=-dg=0$.

Let $h\in\kappa$ with $\bar\tau=[h)$, the Artin--Schreier character of $h$.
Choose $x\in\OL$ with residue $h/g$, and set $c:=1+\pi x$. By
Theorem~\ref{thm:kato-rsw}(c) with $M=L$ and $n=1$,
\[
(\eta,1+\pi x)=\lambda_\pi\bigl([\bar x\omega_\eta],[\bar xf_\eta]\bigr)
=\lambda_\pi(0,[h))=(\tau,\pi)=\alpha.
\]
Also, $(\tau,c)=\iota((\bar\tau,\bar c))=0$, since $\bar c=1$. Thus,
$(\eta,b)=0$, $(\tau,c)=0$, and $(\eta,c)=\alpha$, which is the hypothesis
of Lemma~\ref{lem:zeta-flexible}(a) for $\chi=\tau$.
\end{proof}

\subsection{Swan conductors and slots}\label{ssec:flex-slots}

We collect the facts about wild classes used in the rest of the section. We
write slots and other elements of
$L^\times$ as $b=\pi^\mu w$ with $\mu\in\Z$ and $w\in
\OL^\times$. We call $\mu\bmod p$ the \emph{valuation class} of $b$. Recall
that $\dlog\colon\kappa^\times/\kappa^{\times p}\to\Omega^1_\kappa$ is
injective, since the kernel of $d$ on $\kappa$ is $\kappa^p$.

\begin{lemma}\label{lem:slot-facts}
\begin{enumerate}[label=\textup{(S\arabic*)},ref=S\arabic*,labelindent=\parindent,leftmargin=*]
\item\label{S:bound} Every $\chi\in H^1(L)$ and every $\beta\in\Br(L)[p]$ has
  Swan conductor at most $\lfloor e'\rfloor$.
\item\label{S:lower} If $\alpha\in\Br(L)[p]$ and $0\neq\chi\in\Spl(\alpha,L)$,
  then $\sw(\chi)\ge\sw(\alpha)$.
\item\label{S:slot} Let $\psi\in H^1(L)$ with $n:=\sw(\psi)\ge1$. For every $b=\pi^\mu w\in L^\times$, the class
  $(\psi,b)$ lies in $\fil_nH^2(L)$, and
  $\theta_{(\psi,b),n}=f_\psi\dlog\bar w-\mu\,\omega_\psi$. If $p\nmid
  n$, then $\omega_\psi=-n^{-1}df_\psi$ and $f_\psi\neq0$. If $p\mid n$ and
  $n<e'$, then $f_\psi=0$ and $\omega_\psi\neq0$.
\item\label{S:types} Let $\psi\in H^1(L)$ with $n:=\sw(\psi)\ge1$. If $p\nmid n$, then $L(\psi)/L$ is totally ramified, and
  $N_\psi$ contains an element of valuation $1$. If $p\mid n<e'$, or if
  $n=e'$ and $\zeta_p\notin L$, then $f_\psi=0$, the extension $L(\psi)/L$ is
  fierce, $v_L(N_\psi)=p\Z$, and every element of $\kappa^\times$ is the residue
  of a unit in $N_\psi$.
\item\label{S:ann} Let $b\in L^\times$ with $p\nmid v_L(b)$, let $1\le\ell<e'$,
  and let $\varphi\in\fil_\ell H^1(L)$ with $(\varphi,b)\in\fil_{\ell-1}H^2(L)$.
  Then there is $\varphi_1\in\Ann(b)\cap\fil_\ell H^1(L)$ with
  $\varphi-\varphi_1\in\fil_{\ell-1}H^1(L)$.
\item\label{S:lower-levels} Let $\alpha\in\Br(L)[p]$ be wild with
  $s:=\sw(\alpha)<e'$, and let $\psi_1,\psi_2\in\Spl(\alpha,L)$ with
  $\sw(\psi_1)=\sw(\psi_2)=s$ and $\sw(\psi_1-\psi_2)<s$. Then
  $\psi_1\approx\psi_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{S:bound}, let $N:=\lfloor e'\rfloor$, so that
$N+1>e'$. Let $\mathcal O_{L_T}$ be the valuation ring of the field $L_T$ of \S\ref{ssec:kato-coh}. By
\cite[(2.4.1)]{Kato1989}, $1+\pi^{N+1}\mathcal O_{L_T}\subset(\mathcal O_{L_T}^\times)^p$. Hence,
$\{\chi,1+\pi^{N+1}T\}=0$, and $\chi\in\fil_NH^q(L)$ by~\eqref{eq:kato-fil},
which is \cite[Def.~2.1, Prop.~6.3]{Kato1989}. Fact~\eqref{S:lower} follows from
Lemma~\ref{lem:symbol-calculus}(c) applied to a slot of $\chi$ if $\chi$ is
ramified, and from Theorem~\ref{thm:kato-fil}(b) if $\chi$ is unramified. The
formula in~\eqref{S:slot} is Lemma~\ref{lem:symbol-calculus}(c). By
Theorem~\ref{thm:kato-rsw}(a), $n\omega_\psi+df_\psi=0$ and
$(\omega_\psi,f_\psi)\neq0$. If $p\nmid n$, this gives
$\omega_\psi=-n^{-1}df_\psi$, and hence $f_\psi\neq0$. If $p\mid n<e'$, then
$f_\psi=0$ by Theorem~\ref{thm:kato-fil}(d), and hence $\omega_\psi\neq0$.

For~\eqref{S:types}, recall the three types of Definition~\ref{def:types}. The
character $\psi$ is not unramified, by Theorem~\ref{thm:kato-fil}(b). If
$L(\psi)/L$ is totally ramified, then the norm of a uniformizer of $L(\psi)$
has valuation $1$. If $L(\psi)/L$ is fierce, then the residue field of
$L(\psi)$ is $\kappa^{1/p}$, and $\Gal(L(\psi)/L)$ acts trivially on it. Hence,
the residue of $N(z)$ is $\bar z^p$ for a unit $z$ of $L(\psi)$, and these
residues fill $\kappa^\times$. Moreover, $v_L(N_\psi)=p\Z$, because $L(\psi)/L$
has ramification index $1$.

Suppose that $p\nmid n$ and that $L(\psi)/L$ is
fierce. Choose $\nu\in N_\psi\cap\OL^\times$ with residue $u$. Since
$(\psi,\nu)=0$, \eqref{S:slot} gives $0=f_\psi\dlog u$, which contradicts
$f_\psi\neq0$. Hence, $L(\psi)/L$ is totally ramified. Suppose that $f_\psi=0$
and that $L(\psi)/L$ is totally ramified. Choose $\nu\in N_\psi$ with
$v_L(\nu)=1$. Then~\eqref{S:slot} gives $0=\theta_{(\psi,\nu),n}=-\omega_\psi$,
which contradicts $(\omega_\psi,f_\psi)\neq0$. Hence, $L(\psi)/L$ is fierce. It
remains to show that $f_\psi=0$ in the two cases of~\eqref{S:types}. If $p\mid
n<e'$, this is~\eqref{S:slot}. Let $n=e'$, so that $(p-1)\mid e$, and suppose
that $f_\psi\neq0$. Let $\bar a_0$ be the residue of $a_0:=p\pi^{-e}$. By
Theorem~\ref{thm:kato-fil}(e), $f_\psi\in\kappa^p$ and $f_\psi^{1/p}+\bar
a_0f_\psi=0$. With $g:=f_\psi^{1/p}\in\kappa^\times$, this reads $-\bar
a_0=(g^{-1})^{p-1}$. Since $p-1$ is prime to $p$, Hensel's lemma gives $-a_0\in
L^{\times(p-1)}$, and hence $-p=-a_0\pi^e\in L^{\times(p-1)}$. By Lemma~\ref{lem:zeta-criterion}, applied to $\OL$,
$\zeta_p\in L$.

Fact~\eqref{S:ann} is Lemma~\ref{lem:annihilators}(b), which holds without
$\zeta_p\in L$ by Lemma~\ref{lem:descent}. An element $b$ with $p\nmid
v_L(b)$ is non-degenerate in the sense of \S\ref{sec:chain}.

Fact~\eqref{S:lower-levels}
is the last part of the proof of Theorem~\ref{thm:D}(a). By
Lemma~\ref{lem:lower}(b) if $p\nmid s$, or Lemma~\ref{lem:lower2}(b) if $p\mid
s$, both valid without $\zeta_p\in L$ by Lemma~\ref{lem:descent}, there is
$\psi_2'\in\Spl(\alpha,L)$ with $\sw(\psi_2')=s$ and
$\sw(\psi_1-\psi_2')<\sw(\psi_1-\psi_2)$. The hypothesis of
Lemma~\ref{lem:lower2}(b) that $\psi_2$ be of unit type holds because $1\le
s<e'$ (Lemma~\ref{lem:descent-field}). By the statements of these lemmas,
$\psi_2'\approx\psi_2$. After finitely many steps, we reach $\psi_2''\approx\psi_2$ with $\psi_1-\psi_2''$ unramified. If
$\psi_1=\psi_2''$, we are done. If $\psi_1$ and $\psi_2''$ are linearly
independent, they are linked by Proposition~\ref{prop:unramified-differences},
since the unramified character $\psi_1-\psi_2''$ lies in $\Fpx(\psi_1-\psi_2'')$.
If $\psi_2''=m\psi_1$ with $m\neq1$, then $(1-m)\psi_1$ is unramified, which is
impossible since $\sw(\psi_1)=s\ge1$.
\end{proof}

\subsection{The affine Steinberg graph}\label{ssec:flex-steinberg}

Let $k$ be a perfect field of characteristic $p$, and let $\kappa=k((u))$. Then
$\kappa^p=k((u^p))$, and $1,u,\dots,u^{p-1}$ is a basis of $\kappa$ over
$\kappa^p$. Let $V:=\kappa^\times/\kappa^{\times p}$, written additively. It is
a vector space over $\Fp$. For $y\in\kappa^\times$, let $[y]\in V$ be its
class, and for $\lambda\in\Fpx$, let $\lambda[y]:=[y^{\lambda}]$, computed with
any integer representative of $\lambda$.

\begin{definition}\label{def:steinberg}
The \emph{affine Steinberg graph} $\mathcal{S}(\kappa)$ has vertex set
$V\smallsetminus\{0\}$, and its edges are the pairs
\[
\lambda[y]\ \text{---}\ \lambda[1+y],\qquad \lambda\in\Fpx,\quad
y\in\kappa\smallsetminus\kappa^p.
\]
For vertices $v$ and $w$, write $v\leftrightarrow w$ if $v$ and $w$
lie in the same connected component. The \emph{monodromy group}
of $\mathcal{S}(\kappa)$ at a vertex $v$ is
\[
H(\kappa,v):=\{m\in\Fpx : v\leftrightarrow mv\}.
\]
\end{definition}

\begin{lemma}\label{lem:steinberg-basic}
Both ends of every edge of $\mathcal{S}(\kappa)$ are non-zero, and the edge
relation is symmetric. Let $v$ and $w$ be vertices of $\mathcal{S}(\kappa)$
with $v\leftrightarrow w$. Then $\mu v\leftrightarrow\mu w$ for every
$\mu\in\Fpx$, and $H(\kappa,v)=H(\kappa,w)$. Moreover, $H(\kappa,v)$ is a
subgroup of $\Fpx$.
\end{lemma}

\begin{proof}
If $y\notin\kappa^p$, then $y\neq0,-1$ and $1+y\notin\kappa^p$, hence both ends
are non-zero. Since $-1=(-1)^p$, the substitution $y\mapsto-1-y$ interchanges
the two ends, hence the edge relation is symmetric. Multiplication by $\mu\in\Fpx$ maps edges
to edges, hence $v\leftrightarrow w$ implies $\mu v\leftrightarrow\mu w$.
The set $H(\kappa,v)$ is a subgroup of $\Fpx$. Indeed, if $v\leftrightarrow mv$ and $v\leftrightarrow m'v$, then
$mv\leftrightarrow mm'v$, hence $v\leftrightarrow mm'v$, and $m^{-1}v\leftrightarrow v$. If $v\leftrightarrow w$, then
$H(\kappa,v)=H(\kappa,w)$, since $w\leftrightarrow v\leftrightarrow mv\leftrightarrow mw$.
\end{proof}

Now let $L$ be a two-dimensional local field with residue field $\kappa=k((u))$.

\begin{lemma}\label{lem:Ypsi}
Let $\alpha\in\Br(L)[p]$ be wild, with $s:=\sw(\alpha)$, $p\nmid s$, and
$s<e'$, and let $\psi\in\Spl(\alpha,L)$ with $\sw(\psi)=s$.
\begin{enumerate}
\item For every slot $b=\pi^\mu w$ of $\psi$,
  \begin{equation}\label{eq:flex-leading}
  s\,\theta_\alpha=f_\psi\dlog\bigl(f_\psi^{\mu}\bar w^{s}\bigr).
  \end{equation}
\item There is a unique $Y_\psi\in V\smallsetminus\{0\}$ with
  $\dlog Y_\psi=s\,\theta_\alpha/f_\psi$, and $Y_\psi=[f_\psi^\mu\bar w^s]$
  for every slot $b=\pi^\mu w$ of $\psi$.
\item If $\psi'\in\Spl(\alpha,L)$ satisfies $\sw(\psi')=s$ and
  $Y_{\psi'}=Y_\psi$, then $f_{\psi'}=f_\psi$ and
  $\psi'-\psi\in\fil_{s-1}H^1(L)$.
\item $Y_{m\psi}=m^{-1}Y_\psi$ for $m\in\Fpx$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For every slot $b=\pi^\mu w$ of $\psi$, \eqref{S:slot} gives
$\theta_\alpha=f_\psi\dlog\bar w+\mu s^{-1}df_\psi$, which
is~\eqref{eq:flex-leading}.

(b) By~\eqref{S:slot}, $f_\psi\neq0$. Since $\theta_\alpha\neq0$ and $\dlog$ is injective on $V$, there is a unique
$Y_\psi\in V\smallsetminus\{0\}$ with
$\dlog Y_\psi=s\,\theta_\alpha/f_\psi$,
and $Y_\psi=[f_\psi^\mu\bar w^s]$ for every slot
$b=\pi^\mu w$ of $\psi$, by~\eqref{eq:flex-leading}.

(c) The vertex $Y_\psi$ determines $f_\psi$, and
hence $\psi$ modulo $\fil_{s-1}H^1(L)$ (Theorem~\ref{thm:kato-rsw}(a)).

(d) Since $f_{m\psi}=mf_\psi$, we have $Y_{m\psi}=m^{-1}Y_\psi$ for $m\in\Fpx$.
\end{proof}

\begin{proposition}\label{prop:steinberg}
Let $\alpha\in\Br(L)[p]$ be wild, with $s:=\sw(\alpha)$ prime to $p$ and
$s<e'$, and let $\psi\in\Spl(\alpha,L)$ with $\sw(\psi)=s$.
\begin{enumerate}
\item $H(\kappa,Y_\psi)\subseteq G(\alpha,L)$.
\item If $s=\lfloor e'\rfloor$, then $G(\alpha,L)=H(\kappa,Y_\psi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof rests on three claims about characters $\psi_1,\psi_2\in
\Spl(\alpha,L)$ of Swan conductor $s$. Write $f_i:=f_{\psi_i}$ and
$Y_i:=Y_{\psi_i}$.

First, if $Y_1=Y_2$, then $\psi_1\approx\psi_2$. Indeed, $f_1=f_2$ by
Lemma~\ref{lem:Ypsi}(c), hence
$\sw(\psi_1-\psi_2)<s$, and~\eqref{S:lower-levels} applies.

Second, every edge of $\mathcal{S}(\kappa)$ at $Y_1$ lifts: if $Y_1$ and $Y'$
are joined by an edge, then there is $\psi'\in\Spl(\alpha,L)$ with
$\sw(\psi')=s$, $Y_{\psi'}=Y'$, and a common slot with $\psi_1$. By the symmetry
of the edge relation (Lemma~\ref{lem:steinberg-basic}), we may write $Y_1=\lambda[z]$ and $Y'=\lambda[z-1]$ with
$\lambda\in\{1,\dots,p-1\}$ and $z\in\kappa\smallsetminus\kappa^p$. By~\eqref{S:types},
$N_{\psi_1}$ contains an element of valuation $1$, hence $\psi_1$ has a slot
$b=\pi^\mu w$ with $\mu\equiv\lambda\pmod p$. Then
$[f_1^\mu\bar w^s]=Y_1=\lambda[z]$ by Lemma~\ref{lem:Ypsi}(b), that is,
$[\bar w^s]=\lambda[z/f_1]$. Set $d_0:=f_1/z\in\kappa^\times$.
Then $[d_0^\mu\bar w^s]=0$. By Theorem~\ref{thm:kato-fil}(c),
there is $\varphi_0\in\fil_sH^1(L)$ with $f_{\varphi_0}=-d_0$. By~\eqref{S:slot},
\[
\theta_{(\varphi_0,b),s}=-d_0\dlog\bar w-\mu s^{-1}dd_0
=-s^{-1}d_0\dlog\bigl(d_0^\mu\bar w^s\bigr)=0.
\]
Hence, $(\varphi_0,b)\in\fil_{s-1}H^2(L)$. Since $p\nmid\mu$, \eqref{S:ann}
gives $\varphi\in\Ann(b)$ with $\varphi-\varphi_0\in\fil_{s-1}H^1(L)$, so that
$f_\varphi=-d_0$. Set $\psi':=\psi_1+\varphi$. Then $b$ is a common slot of
$\psi_1$ and $\psi'$, and
$f_{\psi'}=f_1-d_0=f_1(z-1)/z\neq0$, since $z\neq1$. Hence,
$\sw(\psi')=s$, and
\[
Y_{\psi'}=[f_{\psi'}^\mu\bar w^s]=\lambda[f_1]+\lambda[z-1]-\lambda[z]
+\bigl(\lambda[z]-\lambda[f_1]\bigr)=\lambda[z-1]=Y'.
\]

Third, if $\psi_1\neq\psi_2$ have a common slot, then
$Y_1=Y_2$ or $Y_1$ and $Y_2$ are joined by an edge. Let $b=\pi^\mu w$
be a common slot, and set $d_0:=f_1-f_2$, the second component of the Kato
pair of $\psi_1-\psi_2$ at level $s$. If $d_0=0$, then $Y_1=Y_2$. Otherwise,
$(\psi_1-\psi_2,b)=0$, and~\eqref{S:slot} gives
$d_0\dlog(d_0^\mu\bar w^s)=0$, that is,
$[\bar w^s]=-\mu[d_0]$. If $\mu\equiv0\pmod p$, then
$[\bar w]=0$ and $f_1^\mu\in\kappa^p$, and~\eqref{eq:flex-leading}
gives $\theta_\alpha=0$, a contradiction. Hence, $p\nmid\mu$, and
$Y_i=[f_i^\mu\bar w^s]=\mu[f_i/d_0]$. Set $y:=f_2/d_0$. Then
$f_1/d_0=1+y$, so that $Y_1=\mu[1+y]$ and $Y_2=\mu[y]$. Since $Y_2\neq0$,
$y\notin\kappa^p$. This is an edge.

(a) Let $m\in H(\kappa,Y_\psi)$. Since $H(\kappa,Y_\psi)$ is a group
(Lemma~\ref{lem:steinberg-basic}),
$Y_\psi\leftrightarrow m^{-1}Y_\psi=Y_{m\psi}$ (Lemma~\ref{lem:Ypsi}(d)). Let $Y_\psi=v_0,v_1,\dots,v_r=Y_{m\psi}$
be a path in $\mathcal{S}(\kappa)$. By the second claim, there are
$\psi=\psi_0,\psi_1,\dots,\psi_r$ in $\Spl(\alpha,L)$ of Swan conductor $s$ with
$Y_{\psi_i}=v_i$, and with $\psi_{i-1}$ and $\psi_i$ joined by an exact link.
By the first claim, $\psi_r\approx m\psi$. Hence, $\psi\approx m\psi$, and $m\in
G(\alpha,L)$.

(b) Let $s=\lfloor e'\rfloor$. By~\eqref{S:bound} and~\eqref{S:lower}, every
non-zero element of $\Spl(\alpha,L)$ has Swan conductor $s$. Let $m\in
G(\alpha,L)$, and let $\psi=\psi_0,\dots,\psi_r=m\psi$ be an exact chain. By
the third claim, consecutive vertices $Y_{\psi_{i-1}}$ and $Y_{\psi_i}$ are
equal or adjacent. Hence, $Y_\psi\leftrightarrow Y_{m\psi}=m^{-1}Y_\psi$, so that
$m^{-1}\in H(\kappa,Y_\psi)$, and $m\in H(\kappa,Y_\psi)$. With (a), this gives
equality.
\end{proof}

If $e=1$, then $1<e'<2$, hence every wild $\alpha\in\Br(L)[p]$ has
$\sw(\alpha)=1=\lfloor e'\rfloor$, and Proposition~\ref{prop:steinberg}(b)
applies.

\subsection{Monodromy of the affine Steinberg graph}\label{ssec:flex-monodromy}

We use the following form of the inverse function theorem.

\begin{lemma}\label{lem:ift}
Let $F_0$ be a field complete for a non-archimedean absolute value, let
$n\ge1$, give $F_0^{\oplus n}$ the maximum norm, and let $\Psi\colon F_0^{\oplus n}\to
F_0^{\oplus n}$ be a polynomial map with coefficients in $F_0$, with $\Psi(0)=0$ and
invertible linear part $A$. Then for every $r>0$,
$\Psi$ maps the closed ball of radius $r$ centered at $0$ onto a set that contains a
neighborhood of $0$.
\end{lemma}

\begin{proof}
Write
$\Psi(x)=Ax+R(x)$, where $R$ is a finite sum of monomials of degree at least $2$.
There is $C>0$ with $|R(x)|\le C\rho^2$ and $|R(x)-R(x')|\le C\rho|x-x'|$ for
$|x|,|x'|\le\rho\le1$, by the ultrametric inequality. Let $M:=\|A^{-1}\|$ and
fix $0<\rho\le\min(r,1)$ with $MC\rho<1$. For $|z|\le\rho/M$, the map
$x\mapsto A^{-1}(z-R(x))$ sends the closed ball of radius $\rho$ into itself
and is a contraction there. Since $F_0$ is complete, it has a fixed point $x$,
and $\Psi(x)=z$.
\end{proof}

The following theorem is proved for every perfect field $k$ of characteristic
$p$. Part~I uses it for finite $k$, and \S\ref{sec:otherfields} uses the general
case.

\begin{theorem}\label{thm:Hp}
Let $k$ be a perfect field of characteristic $p$, and let $\kappa=k((u))$. Then
$H(\kappa,v)=\Fpx$ for every vertex $v$ of $\mathcal{S}(\kappa)$.
\end{theorem}

\begin{proof}
The proof uses the Nottingham group of power series $u+a_2u^2+\cdots$ under
composition. Explicit paths in $\mathcal{S}(\kappa)$ show that the
substitution $u\mapsto n_a(u):=((1+u)^a-1)/a$ multiplies the class $[u]$ by $a$
up to $\leftrightarrow$, and an inverse function argument shows that the substitutions
close enough to the identity do not move $[u]$ out of its component. Since
$n_a$ has coefficients in $\Fp$, a $p$-power iterate of $n_a$ is close to the
identity, while it multiplies $[u]$ by $a^{p^r}=a$.

For $\tau\in u\,k[[u]]$ with $v_u(\tau)=1$, let $\sigma_\tau$ be the continuous
$k$-automorphism of $\kappa$ with $\sigma_\tau(u)=\tau$. It maps $\kappa^p$ onto
$\kappa^p$, and $\sigma_\tau(1+y)=1+\sigma_\tau(y)$. Hence, $\sigma_\tau$ induces an
$\Fp$-linear bijection of $V$ that maps edges to edges, and $v\leftrightarrow w$ implies
$\sigma_\tau(v)\leftrightarrow\sigma_\tau(w)$. For a power series $h$, we have
$\sigma_\tau(h(u))=h(\tau)=(h\circ\tau)(u)$.

Step 1. We show that if $\tau,\tau'\in u\,k[[u]]$ have valuation $1$ and $[\tau]\leftrightarrow
m[u]$, $[\tau']\leftrightarrow m'[u]$, then $[\tau'\circ\tau]\leftrightarrow mm'[u]$. Apply $\sigma_\tau$ to a
path from $[\tau']$ to $m'[u]$. This gives $[\tau'\circ\tau]\leftrightarrow m'[\tau]$. Multiplying
a path from $[\tau]$ to $m[u]$ by $m'$ gives $m'[\tau]\leftrightarrow mm'[u]$.

Step 2. Let $a\in\{1,\dots,p-1\}$ and
$n_a(u):=((1+u)^a-1)/a=u+\sum_{i\ge2}a^{-1}\binom{a}{i}u^i$, a polynomial with
coefficients in $\Fp$. We show that $[n_a]\leftrightarrow a[u]$. The pair
$[u]\ \text{---}\ [1+u]$ is an edge, with $\lambda=1$ and $y=u$. Let
$a'\in\{1,\dots,p-1\}$ with $aa'\equiv1\pmod p$, and set $y:=-(1+u)^a$. Since
$p\nmid a$ and $1+u\notin\kappa^p$, we have $y\notin\kappa^p$. Then
$a'[y]=a'[-1]+a'a[1+u]=[1+u]$, and $a'[1+y]=a'[1-(1+u)^a]=a'[-a\,n_a(u)]=
a'[n_a(u)]$, since $-a\in\Fpx\subset\kappa^{\times p}$. Thus,
$[1+u]\ \text{---}\ a'[n_a(u)]$ is an edge, and $[u]\leftrightarrow a'[n_a(u)]$.
Multiplying by $a$ gives $a[u]\leftrightarrow[n_a(u)]$.

Step 3. We show that there is $j\ge1$ such that $[u\eta_1]\leftrightarrow[u]$ for every
$\eta_1\in1+u^jk[[u]]$. Set $F_0:=\kappa^p=k((u^p))$, a complete
non-archimedean field. For $i=1,\dots,p-1$, let $a_i:=i$ and let
$a_i'\in\{1,\dots,p-1\}$ with $a_ia_i'\equiv1\pmod p$. Set $N_0:=1$ and
$N_i:=a_ia_i'N_{i-1}$, so that $N_i\equiv1\pmod p$. For
$c=(c_1,\dots,c_{p-1})\in F_0^{\oplus(p-1)}$, define $y_0:=u$ and
\[
y_i(c):=\bigl(c_i+y_{i-1}(c)^{a_i}\bigr)^{a_i'}\qquad(1\le i\le p-1).
\]
Each $y_i$ is a polynomial in $c_1,\dots,c_i$ with coefficients in $\Fp[u]$.
Let $B_0$ be the set of $c\in F_0^{\oplus(p-1)}$ with $v_u(c_i)>a_iN_{i-1}$ for all $i$,
an open neighborhood of $0$. By induction on $i$, $v_u(y_i(c))=N_i$ for $c\in
B_0$. We claim that $[y_{p-1}(c)]\leftrightarrow[u]$ for every $c\in B_0$. It suffices to
show that $[y_{i-1}(c)]$ and $[y_i(c)]$ are equal or adjacent. If $c_i=0$, then
$[y_i]=a_i'a_i[y_{i-1}]=[y_{i-1}]$. If $c_i\neq0$, set
$Y:=y_{i-1}^{a_i}/c_i$. Its valuation is $a_iN_{i-1}-v_u(c_i)\equiv a_i\not\equiv
0\pmod p$, hence $Y\notin\kappa^p$. Since $[c_i]=0$, we have
$a_i'[Y]=a_i'a_i[y_{i-1}]=[y_{i-1}]$ and
$a_i'[1+Y]=a_i'[c_i+y_{i-1}^{a_i}]=[y_i]$. This is an edge.

Set $N:=N_{p-1}$, so that $u^{N-1}\in F_0^\times$, and define
\[
P\colon F_0\times F_0^{\oplus(p-1)}\to\kappa,\qquad
P(c_0,c):=(1+c_0)\,u^{-N}y_{p-1}(c)-1.
\]
In the basis $1,u,\dots,u^{p-1}$ of $\kappa$ over $F_0$, $P$ is a polynomial map
$F_0^{\oplus p}\to F_0^{\oplus p}$ with coefficients in $F_0$ and with $P(0)=0$. Its linear part at $0$ is computed by the chain
rule. Since $a_ia_i'=1$ in $\kappa$, the partial derivatives at $c=0$ satisfy
\[
\frac{\partial y_i}{\partial c_l}\Big/y_i
=a_i'u^{-a_iN_{i-1}}\,[l=i]+\frac{\partial y_{i-1}}{\partial c_l}\Big/y_{i-1},
\]
hence the linear part of $P$ at $0$ is
\[
(c_0,c)\mapsto c_0+\sum_{i=1}^{p-1}a_i'\,u^{-a_iN_{i-1}}c_i.
\]
The exponent $-a_iN_{i-1}$ is congruent to $-i$ modulo $p$. As $i$ runs over
$1,\dots,p-1$, these are the non-zero classes modulo $p$. Hence,
$1,u^{-a_1N_0},\dots,u^{-a_{p-1}N_{p-2}}$ is a basis of $\kappa$ over $F_0$, and
the linear part of $P$ is an isomorphism.

The $u$-adic topology on $\kappa$ is the product topology on $F_0^{\oplus p}$, because
$v_u(\sum_rg_ru^r)=\min_r(v_u(g_r)+r)$ for $g_r\in F_0$, the values $v_u(g_r)+r$
being distinct modulo $p$. Apply Lemma~\ref{lem:ift} to $P$ and a
closed ball $B\subseteq\{|c_0|<1\}\times B_0$. There is $j\ge1$ such that every
$\eta_1\in1+u^jk[[u]]$ is of the form $1+P(c_0,c)$ with $(c_0,c)\in B$.
Then $y_{p-1}(c)=(1+c_0)^{-1}u^N\eta_1$, and
$[u\eta_1]=[u^N\eta_1]=[y_{p-1}(c)]\leftrightarrow[u]$, since
$u^{N-1},1+c_0\in F_0^\times$.

Step 4. We show that $H(\kappa,[u])=\Fpx$. Let $m\in\Fpx$, and let
$a\in\{1,\dots,p-1\}$ with $a\equiv m\pmod p$. The power series $u+b_2u^2+\cdots$
with $b_i\in\Fp$ form a group $\mathcal{N}$ under composition. Let $j$ be as in Step~3. Truncation modulo
$u^{j+1}$ is a homomorphism onto a group of order $p^{j-1}$, whose kernel
consists of the series $u+O(u^{j+1})$. Since $n_a\in\mathcal{N}$, the iterate
$n_a^{\circ q}$ with $q:=p^{j-1}$ lies in this kernel. Hence,
$n_a^{\circ q}(u)=u\eta_1$ with $\eta_1\in1+u^jk[[u]]$, and
$[n_a^{\circ q}(u)]\leftrightarrow[u]$. On the other hand, $[n_a]\leftrightarrow a[u]$ by Step~2, and Step~1,
applied $q-1$ times, gives $[n_a^{\circ q}(u)]\leftrightarrow a^q[u]$. Since $q$ is a
power of $p$, $a^q\equiv a\equiv m\pmod p$. Hence, $[u]\leftrightarrow m[u]$.

Step 5. Let $v$ be any vertex, and let $y\in\kappa^\times$ with $v=[y]$.
Suppose first that $p\nmid v_u(y)$. Let $\lambda\in\Fpx$ with
$\lambda v_u(y)\equiv1\pmod p$. Then $\lambda v=[\tau]$ for some $\tau\in\kappa$ with
$v_u(\tau)=1$, obtained from $y^\lambda$ by dividing by a power of $u^p$. Applying
$\sigma_\tau$ to a path from $[u]$ to $m[u]$ (Step~4) gives $[\tau]\leftrightarrow m[\tau]$. Hence,
$H(\kappa,\lambda v)=\Fpx$, and $H(\kappa,v)=\Fpx$, since multiplication by
$\lambda$ maps components to components. Suppose now that $p\mid v_u(y)$. Since
$k$ is perfect, we may replace $y$ by $y$ divided by a $p$-th power and assume
that $y=\sum_{i\ge0}g_iu^i$ with $g_0=1$. Since $v\neq0$, some $g_i$ with
$p\nmid i$ is non-zero. Set $w_0:=\sum_{p\mid i}g_iu^i$, which lies in
$\kappa^p$ and is a unit, and $z:=(y-w_0)/w_0$. Then $v_u(z)$ is the least $i$
with $p\nmid i$ and $g_i\neq0$, hence $p\nmid v_u(z)$, and
$[1+z]=[y/w_0]=v$. Thus, $[z]\ \text{---}\ v$ is an edge, and
$H(\kappa,v)=H(\kappa,[z])=\Fpx$ by the first case.
\end{proof}

\subsection{Ramified branch fields}\label{ssec:flex-ramified}

We return to a two-dimensional local field $L$ with residue field
$\kappa=k((u))$, $k$ finite, and treat the remaining wild classes.

\begin{lemma}\label{lem:flex-floor}
If $(p-1)\nmid e$, then $\lfloor e'\rfloor<e'$ and $p\nmid\lfloor e'\rfloor$.
If $(p-1)\mid e$, then $e'\in\Z$ and $p\mid e'$.
\end{lemma}

\begin{proof}
Write $e=(p-1)t+r$ with $t\in\Z$ and $0\le r\le p-2$. Then
$e'=pt+r+r/(p-1)$. If $(p-1)\nmid e$, then $1\le r\le p-2$, hence
$0<r/(p-1)<1$, $\lfloor e'\rfloor=pt+r<e'$, and $p\nmid pt+r$. If
$(p-1)\mid e$, then $r=0$ and $e'=pt$.
\end{proof}

\begin{proposition}\label{prop:below-top}
Let $\alpha\in\Br(L)[p]$ be cyclic, with $\sw(\alpha)<\lfloor e'\rfloor$. Then
$\alpha$ is flexible.
\end{proposition}

\begin{proof}
Set $s:=\sw(\alpha)$. If $s=0$, this is Proposition~\ref{prop:tame-flexible}.
Let $s\ge1$. By Lemma~\ref{lem:lower}(a), with Lemma~\ref{lem:descent}, there
is $\psi\in\Spl(\alpha,L)$ with $\sw(\psi)=s$. If $p\nmid s$, then $s<e'$, and
$G(\alpha,L)\supseteq H(\kappa,Y_\psi)=\Fpx$ by
Proposition~\ref{prop:steinberg}(a) and Theorem~\ref{thm:Hp}.

Let $p\mid s$. Then $s<e'$, and $s_1:=s+1$ satisfies $p\nmid s_1$ and $s_1<e'$.
Indeed, if $(p-1)\nmid e$, then $s_1\le\lfloor e'\rfloor<e'$
by Lemma~\ref{lem:flex-floor}, and if $(p-1)\mid e$, then $p$ divides both $s$ and
$e'$ by Lemma~\ref{lem:flex-floor}, hence $s\le e'-p$. We show that $\psi\approx m\psi$ for every $m\in\Fpx$.

The character $\psi$ is fierce by~\eqref{S:types}. Let $b=\pi^\mu w$
be a slot of $\psi$. By~\eqref{S:slot}, $\theta_\alpha=-\mu\,\omega_\psi$.
Hence, $p\nmid\mu$, and every slot of $\psi$ has the valuation class of $\mu$,
because $v_L(N_\psi)=p\Z$. Let $q_1\in\{1,\dots,p-1\}$ with $q_1\mu\equiv s_1\pmod
p$, and set $h:=\bar w^{-q_1}$. By Theorem~\ref{thm:kato-fil}(c), there
is $\varphi_0\in\fil_{s_1}H^1(L)$ with $f_{\varphi_0}=h$, and by~\eqref{S:slot},
\[
\theta_{(\varphi_0,b),s_1}=h\dlog\bar w+\mu s_1^{-1}dh
=hs_1^{-1}(s_1-\mu q_1)\dlog\bar w=0.
\]
By~\eqref{S:ann}, there is $\varphi\in\Ann(b)$ with $\varphi-\varphi_0\in
\fil_{s}H^1(L)$. Set $\chi:=\psi+\varphi$. Then $\chi\in\Spl(\alpha,L)$ has
the slot $b$, so that $\psi\approx\chi$, and $\sw(\chi)=s_1$ with $f_\chi=h$,
because $\sw(\psi)=s<s_1$. By~\eqref{S:types}, $\chi$ is totally ramified.

Let $\mu'\in\Z$ with $p\nmid\mu'$, and let $m\in\Fpx$ with $m\mu'\equiv\mu$.
Choose $\nu\in N_\chi$ with $v_L(\nu)\equiv\mu'-\mu\pmod p$, which is possible
by~\eqref{S:types}. Then $b':=b\nu$ is a slot of $\chi$ of valuation class
$\mu'$. Since $(\chi,b')=\alpha\in\fil_sH^2(L)$,
\eqref{S:ann} applied to $\chi$, $b'$, and $\ell=s_1$ gives $\varphi'\in\Ann(b')$
with $\chi-\varphi'\in\fil_sH^1(L)$. Set $\psi'':=\chi-\varphi'$. Then
$\psi''\in\Spl(\alpha,L)$ has the slot $b'$, so that $\chi\approx\psi''$, and
$\sw(\psi'')=s$ by~\eqref{S:lower}. By~\eqref{S:types}, $\psi''$ is fierce, and
all its slots have the valuation class $\mu'$. If $m'$ is an integer with
$mm'\equiv1$, then $b^{m'}$ is a slot of $m\psi$, of valuation class
$m'\mu\equiv\mu'$. By~\eqref{S:slot},
\[
\theta_\alpha=-\mu'\omega_{\psi''}=-\mu'\omega_{m\psi}.
\]
Hence, the Kato pairs of $\psi''$ and $m\psi$ at level $s$ agree, since both
have second component $0$, and $\sw(\psi''-m\psi)<s$. By~\eqref{S:lower-levels},
$\psi''\approx m\psi$. Thus, $\psi\approx\chi\approx\psi''\approx m\psi$. As
$\mu'$ runs over the integers prime to $p$, $m=\mu/\mu'$ runs over $\Fpx$.
\end{proof}

\begin{proposition}\label{prop:floor}
Assume that $(p-1)\nmid e$, and let $\alpha\in\Br(L)[p]$ be cyclic, with
$\sw(\alpha)=\lfloor e'\rfloor$. Then $\alpha$ is flexible.
\end{proposition}

\begin{proof}
Set $s:=\lfloor e'\rfloor$. By Lemma~\ref{lem:flex-floor}, $p\nmid s$ and $s<e'$.
Let $\psi\in\Spl(\alpha,L)$ be non-zero. By~\eqref{S:bound}
and~\eqref{S:lower}, $\sw(\psi)=s$. By Proposition~\ref{prop:steinberg}(b) and
Theorem~\ref{thm:Hp}, $G(\alpha,L)=H(\kappa,Y_\psi)=\Fpx$.
\end{proof}

\begin{proposition}\label{prop:rigid}
Assume that $(p-1)\mid e$ and $\zeta_p\notin L$, and let $\alpha\in\Br(L)[p]$
be cyclic, with $\sw(\alpha)=e'$. Then $G(\alpha,L)=\{1\}$.
\end{proposition}

\begin{proof}
Let $\psi\in\Spl(\alpha,L)$ be non-zero. By~\eqref{S:bound}
and~\eqref{S:lower}, $\sw(\psi)=e'$. By~\eqref{S:types}, $f_\psi=0$,
$L(\psi)/L$ is fierce, and $v_L(N_\psi)=p\Z$. Hence, all slots of $\psi$ have
the same valuation class $\mu(\psi)\in\Z/p$. Let $b=\pi^\mu w$ be a
slot. By~\eqref{S:slot}, $\theta_\alpha=-\mu\,\omega_\psi$, and since
$\theta_\alpha\neq0$, we get $\mu(\psi)\neq0$. If $\psi_1$ and $\psi_2$ are
joined by an exact link, they have a common slot, hence
$\mu(\psi_1)=\mu(\psi_2)$. If $m\in\Fpx$ and $mm'\equiv1$, then $b^{m'}$ is a
slot of $m\psi$, hence $\mu(m\psi)=m^{-1}\mu(\psi)$. Thus, $\psi\approx m\psi$
implies $\mu(\psi)=m^{-1}\mu(\psi)$, that is, $m=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(b)]
Let $\alpha\in\Br(L)[p]$ and $\chi\in\Spl(\alpha,L)$. By
Lemma~\ref{lem:G-subgroup}(f) and Theorem~\ref{thm:D}(a), the set $G_\chi(\alpha,L)$ of
Theorem~\ref{thm:D}(b) is the group $G(\alpha,L)$, independent of $\chi$. Set
$s:=\sw(\alpha)$, so that $s\le\lfloor e'\rfloor$ by~\eqref{S:bound}. If
$\alpha=0$, then any two characters are linked by the slot $1$, hence
$G(\alpha,L)=\Fpx$. If $\zeta_p\in L$, then $G(\alpha,L)=\Fpx$ by
Lemma~\ref{lem:zeta-flexible}(b). Let $\alpha\neq0$ and
$\zeta_p\notin L$. If $s<\lfloor e'\rfloor$, then $G(\alpha,L)=\Fpx$ by
Proposition~\ref{prop:below-top}. Let $s=\lfloor e'\rfloor$. If $(p-1)\nmid e$,
then $G(\alpha,L)=\Fpx$ by Proposition~\ref{prop:floor}. If $(p-1)\mid e$, then $s=e'$,
and $G(\alpha,L)=\{1\}$ by Proposition~\ref{prop:rigid}. Thus, $G(\alpha,L)=\{1\}$ exactly when
$(p-1)\mid e$, $\zeta_p\notin L$, and $\sw(\alpha)=e'$, and $G(\alpha,L)=\Fpx$
otherwise.
\end{proof}

\subsection{Loops on clean models}\label{ssec:flex-loops}

Let $K$ be a finite extension of $\Qp$, let $F$ be a function field in one
variable over $K$, let $\alpha\in\Br(F)[p]$, and let $\Xc$ be a model of $F$
on which $\mathcal{D}_\alpha$ has strict normal crossings
(Definition~\ref{def:curves} and Lemma~\ref{lem:models}(c)). Let $Q$ be a node of $\Xc$. By
Lemma~\ref{lem:multiplicities}, the completed local ring $R_Q$ has regular
parameters $x,y$ with $p=\varepsilon x^{e_1}y^{e_2}$, $\varepsilon\in
R_Q^\times$, $e_1,e_2\ge1$, such that the two components through $Q$ are
$C_1=\{x=0\}$ and $C_2=\{y=0\}$ near $Q$. Let $\kappa(Q)$ be the residue field of
$R_Q$, and let $\bar\varepsilon(Q)\in \kappa(Q)^\times$ be the residue of
$\varepsilon$. The branch field $F_{\wp_1}$ of $\wp_1=(Q,C_1)$ is the
completion of $F_Q$ along $x$. It is a two-dimensional local field with
uniformizer $x$, with $e(F_{\wp_1})=e_1$, and with residue field
$\kappa(Q)((\bar y))$ (Lemma~\ref{lem:multiplicities}), and symmetrically for
$\wp_2=(Q,C_2)$.

\begin{lemma}\label{lem:zeta-node}
Let $Q$ be a node as above, and let $\wp$ be either branch at $Q$. Then
$\zeta_p\in F_\wp$ if and only if $\zeta_p\in F_Q$, if and only if
$(p-1)\mid e_1$, $(p-1)\mid e_2$, and $-\bar\varepsilon(Q)\in
\kappa(Q)^{\times(p-1)}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:zeta-criterion}, applied to $R_Q$ and to the valuation ring of $F_\wp$,
$\zeta_p$ lies in $F_Q$, respectively $F_\wp$, if and only if $-p$ is a
$(p-1)$-th power there. Since $p-1$ is prime to the residue characteristic and
$R_Q$ is complete, a unit of $R_Q$ is a $(p-1)$-th power if and only if its
residue is.

Suppose that $-p=c^{p-1}$ with $c\in F_Q$. Then $c\in R_Q$, since $R_Q$ is
normal. Since $R_Q$ is factorial and $x$, $y$ are prime elements, comparing
the $x$-adic and $y$-adic valuations gives $(p-1)\mid e_1$ and $(p-1)\mid e_2$,
and then $c=x^{e_1/(p-1)}y^{e_2/(p-1)}c_0$ with $c_0^{p-1}=-\varepsilon$.
Hence, $-\bar\varepsilon(Q)\in \kappa(Q)^{\times(p-1)}$. Conversely, under these
conditions, $-\varepsilon$ is a $(p-1)$-th power in $R_Q$, and so is
$-p=-\varepsilon x^{e_1}y^{e_2}$.

Let $\wp=\wp_1$, the case of $\wp_2$ being symmetric. In $F_{\wp}$, we have
$-p=(-\varepsilon y^{e_2})x^{e_1}$, where $-\varepsilon y^{e_2}$ is a unit with
residue $-\bar\varepsilon\,\bar y^{e_2}\in \kappa(Q)((\bar y))$. Here
$\bar\varepsilon\in \kappa(Q)[[\bar y]]^\times$ is the restriction of $\varepsilon$
to $C_1$, with constant term $\bar\varepsilon(Q)$. By Hensel's lemma, $-p$ is a
$(p-1)$-th power in $F_\wp$ if and only if $(p-1)\mid e_1$ and
$-\bar\varepsilon\,\bar y^{e_2}$ is a $(p-1)$-th power in $\kappa(Q)((\bar y))$. By
the $\bar y$-adic valuation and Hensel's lemma in $\kappa(Q)[[\bar y]]$, the latter
holds if and only if $(p-1)\mid e_2$ and $-\bar\varepsilon(Q)\in
\kappa(Q)^{\times(p-1)}$.
\end{proof}

\begin{lemma}\label{lem:sw-branch}
Let $Q$ be a node as above, let $C$ be one of the two components of $\Xc_s$
through $Q$, and let $\wp=(Q,C)$. Then $\sw(\alpha_{F_C})=\sw(\alpha_{F_\wp})$
and $e(F_\wp)=v_C(p)$.
\end{lemma}

\begin{proof}
We may assume that $C=C_1$, the case of $C_2$ being symmetric. Then
$F_C\subseteq F_\wp$ (Lemma~\ref{lem:patching-fields}), and $x$ is a
uniformizer of both fields. Hence, $e(F_\wp)=v_x(p)=v_C(p)$. By
Lemma~\ref{lem:clean-local}(b), the residue field $\kappa(Q)((\bar y))$ of
$F_\wp$ is separable over $\kappa(C)$, and \cite[Lemma~6.2]{Kato1989} gives
$\sw(\alpha_{F_C})=\sw(\alpha_{F_\wp})$.
\end{proof}

\begin{theorem}\label{thm:norigid}
Let $K$, $F$, $\Xc$, and $\alpha$ be as above, and assume that $\alpha$ is clean
at every closed point of $\Xc$. Then every cycle of the reduction graph of $\Xc$
contains a branch $\wp$ such that $\alpha_{F_\wp}$ is flexible.
\end{theorem}

\begin{proof}
The reduction graph is bipartite, with the components of $\Xc_s$ on one side
and the nodes on the other, and its edges are the branches at nodes. A node $Q$
lies on exactly two components, each of which is regular at $Q$
(Lemma~\ref{lem:snc-fiber}), hence $Q$ has
exactly two edges, $\wp_1$ and $\wp_2$. Every cycle passes through some node
$Q$ and uses both of its edges. It therefore suffices to show that at every node
$Q$, at least one of $\alpha_{F_{\wp_1}}$ and $\alpha_{F_{\wp_2}}$ is flexible.

Since $\alpha$ is clean at $Q$, $\alpha_{F_Q}$ is cyclic by
Lemma~\ref{lem:localcyc-model} and Theorem~\ref{thm:localcyc}. Restricting a character in $\Spl(\alpha,F_Q)$ to
$F_{\wp_i}$ shows that $\Spl(\alpha,F_{\wp_i})\neq\emptyset$, so that
$G(\alpha,F_{\wp_i})$ is defined. Suppose that neither branch is flexible. By
Theorem~\ref{thm:D}(b), for $i=1,2$, we have $(p-1)\mid e_i$,
$\zeta_p\notin F_{\wp_i}$, and $\sw(\alpha_{F_{\wp_i}})=e_i'$, where
$e_i'=pe_i/(p-1)$. Thus, by Lemma~\ref{lem:sw-branch}, the Swan conductor
$\sw(\alpha_{F_{C_i}})$ of $\alpha$ along $C_i$ is $e_i'$, and both branches at $Q$ are at the top level. Since $\alpha$ is clean
at $Q$ and both branches at $Q$ are wild of level $e_i'$, which is divisible
by $p$, the node $Q$ is of type~(f) in Proposition~\ref{prop:clean-types}. Hence, $\zeta_p\in F_Q$. Since
$F_Q\subseteq F_{\wp_1}$ (Lemma~\ref{lem:patching-fields}), this contradicts
$\zeta_p\notin F_{\wp_1}$.
\end{proof}

\begin{remark}\label{rem:norigid-forest}
The proof of Theorem~\ref{thm:norigid} shows that at most one of the two
branches at each node is rigid. A rigid branch at $Q$ requires
$\zeta_p\notin F_Q$, a condition made explicit by Lemma~\ref{lem:zeta-node}.
\end{remark}

\section{A worked example}\label{sec:example}

We run the proof of Theorem~\ref{thm:A} on one class over $\Q_7(t)$. The class is a sum of two symbols, it is wild along the closed fiber, and no character of the constant field splits it. Here $p=7$ and $\mu_7\not\subset\Q_7$. We need one blow-up to get a normal crossings divisor and one more to make the class clean. On every component and at every closed point, a splitting character can be written down. One presentation of the class works on two components of the closed fiber and fails on the third, where a second splitting character is used. A single exact link at one branch joins the two characters, and patching produces the global character.

Let $F=\Q_7(t)$. Let $\chiun\in\Hq1{\Q_7}$ be the unramified character that reduces to $[1)\in\Hq1{\mathbb{F}_7}$. Let $K_z\subset\Q_7(\zeta_{49})$ be the subfield of degree $7$ over $\Q_7$. It is the splitting field of
\[
x^7-21x^5-21x^4+91x^3+112x^2-84x-97,
\]
the minimal polynomial of the Gaussian period of $\zeta_{49}$ over $\{\pm1,\pm18,\pm30\}\subset(\Z/49)^\times$. By local class field theory, the norm group of $\Q_7(\zeta_{49})$ is $7^{\Z}(1+49\Z_7)$, and $K_z$ is the fixed field of the image of $\mu_6$ in $(\Z/49)^\times$. Hence, $\Nm_{K_z/\Q_7}(K_z^\times)=7^{\Z}\mu_6(1+49\Z_7)$, which contains $7$ but not $8$. Let $\chi_z\in\Hq1{\Q_7}$ be the character of $K_z/\Q_7$, normalized so that $(\chi_z,8)=(\chiun,7)$. Then $(\chi_z,7)=0$.

Let $L$ be the completion of $F$ at a component of multiplicity $1$ of the closed fiber of a regular model, or a branch field of such a component. As in the last paragraph of \S\ref{ssec:kato-setting}, Theorem~\ref{thm:kato-rsw}, Lemma~\ref{lem:rsw-unit}, and Lemma~\ref{lem:symbol-calculus} hold, with the same proofs, for every henselian discrete valuation field of characteristic $0$ whose residue field $\kappa$ has characteristic $p$ and satisfies $[\kappa:\kappa^p]\le p$, since Part~I of \cite{Kato1989} treats every henselian discrete valuation field. We use them for $\Q_7$ and for $L$.

\begin{lemma}\label{lem:worked-chiz}
Over $\Q_7$ and over $L$, the character $\chi_z$ has Swan conductor $1$ and Kato pair $(0,1)$ with respect to $7$.
\end{lemma}

\begin{proof}
The norm group of $K_z/\Q_7$ contains $1+49\Z_7$ but not $8$. Hence, $\chi_z$ has conductor $2$ \cite[Ch.~XV, \S2, Thm.~1, Cor.~2]{Serre1979} and Swan conductor $1$ over $\Q_7$ \cite[Prop.~6.8]{Kato1989}. Its Kato pair with respect to $7$ is $(0,f)$ with $f\in\mathbb{F}_7$, since $\Omega^1_{\mathbb{F}_7}=0$. By Theorem~\ref{thm:kato-rsw}(c) with $a=1$, $(\chi_z,8)=(\iota[f),7)$, and the normalization gives $(\iota[f),7)=(\chiun,7)=(\iota[1),7)$. By the injectivity of $\lambda_7$, $[f-1)=0$, hence $f-1=g^7-g$ for some $g\in\mathbb{F}_7$, and $f=1$. Since $L/\Q_7$ has ramification index $1$ and a separable residue field extension, $\chi_z$ also has Swan conductor $1$ and Kato pair $(0,1)$ with respect to $7$ over $L$ \cite[Lemma~6.2]{Kato1989}.
\end{proof}

For $f\in F$, let $\vartheta_f\in\Hq1F$ be the character defined before Proposition~\ref{prop:prescribed-rsw}, and use the notation $\pi_\zeta$, $F'$, $\Delta$, $\chi_{\mathrm{cyc}}$, and $N_\sigma$ of that construction.

\begin{lemma}\label{lem:worked-vartheta}
Let $f=7Z$ with $Z$ in the complete local ring $R$ of a regular model at a closed point. Then $\vartheta_f$ is unramified on $\Spec R$, and its value at the closed point is $[\bar Z)$.
\end{lemma}

\begin{proof}
The character $\vartheta_f$ is unramified on $\Spec R$ by Proposition~\ref{prop:prescribed-rsw}(a) with $a=b=0$. For $\sigma\in\Delta$, since $\pi_\zeta^6=-7$, we have $1-\sigma(\pi_\zeta)f=1+(\zeta-1)^7z_\sigma$ with $\bar z_\sigma=\chi_{\mathrm{cyc}}(\sigma)\bar Z$, because $\sigma(\pi_\zeta)/\pi_\zeta\equiv\chi_{\mathrm{cyc}}(\sigma)$ and $\pi_\zeta/(\zeta-1)\equiv1$. The substitution $X=1+(\zeta-1)S$ in the proof of Proposition~\ref{prop:prescribed-rsw} shows that $\kum(1+(\zeta-1)^7z_\sigma)$ is unramified with value $[\bar z_\sigma)$. Since $\sum_\sigma N_\sigma\chi_{\mathrm{cyc}}(\sigma)\equiv1\pmod 7$, the restriction of $\vartheta_f$ to $F'$ has value $[\bar Z)$. Restriction to $F'$ is injective, because $[F':F]$ is prime to $7$.
\end{proof}

\begin{example}\label{ex:worked}
Let
\[
\alpha=(\chi_z,t)+(\chiun,t-7)\in\Br(F)[7],\qquad
\Theta=\vartheta_{7t/(t-7)},\qquad
\vartheta=\vartheta_{(t-7)/t},
\]
and set
\[
\chi_A=\chi_z+\Theta,\qquad \psi=\vartheta+2\chiun .
\]
\begin{enumerate}
\item The residues of $\alpha$ at $t=0$, $t=7$, and $t=\infty$ are $\chi_z$, $\chiun$, and $-\chi_z-\chiun$. Hence, $\alpha\neq0$, and $\alpha\neq(\chi,b)$ for every $\chi\in\Hq1{\Q_7}$ and $b\in F^\times$.
\item Let $\Xc_1$ be the blow-up of $\PP^1_{\Z_7}$ at the point $t=7=0$, and let $\Xc$ be the blow-up of $\Xc_1$ at the point $t_1-1=7=0$ of the exceptional curve, where $t_1=t/7$. The closed fiber of $\Xc$ is $C'+E+E_2$, a chain with nodes $N_1=C'\cap E$ and $N_2=E\cap E_2$. Here $C'$ is the strict transform of the closed fiber with coordinate $\bar t$, $E$ has coordinate $\bar t_1$, and $E_2$ has coordinate $\bar w$, where $w=(t-7)/49$. All multiplicities are $1$, and $\alpha$ is clean on $\Xc$.
\item The class $\alpha$ is wild of Swan conductor $1$ along $C'$ and $E$, with $\theta_{C'}=\dlog\bar t$ and $\theta_E=\dlog\bar t_1$ with respect to $7$. It is tame along $E_2$, where $\alpha=(\iota[\bar w+2),7)+\iota[\dlog\bar w]$.
\item For every closed point $Q$ of $C'\cup E$, we have $\alpha_{F_Q}=(\chi_A,8t/7)$. For every closed point $Q$ of $E_2$ other than $N_2$, we have $\alpha_{F_Q}=(\psi,(t-7)^4)$. The same identities hold over $F_{C'}$, $F_E$, and $F_{E_2}$.
\item Over $F_{E_2}$, we have $\alpha\neq(\chi_A,8t/7)$. At the branch $\wp$ of $E_2$ at $N_2$, the characters $\chi_A$ and $\psi$ are linked in $\Spl(\alpha,F_\wp)$.
\item There is $\chi\in\Spl(\alpha,F)$ whose restriction to $F_{C'}$ and $F_E$ is $\chi_A$ and whose restriction to $F_{E_2}$ is $\psi$. Hence, $\alpha$ is cyclic, and $\ind\alpha=7$.
\end{enumerate}
\end{example}

\begin{proof}[Verification]
(a) The residue of $(\chi,b)$ at a point of degree one is $v(b)\chi$, and the residues at $\infty$ follow from $\sum\partial=0$. If $\alpha=(\chi,b)$ with $\chi$ constant, all residues would lie in $\mathbb{F}_7\chi$. But $\chi_z$ and $\chiun$ are linearly independent, because $\chi_z$ is ramified.

(b) On $\PP^1_{\Z_7}$, the horizontal curves $t=0$ and $t=7$ meet the closed fiber at the same point $(7,t)$, hence $\cD$ is not a normal crossings divisor there. After the first blow-up, $t=0$ meets $E$ at $Q_0=\{t_1=0\}$, and $t=7$ meets $E$ at $Q_1=\{t_1=1\}$. The point $N_1$ is $\bar t_1=\infty$ on $E$ and $\bar t=0$ on $C'$, with local equation $ts=7$ for $s=7/t$. The second blow-up at $Q_1$ creates $E_2$. Near $N_2$, let $y=t_1-1$ and $r=7/y=1/w$. Then $7=ry$, $E=\{r=0\}$, and $E_2=\{y=0\}$. The curve $t=7$ meets $E_2$ at $Q_w=\{w=0\}$, and $t=\infty$ meets $C'$ at $Q_\infty=\{\bar t=\infty\}$. By Lemma~\ref{lem:tree}(b), the reduction graph is a tree.

(c) Over $F_{C'}$, the unit $(t-7)/t=1-7/t$ is a principal unit and $\chiun$ is unramified, hence $\alpha=(\chi_z+\chiun,t)$. Lemma~\ref{lem:symbol-calculus}(c) with the pair $(0,1)$ of Lemma~\ref{lem:worked-chiz} gives $\theta_{C'}=\dlog\bar t$. Over $F_E$, we have $t=7t_1$ and $t-7=7(t_1-1)$, hence
\[
\alpha=(\chi_z,t_1)+(\chiun,7)+(\chiun,t_1-1),
\]
since $(\chi_z,7)=0$. Thus, $\theta_E=\dlog\bar t_1$. Over $F_{E_2}$, we have $t=7(1+7w)$ and $t-7=49w$. Theorem~\ref{thm:kato-rsw}(c) and Lemma~\ref{lem:worked-chiz} give $(\chi_z,1+7w)=(\iota[\bar w),7)$, and $(\chiun,49w)=(\iota[2),7)+\iota[\dlog\bar w]$.

We check cleanness with~\eqref{eq:clean-local}, where the datum is taken with respect to the local equation of the branch. Replacing $7$ by $7\eta$ multiplies the datum by $\bar\eta$, by Lemma~\ref{lem:rsw-unit} with $n=1$. At $Q_1$ on $\Xc_1$, $E=\{7=0\}$ and the other branch is horizontal, and with $\bar y=\bar t_1-1$,
\[
\theta_E=\frac{d\bar y}{1+\bar y}=\frac{\bar y}{1+\bar y}\,\dlog\bar y .
\]
Thus, $g(Q_1)=0$, and $\alpha$ is not clean at $Q_1$.

On $\Xc$, the equation of $E$ at $N_2$ is $r=7y^{-1}$, hence $\theta_E=(1+\bar y)^{-1}\dlog\bar y$ there, and $g(N_2)=1$. At $N_1$, the equations are $s=7t^{-1}$ for $C'$ and $t=7s^{-1}$ for $E$. Hence, $\theta_{C'}=\bar t^{-1}\dlog\bar t$ and $\theta_E=-\bar s^{-1}\dlog\bar s$, with $g(N_1)=1$ and $-1$. At $Q_\infty$ and $Q_0$, the coefficient of $\dlog$ is $-1$ and $1$. At every other point of $C'\cup E$, the form $\theta$ has no zero.

Hence, $\alpha$ is clean, and Proposition~\ref{prop:clean-types} gives the types. The smooth points of $C'$ and $E$ have type (b), and $Q_\infty$ and $Q_0$ have type (c). The node $N_1$ has type (e), with both levels equal to $1$ and hence generic, and $N_2$ has type (d). The points of $E_2$ other than $N_2$, including $Q_w$, have type (a). Theorems~\ref{thm:smooth-points}, \ref{thm:crossings}, \ref{thm:nodes-generic}, and~\ref{thm:tame-points} cover these points, and part~(d) of Example~\ref{ex:worked} gives explicit splitting characters.

(d) Let $\beta=\alpha-(\chi_A,8t/7)$. Since $(\chi_z,8)=(\chiun,7)$ and $(\chi_z,7)=0$,
\[
\beta=\Bigl(\chiun,\frac{t-7}{7}\Bigr)-\Bigl(\Theta,\frac{8t}{7}\Bigr).
\]
Let $Q\neq N_2$ be a closed point of $C'\cup E$. Then $7t/(t-7)=7Z$ with $Z=t/(t-7)\in R_Q$, hence $\Theta$ is unramified on $\Spec R_Q$, with value $\tau_Q=[\bar Z(Q))$, by Lemma~\ref{lem:worked-vartheta}. Thus, $\tau_Q=\chiun$ on $C'$, including $N_1$ and $Q_\infty$, and $\tau_{Q_0}=0$. Both terms of $\beta$ are symbols with a character of $\Hq1{R_Q}$. The residue of $\beta$ along a height-one prime $\mathfrak p$ is $v_{\mathfrak p}((t-7)/7)\chiun-v_{\mathfrak p}(8t/7)\tau_Q$. It is $-\chiun+\tau_Q=0$ along $C'$ and along $t=\infty$, it is $0$ along $E$, and it is $-\tau_{Q_0}=0$ along $t=0$. By Corollary~\ref{cor:Br-R-zero}, $\beta_{F_Q}=0$.

Over $F_E$, the slot $8t_1$ has residue $\bar t_1$, $\Theta$ is unramified with residue $[\bar t_1/(\bar t_1-1))$, and
\[
\beta=\iota\Bigl[\dlog(\bar t_1-1)-\frac{\bar t_1}{\bar t_1-1}\dlog\bar t_1\Bigr]=0 .
\]
Over $F_{C'}$, $\Theta=\chiun$ and $\beta=0$ in the same way.

The character $\Theta$ is wild along $E_2$. At a closed point of $E_2$ with $\bar w\ne0,\infty$, write $f=7t/(t-7)=7\cdot7^{-1}Z$ with $Z=(1+7w)/w$. Proposition~\ref{prop:prescribed-rsw}(a), with $x=7$ and $a=1$, gives the Kato pair $(d\bar w/\bar w^2,1/\bar w)$ of $\Theta$ with respect to $7$ over the branch field of $E_2$ at that point, hence over $F_{E_2}$ by \cite[Lemma~6.2]{Kato1989}. Hence, by Lemma~\ref{lem:worked-chiz}, $\chi_A$ has Kato pair $(d\bar w/\bar w^2,1+1/\bar w)$ over $F_{E_2}$, and by \cite[Lemma~6.2]{Kato1989} also over the branch field $F_\wp$ of $E_2$ at $N_2$, whose residue field is $\mathbb{F}_7((\bar r))$ with $\bar r=1/\bar w$.

The slot is $8t/7=1+7(1+8w)$, and Theorem~\ref{thm:kato-rsw}(c) gives, over $F_{E_2}$,
\[
(\chi_A,8t/7)=\bigl(\iota[\bar w+2+\bar w^{-1}),7\bigr)+\iota[\dlog\bar w],\qquad \beta=-\bigl(\iota[\bar w^{-1}),7\bigr).
\]
Over $F_\wp$, we have $\beta=-(\iota[\bar r),7)=0$, because $\bar r=\AS(\varrho)$ for some $\varrho\in\mathbb{F}_7[[\bar r]]$, by Hensel's lemma, where $\AS(\varrho)=\varrho^7-\varrho$.

Along $E$ at $N_2$, the computation over $F_E$ applies. The class $\beta$ vanishes over $F_\wp$, by the computation above, and it is unramified at every height-one prime of $R_{N_2}$ other than those of $E$ and $E_2$, since $(t-7)/7=y$, $8t/7=8(1+y)$, and $\Theta$ is unramified off $ry$ by Proposition~\ref{prop:prescribed-rsw}(a). Hence, $\beta_{F_{N_2}}=0$ by Corollary~\ref{cor:Br-R-zero}.

For $E_2$, let $\gamma=\alpha-(\psi,(t-7)^4)$. Since $4\psi=\chiun+4\vartheta$, we have $\gamma=(\chi_z,t)-4(\vartheta,t-7)$. Along $E_2$, $(t-7)/t=7Z$ with $Z=w/(1+7w)$, hence $\vartheta$ is unramified with residue $[\bar w)$, by Lemma~\ref{lem:worked-vartheta}. Over $F_{E_2}$,
\[
\gamma=(\iota[\bar w),7)-8(\iota[\bar w),7)-4\iota[\bar w\dlog\bar w]=0,
\]
since $8\equiv1$ and $\bar w\dlog\bar w=d\bar w$. Along $t=7$, $(\chi_z,t)$ is unramified, and the residue of $(\vartheta,t-7)$ is the specialization $\vartheta_0=0$. At a closed point of $E_2$ other than $N_2$, $\gamma$ is thus unramified at every height-one prime, and $\gamma=0$ by Corollary~\ref{cor:Br-R-zero}.

(e) Over $F_{E_2}$, the computation in (d) gives $\alpha-(\chi_A,8t/7)=-(\iota[1/\bar w),7)$, which is non-zero, because $1/\bar w$ has a simple pole at $\bar w=0$ and hence $[1/\bar w)\neq0$ in $\Hq1{\mathbb{F}_7(\bar w)}$. Moreover, $\chi_A$ is wild along $E_2$ and $\psi$ is unramified there, hence the two local characters are not multiples of each other over $F_\wp$.

Over $F_\wp$, the character $\chi_A$ has Swan conductor $1$, hence $F_\wp(\chi_A)/F_\wp$ is totally ramified by~\eqref{S:types}. Thus, $\chi_A$ has a slot $c$ with $v_\wp(c)=1$. Write $c=7v$ with $v$ a unit. Since $\alpha$ is tame, Lemma~\ref{lem:symbol-calculus}(c) gives
\[
0=\theta_{(\chi_A,c),1}=\Bigl(1+\frac1{\bar w}\Bigr)\dlog\bar v-\frac{d\bar w}{\bar w^2},
\]
hence $\dlog\bar v=\dlog\bigl(\bar w/(\bar w+1)\bigr)$ and $\bar v\equiv(1+\bar r)^{-1}$ modulo $\kappa^{\times7}$. Then
\[
(\psi,c)=\bigl(\iota[\bar w+2),7\bigr)+\iota\bigl[(\bar w+2)\dlog\bar v\bigr].
\]
The residue of $(\bar r^{-1}+2)\cdot(-1)(1+\bar r)^{-1}d\bar r$ at $\bar r=0$ is $-1$, and so is the residue of $\dlog\bar w=-\dlog\bar r$. By Schmid's formula \cite[Ch.~XIV, \S5, Prop.~15 and Cor.]{Serre1979}, the invariant of a class $[h\dlog g]$ in $\Br(\mathbb{F}_7((\bar r)))[7]$ is the residue of $h\dlog g$, up to a universal sign. Hence, $\iota[(\bar w+2)\dlog\bar v]=\iota[\dlog\bar w]$, and $(\psi,c)=\alpha=(\chi_A,c)$. The link is exact, with scalar $1$.

(f) By (d), $\chi_A\in\Spl(\alpha,F_{N_2})$, and $\chi_A$ is linked to itself along $E$ and to $\psi$ along $E_2$, by (e). Lemma~\ref{lem:moving}(b) gives $\chi_{N_2}\in\Spl(\alpha,F_{N_2})$ with restriction $\chi_A$ to the branch of $E$ and $\psi$ to the branch of $E_2$.

Proposition~\ref{prop:patches}, applied to $\chi_A$ on $C'$ and $E$ and to $\psi$ on $E_2$, gives patches $U_{C'}$, $U_E$, and $U_{E_2}$ with characters that restrict to $\chi_A$, $\chi_A$, and $\psi$ over $F_{C'}$, $F_E$, and $F_{E_2}$, hence over every branch field, which contains these fields.

Let $\Pcal$ be the complement of their union, which contains $N_1$ and $N_2$. At $Q\in\Pcal$, take $\chi_A$ on $C'\cup E$, $\chi_{N_2}$ at $N_2$, and $\psi$ on $E_2$. These lie in $\Spl(\alpha,F_Q)$ by (d), and they agree on every branch with the patch characters. Proposition~\ref{prop:hhk-chars} gives $\chi\in\Hq1F$ with these restrictions, and Lemma~\ref{lem:glue} gives $\chi\in\Spl(\alpha,F)$. Finally, $\alpha\neq0$ by (a), and $\alpha=(\chi,c)$ for some $c\in F^\times$. Hence, $\ind\alpha=7$.
\end{proof}

\begin{remark}\label{rem:worked}
Every step above is explicit except four. The patches come from Proposition~\ref{prop:patches}. The character $\chi_{N_2}$ comes from the approximation in Lemma~\ref{lem:moving}(a). The slot $c$ in (e) exists because $\chi_A$ is totally ramified over $F_\wp$, but we do not write it down. The global $\chi$ comes from patching, and it is known only through its restrictions to the fields $F_Q$ and $F_U$ used in (f). In the proof of Theorem~\ref{thm:lgp}, \hyp{Components} and \hyp{Points} hold with restrictions of the two global characters $\chi_A$ and $\psi$. A single explicit link at one branch replaces \hyp{Branches}, and \hyp{Loops} holds because the reduction graph is a tree.
\end{remark}

\part{Other base fields and applications}
\section{Proof of Theorem~\ref{thm:C}}\label{sec:thmC}

This section uses from Part~I Lemmas~\ref{lem:albert}, \ref{lem:dvf-cyclic}, and~\ref{lem:moving}, Proposition~\ref{prop:matching}, the cleaning of \S\ref{sec:clean} in its case~(2), Lemma~\ref{lem:localcyc-model}, Theorem~\ref{thm:localcyc}, and Theorem~\ref{thm:D}(a), and nothing from \S\ref{sec:flex}. In place of Theorem~\ref{thm:lgp}, we prove a local--global principle on blow-ups of $\Spec R$ (Theorem~\ref{thm:lgp-local}). Its conditions \hyp{Components}, \hyp{Points}, and \hyp{Branches} are verified as in the proof of Theorem~\ref{thm:A}. Condition \hyp{Loops} is empty, because the exceptional fiber is a tree (Lemma~\ref{lem:local-models}). Patching on the exceptional fiber goes through the refinements of patching of Harbater, Hartmann, and Krashen \cite{HHK2015b}.

Throughout this section, $R$ is a two-dimensional complete regular local ring of mixed characteristic $(0,p)$ with maximal ideal $\mathfrak{m}$ and finite residue field $k$, and $F=\Frac R$. Except in the first paragraph of the proof of Theorem~\ref{thm:C}, which also covers $p=2$, the prime $p$ is odd. The ring $R$ is excellent, since it is a complete noetherian local ring \cite[\S32, p.~260]{Matsumura1989}, and it is factorial \cite[Thm.~20.3]{Matsumura1989}.

\subsection{Blow-ups of \texorpdfstring{$\Spec R$}{Spec R}}

Let $\beta\colon\Xc\to\Spec R$ be a composite of finitely many blow-ups of closed points. Then $\Xc$ is regular, and the exceptional curve of each blow-up is isomorphic to $\PP^1$ over the residue field of its center \cite[Thm.~8.1.19]{Liu2002}. Since $\beta$ is proper, it maps closed points to the closed point, and $\beta$ is an isomorphism over $\Spec R\smallsetminus\{\mathfrak{m}\}$. Set $\Xc_0=\beta^{-1}(\mathfrak{m})_{\mathrm{red}}$, the \emph{exceptional fiber}. Its \emph{dual graph} has one vertex for each component of $\Xc_0$ and one edge for each closed point at which two components meet.

\begin{lemma}\label{lem:local-models}
Let $D$ be a reduced effective divisor on $\Spec R$ with $V(p)\subseteq D$.
\begin{enumerate}
\item There is a composite $\beta\colon\Xc\to\Spec R$ of finitely many, and at least one, blow-ups of closed points such that $\beta^{-1}(D)_{\mathrm{red}}$ is a strict normal crossings divisor on $\Xc$.
\item Let $\beta$ be as in \textup{(a)}. Every closed point of $\Xc$ lies on $\Xc_0$, every component of $\Xc_0$ is isomorphic to $\PP^1_{k'}$ for a finite extension $k'$ of $k$, and $\Xc_0$ is connected with a tree as dual graph.
\item Let $\beta$ be as in \textup{(a)}, and let $\Xc'\to\Xc$ be the blow-up of a closed point. Then the composite $\Xc'\to\Spec R$ is as in \textup{(a)}.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the local description of the blow-up of a closed point $x$ of a regular two-dimensional scheme given in \S\ref{ssec:clean-blowup}. If $C$ is a curve through $x$ that is regular at $x$, then its strict transform $C'$ is isomorphic to $C$ and meets the exceptional curve $E$ transversally in one point, of residue field $\kappa(x)$. If a reduced divisor is a strict normal crossings divisor at $x$, then its reduced total transform is one at every point of $E$. This proves~(c).

(a) Let $\Xc_1\to\Spec R$ be the blow-up of $\mathfrak{m}$. All further blow-ups are centered at closed points. For such a composite $\Xc\to\Spec R$, let $\cD=\beta^{-1}(D)_{\mathrm{red}}$. Its components are the components of $\Xc_0$, which are regular, and the strict transforms $\Gamma'$ of the components $\Gamma=V(f)$ of $D$. We first make every $\Gamma'$ regular. The ring $B=R/fR$ is a one-dimensional excellent local domain, hence its normalization $\widetilde B$ is a finite $B$-module, and $\widetilde B/B$ has finite length. The strict transform $\Gamma'$ is finite and birational over $\Gamma$, hence $\Gamma'=\Spec B'$ with $B\subseteq B'\subseteq\widetilde B$.

If $\Gamma'$ is singular at a closed point $x$, blow up $x$. The new strict transform is the blow-up of $\Gamma'$ at $x$ \cite[Cor.~8.1.17, Def.~8.1.18]{Liu2002}, and it is not isomorphic to $\Gamma'$, since the maximal ideal of the one-dimensional local domain $\cO_{\Gamma',x}$ is not invertible \cite[Prop.~8.1.12(a)]{Liu2002}. Thus, $B'$ grows strictly, and the length of $\widetilde B/B'$ drops. After finitely many steps, every component of $\cD$ is regular, and it stays regular under further blow-ups.

Now let $C_1$, $C_2$ be distinct components of $\cD$, let $x\in C_1\cap C_2$, and let $f_1,f_2\in\cO_{\Xc,x}$ be local equations. Set $i_x(C_1,C_2)=\operatorname{length}\cO_{\Xc,x}/(f_1,f_2)$. Then $i_x\ge1$, with equality if and only if $C_1$ and $C_2$ meet transversally at $x$. Choose a regular system of parameters $s,t$ at $x$ with $f_1=s$. Then $\cO_{\Xc,x}/(s)$ is a discrete valuation ring with uniformizer $\bar t$, and $i_x=v_{\bar t}(\bar f_2)$.

Blow up $x$. If $i_x=1$, then $C'_1$ and $C'_2$ meet $E$ in distinct points. If $i_x\ge2$, then $f_2\equiv as$ modulo $\mathfrak{m}_x^2$ with $a$ a unit, since $f_2\notin\mathfrak{m}_x^2$. Both strict transforms then pass through the point $x'$ of the chart $\Spec\cO_{\Xc,x}[s/t]$ where $s_1=s/t$ and $t$ vanish. There $C'_1=\{s_1=0\}$, $f_2=tf'_2$ with $f'_2$ a local equation of $C'_2$, and $\cO_{\Xc',x'}/(s_1)\cong\cO_{\Xc,x}/(s)$ with $\bar f'_2=\bar f_2/\bar t$. Hence, $i_{x'}(C'_1,C'_2)=i_x-1$.

Let $r_x$ be the number of components of $\cD$ through $x$, and set
\[
I=\sum_{\{C,C'\}}\ \sum_{x\in C\cap C'}\bigl(i_x(C,C')-1\bigr)\deg x,\qquad J=\sum_x\max(0,r_x-2)\deg x,
\]
where $\deg x=[\kappa(x):k]$. Then $\cD$ is a strict normal crossings divisor if and only if $I=J=0$. Let $x$ be a point at which it is not, and blow up $x$. The curve $E$ meets each strict transform transversally, and only over $x$ do the invariants change. Thus, $I$ drops by $\deg x$ for each pair of components through $x$ with $i_x\ge2$, and does not grow. If there is no such pair, then $r_x\ge3$, the strict transforms of the components through $x$ meet $E$ in distinct points, and $J$ drops by $(r_x-2)\deg x$. Thus, $(I,J)$ drops in the lexicographic order on $\Z_{\ge0}^2$, which is a well-order, and, after finitely many blow-ups, $\cD$ is a strict normal crossings divisor.

(b) A closed point of $\Xc$ maps to $\mathfrak{m}$, hence lies on $\Xc_0$. We prove the rest by induction on the number of blow-ups, for every composite of blow-ups of closed points. On $\Xc_1$, the fiber $\Xc_0$ is $\PP^1_k$.

Assume the assertions, and that $\Xc_0$ is a strict normal crossings divisor. Blow up a closed point $x$, which lies on $\Xc_0$. The new component $E\cong\PP^1_{\kappa(x)}$ meets only the strict transforms of the components through $x$, each in one point, and these strict transforms are isomorphic to the old components. If $x$ lies on one component, the dual graph gains a leaf. If $x$ lies on two components, they meet transversally at $x$, their strict transforms are disjoint over $x$, and the edge of $x$ is subdivided by the vertex $E$. In both cases, the graph remains a tree, and the new exceptional fiber is again a strict normal crossings divisor.
\end{proof}

Let $\alpha\in\Br(F)[p]$. It is the class of an Azumaya algebra over a non-empty open subset of $\Spec R$, hence it ramifies at only finitely many height-one primes of $R$. Let $D_\alpha$ be the union of $V(p)_{\mathrm{red}}$ and of their closures. We say that $\beta\colon\Xc\to\Spec R$ is \emph{adapted to} $\alpha$ if it is as in Lemma~\ref{lem:local-models}(a) for $D=D_\alpha$. In this case, $\Xc$ is as in case~(2) of \S\ref{ssec:clean-setting}. The divisor $\cD=V(p)_{\mathrm{red}}\cup H$ of \S\ref{ssec:clean-setting} is a union of components of $\beta^{-1}(D_\alpha)_{\mathrm{red}}$, hence a strict normal crossings divisor, and Definitions~\ref{def:point-types}--\ref{def:clean} apply on $\Xc$.

\begin{theorem}\label{thm:local-cleaning}
Let $\alpha\in\Br(F)[p]$. There is a morphism $\beta\colon\Xc\to\Spec R$ adapted to $\alpha$ such that $\alpha$ is clean at every closed point of $\Xc$. It is obtained from any morphism adapted to $\alpha$ by blowing up non-clean closed points, in any order.
\end{theorem}

\begin{proof}
A morphism adapted to $\alpha$ exists by Lemma~\ref{lem:local-models}(a). By Lemma~\ref{lem:local-models}(c), blowing up a closed point of $\Xc$ gives again a morphism adapted to $\alpha$. The proof of Theorem~\ref{thm:cleaning} in case~(2) of \S\ref{ssec:clean-setting} shows that after finitely many blow-ups of non-clean closed points, in any order, no non-clean point is left.
\end{proof}

Let $\beta\colon\Xc\to\Spec R$ be adapted to $\alpha$, and let $E_1,\dots,E_s$ be the components of $\Xc_0$. For a closed point $Q$ of $\Xc$, the ring $R_Q$ is the completion of $\cO_{\Xc,Q}$.

For a component $E_i$ through $Q$, the \emph{branch} $\wp=(Q,E_i)$ is the height-one prime of $R_Q$ defined by $E_i$, and $F_\wp$ is the completion of $F_Q$ at the valuation defined by $\wp$. Let $F_{E_i}$ be the completion of $F$ at the discrete valuation defined by $E_i$. Its residue field is the function field of $E_i\cong\PP^1_{k'}$.

\begin{lemma}\label{lem:local-branch-fields}
Let $\beta\colon\Xc\to\Spec R$ be adapted to $\alpha$, let $Q$ be a closed point of $\Xc$, and let $\wp=(Q,E_i)$ be a branch at $Q$.
\begin{enumerate}
\item The ring $R_Q$ is a two-dimensional complete regular local ring of mixed characteristic $(0,p)$ with finite residue field. It has a regular system of parameters $x,y$ in $\cO_{\Xc,Q}$ such that $\cD$ is $\{x=0\}$ or $\{xy=0\}$ near $Q$, $\{x=0\}\subseteq V(p)$, and $p=\varepsilon x^{e_1}y^{e_2}$ with $\varepsilon\in R_Q^\times$, $e_1\ge1$, and $e_2\ge0$.
\item Distinct branches at $Q$ define inequivalent discrete valuations of $F_Q$.
\item The field $F_\wp$ is a two-dimensional local field.
\item The inclusion $\cO_{\Xc,E_i}\subseteq(R_Q)_\wp$ is a local homomorphism of discrete valuation rings, and it induces an inclusion $F_{E_i}\subseteq F_\wp$ compatible with $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:local-models}(b), $Q$ lies on some $E_j\cong\PP^1_{k'}$, hence $\kappa(Q)$ is finite, and $E_j\subseteq V(p)$, since $E_j$ lies over $\mathfrak{m}$. The local ring $\cO_{\Xc,Q}$ is a two-dimensional regular local ring, and $p$ is a non-zero element of its maximal ideal, since $F$ has characteristic $0$ and $Q$ lies over $\mathfrak{m}$. Its completion $R_Q$ is flat over it. Hence, $R_Q$ is a two-dimensional complete regular local ring of mixed characteristic $(0,p)$ with finite residue field. Since $\cD$ is a strict normal crossings divisor and $E_j$ is a component of $\cD$ through $Q$, the ring $\cO_{\Xc,Q}$ has a regular system of parameters $x,y$ such that $\cD$ is $\{x=0\}$ or $\{xy=0\}$ near $Q$, with $\{x=0\}=E_j$ near $Q$. It is also a regular system of parameters of $R_Q$. Since $V(p)\subseteq\cD$, some power of $xy$ lies in $p\cO_{\Xc,Q}$, hence every prime factor of $p$ in the factorial ring $R_Q$ \cite[Thm.~20.3]{Matsumura1989} divides $xy$. The elements $x$ and $y$ are prime in $R_Q$, since $R_Q/xR_Q$ and $R_Q/yR_Q$ are regular \cite[Thm.~14.2]{Matsumura1989}, hence every prime factor of $p$ is associate to $x$ or to $y$. Since $E_j=\{x=0\}$ lies in $V(p)$, we have $p\in xR_Q$, and we get $p=\varepsilon x^{e_1}y^{e_2}$ with $\varepsilon\in R_Q^\times$, $e_1\ge1$, and $e_2\ge0$.

(b) The branch $\wp$ is the set of elements of $R_Q$ of positive valuation for the valuation it defines. Hence, distinct branches define distinct valuation rings of $F_Q$, that is, inequivalent valuations.

(c) Let $x,y$ be as in~(a). The curve $E_i\subseteq V(p)$ is a component of $\cD$ through $Q$. Thus, after exchanging $x$ and $y$ if necessary, $E_i=\{x=0\}$ and $p\in xR_Q$. Then $R_Q/xR_Q\cong \kappa(Q)[[\bar y]]$, since it is a complete discrete valuation ring of characteristic $p$ with residue field $\kappa(Q)$. Hence, the residue field of $F_\wp$ is $\kappa(Q)((\bar y))$, and $F_\wp$ is a two-dimensional local field (Definition~\ref{def:2dlf}).

(d) Since $\wp\cap\cO_{\Xc,Q}$ is the ideal of $E_i$, the inclusion $\cO_{\Xc,E_i}\subseteq(R_Q)_\wp$ is a local homomorphism of discrete valuation rings, and it induces $F_{E_i}\subseteq F_\wp$ compatibly with $F$.
\end{proof}

\subsection{Patching on the exceptional fiber}

For $\chi\in H^1(F)$, let $H_\chi$ be the $F$-variety of \S\ref{sec:lgp}, built from a central simple algebra $A$ with class $\alpha$. Thus, $H_\chi(L)\neq\emptyset$ if and only if $\chi|_L\in\Spl(\alpha,L)$, for every field $L\supseteq F$ \eqref{eq:lgp-H}. It depends only on the extension $F(\chi)$, hence $H_{\lambda\chi}=H_\chi$ for $\lambda\in\Fpx$.

\begin{proposition}\label{prop:local-patching}
Let $\alpha\in\Br(F)[p]$, let $\beta\colon\Xc\to\Spec R$ be adapted to $\alpha$, and for each $i$ let $\chi_i\in H^1(F)$ with $\chi_i|_{F_{E_i}}\in\Spl(\alpha,F_{E_i})$. There is a finite set $\Pcal_0$ of closed points of $\Xc_0$, containing every closed point at which two components of $\beta^{-1}(D_\alpha)_{\mathrm{red}}$ meet, with the following property. Let $\Pcal\supseteq\Pcal_0$ be a finite set of closed points of $\Xc_0$, let $\lambda_1,\dots,\lambda_s\in\Fpx$, and for each $Q\in\Pcal$ let $\chi_Q\in\Spl(\alpha,F_Q)$, such that $\chi_Q|_{F_\wp}=\lambda_i\chi_i|_{F_\wp}$ for every branch $\wp=(Q,E_i)$ with $Q\in\Pcal$. Then $\Spl(\alpha,F)\neq\emptyset$.
\end{proposition}

\begin{proof}
The patches are found by the argument of \cite[Prop.~5.8]{HHK2015}. Patching is not known on $\Xc$ itself. The proof of \cite[Cor.~3.12, Case~I]{HHK2015b} provides it on a normal scheme $\Vhat$ dominating $\Xc$, and the characters are pulled back to $\Vhat$. A module argument replaces \cite[Thm.~3.7]{HHK2009}.

Step 1. Fix $i$, let $E=E_i$, $\chi=\chi_i$, and $H=H_\chi$. Let $\eta$ be the generic point of $E$. Then $R_\eta=\cO_{\Xc,\eta}$ is a discrete valuation ring with uniformizer $s$, its completion $\widehat R_\eta$ has fraction field $F_E$, and $H(F_E)\neq\emptyset$. Choose an affine open subset $H'\subseteq\mathbb{A}^n_F$ of $H$, defined by polynomials $f_1,\dots,f_m$, that contains an $F_E$-point $\hat a$. Replacing $f_j(x)$ by $s^bf_j(s^{-c}x)$ for suitable integers $b,c$, we may assume that $f_j\in R_\eta[x]$ and $\hat a\in\widehat R_\eta^{\,n}$. Let $\widetilde R_\eta$ be the henselization of $R_\eta$. It is a henselian discrete valuation ring of characteristic~$0$ with completion $\widehat R_\eta$. Approximating $\hat a$ modulo a high power of $s$ by an element of $\widetilde R_\eta^{\,n}$ and applying \cite[Thm.~1]{Greenberg1966}, we obtain a common zero $a\in\widetilde R_\eta^{\,n}$ of the $f_j$.

The ring $\widetilde R_\eta$ is a filtered union of local rings of étale $R_\eta$-algebras. Hence, there are an affine open subset $\Spec A\subseteq\Xc$ containing $\eta$ and an étale $A$-algebra $S_0$ such that the coefficients of the $f_j$ lie in $A$, $a\in S_0^n$, $f_j(a)=0$ in $S_0$, and $S_0\to\widetilde R_\eta$ is an $A$-algebra homomorphism. Its composite with $\widetilde R_\eta\to\kappa(\eta)$ is defined over the coordinate ring of a non-empty open subset of $E\cap\Spec A$, since $S_0$ is of finite type over $A$. Thus, there is a non-empty open subset $U_i\subseteq E\cap\Spec A$, meeting no other component of $\beta^{-1}(D_\alpha)_{\mathrm{red}}$, together with a section $\sigma$ of $\Spec S_0\times_{\Spec A}U_i\to U_i$. Set $A_i=A$. We claim the following.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item[$(\ast)$] Let $B$ be a domain that is complete for a radical ideal $I$, and let $A_i\to B$ be an injective homomorphism such that the image of $\Spec(B/I)\to\Spec A_i$ lies in $U_i$. Then $\chi_i|_{\Frac B}\in\Spl(\alpha,\Frac B)$, where $F=\Frac A_i\subseteq\Frac B$.
\end{itemize}
Indeed, since $B/I$ is reduced, $\Spec(B/I)\to\Spec A_i$ factors through $U_i$, and $\sigma$ gives a section of $\Spec(S_0\otimes_{A_i}B/I)\to\Spec(B/I)$. The morphism $\Spec(S_0\otimes_{A_i}B)\to\Spec B$ is étale, hence smooth, and the section lifts to a section over $\Spec B$ \cite[Lemma~4.5]{HHK2009}, that is, to an $A_i$-algebra homomorphism $S_0\to B$. The image of $a$ is a zero of the $f_j$ in $B$. Hence, $H'(\Frac B)\neq\emptyset$, and $\chi_i|_{\Frac B}\in\Spl(\alpha,\Frac B)$ by \eqref{eq:lgp-H}.

Let $\Pcal_0$ be the union of the finite sets $E_i\smallsetminus U_i$. It contains every point at which $E_i$ meets another component of $\beta^{-1}(D_\alpha)_{\mathrm{red}}$. Let $\Pcal$, $\lambda_i$, and $\chi_Q$ be as in the statement. Then $E_i\smallsetminus\Pcal\subseteq U_i$, and $\Xc_0$ is the disjoint union of $\Pcal$ and the sets $E_i\smallsetminus\Pcal$.

Step 2. By \cite[Thm.~29.4(iii)]{Matsumura1989} and its proof, $R$ contains a complete regular local ring $A_0=W(k)[[y]]$, with $y\in\mathfrak{m}$ and residue field $k$, over which $R$ is a finite module. Thus, $F$ is a finite separable extension of $\Frac A_0$, and $R$ is the integral closure of $A_0$ in $F$, since $R$ is normal. Let $T=W(k)$, let $\widehat X=\PP^1_T$, and let $P_0$ be the closed point $p=y=0$ of $\widehat X$, so that $\widehat R_{P_0}=A_0$. This is the situation of \cite[Cor.~3.12]{HHK2015b}, in whose notation $\xi=P_0$, $E=F$, $S=R$, and $D=D_\alpha$.

The proof of its Case~I starts from a regular scheme $\widehat V^*$ with a birational projective morphism to $\Spec S$ on which the inverse image of $D$ is a normal crossings divisor. It uses $\widehat V^*$ only through \cite[Prop.~3.6]{HHK2015b}, which allows any normal such $\widehat V^*$, and through that property of the inverse image of $D$. We take $\widehat V^*=\Xc$. The morphism $\beta$ is projective, as a composite of blow-ups of closed points \cite[Cor.~3.3.32(b)]{Liu2002}. The proof gives a normal integral scheme $\Vhat$, a birational projective morphism $f\colon\Vhat\to\Xc$, and a finite set $\mathcal{Q}$ of closed points of the reduced closed fiber $V$ of $\Vhat\to\Spec R$, such that patching holds \cite[Def.~2.9]{HHK2015b} for the injective diamond
\[
\Bigl(F\le\prod_{Q'\in \mathcal{Q}}F_{Q'},\ \prod_{U'\in\mathcal{W}}F_{U'}\le\prod_{\wp'\in\mathcal{B}}F_{\wp'}\Bigr),
\]
where $\mathcal{W}$ is the set of connected components of $V\smallsetminus \mathcal{Q}$ and $\mathcal{B}$ the set of branches of $V$ at the points of $\mathcal{Q}$. The fields are defined as in \cite[\S3.1]{HHK2015b}, whose definitions carry over to $\Vhat$ \cite[p.~10422]{HHK2015b}. In particular, $\Rhat_{U'}$ is the $p$-adic completion of the ring $R_{U'}$ of rational functions regular at every point of $U'$. The fiber $V$ is a curve, since $\beta$ is not an isomorphism.

By \cite[Rem.~3.13]{HHK2015b}, we may enlarge $\mathcal{Q}$ so that it meets every component of $V$ and contains every singular point of $V$ and every point of $V$ that lies on the strict transform $E'_i$ of some $E_i$ and maps to $\Pcal$. The last set is finite, since $E'_i\to E_i$ is finite. Then every $U'\in\mathcal{W}$ is an affine open subset of one component of $V$. Each component of $V$ is either some $E'_i$, which maps onto $E_i$, or a curve that $f$ contracts to a closed point of $\Xc_0$. Hence, for every $\xi\in \mathcal{Q}\sqcup\mathcal{W}$, either $f(\xi)$ is a point $Q_0\in\Pcal$, or $f(\xi)\subseteq E_i\smallsetminus\Pcal\subseteq U_i$ for a unique $i$.

Step 3. Let $Q$ be a closed point of $\Xc$ and $Q'$ a closed point of $\Vhat$ with $f(Q')=Q$. We show that $\cO_{\Xc,Q}\to\Rhat_{Q'}$ extends to an injective homomorphism $R_Q\to\Rhat_{Q'}$. It extends continuously, since $\mathfrak{m}_Q$ maps into $\mathfrak{m}_{Q'}$. Let $\Vhat_Q=\Vhat\times_\Xc\Spec R_Q$. The projection $\Vhat_Q\to\Vhat$ is flat, hence the generic point of every irreducible component of $\Vhat_Q$ maps to the generic point of $\Vhat$. Thus, no component lies in the fiber over the closed point of $\Spec R_Q$.

Since $\Xc$ is normal, $f$ is an isomorphism over the complement of a closed subset of codimension at least two \cite[Cor.~4.4.3(b)]{Liu2002}, that is, of finitely many closed points. Hence, $\Vhat_Q\to\Spec R_Q$ is an isomorphism over the punctured spectrum, which is irreducible with generic point $(0)$. Therefore, $\Vhat_Q$ is irreducible, its generic point lies over $(0)$, and its local ring there is $F_Q$.

The fiber of $\Vhat_Q\to\Vhat$ over $Q'$ is $\Spec(\kappa(Q')\otimes_{\cO_{\Xc,Q}}R_Q)=\Spec \kappa(Q')$, a single point $Q''$. The map $R_Q\to\cO_{\Vhat_Q,Q''}$ is injective, because its composite with the map to $F_Q$ is. The flat local homomorphism $\cO_{\Vhat,Q'}\to\cO_{\Vhat_Q,Q''}$ satisfies $\mathfrak{m}_{Q'}\cO_{\Vhat_Q,Q''}=\mathfrak{m}_{Q''}$ and has trivial residue extension. Hence, it induces isomorphisms modulo all powers of the maximal ideals, and $\Rhat_{Q'}$ is the completion of $\cO_{\Vhat_Q,Q''}$. Thus, $R_Q\to\Rhat_{Q'}$ is injective, and it induces $F_Q\subseteq F_{Q'}$.

Let $U'\in\mathcal{W}$ with $f(U')=\{Q\}$. Every element of $\mathfrak{m}_Q$ vanishes on $U'$, hence lies in the radical of $p\Rhat_{U'}$, whose quotient is the coordinate ring of $U'$ \cite[Lemma~3.3(a)]{HHK2015b}. Thus, a power of $\mathfrak{m}_Q$ maps into $p\Rhat_{U'}$, and $\cO_{\Xc,Q}\to\Rhat_{U'}$ extends continuously to $R_Q\to\Rhat_{U'}$. For a closed point $Q''\in U'$, its composite with $\Rhat_{U'}\to\Rhat_{Q''}$ \cite[Rem.~3.2(a)]{HHK2015b} is continuous and agrees with the injective map above on $\cO_{\Xc,Q}$, hence $F_Q\subseteq F_{U'}$.

Let $Q'\in \mathcal{Q}$ with $f(Q')=Q$, and let $\wp'$ be a branch of $V$ at $Q'$, a height-one prime of the normal domain $\Rhat_{Q'}$. If $\wp'$ lies on a curve contracted to $Q$, then $\mathfrak{m}_Q$ maps into $\wp'$. If $\wp'$ lies on $E'_i$, then $\wp'\cap\cO_{\Xc,Q}$ is the ideal of $E_i$. In the second case, let $x,y$ be as in Lemma~\ref{lem:local-branch-fields}(a), exchanged if necessary so that $E_i=\{x=0\}$ near $Q$. Then $x\in\wp'$, and $R_Q\to\Rhat_{Q'}$ induces a homomorphism $R_Q/xR_Q\to\Rhat_{Q'}/\wp'$ into a domain. Its kernel is a prime ideal of the discrete valuation ring $R_Q/xR_Q$, whose maximal ideal is generated by the image of $y$. Since $y\notin x\cO_{\Xc,Q}=\wp'\cap\cO_{\Xc,Q}$, the kernel is zero. Hence, $\wp'\cap R_Q=xR_Q$, which is the branch $\wp=(Q,E_i)$. Then $(R_Q)_\wp\to(\Rhat_{Q'})_{\wp'}$ is a local homomorphism of discrete valuation rings, and it induces $F_\wp\to F_{\wp'}$, compatibly with $F_Q\subseteq F_{Q'}\subseteq F_{\wp'}$ by construction.

Step 4. For $\xi\in \mathcal{Q}\sqcup\mathcal{W}$, set $\chi_\xi=\chi_{Q_0}|_{F_\xi}$ if $f(\xi)=\{Q_0\}$ with $Q_0\in\Pcal$, and $\chi_\xi=\lambda_i\chi_i|_{F_\xi}$ if $f(\xi)\subseteq U_i$. Then $\chi_\xi\in\Spl(\alpha,F_\xi)$. In the first case, this holds since $\chi_{Q_0}\in\Spl(\alpha,F_{Q_0})$ and $F_{Q_0}\subseteq F_\xi$. In the second case, apply $(\ast)$ to $B=\Rhat_{Q'}$ with $I=\mathfrak{m}_{Q'}$ if $\xi=Q'$, and to $B=\Rhat_{U'}$ with $I$ the radical of $p\Rhat_{U'}$ if $\xi=U'$. In both cases, $A_i$ maps into $B$, since the elements of $A_i$ are regular on $f^{-1}(\Spec A_i)$, and $\Spec(B/I)$ maps onto $f(\xi)\subseteq U_i$.

We check that $\chi_{Q'}|_{F_{\wp'}}=\chi_{U'}|_{F_{\wp'}}$ for every branch $\wp'$ at $Q'\in \mathcal{Q}$, where $U'$ is the element of $\mathcal{W}$ adjacent to $\wp'$. If $f(Q')\in U_i$, then $f(U')\subseteq U_i$, since $U_i$ meets no other $E_j$. Both characters are restrictions of $\lambda_i\chi_i$, and the maps of the diamond are compatible with $F$. Now let $f(Q')=Q_0\in\Pcal$. If $\wp'$ lies on a curve contracted to $Q_0$, then $f(U')=\{Q_0\}$, and both characters are restrictions of $\chi_{Q_0}$. The two maps $R_{Q_0}\to\Rhat_{\wp'}$, through $\Rhat_{Q'}$ and through $\Rhat_{U'}$, agree on $\cO_{\Xc,Q_0}$, and both are continuous for the $\mathfrak{m}_{Q_0}$-adic topology, since $\mathfrak{m}_{Q_0}$ maps into $\wp'$. Hence, they agree. If $\wp'$ lies on $E'_i$, then $f(U')\subseteq U_i$, and $\wp'$ lies over $\wp=(Q_0,E_i)$. By Step~3 and the hypothesis,
\[
\chi_{Q'}|_{F_{\wp'}}=\bigl(\chi_{Q_0}|_{F_\wp}\bigr)\big|_{F_{\wp'}}=\bigl(\lambda_i\chi_i|_{F_\wp}\bigr)\big|_{F_{\wp'}}=\lambda_i\chi_i|_{F_{\wp'}}=\chi_{U'}|_{F_{\wp'}}.
\]
The constant group $\Z/p$ is a linear algebraic group over $F$, as a closed subgroup of $\GL_p$. By \cite[Thm.~2.8(c)]{HHK2015b}, patching holds for $\Z/p$-torsors. Let $T_\xi$ be a $\Z/p$-torsor over $F_\xi$ of class $\chi_\xi$. On each $F_{\wp'}$, the torsors from the two adjacent vertices have the same class, hence are isomorphic. A choice of isomorphisms is a patching problem, and its solution is a torsor over $F$ whose class $\chi$ satisfies $\chi|_{F_\xi}=\chi_\xi$ for every $\xi\in \mathcal{Q}\sqcup\mathcal{W}$.

Step 5. Write $F_1=\prod_{Q'\in \mathcal{Q}}F_{Q'}$, $F_2=\prod_{U'\in\mathcal{W}}F_{U'}$, and $F_0=\prod_{\wp'\in\mathcal{B}}F_{\wp'}$. Let $N$ be the étale $F$-algebra cut out by $\chi$. It is a field of degree $p$ if $\chi\neq0$, and the product of $p$ copies of $F$ if $\chi=0$. Let $\mathcal{A}=A\otimes_FN$, and let $n=\deg A$. For $j\in\{0,1,2\}$, the algebra $N_j=N\otimes_FF_j$ is a finite product of fields, and $\alpha$ is split over each of them by Step~4, since $F_1\to F_0$. Hence, $\mathcal{A}\otimes_FF_j\cong\operatorname{End}_{N_j}(M_j)$ for a free $N_j$-module $M_j$ of rank $n$, which is a free $F_j$-module of rank $np$.

The $\mathcal{A}\otimes_FF_0$-modules $M_1\otimes_{F_1}F_0$ and $M_2\otimes_{F_2}F_0$ are free of rank $n$ over $N_0$, hence isomorphic, factor by factor over the fields of $N_0$. Choose an isomorphism $\phi$. Since patching holds for free modules \cite[Thm.~2.8(a)]{HHK2015b}, there is an $F$-vector space $M$ with isomorphisms $M\otimes_FF_j\cong M_j$ compatible with $\phi$.

For $b\in\mathcal{A}$, multiplication by $b$ on $M_1$ and $M_2$ is compatible with $\phi$. Since the patching functor is fully faithful, it comes from a unique $F$-linear endomorphism of $M$, and by uniqueness $M$ becomes an $\mathcal{A}$-module with $M\otimes_FF_j\cong M_j$ as $\mathcal{A}\otimes_FF_j$-modules. This is the argument of \cite[Lemma~2.10(b)]{HHK2015b}.

Let $e$ be a primitive idempotent of $N$, and $N_e=eN$. Then $eM$ is a module over $e\mathcal{A}=A\otimes_FN_e$, a central simple $N_e$-algebra of degree $n$. Since $eM\otimes_FF_1\cong eM_1$ is free of rank $n$ over $N_e\otimes_FF_1$, we get $\dim_{N_e}eM=n$. The homomorphism $A\otimes_FN_e\to\operatorname{End}_{N_e}(eM)$ is injective, since its source is simple, and both sides have dimension $n^2$ over $N_e$. Hence, $\alpha$ is split by $N_e$. If $\chi\neq0$, then $N_e=F(\chi)$, and if $\chi=0$, then $N_e=F$. In both cases, $\chi\in\Spl(\alpha,F)$.
\end{proof}

\begin{theorem}\label{thm:lgp-local}
Let $\alpha\in\Br(F)[p]$, and let $\beta\colon\Xc\to\Spec R$ be adapted to $\alpha$. Assume the following conditions.
\begin{itemize}[labelindent=\parindent,leftmargin=!,labelwidth=6.6em,align=left]
\item[\hyp{Components}] $\alpha_{F_E}$ is cyclic for every component $E$ of $\Xc_0$.
\item[\hyp{Points}] $\alpha_{F_Q}$ is cyclic for every closed point $Q$ of $\Xc$.
\item[\hyp{Branches}] $\Spl(\alpha,F_\wp)$ is chain-connected for every branch $\wp$ of $\Xc_0$.
\end{itemize}
Then $\alpha$ is cyclic.
\end{theorem}

\begin{proof}
For each $i$, choose $\psi_i\in\Spl(\alpha,F_{E_i})$ by \hyp{Components}. By Lemma~\ref{lem:moving}(a), applied with $L=F$, $r=1$, and $b=1$, there is $\chi_i\in H^1(F)$ with $\chi_i|_{F_{E_i}}=\psi_i$. Let $\Pcal_0$ be the finite set given by Proposition~\ref{prop:local-patching}, and set $\Pcal=\Pcal_0$.

Let $Q\in\Pcal$. The branches of $\Xc_0$ at $Q$ are the $(Q,E_i)$ with $Q\in E_i$. For each of them, $\chi_i|_{F_\wp}\in\Spl(\alpha,F_\wp)$, since $F_{E_i}\subseteq F_\wp$ compatibly with $F$, by Lemma~\ref{lem:local-branch-fields}(d). The proofs of Lemma~\ref{lem:moving} and Proposition~\ref{prop:matching} use only that $F_Q$ is a field of characteristic $0$ and that the $F_\wp$ are its completions at pairwise inequivalent discrete valuations, which holds by Lemma~\ref{lem:local-branch-fields}(b). Hence, Proposition~\ref{prop:matching}, applied to an element of $\Spl(\alpha,F_Q)$ given by \hyp{Points}, with \hyp{Branches}, gives $\chi_Q\in\Spl(\alpha,F_Q)$ and scalars $m_\wp\in\Fpx$ with $\chi_Q|_{F_\wp}=m_\wp\chi_i|_{F_\wp}$ for every branch $\wp=(Q,E_i)$.

Let $\Gamma$ be the bipartite graph with vertex set $\Pcal\sqcup\{E_1,\dots,E_s\}$ and one edge from $Q$ to $E_i$ for each branch $(Q,E_i)$ with $Q\in\Pcal$. Every point at which two components of $\Xc_0$ meet lies in $\Pcal$ and on exactly two components. Thus, $\Gamma$ is obtained from the dual graph of $\Xc_0$ by subdividing every edge once and attaching finitely many leaves. By Lemma~\ref{lem:local-models}(b), $\Gamma$ is a tree.

Fix a vertex $\xi_0$, and define $\lambda_\xi\in\Fpx$ by induction on the distance to $\xi_0$: set $\lambda_{\xi_0}=1$, and if $\xi$ is joined to its parent by the edge $\wp=(Q,E_i)$, choose $\lambda_\xi$ so that $\lambda_Qm_\wp=\lambda_{E_i}$. Since every edge is the parent edge of exactly one vertex, this relation holds on every edge. Then $\lambda_Q\chi_Q\in\Spl(\alpha,F_Q)$ and $(\lambda_Q\chi_Q)|_{F_\wp}=\lambda_{E_i}\chi_i|_{F_\wp}$ for every branch $\wp=(Q,E_i)$ with $Q\in\Pcal$. By Proposition~\ref{prop:local-patching}, with $\lambda_i=\lambda_{E_i}$, the set $\Spl(\alpha,F)$ is non-empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $D$ be a central division algebra of prime degree $\ell$ over $F$. If $\ell=2$, then $D$ is a quaternion algebra, hence cyclic. Let $\ell\neq p$. The ring $R$ is a two-dimensional henselian excellent local domain, and its residue field $k$ is finite, hence perfect and B1 \cite[Ex.~2.3(2)]{Hu2013}. By \cite[Thm.~3.13]{Hu2013}, the class of $D$, which has index $\ell$, is the class of a cyclic algebra of degree $\ell$, hence $D$ is cyclic. If $p=2$, every prime $\ell$ is $2$ or different from $p$, and the proof is complete.

Let $\ell=p$, which is odd, and let $\alpha\in\Br(F)[p]$ be the class of $D$. By Theorem~\ref{thm:local-cleaning}, there is $\beta\colon\Xc\to\Spec R$ adapted to $\alpha$ such that $\alpha$ is clean at every closed point of $\Xc$. Let $E$ be a component of $\Xc_0$. The field $F_E$ is complete for a discrete valuation, and its residue field $\kappa$ is the function field of $E\cong\PP^1_{k'}$. Thus, $\kappa=k'(t)$ and $\kappa^p=k'(t^p)$, since the finite field $k'$ is perfect, hence $[\kappa:\kappa^p]=p$. Since $\alpha$ has index $p$, the index of $\alpha_{F_E}$ divides $p$. If $\alpha_{F_E}=0$, then $0\in\Spl(\alpha,F_E)$. Otherwise, $\alpha_{F_E}$ is the class of a central division algebra of degree $p$ over $F_E$, which is cyclic by Lemma~\ref{lem:dvf-cyclic}, and $\alpha_{F_E}$ is cyclic by Lemma~\ref{lem:albert}(c). Hence, \hyp{Components} holds. Condition \hyp{Points} holds by Lemma~\ref{lem:localcyc-model} and Theorem~\ref{thm:localcyc}, applied to $R_Q$ at every closed point $Q$. Every branch field is a two-dimensional local field by Lemma~\ref{lem:local-branch-fields}(c), and $p\alpha=0$, hence \hyp{Branches} holds by Theorem~\ref{thm:D}(a). By Theorem~\ref{thm:lgp-local}, $\alpha$ is cyclic, and $D$ is cyclic by Lemma~\ref{lem:albert}(c).
\end{proof}

\begin{corollary}\label{cor:FQ-cyclic}
Let $K$ be a finite extension of $\Qp$, let $\Xc$ be a model of a regular projective curve over $K$, and let $Q$ be a closed point of $\Xc$. Then every central division algebra of prime degree over $F_Q$ is cyclic, and every class in $\Br(F_Q)[p]$ of index dividing $p$ is cyclic.
\end{corollary}

\begin{proof}
The point $Q$ lies on the closed fiber, since $\Xc$ is proper over $\mathcal{O}_K$, and $\kappa(Q)$ is a finite extension of the residue field of $K$. The ring $R_Q$ is the completion of the two-dimensional regular local ring $\cO_{\Xc,Q}$, hence a two-dimensional complete regular local ring. Since $\Xc$ is flat over $\mathcal{O}_K$, the element $p$ is not a zero divisor in $\cO_{\Xc,Q}$, nor in its flat extension $R_Q$. Thus, $R_Q$ has mixed characteristic $(0,p)$ and finite residue field, and the first assertion is Theorem~\ref{thm:C}. Let $\gamma\in\Br(F_Q)[p]$ have index dividing $p$. If $\gamma=0$, then $0\in\Spl(\gamma,F_Q)$. Otherwise, $\gamma$ is the class of a central division algebra of degree $p$, which is cyclic, and $\Spl(\gamma,F_Q)\neq\emptyset$ by Lemma~\ref{lem:albert}(c).
\end{proof}

\section{Equal characteristic: proof of Theorem~\ref{thm:B}}\label{sec:charp}

This section proves Theorem~\ref{thm:B}. In degree $\ell\neq p$, it follows
from the work of Hu, and degree $2$ is classical. In degree $p$, the
proof of Theorem~\ref{thm:A} applies with few changes. There are no roots of unity of order $p$, hence no top level, no
Kummer theory, and no descent from $L(\zeta_p)$. Every class of period $p$ is a
class of differential forms, and the Artin--Schreier identities replace the
Steinberg relation. Two things are new. The class $\alpha$ may be wildly
ramified along horizontal curves, and these curves are spectra of complete
discrete valuation rings, with one closed point each. Moreover, the openness of
$p$-th powers fails in characteristic $p$, and it is replaced by the openness of
norm groups.

The list below records, for each result of
Sections~\ref{sec:prelim}--\ref{sec:flex} used in the proof of
Theorem~\ref{thm:A}, whether in characteristic $p$ it holds verbatim, holds
with the same proof after a stated change, has a new proof, is replaced, or is
not needed. The new proofs and the replacements are given in
\S\S\ref{ssec:charp-kato}--\ref{ssec:charp-flex}.

\subsection{Setting}

Except in the first paragraph of the proof of Theorem~\ref{thm:B}, which
treats $p=2$, the prime $p$ is odd. For a field $M$ of
characteristic $p$, $a\in M$, and $b\in M^\times$, we use the Artin--Schreier
character $[a)$ and the class $[a,b)=([a),b)$ of
Definition~\ref{def:spl}(e). We write $\AS(a)=a^p-a$ for the
Artin--Schreier map. By
\cite[Thm.~9.2.4, Prop.~9.2.5]{GilleSzamuely2017}, there is an isomorphism
\begin{equation}\label{eq:charp-forms}
\Omega^1_M\big/\bigl(dM+\AS\Omega^1_M\bigr)\xrightarrow{\ \sim\ }\Br(M)[p],
\qquad f\dlog g\mapsto[f,g),
\end{equation}
where $\AS\colon\Omega^1_M\to\Omega^1_M/dM$ is the additive map with
$\AS(f\dlog g)=(f^p-f)\dlog g$. Indeed, the cited isomorphism sends $a\,db$ to
the class of the cyclic algebra $[ab,b)$ of
\cite{GilleSzamuely2017}, which is $\pm[ab,b)$ in our notation with a sign
independent of $a$ and $b$, and composing with $-1$ if necessary gives
\eqref{eq:charp-forms}. It is natural in $M$. We write $[\omega]$ for the class
of $\omega\in\Omega^1_M$. In the same way,
$H^3(M):=H^3(M,\Z/p(2))\cong\Omega^2_M/(d\Omega^1_M+\AS\Omega^2_M)$, with
$\{[f),g,h\}\mapsto f\dlog g\wedge\dlog h$ \cite[(1.3)]{Kato1989}, and
$H^1(M)=M/\AS M$.

Kato's results quoted in \S\ref{sec:kato} are proved in \cite{Kato1989} for
henselian discretely valued fields of residue characteristic $p$, of either
characteristic \cite[\S\S1--6]{Kato1989}. Let $L$ be a henselian discretely
valued field of characteristic $p$, with valuation ring $\OL$, uniformizer
$\pi$, and residue field $\kappa$ with $[\kappa:\kappa^p]=p$. Then the definitions \eqref{eq:kato-fil} and
\eqref{eq:kato-test}, the lifting $\iota$ and the injectivity of $\lambda_\pi$
\cite[(1.4)]{Kato1989}, Theorem~\ref{thm:kato-rsw}, the rules
\eqref{eq:rule-unit} and~\eqref{eq:rule-pi}, Lemma~\ref{lem:rsw-unit}, and
Lemma~\ref{lem:symbol-calculus}(a), (b), (c), and~(e) hold for $L$, with the
same references and proofs \cite[Def.~2.1, Thm.~5.1, Prop.~6.3,
(6.3.1)]{Kato1989}. The same holds for Lemma~\ref{lem:base-change} and
Lemma~\ref{lem:tame-classes}(a). Part~(b) of that lemma is not needed. There
is no top level, and we set
$e'=\infty$. Thus, a wild level $n$ is \emph{generic} if $p\nmid n$ and
\emph{fierce} if $p\mid n$.

Let $K$ be a local field of characteristic $p$, and let $F$ be a function field
in one variable over $K$. Models of $F$ over $\cO_K\cong\Fq[[s]]$, the divisor
$\cD=\cD_\alpha=(\Xc_s)_{\mathrm{red}}\cup H_\alpha$, and the branch fields are
as in \S\ref{sec:prelim}. A model exists in characteristic $p$ by
\cite[Thm.~8.3.44, Cor.~8.3.45]{Liu2002}, as in the proof of
Lemma~\ref{lem:models}, which does not use the characteristic.

\subsection{Changes to Part~I}

\begin{enumerate}[labelindent=\parindent,leftmargin=*]
\item \S\ref{sec:prelim}. Definitions~\ref{def:spl}, \ref{def:linked},
  \ref{def:exact}, \ref{def:curves}, and~\ref{def:patching}, and
  Lemmas~\ref{lem:G-subgroup}, \ref{lem:constant-field}, \ref{lem:models},
  and~\ref{lem:patching-fields} hold verbatim. Lemma~\ref{lem:albert}(a)--(c)
  hold verbatim. Part (d) is replaced by Albert's theorem: a central division
  algebra of degree $p$ over a field $L$ of characteristic $p$ is cyclic if it
  is split by $L(c^{1/p})$ for some $c\in L\smallsetminus L^p$
  \cite[Ch.~VII, Thm.~26]{Albert1961}. In Lemma~\ref{lem:multiplicities}, the
  statements on branch fields hold verbatim, with $\kappa=k((\bar y))$ the
  residue field of every branch field, and the statements on $v(p)$ are void.
\item \S\ref{sec:lgp}. The local--global principle holds over a complete
  discrete valuation ring of characteristic $p$
  (Theorem~\ref{thm:lgp-charp}). Proposition~\ref{prop:hhk-chars},
  Lemma~\ref{lem:glue}, Propositions~\ref{prop:matching}
  and~\ref{prop:ob-forest}, and Lemma~\ref{lem:moving}(c) hold verbatim.
  Kummer descent is not used.
  Lemma~\ref{lem:moving}(a) is replaced by Lemma~\ref{lem:charp-ann}(b), and
  Lemma~\ref{lem:moving}(b) needs the change described in the proof of
  Theorem~\ref{thm:lgp-charp}. Lemmas~\ref{lem:component-pbasis}
  and~\ref{lem:dvf-cyclic} hold verbatim, and Proposition~\ref{prop:patches}
  holds with the same proof. Proposition~\ref{prop:components} is not needed.
\item \S\ref{sec:kato}. The statements listed in the setting above hold for
  every henselian discretely valued field of characteristic $p$ whose residue
  field $\kappa$ satisfies $[\kappa:\kappa^p]=p$.
  Theorem~\ref{thm:kato-fil} and the description of the graded pieces are
  replaced by Lemma~\ref{lem:charp-kato}, which also gives all data
  explicitly. Definition~\ref{def:inv} holds with the same proof, by
  Lemma~\ref{lem:charp-kato}(d). Lemma~\ref{lem:symbol-calculus}(d) and
  Definition~\ref{def:top-residue} have no analogue. Definition~\ref{def:levels}
  holds with $e'=\infty$, without the Kummer filtration.
\item \S\ref{sec:rings}. Kato's integrality theorem
  (Theorem~\ref{thm:kato-integrality}) holds verbatim, since
  \cite[Thm.~7.1, (7.3.1), Prop.~7.3]{Kato1989} are stated for excellent
  regular local rings whose residue field has a finite $p$-basis, in any
  characteristic. In characteristic $p$, $H^q(K_A,\Q/\Z(q-1))$ is Kato's group
  $H^q(K_A)$ \cite[(1.2)]{Kato1989}, which is $\Br(K_A)$ for $q=2$. Lemma~\ref{lem:kato-unramified} is replaced by
  Lemma~\ref{lem:charp-unramified}. Corollary~\ref{cor:Br-R-zero} holds for
  $k[[x,y]]$ with the same proof. Saito's reciprocity law (Theorem~\ref{thm:saito}) is replaced by
  Kato's complex \cite[(7.5)]{Kato1989}, \cite[Prop.~1.7]{Kato1986}, and the
  rest of \S\ref{sec:rings} is replaced by the normal form of
  Lemma~\ref{lem:charp-normal}.
\item \S\ref{sec:clean}. All definitions, Lemmas~\ref{lem:clean-local}
  and~\ref{lem:thetaC}, Lemma~\ref{lem:kato-compare}(a) and~(b),
  Lemma~\ref{lem:blowup}, and the proof of Theorem~\ref{thm:cleaning} hold, also
  for wild horizontal curves, with Lemma~\ref{lem:charp-unramified} in place of
  Lemma~\ref{lem:kato-unramified} (Theorem~\ref{thm:charp-cleaning}).
  Proposition~\ref{prop:clean-types} is replaced by
  Proposition~\ref{prop:charp-clean-types}. Lemma~\ref{lem:kato-compare}(c)
  and Proposition~\ref{prop:wildwild-survive} are not needed.
\item \S\S\ref{sec:onewild}--\ref{sec:wildwild}. These are replaced by
  Theorem~\ref{thm:charp-localcyc}, which has a new proof.
  Lemma~\ref{lem:localcyc-model} holds with the same proof, with $\Xc_s$ in
  place of $V(p)$, without the factorization of $p$, and with the setting of
  Theorem~\ref{thm:charp-localcyc}, for $R_Q\cong\kappa(Q)[[x,y]]$, in place
  of the first paragraph of \S\ref{ssec:wildwild-localcyc}.
\item \S\ref{sec:chain}. Theorem~\ref{thm:D}(a) holds over every complete
  discretely valued field of characteristic $p$ with residue field $k((u))$
  (Theorem~\ref{thm:charp-chain}). Propositions~\ref{prop:unramified-differences}
  and~\ref{prop:tame-chain} and Theorem~\ref{thm:nottingham} hold verbatim.
  Lemma~\ref{lem:annihilators}(a) is replaced by
  Lemma~\ref{lem:charp-ann}(a), Lemma~\ref{lem:annihilators}(b) has a new
  proof, Proposition~\ref{prop:kummer-norms} is replaced by the statements
  (a$'$) and (b$'$) in the proof of Theorem~\ref{thm:charp-chain}, and Lemmas~\ref{lem:leading}, \ref{lem:lower}, and~\ref{lem:lower2}
  hold with the same proofs after a change of notation. Lemma~\ref{lem:descent}
  is not needed.
\item \S\ref{sec:flex}. Only \hyp{Loops} is needed, and it holds on every model on
  which \hyp{Points} holds, because every cyclic class over a branch field of characteristic $p$ is
  flexible (Proposition~\ref{prop:as-flexible}). This replaces
  Theorem~\ref{thm:norigid} and makes the rest of \S\ref{sec:flex}
  unnecessary.
\end{enumerate}

\subsection{Kato's theory in characteristic \texorpdfstring{$p$}{p}}\label{ssec:charp-kato}

Let $M$ be a henselian discretely valued field of characteristic $p$, with
valuation ring $\cO_M$, maximal ideal $\mathfrak m_M$, and uniformizer $\pi$.
Let $\Omega_{\cO_M}(\log)$ be the $\cO_M$-submodule of $\Omega^1_M$ generated
by $\dlog\pi$ and by $\dlog w$ for $w\in\cO_M^\times$.

\begin{lemma}\label{lem:charp-small}
The module $\Omega_{\cO_M}(\log)$ contains $d\cO_M$, and
\begin{equation}\label{eq:charp-small}
\mathfrak m_M\,\Omega_{\cO_M}(\log)\subseteq\AS\Omega^1_M .
\end{equation}
\end{lemma}

\begin{proof}
Every $x\in\cO_M$ is a unit or satisfies $1+x\in\cO_M^\times$, and
$dx=x\dlog x$, respectively $dx=(1+x)\dlog(1+x)$. This proves the first
assertion. If $z\in\mathfrak m_M$, then
$X^p-X-z$ has a root $x\in\mathfrak m_M$ by Hensel's lemma, hence
$z\dlog g=\AS(x\dlog g)$ for $g\in\{\pi\}\cup\cO_M^\times$. This
proves~\eqref{eq:charp-small}.
\end{proof}

\begin{lemma}\label{lem:charp-kato}
Let $L$ be a complete discretely valued field of characteristic $p$, with
valuation ring $\OL$, uniformizer $\pi$, and residue field $\kappa$ with
$[\kappa:\kappa^p]=p$. Fix a coefficient field $\kappa\subseteq\OL$ and
$b\in\kappa\smallsetminus\kappa^p$, and set $\OmegaLog=\OL\dlog\pi+\OL\,db$.
\begin{enumerate}
\item One has $\Omega^1_L=L\,d\pi\oplus L\,db$, and $\OmegaLog$ is the module
  $\Omega_{\OL}(\log)$ defined above.
\item Let $n\ge1$ and $x\in\OL$. Then $[\pi^{-n}x)\in\fil_nH^1(L)$, with Kato
  pair $(-d\bar x,\,n\bar x)$ at level $n$. Moreover,
  $\fil_nH^1(L)=\{[a):a\in\pi^{-n}\OL\}$ for $n\ge0$.
\item Let $n\ge0$. Then $\fil_n\Br(L)[p]$ is the set of classes $[\omega]$ with
  $\omega\in\pi^{-n}\OmegaLog$, and $\Br(L)[p]=\bigcup_n\fil_n\Br(L)[p]$. For
  $n\ge1$ and $a,c\in\OL$,
  \[
  \theta_{[\pi^{-n}(a\dlog\pi+c\,db)],\,n}=d\bar a+n\,\bar c\,d\bar b .
  \]
  If $p\mid n$, then $\theta_{\beta,n}\in d\kappa$ for every
  $\beta\in\fil_n\Br(L)[p]$.
\item The class $[a\dlog\pi+c\,db]$, with $a,c\in\OL$, equals
  $\iota[\bar c\,d\bar b]+\{\iota[\bar a),\pi\}$. It is unramified, that is, it
  lies in the image of $\Br(\OL)$, if and only if $\bar a\in\AS\kappa$. If
  $\kappa$ is a local field, then $\beta\mapsto\{\iota(\beta),\pi\}$ is an
  isomorphism $\Br(\kappa)[p]\to H^3(L)$, independent of $\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The complete local ring $\OL$ contains $\Fp$, hence it has a coefficient
field \cite[Thm.~28.3(ii)]{Matsumura1989}. Since $\kappa\subseteq\OL$ is a
coefficient field, $\OL=\kappa[[\pi]]$ and
$L=\kappa((\pi))$ \cite[Ch.~II, \S4, Prop.~5]{Serre1979}.
Since $1,b,\dots,b^{p-1}$ is a basis of $\kappa$ over $\kappa^p$, and
$L^p=\kappa^p((\pi^p))$, the monomials $\pi^ib^j$ with $0\le i,j<p$ form a
basis of $L$ over $L^p$. Thus, $\{\pi,b\}$ is a $p$-basis of $L$, hence a
differential basis \cite[Thm.~26.5]{Matsumura1989}. The module $\OmegaLog$
contains $\dlog\pi$ and $db$. Conversely, let $w\in\OL^\times$. Since
$\OL^p=\kappa^p[[\pi^p]]$ and $1,b,\dots,b^{p-1}$ is a basis of $\kappa$ over
$\kappa^p$, we can write $w=\sum_{0\le i,j<p}w_{ij}^p\pi^ib^j$ with
$w_{ij}\in\OL$. Hence, $dw=\sum_{i,j}w_{ij}^p\,d(\pi^ib^j)$ lies in
$\OL\,d\pi+\OL\,db$. Since
$d\pi=\pi\dlog\pi$, the second assertion follows.

(b) Let $T$ be an indeterminate and $L_T$ the test field of
\S\ref{ssec:kato-coh}. By~\eqref{eq:charp-forms} over $L_T$,
$\{[\pi^{-n}x),1+\pi^{j}T\}$ is the class of
$\pi^{-n}x\,d(\pi^jT)/(1+\pi^jT)$. For $j=n+1$, this form lies in
$\mathfrak m_{L_T}\Omega_{\cO_{L_T}}(\log)$, hence it vanishes
by~\eqref{eq:charp-small}, and $[\pi^{-n}x)\in\fil_n$ by~\eqref{eq:kato-fil}.
For $j=n$, write $(1+\pi^nT)^{-1}=1+z$ with $z\in\pi^n\cO_{L_T}$. Then
\[
\frac{\pi^{-n}x\,d(\pi^nT)}{1+\pi^nT}\equiv x\,dT+nxT\dlog\pi
=d(xT)-T\,dx+nxT\dlog\pi
\]
modulo $\mathfrak m_{L_T}\Omega_{\cO_{L_T}}(\log)$. By the definition of $\iota$
on symbols \cite[(1.4)]{Kato1989} and~\eqref{eq:charp-forms}, the class of
$-T\,dx+nxT\dlog\pi$ is $\lambda_\pi([-T\,d\bar x],[nT\bar x])$. By the
uniqueness in Theorem~\ref{thm:kato-rsw}(a), the Kato pair is
$(-d\bar x,n\bar x)$.

For the description of $\fil_n$, the inclusion $\supseteq$ was just shown, and
$[a)$ with $a\in\OL$ is unramified. Let $[a)\in\fil_n$, and choose $N$ minimal
with $a\in\pi^{-N}\OL+\AS L$. Suppose $N>n$, and write
$a\equiv\pi^{-N}x$ modulo $\pi^{-N+1}\OL$ with $x\in\kappa$. By the first part
and Theorem~\ref{thm:kato-rsw}(a), the pair $(-dx,Nx)$ vanishes. If $p\nmid N$,
then $x=0$. If $p\mid N$, then $x=e^p$ with $e\in\kappa$, and
$[\pi^{-N}x)=[\pi^{-N/p}e)$. In both cases, $N$ is not minimal.

(c) For $a,c\in\OL$, we have
$\pi^{-n}(a\dlog\pi+c\,db)=\pi^{-n}a\dlog\pi+\pi^{-n}cb\dlog b$, whose class is
$([\pi^{-n}a),\pi)+([\pi^{-n}cb),b)$. If $n\ge1$, then, by (b) and
Lemma~\ref{lem:symbol-calculus}(c), both lie in $\fil_n$, and their data at
level $n$ are $d\bar a$ and $n\bar c\bar b\dlog\bar b=n\bar c\,d\bar b$. If
$n=0$, then $[a)$ and $[cb)$ lie in $\fil_0H^1(L)$ by (b), hence
$\{[a),1+\pi T\}=\{[cb),1+\pi T\}=0$ by~\eqref{eq:kato-fil}. Thus,
$\{([a),\pi),1+\pi T\}=-\{[a),1+\pi T,\pi\}=0$, and similarly for
$([cb),b)$, hence both lie in $\fil_0$ by~\eqref{eq:kato-fil}. Every
element of $\Omega^1_L$ lies in $\pi^{-N}\OmegaLog$ for some $N$, by (a). Thus,
it remains to show that if $\beta=[\omega]\in\fil_n$ with
$\omega\in\pi^{-N}\OmegaLog$ and $N>n$, then
$\omega\equiv\omega'$ modulo $dL+\AS\Omega^1_L$ for some
$\omega'\in\pi^{-N+1}\OmegaLog$. Write
$\omega\equiv\pi^{-N}(a_0\dlog\pi+c_0\,db)$ modulo $\pi^{-N+1}\OmegaLog$, with
$a_0,c_0\in\kappa$. Since $\beta\in\fil_{N-1}$, its datum at level $N$
vanishes, that is, $da_0+Nc_0\,db=0$ in $\Omega^1_\kappa$. If $p\nmid N$, then
\[
d(\pi^{-N}a_0)=\pi^{-N}(da_0-Na_0\dlog\pi)=-N\pi^{-N}(a_0\dlog\pi+c_0\,db),
\]
and the leading term is exact. If $p\mid N$, then $da_0=0$, hence $a_0=e^p$
with $e\in\kappa$, and $\pi^{-N}a_0\dlog\pi=(\pi^{-N/p}e)^p\dlog\pi$ is
congruent to $\pi^{-N/p}e\dlog\pi$ modulo $\AS\Omega^1_L$. Write
$c_0=\sum_{j=0}^{p-1}h_j^pb^j$ with $h_j\in\kappa$. For $j\le p-2$, the form
$\pi^{-N}h_j^pb^j\,db=d\bigl(\pi^{-N}h_j^pb^{j+1}/(j+1)\bigr)$ is exact, and
$\pi^{-N}h_{p-1}^pb^{p-1}db=(\pi^{-N/p}h_{p-1}b)^p\dlog b$ is congruent to
$\pi^{-N/p}h_{p-1}\,db$. Since $N/p\le N-1$, this proves the claim.

(d) The first assertion is the case $n=0$ of the computation in (c), with
$\{\iota[\bar a),\pi\}=([a),\pi)$ and $\iota[\bar c\,d\bar b]=[cb,b)$. The
classes $\iota(\beta)$, $\beta\in\Br(\kappa)[p]$, are the classes of Azumaya
$\OL$-algebras $[c,w)$ with $c\in\OL$ and $w\in\OL^\times$, and
$\Br(\OL)\cong\Br(\kappa)$ \cite[Cor.~6.2]{Grothendieck1966}. Hence, the
unramified classes are the classes $\iota(\beta)$. By the injectivity of
$\lambda_\pi$, $[a\dlog\pi+c\,db]$ is unramified if and only if
$[\bar a)=0$. If $\kappa$ is a local field, then, since $[\kappa:\kappa^p]=p$,
\cite[Prop.~6.1(1), (2)]{Kato1989} gives
$H^3(L)=\lambda_\pi(H^3_p(\kappa)\oplus H^2_p(\kappa))$, and
$H^3_p(\kappa)=0$. The rest is as in the proof of Lemma~\ref{lem:H3-iso}.
\end{proof}

Lemma~\ref{lem:kato-unramified} needs mixed characteristic. In characteristic
$p$, it is replaced by the following lemma.

\begin{lemma}\label{lem:charp-unramified}
Let $A$ be a regular local ring of dimension~$2$ and of characteristic~$p$, and
let $K_A=\Frac A$. Let $\pi_1,\dots,\pi_r$, with $r\ge1$, be part of a regular
system of parameters of $A$, and let $\mathfrak p_i=\pi_iA$. Let
$\alpha\in\Br(K_A)[p]$. Then $\alpha$ is unramified on
$\Spec A\setminus\bigcup_iV(\pi_i)$ in the sense of \cite[(1.5)]{Kato1989} if
and only if $\alpha$ is unramified at every height-one prime of $A$ other than
the $\mathfrak p_i$, in the sense of Definition~\ref{def:curves}(c).
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:kato-unramified}, the points of
$\Spec A\setminus\bigcup_iV(\pi_i)$ are the generic point, where Kato's
condition is empty, and the height-one primes $\mathfrak q$ that contain no
$\pi_i$. Fix such a $\mathfrak q$. Let $B=A_{\mathfrak q}$, a discrete
valuation ring, let $B^h$ be its henselization, let $K^h=\Frac B^h$, and let
$\kappa=\kappa(\mathfrak q)$, a field of characteristic $p$. Kato's condition at
$\mathfrak q$ is that $\alpha_{K^h}$ lies in the image of the canonical lifting
$\iota$ of $B^h$ \cite[(1.4), (1.5)]{Kato1989}. Since $\iota$ is injective
\cite[(1.4)]{Kato1989} and $p\alpha=0$, this means that
$\alpha_{K^h}\in\iota(H^2_p(\kappa))$, where $H^2_p(\kappa)=\Br(\kappa)[p]$.

Let $j\colon\Br(B^h)\to\Br(K^h)$ be restriction, which is injective
\cite[Thm.~7.2]{AuslanderGoldman1960}, and let $r\colon\Br(B^h)\to\Br(\kappa)$
be restriction to the closed point, which is an isomorphism
\cite[Cor.~6.2]{Grothendieck1966}. We show that
$\iota(\Br(\kappa)[p])=j(\Br(B^h)[p])$. Let $f\in B^h$ and $g\in(B^h)^\times$,
with residues $\bar f$ and $\bar g$. The $B^h$-algebra generated by $s$ and $z$
with $s^p-s=f$, $z^p=g$, and $z^{-1}sz=s+1$ is an Azumaya $B^h$-algebra
\cite[Thm.~A.12]{AuslanderGoldman1960}, since $B^h[s]/(s^p-s-f)$ is a Galois
extension of $B^h$ with group $\Z/p$. Let
$\gamma_{f,g}\in\Br(B^h)[p]$ be its class. Then $r(\gamma_{f,g})=[\bar f,\bar
g)$ and $j(\gamma_{f,g})=[f,g)$. Since $\iota$ is inflation on $H^1$ and
$\iota(\{\chi,\bar g\})=\{\iota(\chi),g\}$, we have $[f,g)=\iota([\bar f,\bar
g))$. By~\eqref{eq:charp-forms}, every class in $\Br(\kappa)[p]$ is a sum of
classes $[\bar f,\bar g)$. Hence, $\iota(\Br(\kappa)[p])\subseteq
j(\Br(B^h)[p])$. Conversely, let $\gamma\in\Br(B^h)[p]$, and write
$r(\gamma)=\sum_i[\bar f_i,\bar g_i)$. Then $\gamma'=\sum_i\gamma_{f_i,g_i}$
satisfies $r(\gamma')=r(\gamma)$. Since $r$ is injective, $\gamma=\gamma'$, and
$j(\gamma)=\iota(r(\gamma))$. Thus, $\iota=j\circ r^{-1}$ on $\Br(\kappa)[p]$.

Since $j$ is injective and $p\alpha=0$, the class $\alpha_{K^h}$ lies in
$j(\Br(B^h)[p])$ if and only if it lies in $j(\Br(B^h))$. Thus, Kato's
condition at $\mathfrak q$ holds if and only if $\alpha_{K^h}$ lies in the image
of $\Br(B^h)$. If $\alpha$ is unramified at $\mathfrak q$, this holds.
Conversely, suppose that it holds. Let $\widehat B$ be the completion of $B$,
which is also the completion of $B^h$, and let $\widehat K=\Frac\widehat B$.
Then $\alpha_{\widehat K}$ lies in the image of $\Br(\widehat B)$, and $\alpha$
is unramified at $\mathfrak q$ by Lemma~\ref{lem:dvr-completion}.
\end{proof}

Let $k$ be a finite field of characteristic $p$, let $R=k[[x,y]]$, and let
$F_R=\Frac R$. For a height-one prime $\mathfrak q$ of $R$, let
$F_{\mathfrak q}$ be the completion of $F_R$ at $\mathfrak q$, with residue
field $\kappa(\mathfrak q)$. By Lemma~\ref{lem:dvr-completion}, a class
$\gamma\in\Br(F_R)$ is unramified at $\mathfrak q$, that is, it lies in the
image of $\Br(R_{\mathfrak q})$ (Definition~\ref{def:curves}(c)), if and only
if $\gamma_{F_{\mathfrak q}}$ is unramified. For
$\tau\in H^3(F_R)$ and a height-one prime $\mathfrak q$, let
$\partial_{\mathfrak q}\tau\in\Br(\kappa(\mathfrak q))[p]$ be the residue, which
by Lemma~\ref{lem:charp-kato}(d) is characterized by
$\tau_{F_{\mathfrak q}}=\{\iota(\partial_{\mathfrak q}\tau),\varpi\}$ for a
uniformizer $\varpi$ (computing on the completion instead of the henselization
does not change it, since $\lambda_\varpi$ is compatible with restriction). For
a height-one prime $\mathfrak q$, let $\partial'_{\mathfrak q}$ be the sum of
the residues at the closed points of the normalization of $R/\mathfrak q$,
followed by corestriction.

\begin{lemma}\label{lem:charp-reciprocity}
\begin{enumerate}
\item Every class in $\Br(F_R)$ that is unramified at every height-one prime
  of $R$ is zero.
\item For every $\tau\in H^3(F_R)$,
  \begin{equation}\label{eq:charp-reciprocity}
  \sum_{\mathfrak q}\partial'_{\mathfrak q}\,\partial_{\mathfrak q}(\tau)=0
  \quad\text{in } H^1(k).
  \end{equation}
\item Let $\mathfrak q$ be a height-one prime of $R$, and let
  $\tau\in H^3(F_R)$. If $\tau_{F_{\mathfrak q}}$ is the restriction of a class
  unramified on $R_{\mathfrak q}$, then $\partial_{\mathfrak q}\tau=0$. In
  particular, $\partial_{\mathfrak q}(\gamma\cup g)=0$ for every
  $\gamma\in\Br(F_R)[p]$ unramified at $\mathfrak q$ and every
  $g\in R_{\mathfrak q}^\times$.
\item The maps $\partial'_{(x)}\colon\Br(k((\bar y)))[p]\to H^1(k)$ and
  $\partial'_{(y)}\colon\Br(k((\bar x)))[p]\to H^1(k)$ are isomorphisms.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Such a class lies in $\Br(R)$ \cite[Prop.~7.4]{AuslanderGoldman1960}, and
$\Br(R)\cong\Br(k)=0$ \cite[Cor.~6.2]{Grothendieck1966}.

(b) This is Kato's complex for $X=\Spec R$ \cite[(7.5)]{Kato1989},
\cite[Prop.~1.7]{Kato1986}. Its hypothesis holds because $k$ is perfect.

(c) The first assertion is \cite[(7.5)]{Kato1989}. If $\tau=\gamma\cup g$ as
in the statement, then $\tau_{F_{\mathfrak q}}=\iota(\gamma(\mathfrak q)\cup\bar
g)$, which is zero, since $H^3_p(\kappa(\mathfrak q))=0$.

(d) For $\mathfrak q=(x)$, the ring $R/x=k[[\bar y]]$ is regular,
$\kappa(\mathfrak q)=k((\bar y))$, and $\partial'_{(x)}$ is an isomorphism, by
the bijectivity of $\lambda_{\bar y}$ \cite[Prop.~6.1(1), (2)]{Kato1989},
which holds since $k$ is perfect, and $\Br(k)=0$. The same holds for
$\mathfrak q=(y)$.
\end{proof}

\begin{lemma}[Normal form]\label{lem:charp-normal}
Let $\alpha\in\Br(F_R)[p]$ be unramified at every height-one prime of $R$
other than $(x)$ and $(y)$. Let $n_1=\sw_x(\alpha)$ and $n_2=\sw_y(\alpha)$ be
its Swan conductors over $F_x=F_{(x)}$ and $F_y=F_{(y)}$.
\begin{enumerate}
\item There are $A,B\in R$ with
  $\alpha=[x^{-n_1}y^{-n_2}(A\dlog x+B\dlog y)]$. If $\alpha$ is unramified at
  $(y)$, one may take $B\in yR$.
\item If $n_1=n_2=0$, then $\alpha=[c,x^ay^b)$ with $c\in k$ and $a,b\in\Z$,
  and $b=0$ if $\alpha$ is unramified at $(y)$.
\item Let $a_0=A(0,0)$ and $b_0=B(0,0)$. If $n_1\ge1$, then
  $\theta_x:=\theta_{\alpha_{F_x},n_1}=\bar y^{-n_2}g_x\dlog\bar y$ with
  $g_x\in k[[\bar y]]$ and $g_x(0)=n_1b_0-n_2a_0$. If moreover $n_2=0$,
  $p\nmid n_1$, and $\alpha$ is unramified at $(y)$, then $b_0=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a class $\beta$ as in the statement, Kato's integrality theorem
\cite[Thm.~7.1]{Kato1989}, which applies by Lemma~\ref{lem:charp-unramified},
gives, as in the proof of Corollary~\ref{cor:kato-int},
$\theta_{\beta_{F_x},m}\in\bar y^{-n}k[[\bar y]]\dlog\bar y$ for
$m=\sw_x(\beta)\ge1$ and $n=\sw_y(\beta)$, and
$\theta_{\beta_{F_x},m}\in k[[\bar y]]\,d\bar y$ if $\beta$ is unramified at
$(y)$. On $F_x$, we use the uniformizer $x$ and $b=y$ in
Lemma~\ref{lem:charp-kato}. For $m\ge1$ and $a,c\in k[[y]]$, the form
$\sigma=x^{-m}y^{-n}(a\dlog x+c\dlog y)$ has, by
Lemma~\ref{lem:charp-kato}(c), datum
$d(\bar y^{-n}a)+m\bar y^{-n}c\dlog\bar y$ at level $m$ on $F_x$, it lies in
$y^{-n}\Omega_{\cO_{F_y}}(\log)$, and it is unramified at every height-one
prime $\mathfrak q\neq(x),(y)$, since $x$ and $y$ are units in
$R_{\mathfrak q}$ and $[r,w)$ is the class of an Azumaya algebra over
$R_{\mathfrak q}$ for $r\in R_{\mathfrak q}$ and $w\in R_{\mathfrak q}^\times$.

(a) Let $\beta$ be a class as in the statement with $m=\sw_x(\beta)\ge1$ and
$\sw_y(\beta)\le n_2$, and write
$\theta_{\beta_{F_x},m}=\bar y^{-n_2}g\dlog\bar y$ with $g\in k[[\bar y]]$. If
$p\nmid m$, take $a=0$ and $c=g/m$. If $p\mid m$, the datum is exact
(Lemma~\ref{lem:charp-kato}(c)). Writing $\bar y^{-n_2}g=\sum_jg_j\bar y^j$, we
get $g_j=0$ for $p\mid j$, and $a=\sum_j(g_j/j)\bar y^{j+n_2}\in k[[\bar y]]$
satisfies $d(\bar y^{-n_2}a)=\bar y^{-n_2}g\dlog\bar y$. Take $c=0$. In both
cases, $\beta-[\sigma]$ (with $n=n_2$) is again unramified off $(x),(y)$, has
$\sw_x<m$, and has $\sw_y\le n_2$. Starting from $\beta=\alpha$, after
finitely many steps we reach a class $\beta_0$ with $\sw_x(\beta_0)=0$.

We then treat $\beta_0$ in the same way with $x$ and $y$ exchanged, using forms
$y^{-m}(a(x)\dlog y+c(x)\dlog x)$ with $a,c\in k[[x]]$, which lie in
$\Omega_{\cO_{F_x}}(\log)$ and hence do not change $\sw_x=0$. We reach a class
$\beta_1$ that is tame at $(x)$ and $(y)$.

If $\alpha$ is unramified at
$(y)$, we use instead the forms $x^{-m}c(y)\,dy$ (if $p\nmid m$, with $c=g/m$
where the datum is $g\,d\bar y$) and $x^{-m}a(y)\dlog x$ (if $p\mid m$, with
$a$ an integral primitive), which are unramified at $(y)$ because
$dy=(1+y)\dlog(1+y)$ and $1+y\in R^\times$. No $y$-levels occur, and $\beta_1$
is unramified at $(y)$. By (b), $\beta_1=[c,x^ay^b)$, which is the class of
$c\,(a\dlog x+b\dlog y)$. Adding up the forms gives (a).

(b) Let $\beta=\alpha$ be tame at $(x)$ and $(y)$. By
Lemma~\ref{lem:charp-kato}(d), $\beta_{F_x}=\iota(\beta_x)+\{\iota(\psi_x),x\}$
with $\beta_x\in\Br(k((\bar y)))[p]$ and $\psi_x\in H^1(k((\bar y)))$, and
similarly over $F_y$. Let $h\in k[[y]]$ and $g=1+yh\in R^\times$, and set
$\tau=\beta\cup g\in H^3(F_R)$. At $\mathfrak q\neq(x),(y)$, we have
$\partial_{\mathfrak q}\tau=0$ by Lemma~\ref{lem:charp-reciprocity}(c). Over $F_y$, $g\in1+y\cO_{F_y}$, hence $\tau=0$ by
Lemma~\ref{lem:tame-classes}(a). Over $F_x$,
$\tau=\iota(\beta_x\cup\bar g)-\{\iota(\psi_x\cup\bar g),x\}$, and
$\iota(\beta_x\cup\bar g)\in\iota(H^3_p(k((\bar y))))=0$. Thus,
$\partial_{(x)}\tau=-(\psi_x,\bar g)$, and~\eqref{eq:charp-reciprocity} together
with the injectivity of $\partial'_{(x)}$ in Lemma~\ref{lem:charp-reciprocity}(d) gives $(\psi_x,1+\bar y\bar h)=0$ for
every $\bar h\in k[[\bar y]]$.

If $\sw(\psi_x)=n\ge1$, its Kato pair is
$(0,f)$ with $f\in k^\times$, since $\Omega^1_k=0$, and
Theorem~\ref{thm:kato-rsw}(c) for $k((\bar y))$ gives
$(\psi_x,1+\bar y^nc)=\{\iota[cf),\bar y\}$, which is non-zero for $c\in k$
with $cf\notin\AS k$, a contradiction. Hence, $\psi_x$ is unramified. Fix
$c\in k\smallsetminus\AS k$. Then $\psi_x=a[c)$ and $\psi_y=b[c)$ with
$a,b\in\Fp$, and $b=0$ if $\beta$ is unramified at $(y)$, by
Lemma~\ref{lem:charp-kato}(d).

Let $\delta=\beta-[ac,x)-[bc,y)$. Over $F_x$,
$[bc,y)=\iota[bc,\bar y)$, hence $\delta_{F_x}=\iota(\beta'_x)$ for some
$\beta'_x\in\Br(k((\bar y)))[p]$, and similarly
$\delta_{F_y}=\iota(\beta'_y)$. Let $\tau'=\delta\cup x$. Its residues vanish at
$\mathfrak q\neq(x),(y)$, and at $(y)$, where $x$ is a unit, by
Lemma~\ref{lem:charp-reciprocity}(c). At $(x)$, it is
$\beta'_x$. By~\eqref{eq:charp-reciprocity} and
Lemma~\ref{lem:charp-reciprocity}(d), $\beta'_x=0$, and
$\beta'_y=0$ in the same way, using $\delta\cup y$. Thus, $\delta$ is
unramified at every height-one prime, hence $\delta=0$ by
Lemma~\ref{lem:charp-reciprocity}(a), and
$\beta=[c,x^ay^b)$.

(c) Along $x$, write
$x^{-n_1}y^{-n_2}(A\dlog x+B\dlog y)=x^{-n_1}\bigl(y^{-n_2}A\dlog
x+y^{-n_2-1}B\,dy\bigr)$. By Lemma~\ref{lem:charp-kato}(c),
\[
\theta_x=d(\bar y^{-n_2}\bar A)+n_1\bar y^{-n_2}\bar B\dlog\bar y
=\bar y^{-n_2}\bigl(n_1\bar B-n_2\bar A+\bar y\bar A'\bigr)\dlog\bar y,
\]
where $\bar A=A(0,\bar y)$ and $\bar B=B(0,\bar y)$. This gives $g_x(0)$. If
$n_2=0$ and $\alpha$ is unramified at $(y)$, then, along $y$, the form is
$x^{-n_1}A\dlog x+x^{-n_1}B\dlog y$ with $x^{-n_1}A,x^{-n_1}B\in\cO_{F_y}$. By
Lemma~\ref{lem:charp-kato}(d), $\bar x^{-n_1}B(\bar x,0)\in\AS k((\bar x))$.
Every element of $\AS k((\bar x))$ has non-negative valuation or valuation
divisible by $p$. Since $p\nmid n_1$, this forces $b_0=0$.
\end{proof}

By the same computation, $\theta_{\alpha_{F_y},n_2}=\bar x^{-n_1}g_y\dlog\bar x$
with $g_y(0)=n_2a_0-n_1b_0=-g_x(0)$ if $n_2\ge1$. In the one-branch case
$\alpha=[x^{-n_1}(A\dlog x+B\,dy)]$, the datum is
$\theta_x=d\bar A+n_1\bar B\,d\bar y$.

\subsection{Cleaning and clean point types}\label{ssec:charp-clean}

Let $K$ be a local field of characteristic $p$, let $F$ be a function field in
one variable over $K$, let $\alpha\in\Br(F)[p]$, and let $\Xc$ be a model of
$F$ over $\cO_K$ on which $\cD$ is a strict normal crossings divisor. We use
the definitions of \S\ref{sec:clean}, with $V(p)$ replaced by $\Xc_s$. Every
closed point $Q$ lies on $\Xc_s$ and has finite residue field $\kappa(Q)$, and
the complete local ring $R_Q$ is isomorphic to $\kappa(Q)[[x,y]]$, with $x,y$
any regular system of parameters \cite[Thm.~28.3(ii), Thm.~29.7]{Matsumura1989}.

\begin{lemma}\label{lem:charp-horizontal}
Let $H$ be a horizontal component of $\cD$. Then $H=\Spec\cO_H$, where $\cO_H$
is a complete discrete valuation ring isomorphic to $k_H[[t]]$ for a finite
field $k_H$. The unique closed point $Q_H$ of $H$ is a horizontal crossing.
Two horizontal components of $\cD$ do not meet, and no horizontal component
passes through a node.
\end{lemma}

\begin{proof}
By \cite[Prop.~8.3.4(a)]{Liu2002}, $H$ is finite over $\cO_K$. Hence,
$H=\Spec\cO_H$ with $\cO_H$ a domain finite over the complete local ring
$\cO_K$, hence local and complete. It is regular of dimension one, since $H$ is
a component of the strict normal crossings divisor $\cD$. Thus, $\cO_H$ is a
complete discrete valuation ring with finite residue field $k_H$, and
$\cO_H\cong k_H[[t]]$ \cite[Ch.~II, \S4, Thm.~2]{Serre1979}. Its closed point
$Q_H$ lies on $\Xc_s$, hence on a vertical component. At most two components of
$\cD$ pass through a closed point. Hence, $Q_H$ lies on exactly one vertical
component and on no other horizontal component, and it is not a node.
\end{proof}

In particular, no horizontal component contains a smooth point of $\cD$, and
for a wild horizontal component $H$, Definition~\ref{def:swan-divisor} gives
$Z_H=z_H(Q_H)\deg Q_H$.

\begin{theorem}\label{thm:charp-cleaning}
Let $K$ be a local field of characteristic $p$, let $F$ be a function field in
one variable over $K$, and let $\alpha\in\Br(F)[p]$. There is a regular model
of $F$ over $\cO_K$ on which $\cD$ is a strict normal crossings divisor and
$\alpha$ is clean at every closed point. It is obtained from any such model by
blowing up non-clean closed points, in any order.
\end{theorem}

\begin{proof}
Such models exist by \cite[Thm.~8.3.44, Cor.~8.3.45]{Liu2002} and
Lemma~\ref{lem:models}. Lemma~\ref{lem:clean-local},
Definition~\ref{def:swan-divisor}, Lemma~\ref{lem:thetaC},
Lemma~\ref{lem:kato-compare}(a) and~(b), the discussion in
\S\ref{ssec:clean-blowup}, and Lemma~\ref{lem:blowup} hold for $\Xc$, including
for wild horizontal components, with the same proofs, except that
Lemma~\ref{lem:charp-unramified} replaces Lemma~\ref{lem:kato-unramified} in the
proof of Lemma~\ref{lem:clean-local}(a) and in \S\ref{ssec:clean-kato}. In the
proof of Lemma~\ref{lem:kato-compare}, every $R_j$ has characteristic $p$, also
when $\pi_jA$ is horizontal, hence $\Omega^1_{R_j}$ is free of rank one by
\cite[Lemma~7.2]{Kato1989}. Lemma~\ref{lem:charp-unramified} applies to $\cO_{\Xc,Q}$ and the local equations of the components of $\cD$
through $Q$, because $\alpha$ is unramified at every point of codimension one
outside $\cD$. Otherwise, these proofs use only Lemma~\ref{lem:rsw-unit},
\cite[Lemma~6.2, Lemma~7.2, Thm.~7.1, (7.3.1), Prop.~7.3, Thm.~8.1]{Kato1989},
which hold in any characteristic, and computations in the local rings $\cO_{\Xc,Q}$,
on the strict transform of a component through $Q$, which is isomorphic to the
component, and on the exceptional curve $E\cong\PP^1_{\kappa(Q)}$. The degree of a
line bundle is used only on $E$. Lemma~\ref{lem:blowup}(d) concerns smooth
points of $\cD$, which are vertical by Lemma~\ref{lem:charp-horizontal}.

The proof of Theorem~\ref{thm:cleaning} then applies verbatim, with
$\Phi=\sum_C(n_C+1)Z_C$ over all wild components $C$ of $\cD$, vertical or
horizontal. A blow-up at a horizontal crossing $Q_H$ is an instance of case
(i), (ii), or (iii) there, and the new point $Q'_H=H'\cap E$ is again a
horizontal crossing. Every component of $\cD$ other than those through $Q$
misses $E$ and keeps its zeros. Hence, $S=2\Phi+N$ drops at every step, and the
process stops only when every closed point is clean.
\end{proof}

\begin{proposition}\label{prop:charp-clean-types}
In the setting of Theorem~\ref{thm:charp-cleaning}, let $\alpha$ be clean at a
closed point $Q$ of $\Xc$. Then exactly one of the following holds.
\begin{enumerate}
\item No wild component of $\cD$ passes through $Q$.
\item $Q$ is a smooth point of $\cD$ on a wild vertical component.
\item $Q$ is a two-branch point with exactly one wild branch, which is generic,
  and $\alpha$ is tame and ramified along the other branch.
\item $Q$ is a two-branch point with two wild branches, at least one of which is
  generic.
\end{enumerate}
\end{proposition}

\begin{proof}
Smooth points of $\cD$ are vertical by Lemma~\ref{lem:charp-horizontal}. Let
$Q$ be a two-branch point, with branches $\{x=0\}$ and $\{y=0\}$, and with
$\{x=0\}$ wild. By Lemma~\ref{lem:localcyc-model}, the class $\alpha_{F_Q}$ is
unramified at every height-one prime of $R_Q\cong \kappa(Q)[[x,y]]$ other than $(x)$
and $(y)$. Let $n_1\ge1$, $n_2$, $a_0$, $b_0$, and $g_x$ be as in
Lemma~\ref{lem:charp-normal}. As in \S\ref{ssec:clean-types}, the datum
$\theta_x$ over the branch field is the image of the refined Swan conductor of
$\alpha_{F_C}$ \cite[Lemma~6.2]{Kato1989}, and cleanness at $Q$ means
$g_x(0)\neq0$, that is, $n_1b_0-n_2a_0\neq0$. If $p\mid n_1$, then
$\theta_x=\sum_jjc_j\bar y^j\dlog\bar y$ is exact, and its coefficient at
$j=-n_2$ vanishes if $p\mid n_2$. Hence, a fierce branch at $Q$ meets a generic
branch. If the other branch is not wild, then $n_1$ is therefore prime to $p$,
and $n_2=0$. If $\alpha$ were unramified along $\{y=0\}$, then $b_0=0$ by
Lemma~\ref{lem:charp-normal}(c), and $g_x(0)=0$, a contradiction. This proves
that one of (a)--(d) holds, and they are mutually exclusive.
\end{proof}

\subsection{Local cyclicity}\label{ssec:charp-local}

\begin{theorem}\label{thm:charp-localcyc}
Let $k$ be a finite field of characteristic $p$, let $R=k[[x,y]]$, $F_R=\Frac
R$, and $D=\{x=0\}$ or $D=\{xy=0\}$. Let $\alpha\in\Br(F_R)[p]$ be clean at
the closed point of $\Spec R$, in the sense of Definition~\ref{def:clean} with
$D$ in place of the divisor of a model (\S\ref{ssec:onewild-conventions}), and
unramified at every height-one prime of $R$ other than $(x)$, and other than
$(y)$ if $D=\{xy=0\}$. Then one of the following
holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\alpha=0$.
\item $\alpha=[c,x^ay^b)$ for some $c\in k$ and $a,b\in\Z$.
\item $F_R\bigl((zv)^{1/p}\bigr)$ splits $\alpha$ for some
  $z\in\{x,y\}$ and $v\in R^\times$.
\end{enumerate}
If $D=\{x=0\}$, then $\alpha=[G,xv)$ for some $G\in F_R$ and
$v\in R^\times$. If the index of $\alpha$ divides $p$, then $\alpha$
is cyclic.
\end{theorem}

\begin{proof}
The last assertion follows from (i)--(iii). In (iii), if $\alpha\neq0$, then
$\alpha$ is the class of a central division algebra of degree $p$, and it is
cyclic by \cite[Ch.~VII, Thm.~26]{Albert1961}, since $zv$ is not a
$p$-th power. If all branches of $D$ are tame, then (i) or (ii) holds by
Lemma~\ref{lem:charp-normal}(b). If moreover $D=\{x=0\}$, then $\alpha$ is
unramified at $(y)$, hence the same lemma gives $\alpha=[c,x^a)=[ac,x)$ with
$c\in k$ and $a\in\Z$. This is $[G,xv)$ with $G=ac$ and $v=1$.

Case 1. Let $D=\{x=0\}$ with $n=\sw_x(\alpha)\ge1$. By cleanness,
$\theta_x=f\,d\bar y$ with $f\in k[[\bar y]]$ and $f(0)\neq0$. For $v\in
k[[y]]^\times$, $m\ge1$, and $g\in k[[y]]$, the class $[x^{-m}g,xv)$ is
unramified off $(x)$, and by Lemma~\ref{lem:charp-kato}(b) and
Lemma~\ref{lem:symbol-calculus}(c), its datum at level $m$ is
$d\bar g+m\bar g\dlog\bar v=\bar v^{-m}d(\bar g\bar v^m)$. If $p\nmid n$, let
$\bar v=(f/f(0))^{-1/n}\in k[[\bar y]]^\times$ and $\bar g_n=f(0)\bar y\bar
v^{-n}$. If $p\mid n$, then $f\,d\bar y$ is exact, and we let $\bar v=1$ and
$\bar g_n\in k[[\bar y]]$ with $d\bar g_n=f\,d\bar y$. In both cases, the datum
of $[x^{-n}g_n,xv)$ at level $n$ is $\theta_x$. Let $h=\bar g_n\bar v^n$. Then
$dh=\varphi\,d\bar y$ with $\varphi\in k[[\bar y]]^\times$, namely $\varphi=f(0)$,
respectively $\varphi=f$.

We construct, for $m=n-1,\dots,0$, elements $v\in R^\times$ with residue $\bar
v$ on $\{x=0\}$ and $g_{m'}\in k[[y]]$ for $m<m'\le n$, such that
$\beta=\alpha-[\sum_{m'>m}x^{-m'}g_{m'},xv)$ lies in $\fil_m$ over $F_x$. It is
unramified off $(x)$, and its datum $E$ at level $m$ lies in $k[[\bar
y]]\,d\bar y$, by \cite[Thm.~7.1]{Kato1989}, which applies by
Lemma~\ref{lem:charp-unramified}. If $p\mid m\ge1$, then $E$ is
exact, $E=d\bar g_m$ with $\bar g_m\in k[[\bar y]]$, and
$[x^{-m}g_m,xv)$ has datum $E$.

If $p\nmid m$, let $l=n-m$, let $V\in k[[\bar
y]]$, and replace $v$ by $v(1+x^lW)$, where $W\in k[[y]]$ lifts $V\bar v^l$.
This leaves $\bar v$ unchanged, and changes the class only by
$[x^{-n}g_n,1+x^lW)$ at level $m$, by Lemma~\ref{lem:symbol-calculus}(b), and
by classes in $\fil_{m-1}$. The datum of $[x^{-n}g_n,1+x^lW)$ at level $m$ is
$n\bar g_n\,d\bar W+l\bar W\,d\bar g_n$. Substituting $\bar g_n=h\bar v^{-n}$
and $\bar W=V\bar v^l$, it equals
\[
\bar v^{-m}\bigl(nh\,dV+lV\,dh\bigr)=\bar v^{-m}\bigl(n\,d(hV)-mV\varphi\,d\bar
y\bigr).
\]
Write $\bar v^mE=\sum_jc_j\bar y^j\,d\bar y$, and let
$V=-(m\varphi)^{-1}\sum_{j\equiv-1}c_j\bar y^j$. Then the new datum $E'$
satisfies $\bar v^mE'=\bar v^mE-n\,d(hV)+mV\varphi\,d\bar y$, which is exact
with an integral primitive $H$. Let $\bar g_m=\bar v^{-m}H$. Then
$[x^{-m}g_m,xv)$ has datum $E'$ at level $m$. In all cases, we pass to the next
level.

At $m=0$, $\beta$ is tame and unramified off $(x)$, hence $\beta=[c,x)$
with $c\in k$ by Lemma~\ref{lem:charp-normal}(b). Since $[c,v)\in\Br(R)=0$, we
get $\beta=[c,xv)$, and $\alpha=[G,xv)$ with $G=c+\sum_{m'\ge1}x^{-m'}g_{m'}$.
This is (iii) with $z=x$.

Case 2. Let $D=\{xy=0\}$ with a wild branch. By
Proposition~\ref{prop:charp-clean-types}, after exchanging $x$ and $y$ we may
assume that $n_1=\sw_x(\alpha)$ is prime to $p$ and that
$n_1b_0-n_2a_0\neq0$, in the notation of Lemma~\ref{lem:charp-normal}, which
gives $\alpha=[\omega]$ with $\omega=x^{-n_1}y^{-n_2}(A\dlog x+B\dlog y)$. Let
$v\in R^\times$, $t=y/v$, and $L_t=F_R(t^{1/p})$. Then $x,t$ is a regular
system of parameters, $\{x,t\}$ is a $p$-basis of $F_R$, and $dt=0$ in
$\Omega^1_{L_t}$. Let $D_t$ be the derivation $x\,\partial/\partial x$ of $F_R$
with respect to the coordinates $(x,t)$. Then $\omega_{L_t}=\Phi_t\dlog x$ with
\[
\Phi_t=\langle\omega,D_t\rangle=x^{-n_1}y^{-n_2}\Bigl(A+B\,\frac{D_t(v)}{v}\Bigr)
=\sum_{I\ge-n_1,\ m\ge-n_2}\Phi_{I,m}\,x^It^m,\qquad\Phi_{I,m}\in k .
\]
Call $(I,m)$ a \emph{survivor} if $p\mid I$, $p\nmid m$, and $I<0$ or $m<0$, and
set $S(I,m)=\sum_{j\ge0}\Phi_{p^jI,p^jm}^{1/p^j}$, a finite sum.

Step 1. We claim that $\alpha_{L_t}=0$ if $\Phi_{0,0}=0$ and $S(I,m)=0$ for every
survivor. Indeed, the terms with $I,m\ge0$ and $(I,m)\neq(0,0)$ form
$z\dlog x$ with $z$ in the maximal ideal of $k[[x,t^{1/p}]]$, which lies in
$\AS\Omega^1_{L_t}$. By Hensel's lemma in the complete local ring
$k[[x,t^{1/p}]]$, the polynomial $X^p-X-z$ has a root $r$ in its maximal ideal,
and $z\dlog x=\AS(r\dlog x)$.

For fixed $I<0$, let
$\phi_I(t)=\sum_m\Phi_{I,m}t^m$. Since $\phi_I(t)\in L_t^p$, the form
$x^I\phi_I(t)\dlog x=d(x^I\phi_I(t))/I$ is exact if $p\nmid I$. If $p\mid I$, it
is congruent modulo $\AS\Omega^1_{L_t}$ to $x^{I/p}\phi_I^{(1/p)}\dlog x$, where
$\phi_I^{(1/p)}=\sum_m\Phi_{I,m}^{1/p}s^m$ and $s=t^{1/p}$. The terms with
$p\mid m$ form a series in $t$ in row $I/p$, and the terms with $p\nmid m$ have
coefficient $\Phi_{I,m}^{1/p}$. Treating the finitely many rows $-n_1\le I<0$
from the most negative one upward, every row reduces to exact forms and to the
terms $x^{I/p}S(I,m)^{1/p}s^m\dlog x$ with $(I,m)$ a survivor. The columns
$-n_2\le m<0$, with $I\ge0$, are treated in the same way, using
$t^mh(x)\dlog x=d(t^mh_1(x))$ for $h=\sum_{p\nmid I}c_Ix^I$ and
$h_1=\sum_{p\nmid I}(c_I/I)x^I$. This proves the claim.

Step 2. Changing $v$ to $\tilde v=v(1+\lambda x^at^b)$ with $\lambda\in k$, $a\ge1$,
and $b\ge0$ replaces $t$ by $\tilde t=t/(1+\lambda x^at^b)$. Write the
expansion of $\Phi_{\tilde t}$ in $(x,\tilde t)$. Re-expanding $x^It^m$ in
$(x,\tilde t)$ changes only coefficients at positions $(I',m')\ge(I+a,m+b)$
componentwise, and at $(a-n_1,b-n_2)$ only through $(I,m)=(-n_1,-n_2)$, by
$-n_2\lambda\Phi_{-n_1,-n_2}=-n_2\lambda v_0^{-n_2}a_0$, where $v_0=v(0,0)$.
Moreover, $D_{\tilde t}=D_t+D_{\tilde t}(t)\,\partial/\partial t$ with
$D_{\tilde t}(t)\in a\lambda x^at^{b+1}(1+(x,t))$, hence
$\Phi_{\tilde t}-\Phi_t=x^{-n_1}y^{-n_2}B\,D_{\tilde t}(t)\,\partial_t(y)/y$ is
supported at positions $\ge(a-n_1,b-n_2)$, with coefficient
$a\lambda v_0^{-n_2}b_0$ there. In total, the coefficient at
$(a-n_1,b-n_2)$ changes by $\lambda v_0^{-n_2}(ab_0-n_2a_0)$, and no
coefficient at a position not componentwise $\ge(a-n_1,b-n_2)$ changes. If
$(a-n_1,b-n_2)$ is a survivor or $(0,0)$, then $a\equiv n_1$ modulo $p$, and
this change is $\lambda v_0^{-n_2}g_x(0)$ with $g_x(0)\neq0$. Moreover,
$a\ge1$, because $p\nmid n_1$.

Step 3. We choose these modifications in the following order: first the
survivors with $I<0$, in lexicographic order of $(I,m)$, then those with
$I\ge0$ and $m<0$, in lexicographic order of $(m,I)$, and finally $(0,0)$. At
each survivor $(I,m)$ with $I\ge-n_1$ and $m\ge-n_2$, with
$(a,b)=(I+n_1,m+n_2)$, choose $\lambda$ so that $S(I,m)$ becomes $0$, which is
possible because $S(I,m)$ changes by $\lambda v_0^{-n_2}g_x(0)$ plus terms not
involving $\lambda$. For the other survivors, $S(I,m)=0$, and no modification
changes it. A modification at $(I_0,m_0)$ changes $S(I,m)$ only if
$(p^jI,p^jm)\ge(I_0,m_0)$ for some $j$. If $I_0<0$, this forces $I\ge I_0$, and
$m\ge m_0$ if $I=I_0$. If $I_0\ge0>m_0$, it forces $I\ge0$ and $m\ge m_0$, and
$I\ge I_0$ if $m=m_0$. Thus, earlier values are not disturbed.

Within the first
group, for fixed $I$, the exponents $b=m+n_2$ tend to infinity, hence the
product of the factors $1+\lambda x^at^b$ converges in $R$. More generally, for
$\delta\in t^BR$, the computation above, with $\lambda x^at^b$ replaced by
$\delta$, shows that replacing $v$ by $v(1+\delta)$ changes no coefficient at a
position $(I',m')$ with $m'<B-n_2$. Hence, every coefficient stabilizes, and the
coefficients for the limit are the stable values. Within the second group,
$a=I+n_1$ tends to infinity, the product converges in $R$, and the same
argument with $\delta\in x^AR$ and $I'<A-n_1$ applies. The last modification
makes $\Phi_{0,0}=0$. By the claim,
$\alpha_{L_t}=0$ for the final $t=y/v$, which is (iii) with $z=y$ and $v^{-1}$
in place of $v$.
\end{proof}

\subsection{Annihilators, norm groups, and the local--global principle}\label{ssec:charp-lgp}

\begin{lemma}\label{lem:charp-ann}
\begin{enumerate}
\item Let $E$ be a field of characteristic $p$ and $b\in E^\times$. Then
  $\Ann_E(b)=\bigl\{[a):a\in\AS E+\sum_{j=1}^{p-1}E^pb^j\bigr\}$.
\item Let $L$ be a field of characteristic $p$, let $v_1,\dots,v_r$ be pairwise
  inequivalent discrete valuations of $L$, let $L_i$ be the completion at $v_i$,
  and let $b\in L^\times$. Then $\Ann_L(b)\to\prod_i\Ann_{L_i}(b)$ is
  surjective.
\item Let $L'/L$ be a finite separable extension of complete discretely valued
  fields. Then $\Nm_{L'/L}(L'^\times)$ is open in $L^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $m\in E$ and $1\le j\le p-1$, the form $m^pb^j\dlog b=d(m^pb^j)/j$ is
exact, hence $[m^pb^j,b)=0$ by~\eqref{eq:charp-forms}. This gives $\supseteq$.
Conversely, let $[a,b)=0$. If $b\in E^p$, then $\sum_jE^pb^j=E^p$ and
$E=\AS E+E^p$, hence there is nothing to prove. Let $b\notin E^p$, $M=E(\beta)$
with $\beta^p=b$, and $\delta=\beta\,d/d\beta$, the $E$-linear derivation of
$M$ with $\delta(\beta^i)=i\beta^i$. Thus, $\delta^p=\delta$. The cyclic algebra
$([a),b)$ is generated by $s$ and $z$ with $s^p-s=a$, $z^p=b$, and
$z^{-1}sz=s+1$. It is split, hence isomorphic to $\operatorname{End}_E(M)$, and
by the Skolem--Noether theorem we may assume that $z$ acts as multiplication
$L_\beta$ by $\beta$. Let $S$ be the image of $s$. Then $[S,L_\beta]=L_\beta=
[\delta,L_\beta]$. Hence, $S-\delta$ commutes with $L_M$, which is a maximal
commutative subalgebra, and $S=\delta+L_{m_0}$ with $m_0\in M$. By Jacobson's
formula \cite[Prop.~A.7.2]{GilleSzamuely2017},
$S^p=\delta^p+L_{m_0^p}+L_{\delta^{p-1}(m_0)}$. Hence,
$a=m_0^p-m_0+\delta^{p-1}(m_0)$. Writing $m_0=\sum_{i=0}^{p-1}c_i\beta^i$ with
$c_i\in E$, we get $a=c_0^p-c_0+\sum_{i=1}^{p-1}c_i^pb^i$.

(b) Let $[a_i)\in\Ann_{L_i}(b)$. By (a), we may take
$a_i=\sum_{j=1}^{p-1}c_{ij}^pb^j$ with $c_{ij}\in L_i$. By the approximation
theorem, choose $m_j\in L$ with $v_i(m_j-c_{ij})\ge1+|v_i(b)|$ for all $i$ and
$j$, and let $a=\sum_jm_j^pb^j$. Then $[a)\in\Ann_L(b)$ by (a), and
$v_i(a-a_i)\ge1$, hence $a-a_i\in\AS L_i$ by~\eqref{eq:charp-small}.

(c) Choose $w\in\cO_{L'}$ with $t=\Tr_{L'/L}(w)\neq0$. For $\lambda\in\OL$,
$\Nm(1+\lambda w)=1+t\lambda+\lambda^2h(\lambda)$ with $h\in\OL[\lambda]$. Let
$c\in\mathfrak m_L$. The polynomial $\mu+\mu^2h(t\mu)-c\in\OL[\mu]$ has a root in
$\mathfrak m_L$ by Hensel's lemma \cite[Ch.~II, \S4, Prop.~7]{Serre1979}, and
$\lambda=t\mu$ gives $\Nm(1+\lambda w)=1+t^2c$. Hence, the subgroup
$1+t^2\mathfrak m_L$ is contained in the norm group.
\end{proof}

\begin{theorem}\label{thm:lgp-charp}
Let $T$ be a complete discrete valuation ring of characteristic $p$ with
perfect residue field. Let $\Xc$ be a regular integral scheme, projective and
flat over $T$ of relative dimension one, such that $(\Xc_s)_{\mathrm{red}}$ is
a strict normal crossings divisor. Let $F$ be the function field of $\Xc$, and
let $\alpha\in\Br(F)[p]$. Assume that $\Xc$ satisfies the conditions
\hyp{Components}, \hyp{Points}, \hyp{Branches}, and \hyp{Loops} of
Theorem~\ref{thm:lgp}. Then $\alpha$ is cyclic.
\end{theorem}

\begin{proof}
The proof of \S\ref{sec:lgp} applies, with the following changes.
Lemma~\ref{lem:lgp-setting} holds with the same proof, except that in~(c) the
formula for $p$ is void and $F_\wp$ has characteristic $p$.
Lemma~\ref{lem:kummer-descent} is not used. Lemma~\ref{lem:moving}(a) is Lemma~\ref{lem:charp-ann}(b), and
Proposition~\ref{prop:patches} uses it with $b=1$, together with
\cite[Prop.~5.8]{HHK2015}. In the proof of Lemma~\ref{lem:moving}(b), the choice of
$\lambda$ uses that $N_{\psi_i}$ is open in $F_i^\times$, by
Lemma~\ref{lem:charp-ann}(c), instead of $F_i^{\times p}$. Choose
$\lambda\in L_0^\times$ so close to every $\lambda_i$ that
$\Nm(\lambda)/\Nm(\lambda_i)\in N_{\psi_i}$, and set $b=b_0\Nm(\lambda)$. Then
$(\chi_0,b)=\alpha_{F_Q}$, and $b/c_i\in N_{\psi_i}$, hence
$(\psi_i,b)=(\psi_i,c_i)=\alpha_{F_i}=(\chi_0|_{F_i},b)$. The rest of the proof
is unchanged. Proposition~\ref{prop:hhk-chars} and Lemma~\ref{lem:glue} use
\cite[Prop.~6.6]{HH2010}, \cite[Notation~3.3 and~3.5, Thm.~3.7]{HHK2009}, and
\cite[Thm.~2.1.4, Thm.~3.1.1]{HHK2014}, which hold over every complete
discrete valuation ring, and Propositions~\ref{prop:matching}
and~\ref{prop:ob-forest} use no property of the characteristic.
\end{proof}

\subsection{Chain connectivity}\label{ssec:charp-chain}

\begin{theorem}\label{thm:charp-chain}
Let $L$ be a complete discretely valued field of characteristic $p$ with
residue field $\kappa=k((u))$, where $k$ is finite. For every
$\alpha\in\Br(L)[p]$, the set $\Spl(\alpha,L)$ is chain-connected.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{thm:D}(a) in \S\ref{sec:chain} applies with the
following changes. We use the notation of \S\ref{sec:chain}, with $e'=\infty$
and $\bar c=1$. A character $[\pi^{-n}x)$ with $x\in\OL$ replaces
$\kum(1+\pi^ix)$, where $i$ corresponds to $-n$ modulo $p$. By
Lemma~\ref{lem:charp-kato}(b), every $\chi\in\Hone{L}$ with $\sw(\chi)=n\ge1$
has the form $[\pi^{-n}x)$ with $x\in\OL^\times$, and $\bar x\notin\kappa^p$ if
$p\mid n$. Every character is therefore of unit type. By
Lemma~\ref{lem:charp-kato}(b) and Lemma~\ref{lem:symbol-calculus}(b), (c), the
formulas~\eqref{eq:chain-K} become, for $y=\pi^\mu w$, $T\in\OL$, and $1\le
l<n$,
\begin{equation}\label{eq:charp-K}
\theta_{[\pi^{-n}x,\,y),\,n}=\mu\,d\bar x+n\bar x\dlog\bar w,\qquad
\theta_{[\pi^{-n}x,\,1+\pi^lT),\,n-l}=n\bar x\,d\bar T+l\bar T\,d\bar x .
\end{equation}
There is no analogue of~\eqref{eq:chain-K0}. Theorem~\ref{thm:kato-fil}(c)
and~(d) are replaced by Lemma~\ref{lem:charp-kato}(b) and~(c).
Propositions~\ref{prop:unramified-differences} and~\ref{prop:tame-chain} and
Theorem~\ref{thm:nottingham} hold verbatim, with~\eqref{eq:chain-unr} unchanged
and $\fil_0$ described by Lemma~\ref{lem:charp-kato}(d).

Lemma~\ref{lem:annihilators}(b) holds for $L$, without the bound $\ell<e'$.
Let $y=\pi^\mu w$ be non-degenerate, $\varphi\equiv[\pi^{-\ell}x)$ modulo
$\fil_{\ell-1}$, and $(\varphi,y)\in\fil_{\ell-1}$. For $q\in\Z$ prime to $p$
and $h\in L$, the character $[y^qh^p)$ lies in $\Ann(y)$, since
$y^qh^p\dlog y=d(y^qh^p)/q$ (Lemma~\ref{lem:charp-ann}(a)). Suppose $p\nmid
\ell$. If $\mu\equiv0$, then $\bar w\notin\kappa^p$ and~\eqref{eq:charp-K}
forces $\bar x=0$, hence $\varphi\in\fil_{\ell-1}$, and $\varphi_1=0$ works.
Otherwise, let $q\in\{1,\dots,p-1\}$ with
$q\mu\equiv-\ell$. Then the datum is $\mu\bar w^qd(\bar x\bar w^{-q})$, hence
$\bar x=\bar w^q\bar h_0^p$. With a lift $h_0$ and
$h=\pi^{(-\ell-q\mu)/p}h_0$, we get $y^qh^p\equiv\pi^{-\ell}x$ modulo
$\pi^{-\ell+1}\OL$, and $\varphi_1=[y^qh^p)$ works.

Suppose $p\mid\ell$. If
$\mu\not\equiv0$, then $d\bar x=0$, hence $\varphi\in\fil_{\ell-1}$, and
$\varphi_1=0$ works. If
$\mu\equiv0$, write $\bar x=\sum_{q=0}^{p-1}\bar w^q\bar a_q^p$, and let
$\varphi_1=\sum_{q=1}^{p-1}[y^qh_q^p)$ with $h_q=\pi^{(-\ell-q\mu)/p}a_q$. Then
$\varphi-\varphi_1\equiv[\pi^{-\ell}a_0^p)=[\pi^{-\ell/p}a_0)$, which lies in
$\fil_{\ell-1}$.

Proposition~\ref{prop:kummer-norms} is replaced by the following statements,
for $\chi=[a)$ with $a=\pi^{-n}x$, $x\in\OL^\times$, $n\ge1$, and
$L_\chi=L(\rho)$ with $\rho^p-\rho=a$. Since $\prod_{i\in\Fp}(X+i)=X^p-X$,
we have $\Nm(\rho)=\prod_{i\in\Fp}(\rho+i)=a$.
\begin{enumerate}[label=\textup{(\alph*$'$)},labelindent=\parindent,leftmargin=*]
\item Let $p\nmid n$, $nn'\equiv1$ modulo $p$, $1\le r<n$, and $z\in\OL$. Then
  $L_\chi/L$ is totally ramified, and the following are equivalent:
  \textup{(i)} $\bar z\in\bar x^{-n'r}\kappa^p$, \textup{(ii)}
  $(\chi,1+\pi^rz)\in\fil_{n-r-1}$, \textup{(iii)} there is $\nu\in N_\chi$ with
  $\nu\equiv1+\pi^rz$ modulo $U^{r+1}L^{\times p}$.
\item Let $p\mid n$ and $\bar x\notin\kappa^p$. Then $L_\chi/L$ is fierce,
  every element of $\kappa^\times$ is the residue of the norm of a unit, and
  for $1\le t<n/p$ and $z\in\OL$ there is $\nu\in N_\chi$ with
  $\nu\equiv1+\pi^{pt}z$ modulo $U^{pt+1}$.
\end{enumerate}
For (a$'$), normalize $v'$ on $L_\chi$ by $v'(\pi)=p$. Then $v'(\rho)=-n$, the
extension is totally ramified, and $\varpi=\rho^A\pi^B$ with $-nA+pB=1$ is a
uniformizer, with $\Nm(\varpi)=\pi x^A$. Since $\sigma\rho=\rho+1$ for a
generator $\sigma$, and $p\nmid A$, we get $v'(\sigma\varpi/\varpi-1)=n$. Hence,
the different has valuation $D=(p-1)(n+1)$, and
$\Tr(\varpi^M\cO_{L_\chi})=\pi^{\lfloor(M+D)/p\rfloor}\OL$
\cite[Ch.~V, \S3, Lemmas~3 and~4]{Serre1979}. By~\eqref{eq:charp-K}, the datum
in (ii) is $n\bar x\,d\bar z+r\bar z\,d\bar x=n\bar x^{1-n'r}d(\bar z\bar
x^{n'r})$, which gives (i)$\Leftrightarrow$(ii). The implication
(iii)$\Rightarrow$(ii) is as in \S\ref{sec:chain}. For
(i)$\Rightarrow$(iii), since $A\equiv-n'$, write $\bar z=\bar x^{Ar}\bar h^p$,
and set $\eta=\varpi^rh$. The symmetric functions $e_j(\eta)$, $0<j<p$, lie in
$\pi^{\lfloor(r+D)/p\rfloor}\OL\subseteq\pi^{r+1}\OL$, because
$r+D-p(r+1)=(p-1)(n-r)-1\ge0$. Hence, $\Nm(1+\eta)\equiv1+\pi^rx^{Ar}h^p$ modulo
$U^{r+1}$.

For (b$'$), let $\xi=\pi^{n/p}\rho$, a root of
$X^p-\pi^{(p-1)n/p}X-x\in\OL[X]$, whose reduction $X^p-\bar x$ is
irreducible. Hence, $L_\chi/L$ is fierce, $\cO_{L_\chi}=\OL[\xi]$, the residue
of $\Nm(z)$ is $\bar z^p$, and $\kappa(\bar x^{1/p})^p=\kappa$. The derivative
at $\xi$ is $-\pi^{(p-1)n/p}$, hence $\Tr(\cO_{L_\chi})\subseteq\pi^D\OL$ with
$D=(p-1)n/p$, by Euler's lemma \cite[Ch.~III, \S6, Lemma~2]{Serre1979}. With
$\eta=\pi^tz'$ and $\bar z'^p=\bar z$, we get $e_j(\eta)\in\pi^{t+D}\OL$ and
$t+D>pt$, hence $\Nm(1+\eta)\equiv1+\pi^{pt}z$ modulo $U^{pt+1}$.

With these replacements, the proofs of Lemmas~\ref{lem:leading},
\ref{lem:lower}, and~\ref{lem:lower2} apply verbatim, reading $i_0$ as $-n$,
$j$ as $-\ell$, $(b,c)_\zeta$ as $(\chi_b,c)$ for the corresponding Artin--Schreier
character $\chi_b$, and $a'$ as $-n'$. In Lemma~\ref{lem:lower}(a) and
Lemma~\ref{lem:lower2}, the cases with Kummer level $0$ do not occur. The proof
of Theorem~\ref{thm:D}(a) at the end of \S\ref{sec:chain} then applies
verbatim, without Lemma~\ref{lem:descent}.
\end{proof}

\subsection{Flexibility}\label{ssec:charp-flex}

\begin{proposition}\label{prop:as-flexible}
Let $L$ be a complete discretely valued field of characteristic $p$, and let
$\alpha\in\Br(L)[p]$. Then $G_\chi(\alpha,L)=\Fpx$ for every
$\chi\in\Spl(\alpha,L)$.
\end{proposition}

\begin{proof}
If $\alpha=0$, any two characters are linked. Let $\alpha\neq0$, let
$\chi\in\Spl(\alpha,L)$, and write $\chi=[f)$ and $\alpha=[f,b)$
(Lemma~\ref{lem:albert}(a)). Let $n\ge0$ with $[f)\in\fil_n$, and replace $b$
by $b'=b\pi^{pN}$ with $N$ so large that $v(fb')\ge n+1$. Then $\alpha=[f,b')$,
because $[f,\pi^{pN})=pN[f,\pi)=0$. By~\eqref{eq:kato-test}, $[f,1+fb')=0$.
Moreover, $[1/b',b')=0$, since $(1/b')\dlog b'=-d(1/b')$, and
\[
[1/b',1+fb')=[f,b')-[f,1+fb')=\alpha,
\]
since $\frac{1}{b'}\,\frac{d(fb')}{1+fb'}=f\dlog(fb')-f\dlog(1+fb')$ and
$f\dlog(fb')=df+f\dlog b'$. Let $\varphi=[f+1/b')$. Then
$(\chi,b')=\alpha=(\varphi,b')$, hence $\chi$ and $\varphi$ are linked. Let
$m\in\Fpx$ and $mm'\equiv1$ modulo $p$, and set
$c'=b'^{m'}(1+fb')^{1-m'}$. By bilinearity, $(m\chi,c')=mm'\alpha=\alpha$ and
$(\varphi,c')=m'\alpha+(1-m')\alpha=\alpha$. Hence, $\varphi$ and $m\chi$ are
linked, and $\chi\approx m\chi$.
\end{proof}

If $\alpha$ is cyclic, then $\Spl(\alpha,L)\neq\emptyset$, and
Proposition~\ref{prop:as-flexible} shows that $\alpha$ is flexible.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $D$ be a central division algebra of prime degree $\ell$ over $F$. If
$\ell=2$, then $D$ is a quaternion algebra, hence cyclic. Let $K'$ be the
algebraic closure of $K$ in $F$. It is a local field, finite over $K$
(Lemma~\ref{lem:constant-field}). If $\ell\neq p$, then $D$ is cyclic by
\cite[Cor.~3.12]{Hu2013}, applied to a regular model of $F$ over the henselian
discrete valuation ring $\cO_{K'}$, whose residue field is finite, hence
perfect and B1 \cite[Ex.~2.3(2)]{Hu2013}. If $p=2$, every prime $\ell$ is $2$
or different from $p$, and the proof is complete.

Let $\ell=p$, which is odd, and let $\alpha$ be the class of $D$. Replacing $K$ by $K'$,
we may assume that $K$ is algebraically closed in $F$. By
Theorem~\ref{thm:charp-cleaning}, there is a regular model $\Xc$ of $F$ over
$\cO_K$ on which $\cD$ is a strict normal crossings divisor and $\alpha$ is
clean at every closed point. Let $E$ be a component of $\Xc_s$. The field
$F_E$ is complete for a discrete valuation, and its residue field
$\kappa(E)$ satisfies $[\kappa(E):\kappa(E)^p]=p$ by
Lemma~\ref{lem:component-pbasis}. Since $\alpha$ has index $p$, the index of
$\alpha_{F_E}$ divides $p$. If $\alpha_{F_E}=0$, then
$0\in\Spl(\alpha,F_E)$. Otherwise, $\alpha_{F_E}$ is the class of a central
division algebra of degree $p$ over $F_E$, which is cyclic by
Lemma~\ref{lem:dvf-cyclic}, and $\alpha_{F_E}$ is cyclic by
Lemma~\ref{lem:albert}(c). Hence, \hyp{Components} holds. At a closed point
$Q$, the class $\alpha_{F_Q}$ has index dividing $p$, and it satisfies the
hypotheses of Theorem~\ref{thm:charp-localcyc}, with
$R_Q\cong\kappa(Q)[[x,y]]$, by Lemma~\ref{lem:localcyc-model}. Hence,
\hyp{Points} holds. Every branch field is complete with residue field
$k((\bar y))$, hence \hyp{Branches} holds by Theorem~\ref{thm:charp-chain}, and
\hyp{Loops} holds by Proposition~\ref{prop:as-flexible}, since
$\alpha_{F_\wp}$ is cyclic for every branch $\wp$ at a closed point $Q$, being
the restriction of the cyclic class $\alpha_{F_Q}$. By
Theorem~\ref{thm:lgp-charp}, $\alpha$ is cyclic, and $D$ is cyclic by
Lemma~\ref{lem:albert}(c).
\end{proof}

\section{Other base fields}\label{sec:otherfields}

This section uses Theorem~\ref{thm:lgp}, Theorem~\ref{thm:A}, and the local
theory of \S\S\ref{sec:kato}--\ref{sec:flex}. For each base field, we name the
conditions of Theorem~\ref{thm:lgp} that are verified differently.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item Henselian bases (\S\ref{ssec:other-hens}): none. Theorem~\ref{thm:A} is
  applied after approximation and descent.
\item Quasi-finite residue fields (\S\ref{ssec:other-qf}): \hyp{Points},
  \hyp{Branches}, and \hyp{Loops}.
\item Algebraically closed residue fields (\S\ref{ssec:other-K0}): \hyp{Points},
  \hyp{Branches}, and \hyp{Loops}.
\item $K((x))(y)$ and $\Frac K[[x,y]]$ (\S\ref{ssec:other-cd4}):
  \hyp{Components}, \hyp{Points}, and \hyp{Branches}.
\end{itemize}

Throughout, $\ell$ denotes a prime number. A central division algebra of degree
$2$ is a quaternion algebra, hence cyclic. For a field $L$ and
$\chi\in H^1(L,\Z/\ell)$, the field $L(\chi)$, the group $N_\chi$, the symbol
$(\chi,b)$, the set $\Spl(\alpha,L)$ for $\alpha\in\Br(L)[\ell]$, and linked
characters, chains, chain-connected sets, and flexible classes are defined as in
Definitions~\ref{def:spl}, \ref{def:linked}, and~\ref{def:exact}, with $p$
replaced by $\ell$. For $0\neq\chi\in H^1(L,\Z/\ell)$, every class in
$\Br(L)$ that vanishes over $L(\chi)$ has the form $(\chi,b)$, and $(\chi,b)=0$
if and only if $b\in N_\chi$ \cite[Cor.~4.4.6, Cor.~4.7.4]{GilleSzamuely2017}.

\subsection{Henselian bases and algebraic extensions}\label{ssec:other-hens}

The results of this subsection are deduced from Theorem~\ref{thm:A} by approximation and by
descent to a finite extension. Let $K$ be a field of characteristic $0$ with a
henselian discrete valuation, and let $\widehat K$ be its completion. For a
geometrically integral curve $C$ over $K$, let $\widehat K(C)$ be the function
field of $C_{\widehat K}$. It contains $K(C)$.

\begin{lemma}\label{lem:index-completion}
Let $K$ be a field of characteristic $0$ with a henselian discrete valuation,
let $C$ be a geometrically integral curve over $K$, and set $F=K(C)$ and
$\widehat F=\widehat K(C)$.
\begin{enumerate}
\item Every finite system of polynomial equations and inequations with
  coefficients in $F$ that has a solution in $\widehat F$ has a solution in $F$.
\item For every central simple $F$-algebra $A$, $\ind(A\otimes_F\widehat F)=\ind(A)$.
\item Let $A$ be a central division algebra of prime degree over $F$ such that
  $A\otimes_F\widehat F$ is cyclic. Then $A$ is cyclic.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is proved first for $K\subseteq\widehat K$, by Greenberg's theorem,
and then for $F\subseteq\widehat F$, by writing the unknowns in coordinates
over $K$. Parts (b) and (c) express the index and cyclicity by finite systems.

(a) Step 1. Let $R$ be the valuation ring of $K$, $t$ a uniformizer, and $\widehat R$ the
completion. We first prove (a) for $K\subseteq\widehat K$. Replace each
inequation $g\neq0$ by the equation $gZ-1=0$ in a new unknown $Z$. Substitute
$X=t^{-m}Y$ for every unknown $X$, with $m$ so large that the given solution
becomes a point $\hat y\in\widehat R^n$, and multiply each equation by a power of
$t$ so that its coefficients lie in $R$. This gives a system $G$ over $R$ with a
zero $\hat y\in\widehat R^n$, whose zeros in $R^n$ give solutions of the
original system. By \cite[Thm.~1]{Greenberg1966}, which needs no hypothesis in
characteristic $0$, there are integers $N,c\ge1$ and $s\ge0$ such that every
$z\in R^n$ with $G(z)\equiv0\pmod{t^\nu}$ for some $\nu\ge N$ is congruent to a
zero of $G$ in $R^n$ modulo $t^{[\nu/c]-s}$. Since $R/t^N=\widehat R/t^N$, there
is $z\in R^n$ with $z\equiv\hat y\pmod{t^N}$, and then $G(z)\equiv0\pmod{t^N}$.
Hence, $G$ has a zero in $R^n$.

Step 2. Let $V_0=\Spec A_0\subseteq C$ be a non-empty affine open subset. Then
$F=\Frac A_0$, and $\widehat F=\Frac(\widehat K\otimes_KA_0)$, where
$\widehat K\otimes_KA_0$ is a domain because $C$ is geometrically integral.
Write every unknown as a quotient $Y_i/Z$ with a common new unknown $Z$, add the
inequation $Z\neq0$, and clear denominators. This gives a system over $A_0$ with
a solution in $\widehat K\otimes_KA_0$. Choose a finite-dimensional $K$-subspace
$W\subseteq A_0$ that contains the coefficients of the system and such that the
given solution lies in $\widehat K\otimes_KW$, and a finite-dimensional
$K$-subspace $W'\subseteq A_0$ that contains every product of elements of $W$
occurring in the system. Fix bases $(w_i)$ of $W$ and $(w'_j)$ of $W'$. A
$K$-basis of $W'$ is a $\widehat K$-basis of $\widehat K\otimes_KW'$, and the
products $w_iw_{i'}\cdots$ that occur have coordinates in $K$ in the basis
$(w'_j)$. Write each unknown as $\sum_i y_iw_i$ with new unknowns $y_i$. Each
equation becomes finitely many polynomial equations over $K$ in the $y_i$, one
for each coordinate. For each inequation $h\neq0$, choose a coordinate $j$ in
which the given solution has $h$ non-zero, and impose that this coordinate is
non-zero. The resulting finite system over $K$ has a solution in $\widehat K$,
hence in $K$ by the first step. The corresponding elements of $A_0$ solve the
system over $A_0$, and hence give a solution in $F$.

(b) Let $n$ be the degree of $A$. The index of $A\otimes_F\widehat F$ divides
$\ind(A)$. Conversely, let $r=n/\ind(A\otimes_F\widehat F)$. Then
$A\otimes_F\widehat F\cong M_r(\Delta)$ for a division algebra $\Delta$, and it
contains elements $e_{ij}$, $1\le i,j\le r$, with $e_{ij}e_{kl}=\delta_{jk}e_{il}$
and $\sum_ie_{ii}=1$. In an $F$-basis of $A$, these conditions are a finite
system of polynomial equations over $F$. By (a), they have a solution in $A$.
Hence, $A\cong M_r(e_{11}Ae_{11})$, and $\ind(A)$ divides $n/r$.

(c) Let $\ell$ be the degree of $A$, and let $\Phi$ be the statement that there
are $x,z,w\in A$ and $c_0,\dots,c_{\ell-1}\in F$ with
\[
  zw=1,\qquad zxw=\sum_{i=0}^{\ell-1}c_ix^i,\qquad zxw\neq x.
\]
In an $F$-basis of $A$, this is a finite system of equations and inequations
over $F$. If $A\otimes_F\widehat F$ is cyclic, let $x$ generate a cyclic maximal
subfield over $\widehat F$, let $\sigma$ be a generator of its Galois group, and
write $\sigma(x)=\sum_ic_ix^i$. By the Skolem--Noether theorem, there is a unit
$z$ with $zxz^{-1}=\sigma(x)$. Thus, $\Phi$ holds over $\widehat F$, and hence
over $F$ by (a). Let $x,z,w,c_i$ witness $\Phi$ in $A$. The commutative
subalgebra $F[x]$ of the division algebra $A$ is a field, and $x\notin F$
because $zxz^{-1}\neq x$. Since $\ell$ is prime, $[F[x]:F]=\ell$. Conjugation by
$z$ maps $x$ into $F[x]$, hence it restricts to an $F$-automorphism $\tau\neq1$
of $F[x]$. The order of $\operatorname{Aut}(F[x]/F)$ divides $\ell$ and is
larger than $1$, hence $F[x]/F$ is Galois and cyclic of degree $\ell$. Thus, $A$
is cyclic.
\end{proof}

Examples of the fields in the next theorem are $\Qp^{\mathrm{ur}}$,
$\Qp(\mu_{p^\infty})$, every algebraic extension of $\Qp$, and the algebraic
closure of $\Q$ in $\Qp$, which is henselian with residue field $\Fp$.

\begin{theorem}\label{thm:henselian}
Let $K$ be a field of characteristic $0$ with a henselian discrete valuation
whose residue field is finite, let $K'$ be an algebraic extension of $K$, and
let $F$ be a function field in one variable over $K'$. Then every central
division algebra of prime degree over $F$ is cyclic.
\end{theorem}

\begin{proof}
Let $D$ be a central division algebra of prime degree $\ell$ over $F$. Let $K''$
be the algebraic closure of $K'$ in $F$. It is finite over $K'$ and algebraic
over $K$, and since $F/K''$ is separable and $K''$ is algebraically closed in
$F$, there is a regular, projective, and geometrically integral curve $C$ over
$K''$ with $K''(C)=F$. The curve $C$ is defined by finitely many equations, and
$D$ by finitely many structure constants. Hence, there are a finite extension
$K_1$ of $K$ in $K''$, a geometrically integral curve $C_1$ over $K_1$ with
$C_1\otimes_{K_1}K''\cong C$, and a central simple algebra $D_1$ of degree $\ell$
over $F_1=K_1(C_1)$ with $D_1\otimes_{F_1}F\cong D$. The algebra $D_1$ is a
division algebra, since $D$ is.

The field $K_1$ is finite over $K$, hence it carries a unique extension of the
valuation of $K$, which is henselian and discrete, with finite residue field.
Its completion $\widehat K_1$ is a complete discretely valued field of
characteristic $0$ with finite residue field, hence a finite extension of $\Qp$
\cite[Ch.~II, \S5, Thm.~4]{Serre1979}. By
Lemma~\ref{lem:index-completion}(b), $D_1\otimes_{F_1}\widehat K_1(C_1)$ is a
division algebra. It is cyclic by Theorem~\ref{thm:A}, applied to the function
field $\widehat K_1(C_1)$ in one variable over $\widehat K_1$. By
Lemma~\ref{lem:index-completion}(c), $D_1$ is cyclic. Let $M_1\subseteq D_1$ be
a cyclic maximal subfield. Then $M_1\otimes_{F_1}F$ is a commutative subalgebra
of dimension $\ell$ of the division algebra $D$, hence a field, cyclic of degree
$\ell$ over $F$. Thus, $D$ is cyclic.
\end{proof}

\subsection{Quasi-finite residue fields}\label{ssec:other-qf}

A field $k$ is \emph{quasi-finite} if it is perfect and its absolute Galois
group is isomorphic to $\widehat{\Z}$, with a chosen topological generator
$\mathrm{F}_k$ \cite[Ch.~XIII, \S2]{Serre1979}. Every finite extension $k'$ of
$k$ is quasi-finite, with generator $\mathrm{F}_{k'}=\mathrm{F}_k^{[k':k]}$
\cite[Ch.~XIII, \S2, Prop.~3]{Serre1979}.

\begin{theorem}\label{thm:quasifinite}
Let $K$ be a complete discretely valued field of characteristic $0$ whose
residue field $k$ is quasi-finite of characteristic $p$, and let $F$
be a function field in one variable over $K$. Then every central division
algebra of degree $p$ over $F$ is cyclic. If $k$ is algebraic over $\Fp$, then
every central division algebra of prime degree over $F$ is cyclic.
\end{theorem}

The proof runs the proof of Theorem~\ref{thm:A} with Theorem~\ref{thm:lgp},
whose base is any complete discrete valuation ring of characteristic $0$ with
perfect residue field. Local class field theory for the fields $k'((u))$ and for
complete fields with residue field $k'$, for $k'$ finite over $k$, remains
available in the form of a reciprocity isomorphism, without the existence
theorem. For a finite extension $k'$ of $k$ and $x\in k'$, let $y$ be a root of
$Y^p-Y=x$, and set $S(x)=\mathrm{F}_{k'}(y)-y\in\Fp$
\cite[Ch.~XIV, \S5, Lemma~4]{Serre1979}. The proofs of Part~I use the following
facts about $k'$.

\begin{lemma}\label{lem:qf-facts}
Let $k$ be quasi-finite of characteristic $p$, and let $k'$ be a finite
extension of $k$.
\begin{enumerate}[label=\textup{(QF\arabic*)},labelindent=\parindent,leftmargin=*]
\item\label{Q:field} $\Br(k')=0$, and every element of $k'^\times$ is a $p$-th
  power. The map $S$ induces an isomorphism $k'/\AS(k')\cong\Fp$, and
  $H^1(k',\Z/p)\cong\Z/p$.
\item\label{Q:lcft} Let $\kappa$ be a complete discretely valued field with
  residue field $k'$, of characteristic $p$ or $0$. Then
  $\inv_\kappa\colon\Br(\kappa)\to\Q/\Z$ is an isomorphism, and restriction to
  an extension of degree $n$ multiplies invariants by $n$. For every finite
  abelian extension $M/\kappa$, the reciprocity map induces an isomorphism
  $\kappa^\times/N_{M/\kappa}(M^\times)\cong\Gal(M/\kappa)$, and
  $\inv_\kappa(\chi,b)=\chi(\mathrm{rec}(b))$ for $\chi\in H^1(\kappa,\Z/p)$
  and $b\in\kappa^\times$. If $\pi$ is a uniformizer and $\chi$ is unramified,
  then $\inv_\kappa(\chi,\pi)=\chi(\mathrm{F}_{k'})$. The units of $\kappa$ map
  onto the inertia subgroup of $\Gal(M/\kappa)$, and every norm group from a
  finite separable extension of $\kappa$ contains a group of principal units
  $U^n_\kappa$.
\item\label{Q:schmid} Let $\kappa=k'((u))$, let $a\in\kappa$, and let
  $b\in\kappa^\times$. Then the invariant of the class $[a,b)$ is
  $\frac1pS(\Res(a\,\dlog b))$.
\item\label{Q:cd} Let $\kappa$ be as in~\ref{Q:lcft}. If $\kappa$ has
  characteristic $0$, then $\operatorname{cd}_p\kappa\le2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{Q:field} The field $k'$ is quasi-finite
\cite[Ch.~XIII, \S2, Prop.~3]{Serre1979}, hence $\Br(k')=0$ \cite[Ch.~XIII,
\S2, Prop.~5]{Serre1979}, and $k'^\times=k'^{\times p}$ since $k'$ is perfect.
The map $S$ induces an isomorphism $k'/\AS(k')\cong\Fp$ \cite[Ch.~XIV, \S5,
Lemma~4]{Serre1979}. By Artin--Schreier theory, $H^1(k',\Z/p)\cong
k'/\AS(k')\cong\Z/p$.

\ref{Q:lcft} The map $\inv_\kappa$ is an isomorphism \cite[Ch.~XIII, \S3,
Prop.~6]{Serre1979}, and restriction multiplies invariants by the degree
\cite[Ch.~XIII, \S3, Prop.~7]{Serre1979}. The finite extensions of $\kappa$
form a class formation \cite[Ch.~XIII, \S4, Thm.~1]{Serre1979}, which gives the
reciprocity isomorphism \cite[Ch.~XI, \S3]{Serre1979} and the formula
$\inv_\kappa(\chi,b)=\chi(\mathrm{rec}(b))$ \cite[Ch.~XIV, \S1,
Prop.~3]{Serre1979}. If $\chi$ is unramified, then $\mathrm{rec}(\pi)$ restricts
to $\mathrm{F}_{k'}$ on $\kappa(\chi)$ \cite[Ch.~XIII, \S4, Prop.~13]{Serre1979},
hence $\inv_\kappa(\chi,\pi)=\chi(\mathrm{F}_{k'})$. The units map onto the
inertia subgroup by \cite[Ch.~XIII, \S4, Cor.\ to Prop.~13]{Serre1979}, and the
assertion on norm groups is \cite[Ch.~V, \S2, Prop.~3, and \S6,
Cor.~3]{Serre1979}.

\ref{Q:schmid} This is \cite[Ch.~XIV, \S5, Prop.~15]{Serre1979}.

\ref{Q:cd} Since $\operatorname{cd}_p\widehat{\Z}=1$ \cite[Ch.~I, \S3.2,
Ex.~1]{Serre2002}, the perfect field $k'$ satisfies
$\operatorname{cd}_pk'\le1$. Hence, $\operatorname{cd}_p\kappa\le2$
\cite[Ch.~II, \S4.3, Prop.~12]{Serre2002}.
\end{proof}

The following consequences of~\ref{Q:lcft} are the only consequences of local
class field theory for $\kappa$ that Part~I uses.

\begin{lemma}\label{lem:qf-lcft}
Let $\kappa$ be as in~\ref{Q:lcft}, and let $\chi,\psi\in H^1(\kappa,\Z/p)$.
\begin{enumerate}[label=\textup{(\roman*)},labelindent=\parindent,leftmargin=*]
\item If $\chi\neq0$, then $N_\chi$ has index $p$ in $\kappa^\times$, and
  $b\mapsto(\chi,b)$ maps $\kappa^\times$ onto $\Br(\kappa)[p]\cong\Z/p$.
\item If $N_\chi=N_\psi$, then $\Fp\chi=\Fp\psi$.
\item If $\chi$ and $\psi$ are linearly independent, then $b\mapsto
  \bigl(\inv_\kappa(\chi,b),\inv_\kappa(\psi,b)\bigr)$ maps $\kappa^\times$ onto
  $(\frac1p\Z/\Z)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The reciprocity map induces an isomorphism
$\kappa^\times/N_\chi\cong\Gal(\kappa(\chi)/\kappa)$, a group of order $p$, and
$\chi$ is injective on it. By the formula
$\inv_\kappa(\chi,b)=\chi(\mathrm{rec}(b))$ of~\ref{Q:lcft}, the values
$\inv_\kappa(\chi,b)$ for $b\in\kappa^\times$ fill $\frac1p\Z/\Z$. Since
$\inv_\kappa$ is an isomorphism, $\Br(\kappa)[p]\cong\Z/p$, and (i) follows.

(ii) Let $M$ be the compositum of $\kappa(\chi)$ and $\kappa(\psi)$. An element
of $N_\chi\cap N_\psi$ has trivial reciprocity image in
$\Gal(\kappa(\chi)/\kappa)$ and in $\Gal(\kappa(\psi)/\kappa)$, hence in
$\Gal(M/\kappa)$. Thus, $N_{M/\kappa}(M^\times)=N_\chi\cap N_\psi$, and
comparing indices gives $M=\kappa(\chi)=\kappa(\psi)$. Hence, $\chi$ and $\psi$
have the same kernel, and $\Fp\chi=\Fp\psi$.

(iii) Let $M$ be as in (ii). Since $\chi$ and $\psi$ are linearly independent,
$(\chi,\psi)$ maps $\Gal(M/\kappa)$ isomorphically onto $(\Z/p)^2$. The
reciprocity map is onto $\Gal(M/\kappa)$, and the formula of~\ref{Q:lcft}
gives (iii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quasifinite}]
Let $D$ be a central division algebra of degree $p$ over $F$, with class
$\alpha$. We may assume that $p$ is odd. Let $K'$ be the constant field of $F$.
It is finite over $K$, hence complete with residue field finite over $k$, and
$F$ is the function field of a regular, projective, and geometrically integral
curve $C$ over $K'$. We may replace $K$ by $K'$. The proof of
Lemma~\ref{lem:models} uses of $\mathcal{O}_K$ only that it is a complete
discrete valuation ring, except for the finiteness of residue fields of closed
points, which become finite extensions of $k$. Hence, $C$ has a regular model
on which the closed fiber and the ramification locus of a given class $\alpha$
of index $p$ have strict normal crossings. Such a model $\Xc$ satisfies the
setting of \S\ref{ssec:clean-setting} with $k_0=k$, except that the residue
field $\kappa(Q)$ of a closed point $Q$ is a finite extension of $k$ rather
than a finite field. Indeed, $\Xc$ is excellent, being of finite type over the
complete discrete valuation ring $\mathcal{O}_K$. Every closed point lies on
$\Xc_s$, because $\Xc$ is proper over $\mathcal{O}_K$, and $\kappa(Q)$ is finite
over $k$, because $\Xc_s$ is of finite type over $k$. The changes listed in
Lemma~\ref{lem:lgp-setting}(c) for Lemma~\ref{lem:multiplicities} do not
involve $\mathcal{D}$. Hence, Lemma~\ref{lem:multiplicities}(a)--(d) holds for
$\Xc$ and every reduced closed subscheme $\mathcal{D}$ of $\Xc$ with strict
normal crossings that contains $(\Xc_s)_{\mathrm{red}}$, in particular for
$\mathcal{D}=\mathcal{D}_\alpha$, with these changes. In \S\ref{sec:clean}, the
proofs of Lemmas~\ref{lem:clean-local}, \ref{lem:thetaC},
\ref{lem:kato-compare}(a) and~(b), and~\ref{lem:blowup}, and of
Theorem~\ref{thm:cleaning}, use the finiteness of $\kappa(Q)$ only in three
places. Kato's integrality theorem needs only a residue field with a finite
$p$-basis (Theorem~\ref{thm:kato-integrality}). The proof of
Lemma~\ref{lem:kato-compare} uses $\Omega^1_{\kappa(Q)}=\Omega^2_{\kappa(Q)}=0$,
which holds since $\kappa(Q)$ is perfect. Degrees of closed points are now taken
over $k$. Lemma~\ref{lem:cartier-series} and the proof of
Proposition~\ref{prop:clean-types} also need only that $\kappa(Q)$ is perfect. Let
$\Xc$ be a model on which $\alpha$ is clean at every closed point. We verify the conditions of
Theorem~\ref{thm:lgp} on $\Xc$.

\hyp{Components}. Let $E$ be a component of $\Xc_s$. The field $F_E$ is
complete discretely valued, and its residue field $\kappa(E)$ is finitely
generated of transcendence degree one over the perfect field $k$. The proof of
Lemma~\ref{lem:component-pbasis} uses only that $k$ is perfect, hence
$[\kappa(E):\kappa(E)^p]=p$. The index of $\alpha_{F_E}$ divides $p$. If it is
$1$, then $0\in\Spl(\alpha,F_E)$. Otherwise, $\alpha_{F_E}$ is the class of a
central division algebra of degree $p$ over $F_E$, which is cyclic by
Lemma~\ref{lem:dvf-cyclic}. Hence, $\alpha_{F_E}$ is cyclic by
Lemma~\ref{lem:albert}(c).

\hyp{Points}. Let $Q$ be a closed point, with residue field $k'$ finite over
$k$. Part~I proves Theorem~\ref{thm:localcyc} for finite $k'$. Its proof uses
the finiteness of $k'$ at the following places.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item Definition~\ref{def:2dlf}. The branch fields $F_x$, and $F_y$ if
  $e_2\ge1$, are complete discretely valued fields of characteristic $0$ with
  residue fields $k'((\bar y))$ and $k'((\bar x))$
  (Lemma~\ref{lem:lgp-setting}(c)), but they are not two-dimensional local
  fields. The results of \S\ref{sec:kato} and
  Lemma~\ref{lem:specialization}(a) hold for them with the same proofs, since
  these proofs use only that $k'$ is perfect, except for
  Lemma~\ref{lem:H3-iso}, Definition~\ref{def:inv}, the normalization of
  $\Art_\kappa$, and the injectivity of $\inv_\kappa$. These are treated in the
  next item and by~\ref{Q:lcft}.
\item The invariant maps of Definition~\ref{def:inv}. Let $\mathfrak p$ be a
  height-one prime of $R_Q$, let $F_{\mathfrak p}$ be the completion of $F_Q$ at
  $\mathfrak p$, and let $\kappa$ be its residue field. If $\mathfrak p$ is
  vertical, then $[\kappa:\kappa^p]=p$. The proof of Lemma~\ref{lem:H3-iso}
  for $\kappa=k((u))$ uses only this, hence $\beta\mapsto\{\iota(\beta),\pi\}$
  is an isomorphism $\Br(\kappa)[p]\to H^3(F_{\mathfrak p})$ for a uniformizer
  $\pi$ of $F_{\mathfrak p}$. If $\mathfrak p$ is horizontal, then $H^3(F_{\mathfrak
  p})\cong H^3(\kappa,\mu_p^{\otimes2})\oplus H^2(\kappa,\mu_p)$
  \cite[Cor.~6.8.8]{GilleSzamuely2017}, and the first summand vanishes
  by~\ref{Q:cd}. In both cases, $H^3(F_{\mathfrak p})\cong\Br(\kappa)[p]$, and
  $\Br(\kappa)[p]\cong\Z/p$ by~\ref{Q:lcft}.
\item Theorem~\ref{thm:saito}. Part~(a) follows from the definition of the
  invariant maps, because $\{\omega,w\}$ lies in the image of $H^3(\kappa)=0$
  for $\omega$ unramified and $w$ a unit. Part~(b) is replaced by Kato's
  complex for $X=\Spec R_Q$ \cite[\S1, Prop.~1.7]{Kato1986} in the form
  \cite[(7.5)]{Kato1989}, with $q=1$. Its hypothesis at the closed point is
  $[k':k'^p]\le1$, which holds since $k'$ is perfect. It states that
  $\sum_{\mathfrak p}\partial\,\partial_{\mathfrak p}\beta=0$ in $H^1(k',\Z/p)$
  for $\beta\in H^3(\FQ,\Z/p(2))$, where $\mathfrak p$ runs over the height-one
  primes of $R_Q$, $\partial_{\mathfrak p}$ is the residue along
  $\mathfrak p$, and $\partial$ is the residue at the closed point, composed
  with corestriction from the residue fields of the normalization of
  $R_Q/\mathfrak p$. By~\ref{Q:lcft}, $\inv_{F_{\mathfrak p}}(\beta)$ is the
  value of this character at the Frobenius generator, with one sign for all
  $\mathfrak p$. Corestriction from a finite extension $k''$ of $k'$ of degree
  $f$ is compatible with evaluation at Frobenius, since the transfer
  $\Gal(k'^{\mathrm{sep}}/k')\to\Gal(k'^{\mathrm{sep}}/k'')$ is
  $\mathrm{F}_{k'}\mapsto\mathrm{F}_{k'}^f=\mathrm{F}_{k''}$. Hence,
  $\sum_{\mathfrak p}\inv_{F_{\mathfrak p}}(\beta)=0$, which is
  Theorem~\ref{thm:saito}(b).
\item Corollary~\ref{cor:Br-R-zero}. Its proof uses $\Br(k')=0$,
  which holds by~\ref{Q:field}.
\item The character $\chiun$ of \S\ref{sec:onewild} and \S\ref{sec:wildwild}.
  It exists and is unique by~\ref{Q:field}, and its restrictions to the branch
  fields generate their groups of unramified characters.
\item Theorem~\ref{thm:tame-points}. Its proof uses that every homomorphism
  $k'^\times\to\Z/p$ vanishes, which holds because $k'^\times=k'^{\times p}$.
  It uses local class field theory for the residue fields $\kappa_x$ and
  $\kappa_y$ of the branch fields only through the facts listed
  in~\ref{Q:lcft}.
\item The trace $\Tr_{k/\Fp}$ in \S\ref{sec:onewild} and
  \S\ref{sec:wildwild}. It enters through the invariant of a class
  $\{[h),\bar y\}$ with $h\in k'[[\bar y]]$, or of $\lambda_{\bar x}(0,f)$ with
  $f\in k'$. By~\ref{Q:schmid}, or by \cite[(6.3.1)]{Kato1989} and the
  definition of $\inv$, this invariant is $\pm\frac1pS(h(0))$, respectively
  $\pm\frac1pS(f)$. Every use of $\Tr_{k/\Fp}$ is replaced by $S$. Each such use
  needs only that $c\mapsto S(cf)$ maps $k'$ onto $\Fp$ for $f\neq0$, which
  holds by~\ref{Q:field}.
\end{itemize}
Hence, Theorem~\ref{thm:localcyc} holds for $R_Q$. The proof of
Lemma~\ref{lem:localcyc-model} uses only the setting of
\S\ref{ssec:clean-setting}, Lemma~\ref{lem:multiplicities}(a) and~(b) in the
form above, and
Lemma~\ref{lem:clean-local}(b), and it applies verbatim. Since $\alpha$ is clean
at $Q$, the class $\alpha_{F_Q}$ is cyclic.

\hyp{Branches}. Let $\wp$ be a branch. The branch field $F_\wp$ is complete of
characteristic $0$, with residue field $\kappa=k'((\bar y))$ for a finite
extension $k'$ of $k$. By Remark~\ref{rem:chain-inputs}, the proof of
Theorem~\ref{thm:D}(a) in \S\ref{sec:chain} uses the finiteness of $k'$ only
in
Lemma~\ref{lem:cyclic-norms}(c) and
Propositions~\ref{prop:unramified-differences} and~\ref{prop:tame-chain},
through local class field theory for $\kappa$, and in the proof of
Theorem~\ref{thm:nottingham}, through the fact that every element of $k'$ is a
sum of two squares. The first three use exactly Lemma~\ref{lem:qf-lcft} and
the restriction formula of~\ref{Q:lcft}. In the third, the group
$\Lambda_2$ of the proof of Theorem~\ref{thm:nottingham} contains $-2c^2$ for every $c\in k'$, and the squares span $k'$
additively, since $z=((z+1)/2)^2-((z-1)/2)^2$. Hence, $\Lambda_2=k'$, as needed.
Thus, $\Spl(\alpha,F_\wp)$ is chain-connected.

\hyp{Loops}. The proof of Theorem~\ref{thm:norigid} uses
Proposition~\ref{prop:tame-flexible}, Theorem~\ref{thm:Hp}, and the
results of \S\ref{sec:chain} and of \S\S\ref{sec:clean}--\ref{sec:wildwild}
on clean points. Proposition~\ref{prop:tame-flexible} uses Lemma~\ref{lem:qf-lcft}(iii) and the
finiteness of $\Br(\kappa)[p]$, which hold by~\ref{Q:lcft}.
Theorem~\ref{thm:Hp} is proved for every perfect field. The other inputs are
local computations in Kato's filtration, which use only that $k'$ is perfect,
together with Proposition~\ref{prop:unramified-differences}, which holds as
shown under \hyp{Branches}. In Lemma~\ref{lem:zeta-node}, the numerical
criterion for $\zeta_p\in F_Q$ uses only Hensel's lemma. Hence, every cycle of
the reduction graph contains a flexible branch.

By Theorem~\ref{thm:lgp}, $\alpha$ is cyclic. This proves the first assertion.

Let $\ell\neq p$, and assume that $k$ is algebraic over $\Fp$. Then $k$ is a
B1 field in the sense of \cite[Def.~2.2]{Hu2013}, since $\Fp$ is
\cite[Ex.~2.3(2)]{Hu2013} and algebraic extensions of B1 fields are B1
\cite[Ex.~2.3(3)]{Hu2013}. Let $\Xc$ be a regular projective model of $C$ over
$\mathcal{O}_K$. It is an excellent regular surface, proper over the henselian
local domain $\mathcal{O}_K$, with closed fiber of dimension one. Since $k$ is
perfect, every class of index $\ell$ in $\Br(F)$ is cyclic of degree $\ell$ by
\cite[Cor.~3.12]{Hu2013}.
\end{proof}

When $k$ is quasi-finite but not a B1 field, cyclicity in prime degree
$\ell\ge7$, $\ell\neq p$, is open (Question~\ref{q:quasifinite-ell}). The field
$\Fp((t^{\Q}))$ of Hahn series is such a field (Example~\ref{ex:hahn}).

\begin{example}\label{ex:ultraproduct}
Let $\mathcal U$ be a non-principal ultrafilter on the set of positive integers,
and let $k=\prod_n\mathbb{F}_{p^n}/\mathcal U$. Then $k$ is perfect and
quasi-finite, and it is not algebraic over $\Fp$.
\end{example}

\begin{proof}[Verification]
For a fixed integer $d\ge1$, each of the following properties of a field is
expressed by one first-order sentence, with the coefficients of polynomials of
degree at most $d$ as variables. Every element is a $p$-th power. There is an
irreducible polynomial of degree $d$. For every two monic irreducible polynomials
$f,g$ of degree $d$, the polynomial $f$ has a root in $k[X]/(g)$, and there is a
polynomial $h$ of degree less than $d$ such that $X\mapsto h(X)$ defines an
automorphism of $k[X]/(g)$ of order exactly $d$. Every finite field has these
properties, with $X\mapsto X^q$ for the last one. By Łoś's theorem, so does $k$.
Hence, $k$ is perfect, it has exactly one extension $k_d$ of degree $d$ up to
isomorphism, and $k_d/k$ is cyclic. Every finite quotient of
$G=\Gal(k^{\mathrm{sep}}/k)$ is the Galois group of a finite Galois extension of
some degree $d$, that is, of $k_d$, hence cyclic, and $G$ has a quotient of
order $d$ for every $d$. A profinite group all of whose finite quotients are
cyclic is a quotient of $\widehat\Z$, and if it has a quotient of every order,
it is isomorphic to $\widehat\Z$. Thus, $k$ is quasi-finite.

For each $n$, let $a_n$ generate $\mathbb{F}_{p^n}$ over $\Fp$, and let $a$ be
the class of $(a_n)$. If $f(a)=0$ for a non-zero $f\in\Fp[X]$ of degree $d$,
then $f(a_n)=0$ for all $n$ in a set in $\mathcal U$. Since $\mathcal U$ is
non-principal, this set contains some $n>d$, but $a_n$ has degree $n$ over
$\Fp$. Hence, $a$ is transcendental over $\Fp$. Finally, $W(k)$ is a complete
discrete valuation ring of characteristic $0$ with residue field $k$
\cite[Ch.~II, \S5, Thm.~3]{Serre1979}.
\end{proof}

Thus, Theorem~\ref{thm:quasifinite} shows that every central division algebra of
degree $p$ over a function field in one variable over $\Frac W(k)$, with $k$ as
in Example~\ref{ex:ultraproduct}, is cyclic.

The residue field of $K=\Frac W(k)$ is not algebraic over $\Fp$. Hence, $K$,
with its valuation, is not algebraic over a henselian discretely valued field
with finite residue field, and Theorem~\ref{thm:henselian} does not apply to it.

\subsection{Algebraically closed residue fields}\label{ssec:other-K0}

In this subsection, $k$ is an algebraically closed field of characteristic
$p$, for instance $\Fpbar$. Over a finite extension $K$ of $\Frac W(k)$, every
closed point of a model has residue field $k$, and every component of the
closed fiber is a curve over $k$. Condition \hyp{Components} is verified as in
\S\ref{ssec:other-qf}. Condition \hyp{Points} rests on the vanishing of
$H^3(F_{\mathfrak p},\Z/p(2))$ for the height-one primes $\mathfrak p$ of
$R_Q$, which replaces Saito's reciprocity law, and on
Lemma~\ref{lem:K0-points}. Conditions \hyp{Branches} and
\hyp{Loops} rest on Lemma~\ref{lem:K0-branch}, which replaces
Propositions~\ref{prop:unramified-differences} and~\ref{prop:tame-chain}.

\begin{theorem}\label{thm:K0}
Let $k$ be an algebraically closed field of characteristic $p$, let $K$ be a
finite extension of $\Frac W(k)$, and let $F$ be a function field in one
variable over $K$. Then every central division algebra of prime degree over $F$
is cyclic.
\end{theorem}

\begin{remark}\label{rem:K0-C2}
The field $K$ is $C_1$ \cite[Thm.~10]{Lang1952} and has a normic form of order
$1$ \cite[p.~377]{Lang1952}. Hence, $F$ is $C_2$ \cite[Thm.~6]{Lang1952}. For a
class of period $p$ in $\Br(F)$, the index divides $p^2$
\cite[Thm.~3.6]{ParimalaSuresh2014}.
\end{remark}

For a complete discretely valued field $L$ of characteristic $0$ whose residue
field $\kappa$ has characteristic $p$, the tame part of $\Br(L)[p]$ is
$\fil_0\Br(L)[p]=\lambda_\pi\bigl(\Br(\kappa)[p]\oplus H^1(\kappa,\Z/p)\bigr)$
for a uniformizer $\pi$ \cite[Prop.~6.1(1)]{Kato1989}. Thus, a tame class has
the form $\alpha=\iota(\beta)+(\tau,\pi)$, where $\iota(\beta)$ is unramified
and $\tau=\iota(\bar\tau)$ is the unramified lift of $\bar\tau\in
H^1(\kappa,\Z/p)$, and $\bar\tau$ is the \emph{residue} of $\alpha$. For a unit
$w$ of $L$, $(\iota(\bar\tau),w)=\iota((\bar\tau,\bar w))$
\cite[(1.4)]{Kato1989}. If $\kappa$ has characteristic $0$, every class in
$\Br(L)[p]$ is tame in this sense, with the same decomposition
\cite[Cor.~6.8.8]{GilleSzamuely2017}. If $R$ is a regular local ring and $h$ is
a prime element, we say that a class in $\Br(\Frac R)[p]$ is tame along $h$ if
its image over the completion of $\Frac R$ at $hR$ is tame.

\begin{lemma}\label{lem:K0-points}
Let $R$ be a complete regular local ring of dimension $2$ and of mixed
characteristic $(0,p)$ with algebraically closed residue field $k$, and let $(x,y)$ be a regular
system of parameters. Let $\alpha\in\Br(\Frac R)[p]$ be unramified at every
height-one prime of $R$ other than $xR$ and $yR$, and tame along $x$ and along
$y$. Then $\alpha=0$.
\end{lemma}

\begin{proof}
It suffices to show that the residues of $\alpha$ along $x$ and $y$ are
unramified characters, since $k$ has no non-trivial cyclic extensions. A
ramified residue is detected by pairing with a principal unit. After enlarging
the residue field to a perfect field $k'$ with $H^1(k',\Z/p)\neq0$, Kato's
complex turns this pairing into a non-zero element of $H^1(k',\Z/p)$, which must
vanish.

Step 1. By purity for the regular scheme $\Spec R[1/xy]$ \cite[Thm.~2.1(iii)]{Hu2013},
$\alpha$ lies in $\Br(R[1/xy])$. Let $k'$ be the perfection of
$k(T)$. Then $H^1(k',\Z/p)\cong H^1(k(T),\Z/p)\neq0$, since a purely
inseparable extension does not change the absolute Galois group. Since $k$ is perfect, $R$ has a coefficient ring isomorphic to $W(k)$
\cite[Thm.~29.3]{Matsumura1989}, \cite[Ch.~II, \S5, Thm.~3]{Serre1979}. Since
$\mathfrak m_R=(x,y)$, the homomorphism $A=W(k)[[X,Y]]\to R$ with $X\mapsto x$
and $Y\mapsto y$ is surjective (proof of \cite[Thm.~29.4(i)]{Matsumura1989}).
Let $W(k)\to W(k')$ lift $k\subseteq k'$ \cite[Ch.~II, \S5, Prop.~10]{Serre1979},
set $B=W(k')[[X,Y]]$, and set $R'=B\otimes_AR$. The rings $A$ and $B$ are
regular local rings of dimension $3$, and $B/\mathfrak m_AB=k'$. Hence, $B$ is
flat over $A$ \cite[Thm.~23.1]{Matsumura1989}, and $R'$ is flat over $R$. The
ring $R'$ is a quotient of $B$, hence a complete local ring, with
$R'/\mathfrak m_RR'=k'$, and $\dim R'=\dim R=2$ \cite[Thm.~15.1]{Matsumura1989}.
Its maximal ideal is the image of $\mathfrak m_B=\mathfrak m_AB$, that is,
$\mathfrak m_RR'=(x,y)R'$. Hence, $R'$ is a complete regular local ring of
dimension $2$, flat over $R$, with regular system of parameters $(x,y)$. Thus,
$xR'$ and $yR'$ are prime. Let $\alpha'$ be the image of $\alpha$ in
$\Br(R'[1/xy])$. It is unramified at every height-one prime of $R'$ other than
$xR'$ and $yR'$.

Step 2. Let $\bar\tau_x$ be the residue of $\alpha$ along $x$, a character of
$\kappa_x=\Frac(R/x)$. The completion $F'_x$ of $\Frac R'$ at $xR'$ contains
the completion $F_x$ of $\Frac R$ at $xR$, with the same uniformizer $x$, and
the residue field $\kappa'_x=\Frac(R'/x)$ contains $\kappa_x$. Since $\iota$
commutes with restriction, $\alpha'$ is tame along $x$ with residue
$\bar\tau'_x=\bar\tau_x|_{\kappa'_x}$. The fields $\kappa_x\subseteq\kappa'_x$
are complete for discrete valuations with the common uniformizer $\bar y$, and
their residue fields $k\subseteq k'$ form a separable extension. By
\cite[Lemma~6.2]{Kato1989}, $\sw(\bar\tau_x)=\sw(\bar\tau'_x)$.

Step 3. Suppose that $m=\sw(\bar\tau'_x)\ge1$. The residue field $k'$ of $\kappa'_x$
satisfies $[k':k'^p]=1$ and $H^1(k',\Z/p)\neq0$. By \cite[Prop.~6.5]{Kato1989},
with $c=0$ and $q=1$, since $\bar\tau'_x\notin\fil_{m-1}$, there is $\bar a$ in
the valuation ring of $\kappa'_x$ with $\{\bar\tau'_x,1+\bar y^m\bar a\}\neq0$
in $H^2(\kappa'_x)$. Lift $\bar a$ to $a\in R'$, set $g=1+y^ma\in R'^\times$,
and let $t=\{\alpha',g\}\in H^3(\Frac R',\Z/p(2))$. We compute the residues of
$t$ at the height-one primes $\mathfrak q$ of $R'$.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item If $\mathfrak q\neq xR',yR'$, then $\alpha'$ is unramified at
  $\mathfrak q$ and $g$ is a unit there, hence $t$ is unramified at
  $\mathfrak q$, and its residue is $0$.
\item Along $y$, write $\alpha'=\iota(\beta_y)+(\tau_y,y)$. Then
  $\{\iota(\beta_y),g\}$ is unramified, and $\{\tau_y,y,g\}=-\{\iota(\{\bar\tau_y,\bar g\}),y\}$
  has residue $\mp\{\bar\tau_y,\bar g\}$, where $\bar g$ is the image of $g$ in
  $\Frac(R'/y)$. Since $\bar g=1$, the residue of $t$ along $y$ is $0$.
\item Along $x$, the same computation gives the residue
  $\mp\{\bar\tau'_x,1+\bar y^m\bar a\}\neq0$ in $H^2(\kappa'_x)$.
\end{itemize}
By \cite[(7.5)]{Kato1989}, with $q=1$, whose hypothesis at the closed point is
$[k':k'^p]\le1$, the residues at the closed point of these elements sum to $0$
in $H^1(k',\Z/p)$. The complex property is \cite[\S1, Prop.~1.7]{Kato1986}.
Only the term from $x$ remains, and since $R'/x$ is a discrete valuation ring,
it is the residue of $\partial_xt\in H^2(\kappa'_x)$ at the closed point. The
residue map $H^2(\kappa'_x)\to H^1(k',\Z/p)$ is injective. Indeed,
$H^2(\kappa'_x)=\fil_0H^2(\kappa'_x)\cong H^2(k')\oplus H^1(k',\Z/p)$ by
\cite[Prop.~6.1]{Kato1989}, since $[k':k'^p]=1$, and $H^2(k')=0$ because
$\Omega^1_{k'}=0$ if $k'$ has characteristic $p$ \cite[(1.3)]{Kato1989}. This is
a contradiction. Hence, $\sw(\bar\tau_x)=0$, thus $\bar\tau_x$ is unramified, and
$\bar\tau_x=0$ because $k$ is algebraically closed.

Step 4. The same argument, with $x$ and $y$ exchanged, shows that the residue of
$\alpha$ along $y$ is $0$. Hence, $\alpha$ is unramified at every height-one prime
of $R$. As in the proof of Corollary~\ref{cor:Br-R-zero}, with
$\Br(k)=0$ in place of $\Br(k_S)=0$, we get $\alpha=0$.
\end{proof}

\begin{lemma}\label{lem:K0-branch}
Let $L$ be a complete discretely valued field of characteristic $0$ whose
residue field $\kappa$ has characteristic $p$, with $[\kappa:\kappa^p]=p$ and
$\Br(\kappa)[p]=0$. Let $\pi$ be a uniformizer, and let $\alpha\in\Br(L)[p]$.
\begin{enumerate}
\item Let $\chi,\psi\in\Spl(\alpha,L)$ be linearly independent, and assume that
  a non-zero element of $\Fp\chi+\Fp\psi$ is unramified. Then $\chi$ is linked
  to $m\psi$ for some $m\in\Fpx$. If that element lies in
  $\Fpx\chi\cup\Fpx\psi\cup\Fpx(\chi-\psi)$, then $\chi$ and $\psi$ are linked.
\item If $\alpha$ is tame and $H^1(\kappa,\Z/p)\neq0$, there is a non-zero unramified
  $\chi_0\in\Spl(\alpha,L)$, and every $\chi\in\Spl(\alpha,L)$ is linked to
  $m\chi_0$ for some $m\in\Fpx$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use three facts. First, for an unramified $\varphi$ and $c\in L^\times$,
\begin{equation}\label{eq:K0-val}
  (\varphi,c)=v_L(c)\,(\varphi,\pi),
\end{equation}
since $(\varphi,w)=\iota((\bar\varphi,\bar w))\in\iota(\Br(\kappa)[p])=0$ for a
unit $w$. Second, let $L'/L$ be an extension with ramification index $1$ and
residue field $\kappa'$, and let $\varphi$ be unramified. Then $\pi$ is a
uniformizer of $L'$, and $(\varphi,\pi)_{L'}=\lambda_\pi(0,\bar\varphi|_{\kappa'})$
vanishes only if $\bar\varphi|_{\kappa'}=0$ \cite[(1.4)]{Kato1989}. If
$L'=L(\eta)$ is fierce, then $\kappa'/\kappa$ is purely inseparable, restriction
$H^1(\kappa,\Z/p)\to H^1(\kappa',\Z/p)$ is injective, and $(\varphi,\pi)_{L'}\neq0$
for $\varphi\neq0$. If $L'=L(\eta)$ is unramified, then $(\varphi,\pi)_{L'}=0$
only if $\varphi\in\Fp\eta$. Third, if $L(\eta)/L$ is totally ramified, then
$N_\eta$ contains the norm of a uniformizer of $L(\eta)$, which has valuation
$1$.

(a) Let $\varphi=a\chi+b\psi\neq0$ be unramified, with $a,b\in\Fp$.

Suppose first that $b=0$, so that $\chi$ is unramified, and write
$\alpha=(\chi,c)$. If $\alpha=0$, the slot $1$ links $\chi$ and $\psi$. Let
$\alpha\neq0$. By~\eqref{eq:K0-val}, $\alpha=v_L(c)(\chi,\pi)$ with $p\nmid
v_L(c)$. By the second fact, applied to $\varphi=v_L(c)\chi$, the character
$\psi$ is neither fierce nor unramified, since $\chi\notin\Fp\psi$. Hence,
$L(\psi)/L$ is totally ramified. Write $\alpha=(\psi,d)$. By the third fact,
there is $c'\in dN_\psi$ with $v_L(c')\equiv v_L(c)\pmod p$. Then
$(\psi,c')=\alpha$ and $(\chi,c')=v_L(c')(\chi,\pi)=\alpha$. The case $a=0$ is
symmetric.

Suppose now that $ab\neq0$. Set $\psi'=-(b/a)\psi\in\Spl(\alpha,L)$ and
$\varphi'=\chi-\psi'=a^{-1}\varphi$. We show that $\chi$ and $\psi'$ are linked,
which proves both assertions, since $\psi'=\psi$ when
$\varphi\in\Fpx(\chi-\psi)$. Write $\alpha=(\chi,c_1)=(\psi',c_2)$.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item If $L(\psi')/L$ has ramification index $1$, then
  $(\psi',c_1)-\alpha=-(\varphi',c_1)=-v_L(c_1)(\varphi',\pi)$ vanishes over
  $L(\psi')$. By the second fact, and since $\varphi'\in\Fp\psi'$ would give
  $\chi\in\Fp\psi'$, we get $p\mid v_L(c_1)$. Hence, $(\varphi',c_1)=0$ and
  $(\psi',c_1)=\alpha$.
\item If $L(\chi)/L$ has ramification index $1$, the same argument with the
  roles of $\chi$ and $\psi'$ exchanged gives $(\chi,c_2)=\alpha$.
\item Otherwise, both are totally ramified. By the third fact, there is $c\in
  c_1N_\chi$ with $p\mid v_L(c)$. Then $(\chi,c)=\alpha$ and $(\varphi',c)=0$,
  hence $(\psi',c)=\alpha$.
\end{itemize}

(b) By \cite[Prop.~6.1(1)]{Kato1989} and $\Br(\kappa)[p]=0$, $\alpha=(\tau,\pi)$
with $\tau$ unramified. If $\alpha=0$, let $\chi_0$ be any non-zero unramified
character, which exists because $H^1(\kappa,\Z/p)\neq0$. Then every $\chi$ is linked to $\chi_0$ by the slot $1$. If
$\alpha\neq0$, set $\chi_0=\tau$. Let $\chi\in\Spl(\alpha,L)$. If
$\chi\in\Fpx\chi_0$, then $\chi$ is linked to itself. Otherwise, (a) with the
unramified element $\chi_0$ shows that $\chi$ and $\chi_0$ are linked.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:K0}]
Let $D$ be a central division algebra of prime degree $\ell$ over $F$, with
class $\alpha$. As in the proof of Theorem~\ref{thm:quasifinite}, we may assume
that $F=K(C)$ for a regular, projective, and geometrically integral curve $C$
over $K$, and that $\Xc$ is a regular model of $C$ over $\mathcal{O}_K$ on which
$\alpha$ is clean at every closed point. Every closed point of $\Xc$ has
residue field $k$, and every component $E$ of the closed fiber is a curve
over $k$.

If $\ell=2$, then $D$ is a quaternion algebra, hence cyclic. Let $\ell\neq p$. The field $k$ is separably closed, hence B1
\cite[Def.~2.2, Ex.~2.3(1)]{Hu2013}, and perfect. By \cite[Cor.~3.12]{Hu2013},
applied to $\Xc$ over the henselian local domain $\mathcal{O}_K$, the class
$\alpha$ is cyclic of degree $\ell$.

Let $\ell=p$, and let $p$ be odd. We verify the conditions of
Theorem~\ref{thm:lgp}.

\hyp{Components}. Since $k$ is perfect, this holds as in the proof of
Theorem~\ref{thm:quasifinite}.

\hyp{Points}. Let $Q$ be a closed point. The proof of
Theorem~\ref{thm:localcyc} uses the finiteness of the residue field at the
places listed in the proof of Theorem~\ref{thm:quasifinite}.

For every height-one prime $\mathfrak p$ of $R_Q$, the group
$H^3(F_{\mathfrak p},\Z/p(2))$ is $0$, where $F_{\mathfrak p}$ is the completion
of $F_Q$ at $\mathfrak p$. Indeed, let $\kappa$ be the residue field of
$F_{\mathfrak p}$. If $\mathfrak p$ is vertical, then $\kappa=k((\bar y))$ has
characteristic $p$, and $[\kappa:\kappa^p]=p$. The proof of
Lemma~\ref{lem:H3-iso} for $\kappa=k((u))$ uses only this. Hence,
$\beta\mapsto\{\iota(\beta),\pi\}$ maps $\Br(\kappa)[p]$ onto
$H^3(F_{\mathfrak p},\Z/p(2))$, where $\pi$ is a uniformizer of
$F_{\mathfrak p}$. The field $\kappa$ is $C_1$ \cite[Thm.~10]{Lang1952}, hence
$\Br(\kappa)=0$ \cite[Ch.~II, \S3.1, Prop.~5, and \S3.2, Cor.]{Serre2002}, and
$H^3(F_{\mathfrak p},\Z/p(2))=0$. If $\mathfrak p$ is horizontal, then $\kappa$ is a
finite extension of $\Frac W(k)$. It is $C_1$ \cite[Thm.~10]{Lang1952}, hence
$\operatorname{cd}\kappa\le1$ \cite[Ch.~II, \S3.1, Prop.~6(b), and \S3.2,
Cor.]{Serre2002}. Since $\kappa$ has characteristic $0$,
$\operatorname{cd}_pF_{\mathfrak p}\le1+\operatorname{cd}_p\kappa\le2$
\cite[Ch.~II, \S4.3, Prop.~12]{Serre2002}, and $H^3(F_{\mathfrak p},\Z/p(2))=0$
since $\Z/p(2)$ is $p$-torsion.

Thus, every specialization invariant is $0$, and
Lemma~\ref{lem:specialization}(b) holds trivially. In
Lemma~\ref{lem:specialization}(a), the class $\alpha_{L_c}$ is unramified over a
field with residue field $\kappa$, and $\Br(\kappa)[p]=0$ because $\kappa$ is
$C_1$. Hence, every $c$ as there lies in $\Rad(\alpha,L)$. Neither the invariant
maps nor Theorem~\ref{thm:saito} is needed.

Every class to which Part~I applies
Theorem~\ref{thm:tame-points} is unramified off $xy$ and tame along $x$ and
along $y$, where tameness along $y$ is automatic if $e_2=0$. By
Lemma~\ref{lem:K0-points}, it is $0$. In particular, the conclusion of Theorem~\ref{thm:tame-points} becomes
$\alpha_{F_Q}=0$, the leftover class in the proofs of
Theorems~\ref{thm:smooth-points} and~\ref{thm:crossings} vanishes without
Lemma~\ref{lem:horizontal}, and the last steps of the proofs of
Theorems~\ref{thm:nodes-generic} and~\ref{thm:toptop} produce a presentation of
$\alpha_{F_Q}$ directly. The scalar $d_x(c)$ in the proof of
Theorem~\ref{thm:nodes-generic} is $0$, hence one may take $W=0$. Corollary~\ref{cor:Br-R-zero} holds since
$\Br(k)=0$. Hence, by Lemma~\ref{lem:localcyc-model}, which applies as in the
proof of Theorem~\ref{thm:quasifinite}, $\alpha_{F_Q}$ is cyclic.

\hyp{Branches}. Let $\wp$ be a branch. Its branch field has residue field
$\kappa=k((\bar y))$. Then $[\kappa:\kappa^p]=p$, and
$\Br(\kappa)[p]=0$ because $\kappa$ is $C_1$ \cite[Thm.~10]{Lang1952}. Also
$H^1(\kappa,\Z/p)\cong\kappa/\AS(\kappa)$ is non-zero, since
$\bar y^{-1}\notin\AS(\kappa)$. In the
proof of Theorem~\ref{thm:D}(a), replace
Propositions~\ref{prop:unramified-differences} and~\ref{prop:tame-chain} by
Lemma~\ref{lem:K0-branch}(a) and~(b), which have the same conclusions. In the
proof of Theorem~\ref{thm:nottingham}, every element of $k$ is a square.
By Remark~\ref{rem:chain-inputs}, the rest of \S\ref{sec:chain} uses only
that $[\kappa:\kappa^p]=p$ and that the residue field of $\kappa$ is perfect. Hence, $\Spl(\alpha,F_\wp)$ is
chain-connected.

\hyp{Loops}. In \S\ref{sec:flex}, replace
Proposition~\ref{prop:unramified-differences} by Lemma~\ref{lem:K0-branch}(a).
In the proof of Proposition~\ref{prop:tame-flexible}, $\beta=0$. If
$\bar\tau=0$, then $\alpha=0$, and if $\bar\tau\neq0$, one may take
$\bar w=1$, and the map $\Phi$ is $0$, hence every $g\neq0$ in
$\kappa^p$ works. Theorem~\ref{thm:Hp} holds for $k$, since $k$ is
perfect. Every element of $k^\times$ is a $(p-1)$-th power, hence by
Lemma~\ref{lem:zeta-node}, $\zeta_p\in F_Q$ at a node $Q$ if and only if $p-1$
divides $e_1$ and $e_2$. The other steps of the proof of
Theorem~\ref{thm:norigid} use only that the residue field is perfect. Hence,
every cycle of the reduction graph contains a flexible branch.

By Theorem~\ref{thm:lgp}, $\alpha$ is cyclic.
\end{proof}

\subsection{Laurent series over a \texorpdfstring{$p$}{p}-adic field}\label{ssec:other-cd4}

\begin{theorem}\label{thm:cd4}
Let $K$ be a finite extension of $\Qp$, and let $F$ be $K((x))(y)$ or
$\Frac K[[x,y]]$. Then every central division algebra of prime degree over $F$
is cyclic.
\end{theorem}

The field $K((x))(y)$ has cohomological dimension $4$ \cite[Ch.~II, \S4.2,
Prop.~11, and \S4.3, Prop.~12 and its Cor.]{Serre2002}. The proof applies
Theorem~\ref{thm:lgp} over $T=K[[x]]$, whose residue field $K$ has
characteristic $0$. We first describe the relevant classes over the completed
local rings, which have the form $k[[u,v]]$ with $k$ finite over $K$.

Let $k$ be a field of characteristic $0$, and let $\ell$ be a prime. Set
$R=k[[u,v]]$ and $B=k((u))((v))$. Then $B$ is the completion of $\Frac R$ at the
prime $vR$. If $\mu_\ell\subseteq k$, fix a primitive $\ell$-th root of unity
$\zeta$, and for fields $L\supseteq k$ define $\kum(a)\in H^1(L,\Z/\ell)$ and
$(a,b)_\zeta$ as in Definition~\ref{def:spl}(d), with $p$ replaced by $\ell$. We identify $H^i(k,-)$ with its image under
restriction to $B$ and to $\Frac R$.

\begin{lemma}\label{lem:cd4-dvf}
Let $L$ be a complete discretely valued field whose residue field $\kappa$ has
characteristic $0$, let $\pi$ be a uniformizer of $L$, and let $\ell$ be a
prime.
\begin{enumerate}
\item For $i,j\ge1$, every element of $H^i(L,\mu_\ell^{\otimes j})$ can be
  written uniquely as $\mathrm{Inf}(a)+(\pi)\cup\mathrm{Inf}(b)$ with $a\in
  H^i(\kappa,\mu_\ell^{\otimes j})$ and $b\in
  H^{i-1}(\kappa,\mu_\ell^{\otimes(j-1)})$, where $(\pi)$ is the Kummer class
  of $\pi$.
\item The group $H^0(\kappa,\mu_\ell^{\otimes(\ell-2)})$ is $\Z/\ell$ if
  $\mu_\ell\subseteq\kappa$, and $0$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The sequence
\[
  0\to H^i(\kappa,\mu_\ell^{\otimes j})\xrightarrow{\ \mathrm{Inf}\ }
  H^i(L,\mu_\ell^{\otimes j})\xrightarrow{\ \partial\ }
  H^{i-1}(\kappa,\mu_\ell^{\otimes(j-1)})\to0
\]
is exact \cite[Cor.~6.8.8]{GilleSzamuely2017}, and
$\partial\bigl((\pi)\cup\mathrm{Inf}(b)\bigr)=b$
\cite[Lemma~6.8.4 and the proof of Prop.~6.8.7]{GilleSzamuely2017}. Hence,
the map $b\mapsto(\pi)\cup\mathrm{Inf}(b)$ splits $\partial$, and (a) follows.

(b) The Galois group of $\kappa$ acts on $\mu_\ell$ through a character
$\omega$ with values in $(\Z/\ell)^\times$, hence on
$\mu_\ell^{\otimes(\ell-2)}$ through $\omega^{\ell-2}=\omega^{-1}$. This
action is trivial if and only if $\omega=1$, that is, if and only if
$\mu_\ell\subseteq\kappa$. Otherwise, the invariants of the group
$\mu_\ell^{\otimes(\ell-2)}$ of order $\ell$ form a proper subgroup, hence
they are $0$.
\end{proof}

We apply Lemma~\ref{lem:cd4-dvf}(a) with $(i,j)=(2,1)$, which describes
$\Br(L)[\ell]=H^2(L,\mu_\ell)$, and with $(i,j)=(1,\ell-1)$, which describes
$H^1(L,\Z/\ell)$, since $\mu_\ell^{\otimes(\ell-1)}\cong\Z/\ell$.

\begin{lemma}\label{lem:cd4-shape}
Let $k$ be a field of characteristic $0$, and let $\ell$ be a prime.
\begin{enumerate}
\item Every $\alpha\in\Br(B)[\ell]$ can be written uniquely as
  \begin{equation}\label{eq:cd4-shape}
    \alpha=\alpha_0+(\theta_1,v)+(\theta_2,u)+m\,(v,u)_\zeta,
  \end{equation}
  with $\alpha_0\in\Br(k)[\ell]$, $\theta_1,\theta_2\in H^1(k,\Z/\ell)$, and
  $m\in\Z/\ell$, where $m=0$ if $\mu_\ell\not\subseteq k$.
\item Let $\alpha\in\Br(\Frac R)[\ell]$ be unramified at every height-one prime
  of $R$ other than $vR$ and $uR$. Then~\eqref{eq:cd4-shape} holds in
  $\Br(\Frac R)$, with the data of the image of $\alpha$ in $\Br(B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply Lemma~\ref{lem:cd4-dvf} to $B$, with residue field $\kappa=k((u))$
and uniformizer $v$, and then to $\kappa$, with residue field $k$ and
uniformizer $u$. This gives $\Br(\kappa)[\ell]=\Br(k)[\ell]\oplus(H^1(k,\Z/\ell),u)$,
and $H^1(\kappa,\Z/\ell)=H^1(k,\Z/\ell)$ if $\mu_\ell\not\subseteq k$, and
$H^1(\kappa,\Z/\ell)=H^1(k,\Z/\ell)\oplus\Z/\ell\cdot\kum(u)$ otherwise. Since
$(\kum(u),v)=-(v,u)_\zeta$, the result follows from
$\Br(B)[\ell]=\Br(\kappa)[\ell]\oplus(H^1(\kappa,\Z/\ell),v)$.

(b) Let $\alpha'$ be the right side of~\eqref{eq:cd4-shape}, formed in
$\Br(\Frac R)$ with the data of $\alpha_B$, and let $\gamma=\alpha-\alpha'$.
Every term of $\alpha'$ is a cup product of classes of $k$ and of $\kum(v)$,
$\kum(u)$, $v$, or $u$. Classes of $k$ are unramified on $\Spec R$, and $u$ and
$v$ are units of $R[1/uv]$. Hence, $\gamma$ is unramified at every height-one
prime other than $vR$ and $uR$. Since
$\gamma_B=0$, $\gamma$ is unramified along $v$. Let $\partial_u\gamma\in
H^1(k((v)),\Z/\ell)$ be its residue along $u$, where $k((v))=\Frac(R/u)$.
Kato's complex for $X=\Spec R$ and $n=\ell$, which is defined because $\ell$ is
invertible on $X$ \cite[\S1, Prop.~1.7]{Kato1986}, shows that the sum of the
residues at the closed point of the residues of $\gamma$ along all height-one
primes vanishes. Only the term from $u$ remains. Hence, $\partial_u\gamma$ lies
in the kernel of the residue map of $k((v))$, which is $H^1(k,\Z/\ell)$. Let
$\theta_3\in H^1(k,\Z/\ell)$ be the element with
$\partial_u(\theta_3,u)=\partial_u\gamma$, which is $\pm\partial_u\gamma$. Then
$\gamma-(\theta_3,u)$ has residue $0$ along every height-one prime, hence it is unramified there
\cite[p.~1925]{Hu2013}. By purity \cite[Thm.~2.1(iii)]{Hu2013}, it lies in
$\Br(R)$, and $\Br(R)\cong\Br(k)$ \cite[Thm.~2.1(iv)]{Hu2013}. Thus,
$\gamma=\beta_0+(\theta_3,u)$ with $\beta_0\in\Br(k)$. Over $B$, this gives
$0=\beta_0+(\theta_3,u)$, and the uniqueness in (a) gives $\beta_0=0$ and
$\theta_3=0$. Hence, $\gamma=0$.
\end{proof}

From now on, $k$ is a finite extension of $\Qp$.

\begin{lemma}\label{lem:cd4-local}
Let $k$ be a finite extension of $\Qp$, let $\ell$ be a prime, let $\theta\in
H^1(k,\Z/\ell)$, and let $c\in k^\times$.
\begin{enumerate}
\item $(\theta,c)=0$ if and only if $c\in N_\theta$.
\item If $\theta\neq0$, then $c\mapsto(\theta,c)$ maps $k^\times$ onto
  $\Br(k)[\ell]$.
\item Restriction to an extension of degree $\ell$ of $k$ kills $\Br(k)[\ell]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is \cite[Ch.~XIV, \S1, Prop.~2, Cor.~1]{Serre1979}. For (b), local
class field theory gives $k^\times/N_\theta\cong\Gal(k(\theta)/k)\cong\Z/\ell$
\cite[Ch.~XIII, \S4, Thm.~1, and Ch.~XI, \S3]{Serre1979}. By (a), the map
$c\mapsto(\theta,c)$ induces an injection of $k^\times/N_\theta$ into
$\Br(k)[\ell]$, which is isomorphic to $\Z/\ell$ \cite[Ch.~XIII, \S3,
Prop.~6]{Serre1979}. Hence, it is onto. Part (c) holds because restriction
multiplies invariants by $\ell$ \cite[Ch.~XIII, \S3, Prop.~7]{Serre1979}.
\end{proof}

\begin{lemma}\label{lem:cd4-index}
Let $k$ be a finite extension of $\Qp$, let $\ell$ be a prime, and let
$\alpha\in\Br(B)[\ell]$ have index at most $\ell$. Then one of the following
holds.
\begin{enumerate}
\item $\alpha=\alpha_0\in\Br(k)[\ell]$.
\item $\alpha=(\theta,cv^au^b)$ for some $0\neq\theta\in H^1(k,\Z/\ell)$,
  $c\in k^\times$, and integers $a,b$ with $(a,b)\not\equiv(0,0)\pmod\ell$.
\item $\mu_\ell\subseteq k$, and $\alpha=m(v',u')_\zeta$ for some $m\in\Flx$,
  $v'\in vk^\times$, and $u'\in uk^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\alpha$ as in~\eqref{eq:cd4-shape}, and set $\kappa=k((u))$,
$\beta=\alpha_0+(\theta_2,u)\in\Br(\kappa)$, and
$\chi=\theta_1-m\kum(u)\in H^1(\kappa,\Z/\ell)$, so that
$\alpha=\beta+(\chi,v)$. Let $\tilde\chi$ be the unramified lift of $\chi$ to
$B$. If $\chi\neq0$, then $(\tilde\chi,v)$ is a nicely semiramified division
algebra with residue field $\kappa(\chi)$
\cite[Ex.~4.3]{JacobWadsworth1990}, and
\[
  \ind(\alpha)=\ell\cdot\ind(\beta_{\kappa(\chi)})
\]
\cite[Thm.~5.15(a)]{JacobWadsworth1990}. If $\chi=0$, then
$\ind(\alpha)=\ind(\beta)$ \cite[Thm.~2.8(b)]{JacobWadsworth1990}.

Suppose that $\chi=0$, that is, $\theta_1=0$ and $m=0$. If $\theta_2=0$, then
(a) holds. Otherwise, by Lemma~\ref{lem:cd4-local}(b), there is $c\in k^\times$
with $(\theta_2,c)=\alpha_0$. Then
$\alpha=(\theta_2,cu)$, and (b) holds.

Suppose that $\chi\neq0$ and $m=0$. Then $\chi=\theta_1\in H^1(k,\Z/\ell)$,
and $\kappa(\chi)=k_1((u))$ with $k_1=k(\theta_1)$ of degree $\ell$. Since
$\ind(\alpha)\le\ell$, $\beta$ vanishes over $k_1((u))$, where it equals
$(\theta_2|_{k_1},u)$ by Lemma~\ref{lem:cd4-local}(c). Hence, $\theta_2|_{k_1}=0$, thus $\theta_2=b\theta_1$ for
some $b\in\Z$. By Lemma~\ref{lem:cd4-local}(b), there is $c\in k^\times$ with
$(\theta_1,c)=\alpha_0$. Then
$\alpha=(\theta_1,cvu^b)$, and (b) holds.

Suppose that $m\neq0$. Then $\mu_\ell\subseteq k$. Write
$\theta_i=\kum(c_i)$ with $c_i\in k^\times$, and choose $s\in\Z$ with
$sm\equiv1\pmod\ell$. Then $\chi=\kum(c_1u^{-m})$, and $\kappa(\chi)$ is
totally ramified of degree $\ell$ over $\kappa$, with residue field $k$. It
contains an element $w$ with $w^\ell=c_1^{-s}u$, namely $z^{-s}u^{-r}$, where
$z^\ell=c_1u^{-m}$ and $sm=1+\ell r$. Thus, $\kappa(\chi)=k((w))$ and
$u=c_1^sw^\ell$, hence
\[
  \beta_{\kappa(\chi)}=\alpha_0+(c_2,c_1^sw^\ell)_\zeta=\alpha_0+s(c_2,c_1)_\zeta,
\]
a class of $k$. Since $\Br(k)\to\Br(k((w)))$ is injective,
$\ind(\alpha)\le\ell$ forces $\alpha_0=-s(c_2,c_1)_\zeta$. Set
$v'=vc_2^s$ and $u'=uc_1^{-s}$. By bilinearity, $(v,c_1)_\zeta=-(c_1,v)_\zeta$,
and $ms\equiv1$,
\[
  m(v',u')_\zeta=m(v,u)_\zeta+(c_1,v)_\zeta+(c_2,u)_\zeta-s(c_2,c_1)_\zeta=\alpha.
\]
Thus, (c) holds.
\end{proof}

\begin{lemma}\label{lem:cd4-branch}
Let $k$ be a finite extension of $\Qp$, let $\ell$ be an odd prime, and let
$\alpha\in\Br(B)[\ell]$ have index at most $\ell$. Then $\Spl(\alpha,B)$ is
chain-connected.
\end{lemma}

\begin{proof}
We go through the cases of Lemma~\ref{lem:cd4-index}. If $\alpha=0$, any two
characters are linked by the slot $1$. Recall that $\Spl(\alpha,B)$ is stable
under $\Flx$, and that every $\chi\in\Spl(\alpha,B)$ is linked to every element
of $\Flx\chi$. If $\mu_\ell\subseteq k$, we use the following facts. The group
$B^\times/B^{\times\ell}$ is generated by the classes of $k^\times$, $v$, and
$u$, since principal units of $B$ and of $k((u))$ are $\ell$-th powers by
Hensel's lemma. For $x,y\in B^\times$, $(x,-x)_\zeta=0$, hence
\begin{equation}\label{eq:cd4-swap}
  (x,y)_\zeta=(x,-xy)_\zeta=(y^{-1},-xy)_\zeta .
\end{equation}
Thus, $\kum(x)$ and $-\kum(y)$ are linked by the slot $-xy$ whenever
$(x,y)_\zeta$ represents $\alpha$. Since $\ell$ is odd, $-1\in B^{\times\ell}$
and $(x,x)_\zeta=0$. For $g=g_0v^{a'}u^{b'}$ and $d=d_0v^{a''}u^{b''}$ with
$g_0,d_0\in k^\times$, bilinearity gives the data of $(g,d)_\zeta$ in
Lemma~\ref{lem:cd4-shape}(a):
\begin{equation}\label{eq:cd4-data}
  \alpha_0=(g_0,d_0)_\zeta,\quad
  \theta_1=a''\kum(g_0)-a'\kum(d_0),\quad
  \theta_2=b''\kum(g_0)-b'\kum(d_0),\quad
  m=a'b''-a''b'.
\end{equation}

Case (a) with $\alpha_0\neq0$. Let $0\neq\chi\in H^1(B,\Z/\ell)$. Since the
residue characteristic is $0$, the extension $B(\chi)/B$ is either totally
ramified, or unramified with residue field $\kappa(\bar\chi)$ for some
$0\neq\bar\chi\in H^1(\kappa,\Z/\ell)$. In the first case, and in the second
case when $\kappa(\bar\chi)/\kappa$ is ramified, the field $B(\chi)$ is an
iterated Laurent series field over $k$ in two variables, and $\alpha_0$ does not
vanish over it by Lemma~\ref{lem:cd4-shape}(a). In the remaining case,
$\bar\chi=\theta\in H^1(k,\Z/\ell)$, and $\alpha_0$ vanishes over $k(\theta)$.
Hence, $\Spl(\alpha,B)=H^1(k,\Z/\ell)\smallsetminus\{0\}$. Let $\theta,\theta'$
be linearly independent. By local class field theory, $k^\times\to
\Gal(k(\theta,\theta')/k)\cong(\Z/\ell)^2$ is onto, hence there is $c\in k^\times$
with $(\theta,c)=(\theta',c)=\alpha_0$. Thus, $\theta$ and $\theta'$ are linked.

Case (b). Let $\alpha=(\theta,g)$ with $g=cv^au^b$. Suppose first that
$\mu_\ell\not\subseteq k$. Then $H^1(B,\Z/\ell)=H^1(k,\Z/\ell)$ by
Lemma~\ref{lem:cd4-dvf}. Let $\theta'\in H^1(k,\Z/\ell)\smallsetminus\Fl\theta$ and
$k'=k(\theta')$. Then $\theta|_{k'}\neq0$, and over $k'((u))((v))$ the class
$\alpha$ has data $\theta_1=a\theta|_{k'}$ and $\theta_2=b\theta|_{k'}$, not both
zero. Hence, $\theta'\notin\Spl(\alpha,B)$, and $\Spl(\alpha,B)=\Flx\theta$.
Suppose now that $\mu_\ell\subseteq k$, and write $\theta=\kum(t)$. Let
$\chi=\kum(h)\in\Spl(\alpha,B)$ be non-zero, with $h=h_0v^{a'}u^{b'}$, and write
$\alpha=(h,d)_\zeta$ with $d=d_0v^{a''}u^{b''}$. By~\eqref{eq:cd4-data} and the
uniqueness in Lemma~\ref{lem:cd4-shape}(a), $a'b''=a''b'$, and
$a''\kum(h_0)-a'\kum(d_0)=a\kum(t)$, $b''\kum(h_0)-b'\kum(d_0)=b\kum(t)$. If
$(a',b')\equiv(0,0)$, these give $\kum(h_0)\in\Flx\kum(t)$, hence
$\chi\in\Flx\theta$. Otherwise, $(a'',b'')\equiv\lambda(a',b')$ for some
$\lambda\in\Z$. Set $\vartheta=\lambda\kum(h_0)-\kum(d_0)$. Then
$(a',b')\vartheta=(a,b)\kum(t)$, hence $\vartheta=\nu\kum(t)$ for some
$\nu\in\Flx$. Modulo $\ell$-th powers, $d=d_0h_0^{-\lambda}h^\lambda$, and
$(h,h)_\zeta=0$. Hence,
\[
  \alpha=(h,d_0h_0^{-\lambda})_\zeta=(h,t^{-\nu})_\zeta=(t,h^\nu)_\zeta .
\]
By~\eqref{eq:cd4-swap}, $\kum(t)$ is linked to $-\nu\kum(h)=-\nu\chi$. Thus,
every element of $\Spl(\alpha,B)$ is joined to $\theta$ by a chain of length at
most one.

Case (c). We have $B=k((u'))((v'))$, and we may assume that $v'=v$ and
$u'=u$. Let $\chi=\kum(h)\in\Spl(\alpha,B)$ be non-zero, and write
$\alpha=(h,d)_\zeta$ with notation as above. By~\eqref{eq:cd4-data} and
uniqueness, $\delta=a'b''-a''b'=m\neq0$, $a''\kum(h_0)=a'\kum(d_0)$, and
$b''\kum(h_0)=b'\kum(d_0)$. Multiplying the last two by $b'$ and $a'$, and by
$b''$ and $a''$, gives $\delta\kum(h_0)=\delta\kum(d_0)=0$. Hence,
$\chi=\kum(v^{a'}u^{b'})$ with $(a',b')\not\equiv(0,0)$. Let
$\chi=\kum(g)$ and $\chi'=\kum(g')$ be two such characters, with
$g=v^{a'}u^{b'}$ and $g'=v^{a''}u^{b''}$. If they are linearly dependent,
they are joined by a chain of length one. Otherwise, $\delta=a'b''-a''b'\neq0$,
and $(g,g')_\zeta=\delta(v,u)_\zeta$ by~\eqref{eq:cd4-data}. Let
$\lambda\in\Z$ with $\lambda\delta\equiv m$. Then
$\alpha=(g,g'^\lambda)_\zeta$, and by~\eqref{eq:cd4-swap}, $\chi$ is linked to
$-\lambda\chi'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cd4}]
Let $D$ be a central division algebra of prime degree $\ell$ over $F$, with
class $\alpha$. We may assume that $\ell$ is odd.

First let $F=K((x))(y)$, the function field of $\PP^1_T$. The ring $T$ is a
complete, hence excellent, discrete valuation ring. The proof of
Lemma~\ref{lem:models}(a)--(d) uses of $\mathcal{O}_K$ only that it is
an excellent complete discrete valuation ring, except that the residue field of
a closed point is now finite over $K$. Applied to $\PP^1_T$, it gives a finite
sequence of blow-ups of closed points $\Xc\to\PP^1_T$ such that the closed fiber
of $\Xc$ and the ramification locus of $\alpha$ together form a strict normal
crossings divisor. The reduction graph of $\PP^1_T$ is a single vertex. The
blow-up of a closed point on one component adds a component meeting only that
one, and the blow-up of a node adds a component meeting the two components
through it, which no longer meet. Hence, the reduction graph of $\Xc$ is a
tree.

The proof of Theorem~\ref{thm:lgp} uses the residue field of $T$ only in
Proposition~\ref{prop:components}. Its other inputs,
Propositions~\ref{prop:hhk-chars}, \ref{prop:patches},
and~\ref{prop:matching}, Lemmas~\ref{lem:moving} and~\ref{lem:glue}, and
Proposition~\ref{prop:ob-forest}, use only that $T$ is a complete discrete
valuation ring, that $F$ has characteristic $0$, and that $p$ is a prime. Hence,
Theorem~\ref{thm:lgp} holds for $\Xc$ over $T$, with $p$ replaced by $\ell$ and
with \hyp{Components} as a hypothesis. Since the reduction graph is a tree,
\hyp{Loops} holds vacuously (as in Lemma~\ref{lem:tree}(a)).

\hyp{Components}. Let $E$ be a component of $\Xc_s$. Its function field
$\kappa(E)$ is a function field in one variable over a finite extension of
$K$. If $\alpha_{F_E}=0$, it is cyclic. Otherwise, $\alpha_{F_E}$ is the class
of a central division algebra $D_E$ of degree $\ell$ over the complete
discretely valued field $F_E$. Since $\kappa(E)$ has characteristic $0$,
$D_E$ is tame, and by \cite[Thm.~4.11]{Tignol1990}, $D_E$ is cyclic unless its
residue algebra $\overline{D_E}$ is a central division algebra of degree $\ell$
over $\kappa(E)$, in which case $D_E$ is cyclic if and only if
$\overline{D_E}$ is. By Theorem~\ref{thm:A}, $\overline{D_E}$ is cyclic.

\hyp{Points}. Let $Q$ be a closed point, and let $k$ be its residue field,
which is finite over $K$. The complete local ring $R_Q$ is regular of
dimension $2$ and contains $K$. Choose a regular system of parameters $u,v$ such
that the closed fiber and the ramification locus of $\alpha$ lie in
$\{uv=0\}$ near $Q$. By Cohen's structure theorem \cite[Thm.~28.3,
Thm.~29.7]{Matsumura1989}, $R_Q=k[[u,v]]$ for a coefficient field $k$. The
index of $\alpha_{F_Q}$ is at most $\ell$, hence so is that of its image in the
branch field $F_{(Q,vR_Q)}=B$. By Lemma~\ref{lem:cd4-index}, this image is as in
(a), (b), or (c) there, and by Lemma~\ref{lem:cd4-shape}(b), $\alpha_{F_Q}$ is
given by the same expression in $\Br(F_Q)$. In case (a), choose any
$0\neq\theta\in H^1(k,\Z/\ell)$ and $c$ with $\alpha_0=(\theta,c)$
(Lemma~\ref{lem:cd4-local}(b)). In each case,
$\alpha_{F_Q}$ is a cyclic class $(\theta,c)$, $(\theta,cv^au^b)$, or
$(\kum(v'),u'^m)$, with a non-zero character. Hence, $\alpha_{F_Q}$ is cyclic.

\hyp{Branches}. Let $\wp$ be a branch at $Q$, defined by $v$, say. Then
$F_\wp=k((u))((v))=B$, and the index of $\alpha_{F_\wp}$ is at most $\ell$. By
Lemma~\ref{lem:cd4-branch}, $\Spl(\alpha,F_\wp)$ is chain-connected.

By Theorem~\ref{thm:lgp}, $\alpha$ is cyclic.

Now let $F=\Frac K[[x,y]]$, and set $R=K[[x,y]]=T[[y]]$. The proof of
Theorem~\ref{thm:C} in \S\ref{sec:thmC} reduces cyclicity over $\Frac R$ to the
conditions of Theorem~\ref{thm:lgp} on the exceptional fiber of an embedded
resolution of the ramification locus of $\alpha$ together with $V(x)$
(Lemma~\ref{lem:local-models}, Proposition~\ref{prop:local-patching}, and
Theorem~\ref{thm:lgp-local}). Their proofs apply to $R=T[[y]]$ with the following
changes. The prime $p$ is replaced by $\ell$, and $V(p)$ by $V(x)$ in
Lemma~\ref{lem:local-models} and in the definition of a morphism adapted to
$\alpha$. The $p$-adic completions in Proposition~\ref{prop:local-patching}
become $x$-adic completions. In Step~2 of its proof, take $A_0=R$,
$\widehat X=\PP^1_T$, and $P_0$ the point $x=y=0$. Then Cohen's structure theorem
is not needed, and \cite[Cor.~3.12]{HHK2015b} holds for every complete discrete
valuation ring $T$. Theorem~\ref{thm:local-cleaning} is not used, since
\hyp{Points} is verified as above without cleanness. The
exceptional fiber is a tree of projective lines over finite extensions of $K$.
Its components, closed points, and branches are as above, hence \hyp{Components},
\hyp{Points}, and \hyp{Branches} hold by the same arguments. Thus, $\alpha$ is
cyclic.
\end{proof}

\section{Consequences}\label{sec:conseq}

This section uses Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C}, the
cleaning theorem (Theorem~\ref{thm:cleaning}), and, for
Corollary~\ref{cor:albert-fields-list}, the theorems of
\S\ref{sec:otherfields}. It also uses the analysis of clean points
(Theorems~\ref{thm:tame-points} and~\ref{thm:localcyc}), and, for
Theorem~\ref{thm:prescribed}, the proof of Theorem~\ref{thm:lgp}, whose four
conditions are verified as in the proof of Theorem~\ref{thm:A}. The first
subsection concerns arbitrary fields over which Albert's question has a positive
answer in every prime degree. The other two concern a function field $F$ in one
variable over a finite extension $K$ of $\Qp$, with $p$ odd, and a regular model
$\Xc$ of $F$ over $\mathcal{O}_K$. We use $F_E$ and $F_Q$ as in
Definition~\ref{def:patching}.

\subsection{Cyclic classes, symbols, and squarefree degree}\label{ssec:conseq-albert}

Let $\ell$ be a prime, and let $F$ be a field. A \emph{cyclic algebra of degree
$\ell$} over $F$ is an algebra $(\chi,b)$ with $0\neq\chi\in H^1(F,\Z/\ell)$ and
$b\in F^\times$, as in \cite[Construction~2.5.1]{GilleSzamuely2017}. If $\ell$
is different from the characteristic of $F$ and $\zeta$ is a primitive $\ell$-th
root of unity in $F$, then for $a,b\in F^\times$ the \emph{symbol algebra}
$(a,b)_\zeta$ is the $F$-algebra generated by elements $\xi$ and $\eta$ with
$\xi^\ell=a$, $\eta^\ell=b$, and $\xi\eta=\zeta\eta\xi$. A \emph{symbol} is the
class in $\Br(F)$ of a symbol algebra. For $\ell=p$, the class of $(a,b)_\zeta$
is $(\kum(a),b)$, that is, $(a,b)_\zeta$ in the notation of
Definition~\ref{def:spl}(d) \cite[Cor.~2.5.5(1)]{GilleSzamuely2017}.

\begin{proposition}\label{prop:albert-fields}
Let $F$ be a field over which every central division algebra of prime degree is
cyclic, and let $\ell$ be a prime.
\begin{enumerate}
\item The group $\Br(F)[\ell]$ is generated by classes of cyclic
  algebras of degree $\ell$.
\item If $\ell$ is different from the characteristic of $F$ and
  $\mu_\ell\subset F$, then every class of index $\ell$ in $\Br(F)$ is a symbol.
\item Every central division algebra of squarefree degree over $F$
  is cyclic.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By a theorem of Merkurjev, valid over every field,
$\Br(F)[\ell]$ is generated by its elements of index $\ell$
\cite[\S4, Thm.~2]{Merkurjev1983}. An element of index $\ell$ is the class of a
central division algebra $D$ of degree $\ell$. By hypothesis, $D$ has a maximal
subfield $M$ that is cyclic of degree $\ell$ over $F$. By
\cite[Prop.~2.5.3]{GilleSzamuely2017}, $D$ is isomorphic to a cyclic algebra
$(\chi,b)$ with $F(\chi)=M$.

(b) Let $\alpha\in\Br(F)$ have index $\ell$, let $D$ be the division algebra with
class $\alpha$, and let $\zeta\in F$ be a primitive $\ell$-th root of unity. As
in (a), $D$ has a maximal subfield $M$, cyclic of degree $\ell$ over $F$. Since
$\mu_\ell\subset F$ and $\ell$ is different from the characteristic of $F$,
Kummer theory gives $a\in F^\times$ with $M=F(\sqrt[\ell]{a})$. Let $\chi$ be
the isomorphism $\Gal(M/F)\to\Z/\ell$ that sends the automorphism
$\sqrt[\ell]{a}\mapsto\zeta\sqrt[\ell]{a}$ to $1$. By
\cite[Prop.~2.5.3]{GilleSzamuely2017}, $D\cong(\chi,b)$ for some $b\in
F^\times$, and $(\chi,b)\cong(a,b)_\zeta$ by
\cite[Cor.~2.5.5(1)]{GilleSzamuely2017}. Hence, $\alpha$ is a symbol.

(c) Let $D$ be a central division algebra of squarefree degree
$n=\ell_1\cdots\ell_r$, with distinct primes $\ell_i$. By Brauer's primary
decomposition \cite[Prop.~2.8.13]{GilleSzamuely2017}, $D\cong
D_1\otimes_F\cdots\otimes_FD_r$, where $D_i$ is a central division algebra of
index, hence of degree, $\ell_i$. By hypothesis, $D_i$ has a maximal subfield
$L_i$ that is cyclic of degree $\ell_i$ over $F$. The subalgebras
$L_i\subset D_i\subset D$ commute with each other, hence the multiplication map
$L=L_1\otimes_F\cdots\otimes_FL_r\to D$ is a homomorphism of $F$-algebras. It is
injective, since it is the composite of
$L_1\otimes_F\cdots\otimes_FL_r\to D_1\otimes_F\cdots\otimes_FD_r$, a tensor
product of injective maps of vector spaces, with the isomorphism
$D_1\otimes_F\cdots\otimes_FD_r\cong D$. Thus, $L$ is a commutative subalgebra of $D$ of
dimension $n$. It is a domain because $D$ is a division algebra, hence a field,
and it is a maximal subfield of $D$ since $[L:F]=n=\deg D$. The group
$\prod_i\Gal(L_i/F)$ acts faithfully on $L$ by $F$-automorphisms, and its order
is $n=[L:F]$. Hence, $L/F$ is Galois with group
$\prod_i\Z/\ell_i\cong\Z/n$, and $D$ is cyclic.
\end{proof}

\begin{corollary}\label{cor:albert-fields-list}
The conclusions of Proposition~\ref{prop:albert-fields} hold for every field $F$
in the following list.
\begin{enumerate}
\item A function field in one variable over a local field.
\item The fraction field of a two-dimensional complete regular
  local ring of mixed characteristic $(0,p)$ with finite residue field.
\item The fields $K((x))(y)$ and $\Frac K[[x,y]]$, for $K$ a finite
  extension of $\Qp$.
\item A function field in one variable over an algebraic extension
  of a field of characteristic $0$ with a henselian discrete valuation and finite
  residue field.
\item A function field in one variable over a finite extension of
  $\Frac W(k)$, for $k$ an algebraically closed field of characteristic $p$.
\item A function field in one variable over a complete discretely
  valued field of characteristic $0$ whose residue field is
  quasi-finite and algebraic over $\Fp$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:albert-fields}, it suffices that every central division
algebra of prime degree over $F$ be cyclic. For the fields in (a), this is
Theorem~\ref{thm:A} over finite extensions of $\Qp$, Theorem~\ref{thm:B} over
local fields of positive characteristic, and Remark~\ref{rem:archimedean} over
$\mathbb{R}$ and $\mathbb{C}$. For (b), it is Theorem~\ref{thm:C}. For (c), (d),
(e), and (f), it is Theorems~\ref{thm:cd4}, \ref{thm:henselian}, \ref{thm:K0},
and~\ref{thm:quasifinite}, respectively.
\end{proof}

Over the fields of Theorem~\ref{thm:A}, part (a) of
Proposition~\ref{prop:albert-fields} was known for $\ell\neq p$ by Saltman's
theorem \cite[Thm.~5.1]{Saltman2007}, for $\ell\le5$ by the theorems of
Wedderburn and of Belmans and Van den Bergh
\cite{Wedderburn1921, BelmansVandenBergh2026}, and for $\ell=p$ with
$[F(\mu_p):F]\le3$ by Merkurjev \cite[\S4, Cor.\ on p.~2616]{Merkurjev1983}.
It is new for $\ell=p\ge7$ and $[F(\mu_p):F]\ge4$. Over the same fields, part (b)
follows from Saltman's theorem for $\ell\neq p$, and from the theorems of
Wedderburn and of Belmans and Van den Bergh for $\ell=p\le5$. It is new for
$\ell=p\ge7$. Likewise, part (c) follows from these theorems unless $p\ge7$ and
$p$ divides $n$, and it is new in that case.

\subsection{Prescribed splitting fields along the closed fiber}\label{ssec:conseq-prescribed}

The proof of Theorem~\ref{thm:lgp} starts from an arbitrary splitting character
on each component of the closed fiber, and it changes these characters only by
scalars in $\Fpx$. Together with Theorem~\ref{thm:A}, this gives cyclic maximal
subfields with prescribed completions along finitely many components.

\begin{theorem}\label{thm:prescribed}
Let $p$ be odd, let $K$ be a finite extension of $\Qp$, let $F$ be a function
field in one variable over $K$, and let $D$ be a central division algebra of
degree $p$ over $F$ with class $\alpha$. Let $\Xc$ be a regular model of $F$ over
$\mathcal{O}_K$, let $E_1,\dots,E_r$ be distinct components of its closed fiber,
and let
$\psi_i\in\Spl(\alpha,F_{E_i})$ for each $i$. Then $D$ has a maximal subfield
$F(\chi)$ with $\chi\in H^1(F,\Z/p)$ and $\chi|_{F_{E_i}}\in\Fpx\psi_i$ for each
$i$.
\end{theorem}

\begin{proof}
We pass to a clean model, on which the four conditions of
Theorem~\ref{thm:lgp} hold, and run the proof of Theorem~\ref{thm:lgp} with
$\psi_i$ as the splitting character on the strict transform of $E_i$.

Let $K'$ be the algebraic closure of
$K$ in $F$, a finite extension of $K$ (Lemma~\ref{lem:constant-field}). The
elements of the integral closure $\mathcal{O}_{K'}$ of $\mathcal{O}_K$ in $F$
lie in every local ring of the normal scheme $\Xc$, hence
$\mathcal{O}_{K'}\subseteq\Gamma(\Xc,\mathcal{O}_\Xc)$, and $\Xc$ is a regular
projective model of $F$ over $\mathcal{O}_{K'}$. Replacing $K$ by $K'$, we may
assume that $K$ is algebraically closed in $F$, as in the proof of
Theorem~\ref{thm:A}. By Lemma~\ref{lem:models} and
Theorem~\ref{thm:cleaning}, there is a regular projective model $\Xc'$ of $F$,
obtained from $\Xc$ by a finite sequence of blow-ups of closed points, on which
$\mathcal{D}_\alpha$ has strict normal crossings, and on which $\alpha$ is clean at every
closed point. The morphism $\Xc'\to\Xc$ is an isomorphism over the complement of
finitely many closed points. Hence, the strict transform $E'_i$ of $E_i$ is a
component of $\Xc'_s$, and the local rings of $\Xc'$ at the generic point of
$E'_i$ and of $\Xc$ at the generic point of $E_i$ are the same subring of $F$.
Thus, $E_i$ and $E'_i$ define the same discrete valuation of $F$, and
$F_{E'_i}=F_{E_i}$. Distinct $E_i$ have distinct strict transforms.

Since $D$ is a division algebra of degree $p$, the class $\alpha$ has index
$p$. The four conditions of Theorem~\ref{thm:lgp} hold on $\Xc'$, as in the
proof of Theorem~\ref{thm:A}. Condition \hyp{Components} holds by
Proposition~\ref{prop:components}, \hyp{Points} by Lemma~\ref{lem:localcyc-model} and
Theorem~\ref{thm:localcyc},
\hyp{Branches} by Theorem~\ref{thm:D}(a) and Lemma~\ref{lem:multiplicities},
and \hyp{Loops} by Theorem~\ref{thm:norigid}.

We run the proof of Theorem~\ref{thm:lgp} on $\Xc'$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each component $E$ of $\Xc'_s$, choose $\psi_E\in\Spl(\alpha,F_E)$,
  with $\psi_{E'_i}=\psi_i$ for $1\le i\le r$. For the other components, such a
  choice is possible by \hyp{Components}.
\item By Proposition~\ref{prop:patches}, each $\psi_E$ spreads to a character
  $\chi_E\in\Spl(\alpha,F_{U_E})$ on a non-empty open subset $U_E$ of $E$, with
  $\chi_E|_{F_E}=\psi_E$. The complement $\Pcal$ of the union of the $U_E$ in
  $\Xc'_s$ is a finite set of closed points that contains every node.
\item At each $Q\in\Pcal$, conditions \hyp{Points} and \hyp{Branches} and
  Proposition~\ref{prop:matching} give $\chi_Q\in\Spl(\alpha,F_Q)$ and scalars
  $m_\wp\in\Fpx$ with $\chi_Q|_{F_\wp}=m_\wp\,\chi_E|_{F_\wp}$ for every branch
  $\wp=(Q,E)$ at $Q$.
\item The scalars $m_\wp$ at the branches at nodes form a cochain
  $m\in C^1(\Gamma,\Fpx)$ on the reduction graph $\Gamma$, where we take
  $m_\wp=1$ if $\chi_E|_{F_\wp}=0$. By \hyp{Loops} and
  Proposition~\ref{prop:ob-forest}, its class in $\Ob(\alpha,\Xc')$
  (Definition~\ref{def:Ob}) vanishes. Thus, after changing each $\chi_Q$ by
  twists at flexible branches (Lemma~\ref{lem:moving}(c)), which again changes
  only the characters at the points of $\Pcal$, the cochain becomes a
  coboundary. That is, there are
  $\lambda_Q\in\Fpx$ for $Q\in\Pcal$ and $\lambda_E\in\Fpx$ for each component
  $E$ such that $\lambda_Q\chi_Q|_{F_\wp}=\lambda_E\chi_E|_{F_\wp}$ for every
  branch $\wp=(Q,E)$ with $Q\in\Pcal$.
\item The characters $\lambda_Q\chi_Q$ and $\lambda_E\chi_E$ lie in the
  respective sets $\Spl$, since these sets are stable under $\Fpx$
  (Lemma~\ref{lem:G-subgroup}(g)). They agree
  on every branch field, hence they patch to $\chi\in H^1(F,\Z/p)$
  (Proposition~\ref{prop:hhk-chars}), and $\chi\in\Spl(\alpha,F)$ by
  Lemma~\ref{lem:glue}.
\end{enumerate}
Since $F_{U_E}\subseteq F_E$ (Lemma~\ref{lem:patching-fields}), we get
$\chi|_{F_E}=\lambda_E\chi_E|_{F_E}=\lambda_E\psi_E$ for every component $E$.
In particular, $\chi|_{F_{E_i}}=\lambda_{E'_i}\psi_i\in\Fpx\psi_i$ for each $i$.

Finally, $\alpha\neq0$, hence $\chi\neq0$. By Lemma~\ref{lem:albert},
$\alpha=(\chi,b)$ for some $b\in F^\times$. The cyclic algebra $(\chi,b)$ has
degree $p$ and contains $F(\chi)$ \cite[Prop.~2.5.2]{GilleSzamuely2017}. It has
the same class and the same degree as $D$, hence it is isomorphic to $D$, and
$F(\chi)$ is a maximal subfield of $D$.
\end{proof}

\begin{corollary}\label{cor:prescribed-exact}
Let $p$, $K$, $F$, $D$, $\Xc$, $E_1,\dots,E_r$, and $\psi_1,\dots,\psi_r$ be as
in Theorem~\ref{thm:prescribed}, and assume that $r=1$ or that
$\mu_p\subset K$. Then $D$ has a maximal subfield $F(\chi)$ with
$\chi\in H^1(F,\Z/p)$ and $\chi|_{F_{E_i}}=\psi_i$ for each $i$.
\end{corollary}

\begin{proof}
Let $r=1$. By Theorem~\ref{thm:prescribed}, $D$ has a maximal subfield
$F(\chi)$ with $\chi|_{F_{E_1}}=m\psi_1$ for some $m\in\Fpx$. Then
$(m^{-1}\chi)|_{F_{E_1}}=\psi_1$, and $F(m^{-1}\chi)=F(\chi)$.

Let $\mu_p\subset K$. We use the notation of the proof of
Theorem~\ref{thm:prescribed} and change step~(4). Let $Q\in\Pcal$ be a node, and
let $\wp=(Q,E)$ be a branch at $Q$. The field $F_\wp$ has characteristic $0$ and
contains $\zeta_p$, and $\chi_Q|_{F_\wp}\in\Spl(\alpha,F_\wp)$. By
Lemma~\ref{lem:zeta-flexible}(b) and the paragraph after it,
$\chi_Q|_{F_\wp}\approx m\chi_Q|_{F_\wp}$ for every $m\in\Fpx$. Applying
Lemma~\ref{lem:moving}(c) to each branch at $Q$ in turn, we replace $\chi_Q$ by
an element of $\Spl(\alpha,F_Q)$ with $\chi_Q|_{F_\wp}=\chi_E|_{F_\wp}$ for
every branch $\wp=(Q,E)$ at $Q$. Then step~(4) holds with $\lambda_E=1$ for
every component $E$, with $\lambda_Q=1$ for every node $Q$, and with
$\lambda_Q=m_\wp^{-1}$ for every $Q\in\Pcal$ that is not a node, where $\wp$ is
the branch at $Q$. Step~(5) gives $\chi\in\Spl(\alpha,F)$ with
$\chi|_{F_E}=\psi_E$ for every component $E$, hence
$\chi|_{F_{E_i}}=\psi_{E'_i}=\psi_i$ for each $i$. As in the last paragraph of
the proof of Theorem~\ref{thm:prescribed}, $F(\chi)$ is a maximal subfield of
$D$.
\end{proof}

\subsection{The index and the components of a clean model}\label{ssec:conseq-index}

For a central simple algebra over the function field of a curve over a complete
discretely valued field, Harbater, Hartmann, and Krashen proved that the index
is the least common multiple of the indices at the points of the closed fiber of
a normal model, closed points and generic points of components alike
\cite[Thm.~9.12]{HHK2015}. On a clean model, the closed points contribute nothing
beyond the components.

\begin{lemma}\label{lem:clean-index}
Let $p$ be odd, let $K$ be a finite extension of $\Qp$, let $F$ be a function
field in one variable over $K$, and let $\alpha\in\Br(F)[p]$. Let $\Xc$ be a
regular model of $F$ over $\mathcal{O}_K$ on which $\mathcal{D}_\alpha$ has
strict normal crossings, and let $Q$ be a closed point of $\Xc$.
\begin{enumerate}
\item If $\alpha$ is clean at $Q$, then $\ind(\alpha_{F_Q})\le p$.
\item If $\alpha_{F_E}=0$ for every component $E$ of $\Xc_s$
  through $Q$, then $\alpha_{F_Q}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:localcyc-model} and Theorem~\ref{thm:localcyc}, which has
no hypothesis on the index,
$\alpha_{F_Q}$ is cyclic. That is, there is $\chi\in\Spl(\alpha,F_Q)$, and
$\alpha_{F_Q}$ is split by the separable extension $F_Q(\chi)$ of degree at most
$p$. The index divides the degree of every finite separable splitting field
\cite[Prop.~4.5.1]{GilleSzamuely2017}, hence $\ind(\alpha_{F_Q})\le p$.

(b) Let $E$ be a component of $\Xc_s$ through $Q$. By
Lemma~\ref{lem:localcyc-model} and its proof, there are regular parameters $x,y$ of $R_Q$ such that $x$ is a local equation of $E$, the class
$\alpha_{F_Q}$ is unramified on $R_Q[1/xy]$, and $y$ is a local equation of the
second component of $\Xc_s$ through $Q$ if $Q$ is a node. Let $\wp$ be the branch
of $E$ at $Q$. Then $F_E\subseteq F_\wp$ (Lemma~\ref{lem:patching-fields}),
hence $\alpha_{F_\wp}=0$. In particular, $\alpha$ is tame along $x$. It is
also tame along $y$. If $Q$ is a node, this holds by the same argument.
Otherwise, $\{y=0\}$ is not a component of $\Xc_s$, hence it is horizontal, and
the residue field of the completion of $F_Q$ along $y$ has characteristic $0$. By Theorem~\ref{thm:tame-points}, there
are $a,b\in\Fp$ with
\[
\alpha_{F_Q}=a\,(\chiun,x)+b\,(\chiun,y),
\]
where $\chiun\in H^1(F_Q,\Z/p)$ is the character of the unramified extension of
$F_Q$ of degree $p$. It remains to show that $a=b=0$.

Let $k$ be the residue field of $R_Q$, and let $k'$ be its extension of degree
$p$. The field $F_\wp$ is complete for the discrete valuation defined by $x$, its
residue field is $\kappa=k((\bar y))$, and $\chiun|_{F_\wp}$ is the character of
the unramified extension $L$ of $F_\wp$ with residue field $\kappa'=k'((\bar
y))$, of degree $p$ over $\kappa$. Restricting to $F_\wp$, we get
\[
0=\alpha_{F_\wp}=(\chiun|_{F_\wp},x^ay^b).
\]
Thus, $x^ay^b$ is a norm from $L$ \cite[Cor.~4.7.5]{GilleSzamuely2017}. Since
$L/F_\wp$ is unramified of degree $p$, the group $F_\wp^\times/\Nm(L^\times)$ is
isomorphic to $\Z/p\times\kappa^\times/\Nm(\kappa'^\times)$, where the first
factor records the valuation modulo $p$ and the second the residue of the unit
part, computed with the uniformizer $x$ \cite[Ch.~V, \S2, Prop.~3(c)]{Serre1979}.
The valuation of $x^ay^b$ is $a$, hence $p\mid a$. Then the unit part of
$x^ay^b$ is $y^b$, with residue $\bar y^{\,b}$, and $\bar y^{\,b}$ is a norm
from $\kappa'$. Now $\kappa'/\kappa$ is unramified of degree $p$, the residue
field $k$ of $\kappa$ is finite, and the same proposition, together with the
surjectivity of norms between finite fields, shows that $\kappa^\times/
\Nm(\kappa'^\times)\cong\Z/p$ through the valuation. Hence, $p\mid b$, and
$\alpha_{F_Q}=0$.
\end{proof}

\begin{theorem}\label{thm:index-components}
Let $p$ be odd, let $K$ be a finite extension of $\Qp$, let $F$ be a function
field in one variable over $K$, and let $\alpha\in\Br(F)[p]$. Let $\Xc$ be a
regular model of $F$ over $\mathcal{O}_K$ on which $\mathcal{D}_\alpha$ has
strict normal crossings, and on which $\alpha$ is clean at every closed point. Then
$\ind(\alpha)=\max_E\ind(\alpha_{F_E})$, where $E$ runs over the components of
the closed fiber of $\Xc$.
\end{theorem}

\begin{proof}
If $\alpha=0$, both sides are $1$. Let $\alpha\neq0$. The scheme $\Xc$ is a
regular, hence normal, connected projective curve over the complete discrete
valuation ring $\mathcal{O}_K$, with function field $F$. By
\cite[Thm.~9.12]{HHK2015}, $\ind(\alpha)$ is the least common multiple of the
indices $\ind(\alpha_{F_P})$, where $P$ runs over the points of the closed fiber
$\Xc_s$, and $F_P$ is the fraction field of the completed local ring of $\Xc$ at
$P$. For the generic point of a component $E$, the local ring of $\Xc$ at $P$
is a discrete valuation ring with fraction field $F$, its completion is the
valuation ring of $F_E$, and $F_P=F_E$. The period of every
$\alpha_{F_P}$ divides $p$, hence every $\ind(\alpha_{F_P})$ is a power of $p$
\cite[Thm.~2.8.7(2)]{GilleSzamuely2017}, and the least common multiple is the
maximum. Thus,
\[
\ind(\alpha)=\max\Bigl(\max_Q\ind(\alpha_{F_Q}),\ \max_E\ind(\alpha_{F_E})\Bigr),
\]
where $Q$ runs over the closed points of $\Xc$.

By Lemma~\ref{lem:clean-index}(a), $\ind(\alpha_{F_Q})\le p$ for every closed
point $Q$. Since $\ind(\alpha)>1$, the displayed formula gives a point $P$ of
$\Xc_s$ with $\alpha_{F_P}\neq0$. If $P$ is a closed point, then some component
$E$ through $P$ has $\alpha_{F_E}\neq0$, by Lemma~\ref{lem:clean-index}(b). In
either case, $\max_E\ind(\alpha_{F_E})\ge p\ge\max_Q\ind(\alpha_{F_Q})$, hence
$\ind(\alpha)=\max_E\ind(\alpha_{F_E})$.
\end{proof}

\begin{corollary}\label{cor:index-valuations}
Let $p$, $K$, $F$, $\alpha$, and $\Xc$ be as in
Theorem~\ref{thm:index-components}.
\begin{enumerate}
\item $\ind(\alpha)=\max_v\ind(\alpha_{F_v})$, where $v$ runs over all discrete
  valuations of $F$ and $F_v$ is the completion of $F$ at $v$. The maximum is
  attained at the valuation defined by a component of $\Xc_s$.
\item The class $\alpha$ is cyclic if and only if $\ind(\alpha_{F_E})\le p$ for
  every component $E$ of $\Xc_s$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Each $F_E$ is the completion of $F$ at a discrete valuation, and the index
does not increase under field extensions. Hence, the assertion follows from
Theorem~\ref{thm:index-components}.

(b) Every class of index at most $p$ in $\Br(F)[p]$ is cyclic, by Theorem~\ref{thm:A} and Lemma~\ref{lem:albert}, and
conversely a cyclic class is split by an extension of degree at most $p$, hence
has index at most $p$. Thus, the assertion follows from
Theorem~\ref{thm:index-components}.
\end{proof}

For a class of index $\ell^d$, with $\ell\neq p$ prime and
$\mu_{\ell^d}\subset K$, the analogue of
Corollary~\ref{cor:index-valuations}(a) is due to Reddy and Suresh
\cite[Thm.~2.6]{ReddySuresh2013}. Since $\ind(\alpha)$ divides $p^2$ by the
theorem of Parimala and Suresh \cite[Thm.~1]{ParimalaSuresh2014}, the
components that obstruct cyclicity are those with $\ind(\alpha_{F_E})=p^2$.

\part{Obstructions and open problems}
\section{Obstructions}\label{sec:fails}

This section collects the obstructions. Two central division algebras of
degree $p$ over the function field of a curve over a non-archimedean local field,
or over $\Frac k[[x,y]]$ with $k$ finite, need not share a maximal subfield (Corollary~\ref{cor:no-common-subfield}). The
exceptional case of Theorem~\ref{thm:D}(b) occurs (Example~\ref{ex:rigid}), and
over $\Q_r$, with $r\neq p$ prime and $p\nmid r-1$, every non-zero class is
rigid (Example~\ref{ex:monodromy-Ql}). Splitting
characters cannot be prescribed at closed points, except under a compatibility
condition that is also necessary (Example~\ref{ex:closed-points} and
Proposition~\ref{prop:closed-points-compat}).

\subsection{Linkage}\label{ssec:fails-linkage}

For a field $L$ with a discrete valuation $v$ and residue field $\kappa$, and
for $\bar\psi\in H^1(\kappa,\Z/p)$, we write $\bar\psi^{\mathrm{nr}}\in
H^1(L_v,\Z/p)$ for the inflation of $\bar\psi$ along $\Gal(L_v^{\mathrm{sep}}/L_v)
\to\Gal(\kappa^{\mathrm{sep}}/\kappa)$, where $L_v$ is the completion. The
extension $L_v(\bar\psi^{\mathrm{nr}})/L_v$ is unramified with residue field
$\kappa(\bar\psi)$.

\begin{theorem}\label{thm:linkage-fails}
Let $p$ be odd. Let $F$ be a function field in one variable over a finite
extension of $\Qp$ or of $\Fp((s))$, or let $F=\Frac k[[x,y]]$ with $k$ a finite
field of characteristic $p$. Then there are central division algebras $D_1$ and
$D_2$ of degree $p$ over $F$ such that $D_1\otimes_FD_2$ is a division algebra.
\end{theorem}

\begin{proof}
We construct a discrete valuation $v$ of $F$ whose residue field is a global
function field, lift a division algebra of degree $p$ from the residue field, and
compute the index of $D_1\otimes_FD_2$ over the completion $F_v$ with a theorem
of Jacob and Wadsworth.

We first let $F$ be a function field in one variable over a finite extension $K$
of $\Qp$ or of $\Fp((s))$.

Step 1. Let $\pi_K$ be a uniformizer of $K$, and let
$k_K$ be its residue field. Choose $t\in F$ transcendental over $K$. The prime
element $\pi_K$ of the factorial ring $\mathcal{O}_K[t]$ generates a height-one
prime, hence $A=\mathcal{O}_K[t]_{(\pi_K)}$ is a discrete valuation ring with
fraction field $K(t)$ and residue field $k_K(\bar t)$. Let $B$ be the integral
closure of $A$ in the finite extension $F$ of $K(t)$. By the Krull--Akizuki
theorem \cite[Thm.~11.7 and its Cor.]{Matsumura1989}, $B$ is a Dedekind domain,
and $B/\mathfrak{m}$ is an $A$-module of finite length for every maximal ideal
$\mathfrak m$ of $B$. Since $A$ is normal, $B\cap K(t)=A$, hence
$\pi_K^{-1}\notin B$, and $\pi_K$ lies in some maximal ideal $\mathfrak m$ of
$B$. Let $v$ be the normalized discrete valuation of $F$ defined by
$B_{\mathfrak m}$, let $F_v$ be the completion, and let $\kappa=B/\mathfrak m$.
Then $\kappa$ is a finite extension of $k_K(\bar t)$, hence a finitely generated
field of transcendence degree one over a finite field. Let $k$ be the algebraic
closure of $\Fp$ in $\kappa$. It is a finite field. The field $F_v$ is complete,
hence henselian, and its residue field is $\kappa$.

Step 2. We claim that the restriction map
$H^1(F,\Z/p)\to H^1(F_v,\Z/p)$ is surjective. If $K$ has characteristic $0$,
this is Lemma~\ref{lem:moving}(a), applied with $L=F$, $r=1$, and $b=1$. If $K$
has characteristic $p$, it is Lemma~\ref{lem:charp-ann}(b), applied with $r=1$
and $b=1$, since every character annihilates $1$.

Step 3. Choose $w\in\kappa$ transcendental over $k$,
a monic irreducible polynomial $h\in k[w]$ of degree $p$, and a place $P$ of
$\kappa$ over the place of $k(w)$ defined by $h$. Its residue field $\kappa(P)$
contains $k[w]/(h)$, which is the extension $k_p$ of $k$ of degree $p$. Choose
$c\in\kappa(P)$ with $\Tr_{\kappa(P)/\Fp}(c)\neq0$, an element $f\in\kappa$ that
is integral at $P$ with residue $c$, and $\bar g\in\kappa^\times$ with
$v_P(\bar g)=1$. Let $\bar\psi\in H^1(\kappa,\Z/p)$ be the Artin--Schreier
character of $f$, and set $\alpha_0=(\bar\psi,\bar g)\in\Br(\kappa)$. Over the
completion $\kappa_P$, the character $\bar\psi$ is unramified, with residue
extension generated by a root of $T^p-T-c$. Since $\Tr(z^p-z)=0$ for every
$z\in\kappa(P)$, the element $c$ is not of the form $z^p-z$ with
$z\in\kappa(P)$, hence this extension has
degree $p$. Norms from it have valuation divisible by $p$, hence $\bar g$ is not a
norm, and $(\alpha_0)_{\kappa_P}\neq0$ \cite[Cor.~4.7.5]{GilleSzamuely2017}.

Choose $c_0\in k$ with $\Tr_{k/\Fp}(c_0)\neq0$, and let $\bar\psi_c\in
H^1(\kappa,\Z/p)$ be the Artin--Schreier character of $c_0$. Then
$\kappa'=\kappa(\bar\psi_c)$ is $\kappa\otimes_kk_p$, a field because $k$ is
algebraically closed in $\kappa$. Since $k_p\subseteq\kappa(P)$, the extension
$k_p$ embeds into $\kappa_P$ by Hensel's lemma, and
$\kappa'\otimes_\kappa\kappa_P\cong\kappa_P\otimes_kk_p$ is a product of copies
of $\kappa_P$. Hence, the completion of $\kappa'$ at a place over $P$ is
$\kappa_P$, and $\alpha_0\otimes_\kappa\kappa'$ restricts to
$(\alpha_0)_{\kappa_P}\neq0$ there. Thus, $\alpha_0\neq0$ and
$\alpha_0\otimes_\kappa\kappa'\neq0$. Both have index dividing $p$, hence both
have index $p$.

Step 4. By Step 2, there are $\chi,\chi_c\in H^1(F,\Z/p)$
with $\chi|_{F_v}=\bar\psi^{\mathrm{nr}}$ and
$\chi_c|_{F_v}=\bar\psi_c^{\mathrm{nr}}$. Both are non-zero. Choose $g\in F$
with $v(g)=0$ and residue $\bar g$, and $\varpi\in F$ with $v(\varpi)=1$. Let
$D_1$ and $D_2$ be the cyclic algebras of degree $p$ with classes
$\alpha_1=(\chi,g)$ and $\alpha_2=(\chi_c,\varpi)$.

Step 5. The algebra $(\alpha_1)_{F_v}$ is the cyclic
algebra of the unramified extension $F_v(\bar\psi^{\mathrm{nr}})$ with the unit
$g$. It is the class of an Azumaya algebra over the valuation ring of $F_v$
whose reduction is $\alpha_0$ \cite[Ex.~2.4(i), p.~140]{JacobWadsworth1990}.
By \cite[Thm.~2.8(b), p.~142]{JacobWadsworth1990}, the division algebra $I$ of
class $(\alpha_1)_{F_v}$ is inertial over $F_v$, its residue algebra $\bar I$
has class $\alpha_0$, and $\ind I=\ind\alpha_0=p$. The cyclic algebra $N$ of
the unramified extension $F_v(\bar\psi_c^{\mathrm{nr}})$ with $\varpi$ is a
nicely semiramified division algebra, with residue field $\bar N=\kappa'$ and
$|\Gamma_N:\Gamma_{F_v}|=p$, because $\frac1pv(\varpi)$ has order $p$ in
$\frac1p\Z/\Z$ \cite[Ex.~4.3, p.~149]{JacobWadsworth1990}. Let $D$ be the
division algebra of class $(\alpha_1+\alpha_2)_{F_v}$, so that $D\sim
I\otimes_{F_v}N$. By \cite[Thm.~5.15(a), p.~161]{JacobWadsworth1990},
\[
\ind D=\ind(\bar I\otimes_\kappa\bar N)\cdot|\Gamma_N:\Gamma_{F_v}|
=\ind(\alpha_0\otimes_\kappa\kappa')\cdot p=p^2.
\]

Step 6. Since $(\alpha_1)_{F_v}$ and $(\alpha_2)_{F_v}$ are
non-zero, $\alpha_1$ and $\alpha_2$ are non-zero, hence $D_1$ and $D_2$ are
division algebras of prime degree $p$. The index does not increase under field
extension, hence $\ind(\alpha_1+\alpha_2)\ge p^2$. The algebra
$D_1\otimes_FD_2$ has degree $p^2$ and class $\alpha_1+\alpha_2$, hence it is a
division algebra.

Now let $F=\Frac k[[x,y]]$, with $k$ a finite field of characteristic $p$. For
$0\neq f\in k[[x,y]]$, let $\operatorname{ord}(f)$ be the
largest $n$ with $f\in(x,y)^n$, and let $\operatorname{in}(f)\in k[X,Y]$ be the
homogeneous part of $f$ of degree $\operatorname{ord}(f)$. Since $k[X,Y]$ is a
domain, $\operatorname{in}(f_1f_2)=\operatorname{in}(f_1)\operatorname{in}(f_2)$,
hence $\operatorname{ord}$ extends to a discrete valuation $v$ of $F$ with
$v(x)=1$. The map $f_1/f_2\mapsto\operatorname{in}(f_1)/\operatorname{in}(f_2)$,
for $\operatorname{ord}(f_1)=\operatorname{ord}(f_2)$, identifies the residue
field of $v$ with the field $k(u)$, $u=Y/X$, of homogeneous fractions of degree
$0$. This replaces Step~1, and Steps 2--6 apply verbatim, with $\varpi=x$.
\end{proof}

\begin{corollary}\label{cor:no-common-subfield}
Let $D_1$ and $D_2$ be as in Theorem~\ref{thm:linkage-fails}. Then the class of
$D_1\otimes_FD_2$ has period $p$ and index $p^2$, and $D_1$ and $D_2$ have no
common maximal subfield.
\end{corollary}

\begin{proof}
Let $\beta$ be the class of $D_1\otimes_FD_2$. Since $D_1\otimes_FD_2$ is a
division algebra of degree $p^2$, $\beta$ has index $p^2$. It is the sum of the
classes of $D_1$ and $D_2$, which are killed by $p$, and it is non-zero, hence
it has period $p$. Suppose that a field $M$ is a maximal subfield of both $D_1$
and $D_2$. Then $[M:F]=p$, and $M$ splits $D_1$ and $D_2$
\cite[\S13.3, Thm.]{Pierce1982}, hence it splits $\beta$. This is impossible,
since the index of $\beta$ divides the degree of every finite field extension
of $F$ that splits $\beta$ \cite[\S13.4, Lemma]{Pierce1982}. Hence, $D_1$ and
$D_2$ have no common maximal subfield.
\end{proof}

The construction in Theorem~\ref{thm:linkage-fails} needs a
non-zero class in the Brauer group of the residue field of a discrete valuation
of $F$. Now let $F$ be a function field in one variable over a finite extension
$K$ of $\Frac W(k)$, with $k$ algebraically closed of characteristic $p$. The
residue field of a discrete valuation of $F$ whose restriction to $K$ is
trivial is a finite extension of $K$, and the residue field of a discrete
valuation of $F$ whose restriction to $K$ is equivalent to the valuation of $K$
has transcendence degree at most one over $k$. Both kinds of field are $C_1$ \cite[Thm.~10 and Cor.\ to Thm.~6]{Lang1952}, hence
have trivial Brauer group, and the construction does not apply to these
valuations.

\begin{remark}\label{rem:no-linkage-route}
By Theorem~\ref{thm:linkage-fails}, two classes of index $p$ need not have a common
splitting character, already over the completion $F_v$. A pair $\alpha,\beta$
with a common splitting character satisfies $\ind(i\alpha+\beta)\le p$ for all
$i$, and in the example $\ind(\alpha_1+i\alpha_2)=p^2$ for $i\in\Fpx$, by the
same computation. Whether this condition suffices over $F$ is
Question~\ref{q:linkage}(a). Symbol
length two would follow from a local linkage statement on branch fields
(Definition~\ref{def:LK} and Theorem~\ref{thm:conditional-symbol}).
\end{remark}

\subsection{Exact chains}\label{ssec:fails-exact}

The next example satisfies the hypotheses of the exceptional case of
Theorem~\ref{thm:D}(b). Let $p$ be odd, and let $K=\Qp(\varpi)$ with
$\varpi^{p-1}=p$. The polynomial $T^{p-1}-p$ is Eisenstein, hence $K/\Qp$ is
totally ramified of degree $p-1$ with residue field $\Fp$, and $\varpi$ is a
uniformizer. Let $\mathcal{O}$ be the $\varpi$-adic completion of
$\mathcal{O}_K[[u]][u^{-1}]$, and let $L=\mathcal{O}[\varpi^{-1}]$. Then $L$ is
a complete discretely valued field with uniformizer $\varpi$ and residue field
$\kappa=\Fp((u))$, that is, a two-dimensional local field. Here $e=v_L(p)=p-1$ and $e'=p$.

\begin{example}\label{ex:rigid}
Let $p$, $K$, and $L$ be as above. Then $\zeta_p\notin L$, and there are
$\chi\in H^1(L,\Z/p)$ and $\alpha=(\chi,\varpi)\in\Br(L)[p]$ with
$\sw(\alpha)=e'$. By Theorem~\ref{thm:D}(b) (Proposition~\ref{prop:rigid}),
$G_\chi(\alpha,L)=\{1\}$. Thus, for $m\in\Fpx\smallsetminus\{1\}$, there is no
exact chain from $\chi$ to $m\chi$, although $L(m\chi)=L(\chi)$.
\end{example}

\begin{proof}[Verification]
Suppose that $\zeta=\zeta_p\in L$. From
$p=\prod_{i=1}^{p-1}(1-\zeta^i)$, the congruences
$(1-\zeta^i)/(1-\zeta)\equiv i$ modulo $1-\zeta$, and Wilson's theorem, we get
$(\zeta-1)^{p-1}=-pw$ with $w\equiv1$ modulo $\zeta-1$. Since $v_L(\zeta-1)=1$,
the element $z=(\zeta-1)/\varpi$ is a unit of $L$ with $z^{p-1}=-w$. Its residue
$\bar z\in\Fp((u))$ satisfies $\bar z^{p-1}=-1$. Hence, $\bar z$ is algebraic
over $\Fp$, hence $\bar z\in\Fp^\times$ and $\bar z^{p-1}=1\neq-1$, a
contradiction.

In Theorem~\ref{thm:kato-fil}, take $\pi=\varpi$. Then $a_0=p\varpi^{-e}=1$. Let
\[
\omega=\sum_{j\ge0}(-1)^ju^{p^j}\dlog u\in\Omega^1_\kappa.
\]
The Cartier operator satisfies $\Cart(u^{pn}\dlog u)=u^n\dlog u$, hence
$\Cart(\omega)=\sum_{j\ge1}(-1)^ju^{p^{j-1}}\dlog u=-\omega$, that is,
$\Cart(\omega)+\bar a_0\omega=0$. The pair $(\omega,0)$ satisfies the conditions of
Theorem~\ref{thm:kato-fil}(e), hence there is $\chi\in H^1(L,\Z/p)$ with Kato
pair $(\omega,0)$ at level $e'$. By Lemma~\ref{lem:symbol-calculus}(c), with
$y=\varpi$, the class $\alpha=(\chi,\varpi)$ has datum $-\omega\neq0$ at level
$e'$. By Theorem~\ref{thm:kato-rsw}(b), $\alpha\notin\fil_{e'-1}H^2(L)$, hence
$\sw(\alpha)=e'$. Clearly, $\chi\in\Spl(\alpha,L)$. Since $(p-1)\mid e$ and
$\zeta_p\notin L$, Theorem~\ref{thm:D}(b) gives $G_\chi(\alpha,L)=\{1\}$.
\end{proof}

Example~\ref{ex:rigid} also decides the form of Theorem~\ref{thm:D}(a) for
presentations (Definition~\ref{def:linked}(d)).

\begin{example}\label{ex:rigid-presentations}
Let $p$, $L$, $\chi$, and $\alpha$ be as in Example~\ref{ex:rigid}, let
$m\in\Fpx\smallsetminus\{1\}$, and let $m'\in\Z$ with $mm'\equiv1$ modulo $p$.
Then $(\chi,\varpi)$ and $(m\chi,\varpi^{m'})$ are presentations of $\alpha$
that are not joined by finitely many changes of slot and changes of character.
\end{example}

\begin{proof}[Verification]
By bilinearity, $(m\chi,\varpi^{m'})=(\chi,\varpi)=\alpha$. A change of slot
keeps the character, and a change of character from $(\psi,c)$ to
$(\psi+\varphi,c)$ gives $\alpha=(\psi,c)=(\psi+\varphi,c)$, an exact link.
Such a sequence would therefore give an exact chain from $\chi$ to $m\chi$,
which Example~\ref{ex:rigid} excludes.
\end{proof}

\begin{example}\label{ex:monodromy-Ql}
Let $r\neq p$ be a prime with $p\nmid r-1$, and let $0\neq\alpha\in
\Br(\Q_r)[p]$. Then $\Spl(\alpha,\Q_r)=\Fpx\chiun$ is chain-connected, and
$G_{\chiun}(\alpha,\Q_r)=\{1\}$.
\end{example}

\begin{proof}[Verification]
The units of $\Q_r$ are $p$-th powers, hence $\Q_r^\times/p$ is
generated by $r$. By local class field theory, $\chi\mapsto\chi\circ\mathrm{rec}$ maps
$H^1(\Q_r,\Z/p)$ injectively into
$\operatorname{Hom}(\Q_r^\times/\Q_r^{\times p},\Z/p)\cong\Z/p$ \cite[Ch.~XIII,
\S4]{Serre1979}, hence $H^1(\Q_r,\Z/p)=\Fp\chiun$. Thus,
$\Spl(\alpha,\Q_r)=\Fpx\chiun$, and it is chain-connected. If $i\chiun$ and
$j\chiun$ are linked by $c$ with $i\neq j$ in $\Fp$, then $((i-j)\chiun,c)=0$,
hence $c\in N_{\chiun}$ and $\alpha=(i\chiun,c)=0$, a contradiction. Hence,
$G_{\chiun}(\alpha,\Q_r)=\{1\}$.
\end{proof}

\subsection{Closed points}\label{ssec:fails-points}

By Theorem~\ref{thm:prescribed}, the splitting character of a division algebra
of degree $p$ can be prescribed up to $\Fpx$ on finitely many components of a
model. At closed points this fails. Let $p$ be odd and $K$ finite over $\Qp$,
with uniformizer $\varpi$ and residue field $k$. Let $K_p/K$ be unramified of
degree $p$, with character $\chiun$.

\begin{example}\label{ex:closed-points}
Let $F=K(t)$, $\alpha=(\chiun,t)$, $\Xc=\PP^1_{\mathcal{O}_K}$, $E$ its closed
fiber, and $Q$ the closed point $(\varpi,t-1)$. Then $\alpha$ is the class of a
division algebra of degree $p$, and $\Spl(\alpha,F_Q)=H^1(F_Q,\Z/p)$. There is
$\chi_Q\in H^1(F_Q,\Z/p)$ such that no $\chi\in H^1(F,\Z/p)$ satisfies
$\chi|_{F_Q}\in\Fpx\chi_Q$.
\end{example}

\begin{proof}[Verification]
Over the completion $K((t))$ of $F$ at $t$, the character
$\chiun$ cuts out the unramified extension $K_p((t))$, whose norms have
$t$-adic valuation divisible by $p$. Hence, $\alpha\neq0$
\cite[Cor.~4.7.5]{GilleSzamuely2017}, and the cyclic algebra $\alpha$ of degree
$p$ is a division algebra. The ring $R_Q$ is $\mathcal{O}_K[[s]]$ with $s=t-1$.
The character $\chiun$ is unramified at every height-one prime of $R_Q$, and
$t=1+s$ is a unit of $R_Q$. Hence, $\alpha_{F_Q}$ is unramified at every
height-one prime of $R_Q$, and $\alpha_{F_Q}=0$ by
Corollary~\ref{cor:Br-R-zero}. Thus, $\Spl(\alpha,F_Q)=H^1(F_Q,\Z/p)$.

Let $\wp=(Q,E)$. Every $\chi\in H^1(F,\Z/p)$ satisfies
$\chi|_{F_\wp}=(\chi|_{F_E})|_{F_\wp}$ (Lemma~\ref{lem:patching-fields}(b)). We
show that $H^1(F_E,\Z/p)$ is countable. Let $F'=F_E(\zeta_p)$, a complete
discretely valued field with countable residue field, since the residue field of
$F_E$ is $k(\bar t)$. Restriction $H^1(F_E,\Z/p)\to H^1(F',\Z/p)$ is injective,
since $[F':F_E]$ is prime to $p$, and $H^1(F',\Z/p)\cong F'^\times/F'^{\times
p}$. Let $\mathfrak m$ be the maximal ideal of $F'$ and $N>2v(p)$. For
$a\in\mathfrak m^N$, the polynomial $f(T)=T^p-(1+a)$ satisfies $|f(1)|<|f'(1)|^2$,
hence has a root in $F'$ by Hensel's lemma. Thus, $1+\mathfrak m^N\subseteq
F'^{\times p}$, and $F'^\times/F'^{\times p}$ is a quotient of
$\Z\times(\mathcal{O}_{F'}/\mathfrak m^N)^\times$, which is countable. Hence, the
set $\Fpx\cdot\{\chi|_{F_\wp}:\chi\in H^1(F,\Z/p)\}$ is countable.

The field $F_\wp$ is a two-dimensional local field with residue field $k((\bar
s))$ (Lemma~\ref{lem:multiplicities}). Since $1<e'$, Theorem~\ref{thm:kato-fil}(c)
gives $\gr_1H^1(F_\wp)\cong k((\bar s))$, which is uncountable. Hence,
$H^1(F_\wp,\Z/p)$ is uncountable, and there is $\psi\in H^1(F_\wp,\Z/p)$ outside
the countable set above. By Lemma~\ref{lem:moving}(a), applied with $L=F_Q$,
$r=1$, and $b=1$, there is $\chi_Q\in H^1(F_Q,\Z/p)$ with
$\chi_Q|_{F_\wp}=\psi$. If $\chi|_{F_Q}=m\chi_Q$ with $m\in\Fpx$, then
$\psi=m^{-1}\chi|_{F_\wp}$ lies in the countable set, a contradiction.
\end{proof}

The same argument applies at every closed point $Q$ of a model that lies on a
single component and satisfies $\alpha_{F_Q}=0$. The following proposition gives
the correct statement, on models whose reduction graph is a tree. For $F=K(t)$,
every model obtained from $\PP^1_{\mathcal{O}_K}$ by blowing up closed points,
with $(\Xc_s)_{\mathrm{red}}$ a strict normal crossings divisor, has this
property (Lemma~\ref{lem:tree}(b)).

\begin{proposition}\label{prop:closed-points-compat}
Let $p$ be odd, let $K$ be a finite extension of $\Qp$, let $F$ be a function
field in one variable over $K$, and let $D$ be a central division algebra of
degree $p$ over $F$ with class $\alpha$. Let $\Xc$ be a model of $F$ on which
$\mathcal{D}_\alpha$ has strict normal crossings and whose reduction graph is a
tree. Let $S$ be a finite set of closed points of $\Xc$, and let
$\chi_Q\in\Spl(\alpha,F_Q)$ for $Q\in S$. The following are equivalent.
\begin{enumerate}
\item There is $\chi\in\Spl(\alpha,F)$ with $\chi|_{F_Q}\in\Fpx\chi_Q$ for every
  $Q\in S$.
\item For every component $E$ of $\Xc_s$, there is $\psi_E\in\Spl(\alpha,F_E)$
  with $\chi_Q|_{F_\wp}\in\Fpx\,\psi_E|_{F_\wp}$ for every $Q\in S\cap E$, where
  $\wp=(Q,E)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Assume (a). Set $\psi_E=\chi|_{F_E}$. Let $Q\in S\cap E$ and $\wp=(Q,E)$, and
write $\chi|_{F_Q}=m\chi_Q$. By Lemma~\ref{lem:patching-fields}(b),
$\chi_Q|_{F_\wp}=m^{-1}\chi|_{F_\wp}=m^{-1}\psi_E|_{F_\wp}$. This gives (b).

Assume (b). We follow the proof of Theorem~\ref{thm:lgp}, with $\chi_Q$ fixed
for $Q\in S$. For each component $E$, Proposition~\ref{prop:patches} gives a
non-empty affine open subset $U_E\subseteq E$ that meets no other component, and
$\chi_E\in\Spl(\alpha,F_{U_E})$ with $\chi_E|_{F_E}=\psi_E$. Let
$\Pcal=(\Xc_s\smallsetminus\bigcup_EU_E)\cup S$. It is a finite set of closed
points that contains all nodes and meets every component, and
$E\smallsetminus\Pcal=U_E\smallsetminus S$. Set $U'_E=U_E\smallsetminus S$. Then
$F_{U_E}\subseteq F_{U'_E}$ (see the proof of Lemma~\ref{lem:glue}), and we replace $\chi_E$ by its restriction to
$F_{U'_E}$. For every branch $\wp=(Q,E)$ with $Q\in\Pcal$,
Lemma~\ref{lem:patching-fields}(c) gives $\chi_E|_{F_\wp}=\psi_E|_{F_\wp}$.

By Theorem~\ref{thm:A}, $\alpha$ is cyclic, hence so is $\alpha_{F_Q}$ for
every closed point $Q$. Every branch field is a two-dimensional local field
(Lemma~\ref{lem:multiplicities}), hence $\Spl(\alpha,F_\wp)$ is chain-connected
by Theorem~\ref{thm:D}(a). For $Q\in\Pcal\smallsetminus S$,
Proposition~\ref{prop:matching} gives $\chi_Q\in\Spl(\alpha,F_Q)$ with
$\chi_Q|_{F_\wp}\in\Fpx\psi_E|_{F_\wp}$ for every branch $\wp=(Q,E)$. For
$Q\in S$, this holds by (b). Thus, for every branch $\wp=(Q,E)$ with
$Q\in\Pcal$, there is $m_\wp\in\Fpx$ with $\chi_Q|_{F_\wp}=m_\wp\chi_E|_{F_\wp}$. If $\chi_E|_{F_\wp}=0$, we take $m_\wp=1$.

Let $\Gamma'$ be the graph with vertex set $\Pcal\sqcup\{U'_E\}$ and one edge
$\wp=(Q,E)$ joining $Q$ and $U'_E$ for each branch at a point of $\Pcal$. It has
the same cycles as the reduction graph (Lemma~\ref{lem:same-cycles}), hence it
is a tree. Choose a vertex of $\Gamma'$ and give it the scalar $1$. Propagating along the edges, we obtain $\lambda_Q,\lambda_E\in
\Fpx$ with $\lambda_Qm_\wp=\lambda_E$ for every edge $\wp=(Q,E)$. Then the
characters $\lambda_Q\chi_Q$ and $\lambda_E\chi_E$ agree on every $F_\wp$. By
Proposition~\ref{prop:hhk-chars}, there is $\chi\in H^1(F,\Z/p)$ with
$\chi|_{F_Q}=\lambda_Q\chi_Q$ for $Q\in\Pcal$ and
$\chi|_{F_{U'_E}}=\lambda_E\chi_E$ for every $E$. These restrictions split
$\alpha$, since $\Spl$ is stable under $\Fpx$ (Lemma~\ref{lem:G-subgroup}(g)).
By Lemma~\ref{lem:glue},
$\chi\in\Spl(\alpha,F)$. For $Q\in S$, we have $\chi|_{F_Q}=\lambda_Q\chi_Q$.
\end{proof}

By Example~\ref{ex:closed-points}, condition (b) can fail, since
$H^1(F_E,\Z/p)$ is countable and $\Spl(\alpha,F_Q)$ can restrict to uncountably
many lines in $H^1(F_\wp,\Z/p)$. On a model whose reduction graph has cycles, the
scalars $m_\wp$ at the points of $S$ cannot be changed, and the proof above needs
the class of the cochain $(m_\wp)$ to vanish modulo cochains supported on
flexible branches at points outside $S$. Whether (b) implies (a) on such models is Question~\ref{q:prescribed}(b).

\section{Open problems}\label{sec:open}

This section collects questions that the methods of this paper leave open. The
first question
concerns classes of period $p$ and index $p^2$ over the fields of
Theorem~\ref{thm:A}. We reduce it to a statement about pairs of classes over
two-dimensional local fields (Theorem~\ref{thm:conditional-symbol}). The other
questions concern other base fields and explicit constructions. Every central
division algebra of degree $2$ is cyclic, and so is every central division
algebra of degree $3$ \cite{Wedderburn1921}. Haile's proof of
the latter holds over every field \cite[pp.~318--319]{Haile1989}. Every central division
algebra of degree $5$ is cyclic \cite{BelmansVandenBergh2026}. Hence, the questions below on
cyclicity in a fixed prime degree concern degrees at least $7$.

If $\zeta_p$ lies in a field $L$ of characteristic different from $p$, we use
$\kum(a)$ and $(a,b)_\zeta=(\kum(a),b)$ as in Definition~\ref{def:spl}(d).
Every class of a cyclic algebra of degree $p$ over $L$ has this form. The symbol $(a,b)_\zeta$ is bimultiplicative, and it vanishes if $a$
or $b$ lies in $L^{\times p}$.

\subsection{Symbol length}\label{ssec:open-symbol}

Let $K$ be a finite extension of $\Qp$, and let $F$ be a function field in one
variable over $K$. Every class $\alpha\in\Br(F)[p]$ has index $1$, $p$, or
$p^2$ \cite[Thm.~1]{ParimalaSuresh2014}, and index $p^2$ occurs
(Theorem~\ref{thm:linkage-fails}). By Theorem~\ref{thm:A}, the classes of
index at most $p$ are the classes $(\chi,b)$ of cyclic algebras of degree $p$.

\begin{question}\label{q:symbol-length}
Let $K$ be a finite extension of $\Qp$ with $\zeta_p\in K$, and let $F$ be a
function field in one variable over $K$.
\begin{enumerate}
\item Is every class in $\Br(F)[p]$ a sum of two classes of cyclic algebras of
  degree $p$?
\item Is every central division algebra of period $p$ and index $p^2$ over $F$
  isomorphic to a tensor product of two cyclic algebras of degree $p$, and hence
  a $(\Z/p)^2$-crossed product?
\end{enumerate}
\end{question}

For a prime $\ell\neq p$ with $\mu_\ell\subset F$, Suresh proved that every class
in $\Br(F)[\ell]$ is a sum of two symbols \cite{Suresh2010}. Brussel and Tengan
showed that every division algebra of prime period $\ell\neq p$ over $F$ is a
crossed product \cite{BrusselTengan2014}, and, for curves over $\Qp$, Brussel, McKinnie, and Tengan
determined the cyclic length of the prime-to-$p$ part of $\Br(F)$
\cite{BMT2016}. Auel, Brussel, Garibaldi, and Vishne ask for bounds on the
number of symbols needed for classes of period $p$ and index $p^2$ over general
fields \cite[Problem~3.6]{ABGV2011}. Parts (a) and (b) are equivalent, by the
next two lemmas.

\begin{lemma}\label{lem:two-symbols}
Let $F$ be a field, let $\alpha\in\Br(F)$ have index $p^2$, and let $D$ be the division algebra with class $\alpha$. Let
$\chi_1,\chi_2\in H^1(F,\Z/p)$ and $b_1,b_2\in F^\times$ satisfy
$\alpha=(\chi_1,b_1)+(\chi_2,b_2)$. Then $\chi_1$ and $\chi_2$ are non-zero,
the cyclic algebras $D_1$ and $D_2$ of degree $p$ with classes
$(\chi_1,b_1)$ and $(\chi_2,b_2)$ are division algebras, $D\cong
D_1\otimes_FD_2$, and $F(\chi_1)\otimes_FF(\chi_2)$ is a maximal subfield of
$D$ that is Galois over $F$ with group $(\Z/p)^2$.
\end{lemma}

\begin{proof}
The index of each $(\chi_i,b_i)$ divides $p$. If it is $1$ for some $i$, then
$\alpha$ is the class of a cyclic algebra of degree $p$, and
$\ind(\alpha)\le p$. Hence, both indices are $p$, $\chi_1$ and $\chi_2$ are
non-zero, and $D_1$ and $D_2$ are division algebras of degree $p$. The algebras
$D$ and $D_1\otimes_FD_2$ are Brauer equivalent and both have degree $p^2$,
hence they are isomorphic. If $\chi_1$ and $\chi_2$ generated the same subgroup
of $H^1(F,\Z/p)$, then the field $F(\chi_1)$ of degree $p$ would split
$\alpha$, which contradicts $\ind(\alpha)=p^2$. Hence,
$F(\chi_1)\otimes_FF(\chi_2)$ is a field, Galois over $F$ with group
$(\Z/p)^2$. Under $D\cong D_1\otimes_FD_2$, it is the commutative subalgebra
generated by $F(\chi_1)\subset D_1$ and $F(\chi_2)\subset D_2$. Its degree over
$F$ is $p^2=\deg D$, hence it is a maximal subfield of $D$.
\end{proof}

\begin{lemma}\label{lem:symbol-length-equiv}
Let $K$ be a finite extension of $\Qp$, and let $F$ be a function field in one
variable over $K$. Then every class in $\Br(F)[p]$ is a sum of two classes of
cyclic algebras of degree $p$ if and only if every central division algebra of
period $p$ and index $p^2$ over $F$ is isomorphic to a tensor product of two
cyclic algebras of degree $p$.
\end{lemma}

\begin{proof}
Assume the first condition, and let $D$ be a central division algebra of period
$p$ and index $p^2$ over $F$, with class $\alpha$. Write
$\alpha=(\chi_1,b_1)+(\chi_2,b_2)$. By Lemma~\ref{lem:two-symbols}, $D$ is
isomorphic to a tensor product of two cyclic algebras of degree $p$.

Conversely, assume the second condition, and let $\alpha\in\Br(F)[p]$. The
index of $\alpha$ is $1$, $p$, or $p^2$ \cite[Thm.~1]{ParimalaSuresh2014}. If
it is $1$, then $\alpha=(\chi,1)+(\chi,1)$ where $\chi\neq0$ is the character of
$F$ given by the unramified extension of degree $p$ of the algebraic closure of
$K$ in $F$. If it is $p$, then $\alpha$ is the
class of a cyclic algebra $(\chi,b)$ of degree $p$, by Theorem~\ref{thm:A} and
\cite[Prop.~2.5.3]{GilleSzamuely2017}, and $\alpha=(\chi,b)+(\chi,1)$. If the index is $p^2$, then $\alpha\neq0$ has
period $p$, and the division algebra with class $\alpha$ is isomorphic to
$D_1\otimes_FD_2$ with $D_1$ and $D_2$ cyclic of degree $p$. Thus,
$\alpha$ is the sum of the classes of $D_1$ and $D_2$.
\end{proof}

Two classes of index $p$ over $F$ need not have a common splitting field of
degree $p$ (Theorem~\ref{thm:linkage-fails}), hence a positive answer cannot
come from a global common slot. The proof of Theorem~\ref{thm:A} glues splitting
characters, and this needs the local characters to agree exactly on every
branch. To write $\alpha$ as a sum of two cyclic classes, it suffices to glue
central simple algebras of degree $p$, and these need to agree on the branches
only up to isomorphism. The scalars in $\Fpx$ of Theorem~\ref{thm:D}(b) then
play no role. The local input becomes the following property of the branch
fields.

\begin{definition}\label{def:LK}
Let $L$ be a field, and let $p$ be a prime different from the characteristic of
$L$. The field $L$ satisfies \hyp{LK} if, for all $\beta_1,\beta_2\in\Br(L)[p]$,
there is a non-zero $\chi\in\Spl(\beta_1,L)\cap\Spl(\beta_2,L)$.
\end{definition}

By Theorem~\ref{thm:linkage-fails}, the fields $F$ of Theorem~\ref{thm:A} do not
satisfy \hyp{LK}. A model as in the following theorem exists by
Lemma~\ref{lem:models} and Theorem~\ref{thm:cleaning}.

\begin{theorem}\label{thm:conditional-symbol}
Let $K$ be a finite extension of $\Qp$ with $\zeta_p\in K$, let $F$ be a function
field in one variable over $K$, and let $\alpha\in\Br(F)[p]$. Let $\Xc$ be a
regular projective model of $F$ over $\mathcal{O}_K$ on which $\cD_\alpha$ is a
strict normal crossings divisor, and such that $\alpha$ is clean
at every closed point of $\Xc$. Assume that the branch field $F_\wp$ satisfies
\hyp{LK} for every branch $\wp$ of $\Xc_s$.
\begin{enumerate}
\item There are $\chi_1,\chi_2\in H^1(F,\Z/p)$ and $b_1,b_2\in F^\times$ such that
  $\alpha=(\chi_1,b_1)+(\chi_2,b_2)$.
\item If $\ind(\alpha)=p^2$, let $D$ be the division algebra with class $\alpha$,
  and let $D_i$ be the cyclic algebra with class $(\chi_i,b_i)$ for $i=1,2$. Then
  $D_1$ and $D_2$ are division algebras of degree $p$, $D\cong
  D_1\otimes_FD_2$, and $F(\chi_1)\otimes_FF(\chi_2)$ is a maximal subfield of
  $D$ that is Galois over $F$ with group $(\Z/p)^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
On each component $E$ of $\Xc_s$, the class $\alpha_{F_E}$ is a sum
of two symbols, and we approximate one of them by a global cyclic class
$\gamma^{(E)}$. At a closed point, \hyp{LK} gives a splitting character of
$\alpha$ that also splits the restrictions of the classes $\gamma^{(E)}$ to the
branches, and this produces a cyclic class at the point that agrees with every
$\gamma^{(E)}$ on the branches. Central simple algebras of degree $p$ with these
local classes patch to a class $\gamma$ of index at most $p$, and the local
choices make $\alpha-\gamma$ of index at most $p$ everywhere. Theorem~\ref{thm:A}
then shows that $\gamma$ and $\alpha-\gamma$ are cyclic.

Since $\zeta_p\in K\subseteq F$, every field $L$ containing $F$ has $\zeta_p\in
L$, and $L^{\times p}$ is open in $L^\times$ when $L$ is a complete discretely
valued field of characteristic~$0$ (Hensel's lemma). For a non-zero $\chi\in
H^1(L,\Z/p)$ and $\beta\in\Br(L)$, the class $\beta$ is split by $L(\chi)$ if
and only if $\beta=(\chi,c)$ for some $c\in L^\times$, and $(\chi,c)=0$ if and
only if $c$ is a norm from $L(\chi)$
\cite[Cor.~4.7.4, Cor.~4.7.5]{GilleSzamuely2017}. In particular, $(\chi,c)=0$
for $c\in L^{\times p}$.

Step 1. Let $L$ be a complete discretely
valued field of characteristic $0$ with $\zeta_p\in L$, whose residue field
$\kappa$ has characteristic $p$ and satisfies $[\kappa:\kappa^p]=p$. Let $\pi$ be
a uniformizer of $L$, and let $v\in\mathcal{O}_L^\times$ with $\bar
v\notin\kappa^p$. We show that every $\beta\in\Br(L)[p]$ can be written
\begin{equation}\label{eq:16.two-symbols}
  \beta=(v,w)_\zeta+(\pi,c)_\zeta\qquad\text{with } w,c\in L^\times.
\end{equation}
Since $\bar v$ is a $p$-basis of $\kappa$, we have $\Omega^1_\kappa=\kappa\dlog\bar v$
and $\Omega^2_\kappa=0$. We use the Kummer filtration $\fil^iH^2$ of Definition~\ref{def:levels},
viewed in $H^2(L,\Z/p(2))$, and Kato's description of its graded pieces
\cite[4.1(6), (4.2.1)--(4.2.3)]{Kato1989}. Under the identification
$\Z/p(1)\cong\Z/p$ given by $\zeta_p$, the symbol $\{a,b\}$ corresponds to
$(a,b)_\zeta$ (Definition~\ref{def:levels}). Since $\{w,v\}=\{v,w^{-1}\}$ and
the symbols are bimultiplicative, it suffices to show that $\beta$ is a sum of
symbols of the forms $\{x,v\}$ and $\{x,\pi\}$. Let $e'=pe/(p-1)$, where
$e=v_L(p)$, which is an integer since $\zeta_p\in L$.
\begin{itemize}[labelindent=\parindent,leftmargin=*]
\item Modulo $\fil^1$, every class is $\rho(a)+\{\rho(b),\pi\}$ with
  $a\in\Omega^2_{\kappa,\log}$ and $b\in\Omega^1_{\kappa,\log}$, where
  $\rho(\dlog\bar r)=\{r\}$ for $r\in\mathcal{O}_L^\times$
  \cite[(4.2.1)]{Kato1989}. Here $a=0$, and $b$ is a sum of forms $\dlog\bar r$.
  Hence, every class is congruent to some $\{r,\pi\}$ modulo $\fil^1$.
\item Let $0<i<e'$. If $p\nmid i$, then $\fil^i/\fil^{i+1}$ is the image of
  $\Omega^1_\kappa$ under $\bar x\dlog\bar y\mapsto\{1+\pi^ix,y\}$
  \cite[(4.2.2)]{Kato1989}. Since every form is $\bar x\dlog\bar v$, every class
  in $\fil^i$ is congruent to some $\{1+\pi^ix,v\}$ modulo $\fil^{i+1}$. If
  $p\mid i$, then $\fil^i/\fil^{i+1}$ is the image of
  $\Omega^1_\kappa/Z_1\Omega^1_\kappa\oplus\kappa/\kappa^p$ under
  $(a,\bar x)\mapsto\rho_i(a)+\{1+\pi^ix,\pi\}$ \cite[(4.2.2)]{Kato1989}. Since
  $\Omega^2_\kappa=0$, we have $Z_1\Omega^1_\kappa=\Omega^1_\kappa$, and every
  class in $\fil^i$ is congruent to some $\{1+\pi^ix,\pi\}$ modulo $\fil^{i+1}$.
\item By \cite[4.1(2), 4.1(6)]{Kato1989}, $\fil^{e'}$ is generated by the image of
  Kato's lifting $\iota\colon\Br(\kappa)[p]\to H^2(L,\Z/p(2))$ and by the classes
  $\{\iota(\psi),\pi\}$ with $\psi\in H^1(\kappa,\Z/p)$. By
  \cite[(4.2.3)]{Kato1989}, $\iota$ sends the class of $\bar x\dlog\bar v$ to
  $\{1+(\zeta_p-1)^px,v\}$, and $\iota(\psi)$ is the Kummer character of an
  element $1+(\zeta_p-1)^px'$. Hence, every class in $\fil^{e'}$ is a sum
  $\{1+(\zeta_p-1)^px,v\}+\{1+(\zeta_p-1)^px',\pi\}$.
\end{itemize}
Subtracting one symbol at each level, from $\fil^0$ up to $\fil^{e'}$, writes
$\beta$ as a sum of symbols of the two forms, and~\eqref{eq:16.two-symbols}
follows.

Step 2. Let $E$ be a component of
$\Xc_s$. The field $F_E$ is a complete discretely valued field of
characteristic~$0$, and its residue field $\kappa(E)$ is a function field in one
variable over a finite field, hence $[\kappa(E):\kappa(E)^p]=p$. By Step~1,
$\alpha_{F_E}=(v_E,w_E)_\zeta+(\pi_E,c_E)_\zeta$ for some $v_E,w_E,\pi_E,c_E\in
F_E^\times$. Since $F$ is dense in $F_E$ and $F_E^{\times p}$ is open, there are
$a_E,b_E\in F^\times$ with $a_E/\pi_E$ and $b_E/c_E$ in $F_E^{\times p}$. Set
\[
  \gamma^{(E)}=(a_E,b_E)_\zeta\in\Br(F).
\]
Then $\gamma^{(E)}_{F_E}=(\pi_E,c_E)_\zeta$, and
$(\alpha-\gamma^{(E)})_{F_E}=(v_E,w_E)_\zeta$ has index at most $p$.

Let $A_E$ be a central simple $F$-algebra of degree $p^2$ with class
$\alpha-\gamma^{(E)}$, which exists since this class has period dividing $p$
and index dividing $p^2$ \cite[Thm.~1]{ParimalaSuresh2014}. Let $H_E$ be the
generalized Severi--Brauer variety of right ideals of $A_E$ of dimension $p\cdot
p^2$. For a field $L\supseteq F$, the set $H_E(L)$ is non-empty if and only if
$\ind((A_E)_L)$ divides $p$ (see the proof of \cite[Thm.~5.1]{HHK2009}). Thus,
$H_E(F_E)\neq\emptyset$. By \cite[Prop.~5.8]{HHK2015}, there is a non-empty
affine open subset $U_E\subset E$ that meets no other component of $\Xc_s$, with
$H_E(F_{U_E})\neq\emptyset$. Hence,
\begin{equation}\label{eq:16.UE}
  \ind\bigl((\alpha-\gamma^{(E)})_{F_{U_E}}\bigr)\le p.
\end{equation}

Step 3. Let $\Pcal_0$ be the set of closed points of
$\Xc_s$ that lie in no $U_E$. It is finite, and it contains every closed point
that lies on two components. By \cite[Prop.~6.6]{HH2010}, there is a finite
morphism $f\colon\Xc\to\PP^1_{\mathcal{O}_K}$ such that $\Pcal_0$ lies over the
point $\infty$ of the closed fiber of $\PP^1_{\mathcal{O}_K}$. Let $\Pcal$ be
the set of points of $\Xc_s$ over this point $\infty$, a finite set of closed
points, and let $\Ucal$ be the set of connected components of
$\Xc_s\smallsetminus\Pcal$. Each $U\in\Ucal$ lies in a unique component $E$, and
then $U\subseteq U_E$. Each $Q\in\Pcal\smallsetminus\Pcal_0$ lies in $U_E$ for a
unique component $E$, and it lies on no other component. As in the proof of
Lemma~\ref{lem:glue}, $F_{U_E}\subseteq F_U$ and $F_{U_E}\subseteq F_Q$,
compatibly with $F$, in these two cases.

For $U\in\Ucal$ contained in $E$, set $\gamma_U=\gamma^{(E)}_{F_U}$. For
$Q\in\Pcal\smallsetminus\Pcal_0$ lying on $E$, set $\gamma_Q=\gamma^{(E)}_{F_Q}$.
By~\eqref{eq:16.UE}, $\ind(\alpha_{F_\xi}-\gamma_\xi)\le p$ for each such
$\xi$, and $\ind(\gamma_\xi)\le p$ since $\gamma^{(E)}$ is cyclic of degree $p$.

Step 4. Let $Q\in\Pcal_0$, and let
$\wp_1,\dots,\wp_r$ be the branches of $\Xc_s$ at $Q$, with $\wp_i$ on the
component $E_i$. Thus, $r\le2$, and $E_1\neq E_2$ if $r=2$. Set
$g_i=\gamma^{(E_i)}_{F_{\wp_i}}$. By \hyp{LK} for $F_{\wp_i}$, there is a
non-zero $\psi_i\in\Spl(\alpha,F_{\wp_i})\cap\Spl(g_i,F_{\wp_i})$. Since
$\alpha$ is clean at $Q$, the class $\alpha_{F_Q}$ is cyclic
(Lemma~\ref{lem:localcyc-model} and Theorem~\ref{thm:localcyc}). Every branch field is a two-dimensional local field
(Lemma~\ref{lem:multiplicities}), hence $\Spl(\alpha,F_{\wp_i})$ is
chain-connected by Theorem~\ref{thm:D}(a). By Proposition~\ref{prop:matching},
there is $\chi_Q\in\Spl(\alpha,F_Q)$ with $\chi_Q|_{F_{\wp_i}}\in\Fpx\psi_i$ for
each $i$. In particular, $\chi_Q\neq0$, and $\chi_Q|_{F_{\wp_i}}$ is non-zero and
splits $g_i$. Hence, $\alpha_{F_Q}=(\chi_Q,c)$ for some $c\in F_Q^\times$, and
$g_i=(\chi_Q|_{F_{\wp_i}},c_i)$ for some $c_i\in F_{\wp_i}^\times$.

The fields $F_{\wp_i}$ are the completions of $F_Q$ at the discrete valuations
defined by the distinct components $E_i$ through $Q$, and these valuations are
inequivalent. By the approximation theorem for finitely many inequivalent
valuations, and since $F_{\wp_i}^{\times p}$ is open in $F_{\wp_i}^\times$,
there is $c'\in F_Q^\times$ with $c'/c_i\in F_{\wp_i}^{\times p}$ for each $i$.
Set $\gamma_Q=(\chi_Q,c')$. Then
\[
  (\gamma_Q)_{F_{\wp_i}}=(\chi_Q|_{F_{\wp_i}},c')=(\chi_Q|_{F_{\wp_i}},c_i)=g_i,
  \qquad \alpha_{F_Q}-\gamma_Q=(\chi_Q,c/c'),
\]
and both $\gamma_Q$ and $\alpha_{F_Q}-\gamma_Q$ have index at most $p$.

Step 5. Let $Q\in\Pcal$, let $U\in\Ucal$, and let $\wp$ be a
branch at $Q$ on the closure of $U$, so that $U$ and $\wp$ lie on the same
component $E$. Then
\[
  (\gamma_Q)_{F_\wp}=\gamma^{(E)}_{F_\wp}=(\gamma_U)_{F_\wp},
\]
by Step~4 if $Q\in\Pcal_0$, and by definition otherwise. For each
$\xi\in\Pcal\cup\Ucal$, the class $\gamma_\xi$ has index dividing $p$, hence it is
the class of a central simple $F_\xi$-algebra $B_\xi$ of degree $p$. For $Q$,
$U$, and $\wp$ as above, $B_Q\otimes F_\wp$ and $B_U\otimes F_\wp$ are Brauer
equivalent and of the same degree, hence isomorphic. Choose such an isomorphism
for every branch at a point of $\Pcal$. The morphism $f$ and $S'=\{\infty\}\subset\PP^1_k$, where $k$ is the residue
field of $K$, satisfy Hypothesis~6.1 of \cite{HH2010}, since $\Pcal$ contains
every point that lies on two components. By \cite[Thm.~6.4, Thm.~7.1(vi)]{HH2010},
there is a central simple $F$-algebra $B$ of degree $p$ with
$B\otimes_FF_\xi\cong B_\xi$ for every $\xi\in\Pcal\cup\Ucal$. Let
$\gamma\in\Br(F)$ be its class. Then $\ind(\gamma)\le p$, and
$\gamma_{F_\xi}=\gamma_\xi$ for every $\xi$.

Step 6. The data $f$, $\Pcal$, and $\Ucal$
are as in \cite[Notation~3.5]{HHK2009}. By \cite[Thm.~5.1]{HHK2009},
\[
  \ind(\alpha-\gamma)=\operatorname{lcm}_{\xi\in\Pcal\cup\Ucal}
  \ind\bigl(\alpha_{F_\xi}-\gamma_\xi\bigr).
\]
Each term divides $p$, by Steps~3 and~4. Hence, $\ind(\alpha-\gamma)$ divides
$p$.

Step 7. Each of $\gamma$ and $\alpha-\gamma$ is $0$ or the
class of a division algebra of degree $p$. By Theorem~\ref{thm:A}, such a
division algebra is cyclic, hence isomorphic to a cyclic algebra $(\chi,b)$
\cite[Prop.~2.5.3]{GilleSzamuely2017}. Since $(0,b)=0$, this proves~(a).

Part (b) follows from (a) and Lemma~\ref{lem:two-symbols}.
\end{proof}

Thus, if every two-dimensional local field containing $\zeta_p$ satisfies
\hyp{LK}, then Question~\ref{q:symbol-length} has a positive answer. The proof
uses \hyp{LK} only at the finitely many points of $\Pcal_0$, and there only for
the pairs $(\alpha_{F_\wp},\gamma^{(E)}_{F_\wp})$, in which
$\gamma^{(E)}_{F_\wp}$ is split by the Kummer character of $a_E$.

Let $L$ be a two-dimensional local field. Period equals index in $\Br(L)$, by a
theorem of Chipchakov \cite[Thm.~2.3, Prop.~5.2]{Chipchakov2022}. Thus,
\hyp{LK} is a statement about pairs of classes of index $p$. By the next
lemma, it is a statement about subgroups of $\Br(L)[p]$ generated by two
elements.

\begin{lemma}\label{lem:LK-subgroup}
Let $L$ be a field, and let $\beta_1,\beta_2,\beta'_1,\beta'_2\in\Br(L)[p]$.
Assume that $\beta_1$ and $\beta_2$ generate the same subgroup of $\Br(L)$ as
$\beta'_1$ and $\beta'_2$. Then
$\Spl(\beta_1,L)\cap\Spl(\beta_2,L)=\Spl(\beta'_1,L)\cap\Spl(\beta'_2,L)$.
\end{lemma}

\begin{proof}
For $\chi\in H^1(L)$, the classes that vanish over $L(\chi)$ form a subgroup of
$\Br(L)$. Hence, $\chi$ lies in $\Spl(\beta_1,L)\cap\Spl(\beta_2,L)$ if and only
if every element of the subgroup generated by $\beta_1$ and $\beta_2$ vanishes
over $L(\chi)$. The same holds for $\beta'_1$ and $\beta'_2$.
\end{proof}

The case of a cyclic subgroup rests on
Proposition~\ref{prop:2dlf-cyclic}, and it does not follow formally from the
equality of period and index.

\begin{lemma}\label{lem:LK-cyclic}
Let $L$ be a two-dimensional local field, and let $\beta_1,\beta_2\in\Br(L)[p]$
generate a cyclic subgroup of $\Br(L)$. Then there is a non-zero
$\chi\in\Spl(\beta_1,L)\cap\Spl(\beta_2,L)$.
\end{lemma}

\begin{proof}
Let $\beta_0$ generate the subgroup. If $\beta_0\neq0$, then
$\Spl(\beta_0,L)$ is non-empty by Proposition~\ref{prop:2dlf-cyclic}, and its
elements are non-zero and lie in $\Spl(\beta_1,L)\cap\Spl(\beta_2,L)$. If
$\beta_0=0$, then every non-zero element of $H^1(L,\Z/p)$ will do, and
$H^1(L,\Z/p)\neq0$ by Theorem~\ref{thm:kato-fil}(c).
\end{proof}

We know of no pair without a common splitting character.

\begin{question}\label{q:linkage}
\begin{enumerate}
\item Let $K$ be a finite extension of $\Qp$, let $F$ be a function field in one
  variable over $K$, and let $\alpha,\beta\in\Br(F)$ have index $p$, with
  $\ind(i\alpha+\beta)\le p$ for every $i\in\Fp$. Is
  $\Spl(\alpha,F)\cap\Spl(\beta,F)$ non-empty?
\item Let $L$ be a two-dimensional local field that contains $\zeta_p$, and let
  $\beta_1,\beta_2\in\Br(L)[p]$ generate a subgroup of order $p^2$. Is there a
  non-zero $\chi\in\Spl(\beta_1,L)\cap\Spl(\beta_2,L)$?
\end{enumerate}
\end{question}

Part (a) asks whether the necessary condition of
Remark~\ref{rem:no-linkage-route} is sufficient.

\begin{proposition}\label{prop:finite-length}
Let $K$ be a finite extension of $\Qp$ with $\zeta_p\in K$, and let $F$ be a
function field in one variable over $K$. There is an integer $M(p)$, depending
only on $p$, such that every class in $\Br(F)[p]$ is a sum of at most $M(p)$
classes of cyclic algebras of degree $p$.
\end{proposition}

\begin{proof}
Since $\mu_p\subset F$, we have $\Br(F)[p]\cong H^2(F,\mu_p^{\otimes2})$, and
symbols are classes of cyclic algebras of degree $p$. For every field
$L\supseteq F$, every class in $H^1(L,\mu_p)$ is split by an extension of degree
at most $p$. Hence, Krashen's theorem \cite[Thm.~4.2]{Krashen2016}, applied in
degree $2$, bounds the symbol length of a class in $H^2(F,\mu_p^{\otimes2})$ in
terms of $p$ and the index of the class. The index of every class in
$\Br(F)[p]$ divides $p^2$ \cite[Thm.~1]{ParimalaSuresh2014}.
\end{proof}

The bound $M(p)$ is not explicit.

\subsection{Other base fields}\label{ssec:open-fields}

Theorem~\ref{thm:quasifinite} treats degree $p$ over function fields in one
variable over complete discretely valued fields of characteristic $0$ with
quasi-finite residue field. For degrees $\ell\neq p$, we use Hu's
theorem, which needs a further hypothesis on the residue field.

\begin{question}\label{q:quasifinite-ell}
Let $K$ be a complete discretely valued field of characteristic $0$ whose
residue field $k$ is quasi-finite of characteristic $p$ and not a B1 field, let $F$ be a function
field in one variable over $K$, and let $\ell\ge7$ be a prime different from
$p$. Is every central division algebra of degree $\ell$ over $F$ cyclic?
\end{question}

Hu proves cyclicity in degree $\ell$ when $k$ is a perfect B1 field, where B1
means that $\Br(C)=0$ for every proper regular integral curve $C$ over $k$
\cite[Def.~2.2, Cor.~3.12]{Hu2013}. Every algebraic extension of a finite field
is B1 \cite[Ex.~2.3]{Hu2013}, hence the answer is yes when $k$ is algebraic over
$\Fp$. Hu's argument splits the ramification of $\alpha$ on a regular proper
model $\Xc$ of $F$ and concludes because $\Br(\Xc)=0$ \cite[Cor.~2.5]{Hu2013}.
A quasi-finite field need not be B1.

\begin{example}\label{ex:hahn}
Let $k=\Fp((t^{\Q}))$ be the field of Hahn series with rational exponents and
well-ordered support. Then $k$ is quasi-finite and not a B1 field.
\end{example}

\begin{proof}[Verification]
The field $k$ is perfect, and $\Fpbar((t^{\Q}))$ is algebraically closed \cite[Cor.~4]{Poonen1993}.
An element of $\Fpbar((t^{\Q}))$ that is algebraic over $k$ has finitely many
conjugates under the Frobenius acting on coefficients, hence its coefficients
lie in a finite field. Thus, $\Gal(k)\cong\Gal(\Fpbar/\Fp)\cong\widehat{\Z}$, and
$k$ is quasi-finite. The field $k$ is complete for a valuation of rank one, and
$0<|t|<1$. Let $E$ be the Tate curve over $k$ with parameter $t$, the elliptic
curve whose function field is the field of $t$-periodic meromorphic functions
over $k$ \cite[\S2, IV]{Roquette1970}. Then
$E(\bar k)\cong\bar k^\times/t^{\Z}$ as Galois modules
\cite[\S2, V and Additional remarks~2, 3]{Roquette1970}. Since
$H^1(k,\bar k^\times)=0$ \cite[Ch.~X, \S1, Prop.~2, and \S3]{Serre1979} and
$\Br(k)=0$ \cite[Ch.~XIII, \S2, Prop.~5]{Serre1979},
this gives $H^1(k,E)\cong H^2(k,\Z)\cong\Q/\Z$. As $E(k)\neq\emptyset$, the
Hochschild--Serre spectral sequence gives $\Br(E)\cong H^1(k,E)$. Thus,
$\Br(E)[\ell]\neq0$ for every prime $\ell$, and $k$ is not B1.
\end{proof}

\begin{question}\label{q:charp-local}
Let $k$ be a finite field of characteristic $p$. Is every central division
algebra of degree $p$ over $\Frac k[[x,y]]$ cyclic?
\end{question}

In degree $\ell\neq p$, the answer is yes by Hu's theorem
\cite[Thm.~3.13]{Hu2013}. In degree $p$, every class in $\Br(F)[p]$ has
the form $[a,x)+[b,y)$ by~\eqref{eq:charp-forms}, since $\{x,y\}$ is a
$p$-basis of $F=\Frac k[[x,y]]$. Hence, its index divides $p^2$, and it can
equal $p^2$ (Theorem~\ref{thm:linkage-fails}).

The proof of Theorem~\ref{thm:C} cleans $\alpha$ on an embedded resolution of the
ramification locus together with $V(p)$ over $\Spec R$
(Theorem~\ref{thm:local-cleaning}), and then patches on the exceptional fiber
(Proposition~\ref{prop:local-patching} and Theorem~\ref{thm:lgp-local}). Over
$k[[x,y]]$, there is no divisor $V(p)$, every branch of the ramification locus
through the closed point can be wild, and its Swan conductor is not bounded.
Local cyclicity at clean points and the chain lemma are available in
characteristic $p$ (Theorems~\ref{thm:charp-localcyc} and~\ref{thm:charp-chain}),
and every cyclic class over a complete discretely valued field of characteristic
$p$ is flexible (Proposition~\ref{prop:as-flexible}). What is missing is a version of
Theorem~\ref{thm:local-cleaning} in characteristic $p$, in which the
non-proper branches through the closed point are treated as the wild horizontal
curves are in Theorem~\ref{thm:charp-cleaning}. We expect that the patching
step transfers as in the proof of Theorem~\ref{thm:cd4}, with $V(x)$ in place
of $V(p)$.

\begin{question}\label{q:residue}
Let $K$ be a complete discretely valued field of characteristic $0$ whose
residue field $k$ has characteristic $p$, and let $F$ be a function field in one
variable over $K$. Assume that $k$ is perfect but neither quasi-finite nor
algebraically closed, or that $k$ is imperfect with $[k:k^p]$ finite. Is every
central division algebra of degree $p$ over $F$ cyclic?
\end{question}

Examples are $K=\Frac W(k)$ with $k$ the perfect closure of $\Fp((x))$, and the
fraction field $K$ of the completion of the local ring of $\Zp[[x]]$ at the
prime ideal $(p)$, whose residue field is $\Fp((x))$. The case of an algebraically closed field $k$ is
Theorem~\ref{thm:K0}. For perfect $k$, we have
$\Br(k((u)))[p]\cong H^1(k,\Z/p)$ \cite[Ch.~XII, \S3, Thm.~2]{Serre1979},
since $\Br(k)[p]=0$, because $x\mapsto x^p$ is bijective on $\bar k^\times$.
This group is $\Z/p$ for quasi-finite $k$, and it vanishes for algebraically
closed $k$, which Theorem~\ref{thm:K0} uses. If the maximal pro-$p$ quotient of
$\Gal(k)$ has rank at least $2$, then $\Br(k((u)))[p]\cong H^1(k,\Z/p)$ has rank
at least $2$, and the proof of Proposition~\ref{prop:unramified-differences}
fails. That proof uses local class field theory for $k((u))$
\cite[Ch.~XIII]{Serre1979}, which requires $k$ to be quasi-finite.

If $k$ is imperfect, then the residue fields
$\kappa$ of the branch fields satisfy $\Omega^2_\kappa\neq0$, the graded pieces of
Kato's filtration are no longer described by a single $1$-form
\cite[4.1(3)--(5)]{Kato1989}, and cleanness (Definition~\ref{def:clean}) and
the cascades of \S\ref{sec:onewild} must be reformulated. Moreover, in
the proof of Lemma~\ref{lem:dvf-cyclic}, case~(b) of Tignol's theorem is then no
longer excluded, and case~(a) needs cyclicity of division algebras of degree $p$
over the function fields $\kappa(E)$ of the components, which have $p$-rank at
least $2$.

\begin{question}\label{q:perfectoid}
Let $K$ be a perfectoid field of characteristic $0$, for instance the completion
of $\Qp(\mu_{p^\infty})$, and let $F$ be a function field in one variable over
$K$. Is every central division algebra of degree $p$ over $F$ cyclic? Does the
period of every class in $\Br(F)[p]$ equal its index?
\end{question}

The absolute Galois group of $K$ is isomorphic to that of its tilt, a perfect
field of characteristic $p$ \cite[Thm.~1.3]{Scholze2012}, hence
$\mathrm{cd}_p(K)\le1$ \cite[Ch.~II, \S2.2, Prop.~3]{Serre2002} and
$\Br(K)[p]=0$. If $K$ is the completion of an algebraic extension $K_0$ of
$\Qp$, then Theorem~\ref{thm:henselian} covers the function fields over $K_0$,
but a class over $F$ need not come from a dense subfield with the same index.

Over $K$ itself, the valuation ring is not noetherian, hence there are no regular
models and no Swan conductors. At a valuation of $F$ that extends the
valuation of $K$ and has residue field transcendental over that of $K$, the
value group is $p$-divisible. A cyclic extension of degree $p$ of the
completion is then never totally ramified, and wild ramification appears as
defect. Tignol's analysis \cite{Tignol1990}, which gives
\hyp{Components}, assumes that there is no defect. Mehmeti's local--global
principle over Berkovich curves \cite[Thm.~3.11]{Mehmeti2019} can replace the
local--global principle of Harbater, Hartmann, and Krashen, but the patching of
$\Z/p$-characters in that setting has not been worked out.

\begin{question}\label{q:dim3}
Let $F$ be a function field in two variables over a finite field or over a
finite extension of $\Qp$. Is every central division algebra of prime degree
over $F$ cyclic?
\end{question}

Over a finite field, Lieblich proved that $\ind(\alpha)$ divides
$\per(\alpha)^2$ for every $\alpha\in\Br(F)$ \cite[Thm.~1.1]{Lieblich2015}. Over
a finite extension of $\Qp$, Antieau, Auel, Ingalls, Krashen, and Lieblich
proved $\ind(\alpha)\mid\per(\alpha)^5$ for periods prime to $p$
\cite[Thm.~1.1]{AAIKL2019}, and we know of no bound for classes of period
$p$. Theorem~\ref{thm:cd4} treats
$K((x))(y)$, a function field in one variable over $K((x))$, and there the
relevant discrete valuations have residue fields of characteristic~$0$. Its
proof uses that the reduction graph of a model of $\PP^1_{K[[x]]}$ is a tree,
which need not hold for models of other curves over $K((x))$.

Over a finite field, write $F=F_0(Y)$, where $F_0=\Fq(x)$ and $Y$ is a curve
over $F_0$. For every place $v$ of $F_0$, the function field $F_{0,v}(Y)$ of $Y$
over the completion $F_{0,v}$ is covered by Theorem~\ref{thm:B}. The obstruction
is global. Let $\alpha\in\Br(F)$ have prime index $\ell$ different from the
characteristic of $F$, let $\chi\in
H^1(F,\Z/\ell)$ be such that $F_{0,v}(Y)(\chi)$ splits
$\alpha$ for every $v$, and let $Y_\chi$ be the curve over $F_0$ with function
field $F(\chi)$. Then $\alpha_{F(\chi)}$ lies in the kernel of
$\Br(F_0(Y_\chi))[\ell]\to\prod_v\Br(F_{0,v}(Y_\chi))[\ell]$. When $Y_\chi(F_0)\neq\emptyset$,
this kernel is the $\ell$-torsion of the Tate--Shafarevich group of the Jacobian
of $Y_\chi$, by the argument of \cite[Ex.~2.3]{HKP2021}, which can be non-zero.
That argument uses $\mu_\ell$-coefficients, and for $\ell$ equal to the
characteristic even this description is not available. Over a finite extension of $\Qp$, three inputs are missing: cleaning
for classes on regular schemes of dimension $3$, a substitute for the analysis of
closed points (\S\S\ref{sec:rings}--\ref{sec:wildwild}) at closed points of a
regular scheme of dimension $3$, and patching over two-dimensional bases.

\begin{question}\label{q:global}
Let $F$ be a function field in one variable over a number field. Is every
central division algebra of prime degree over $F$ cyclic?
\end{question}

Let $D$ be a central division algebra of prime degree over $\Q(t)$. It is cyclic
over $\Q_v(t)$ for every finite place $v$, by Theorem~\ref{thm:A}, and over
$\mathbb{R}(t)$, since $\Br(\mathbb{R}(t))$ is $2$-torsion and quaternion algebras
are cyclic. One global character would have to match local ones at infinitely
many places, and we know no such local--global principle. The field $\Q$ is not
existentially closed in $\Q_3$, since $x^2=7$ has a solution in $\Q_3$ but not
in $\Q$, hence the transfer of Theorem~\ref{thm:henselian} does not reach
$\Q(t)$.

\begin{remark}\label{rem:non-corollaries}
Theorem~\ref{thm:B} is not obtained from Theorem~\ref{thm:A} by an
ultraproduct or Ax--Kochen--Ershov transfer from $\Qp(t)$ to $\Fp((s))(t)$ for
almost all $p$. The degree equals the residue characteristic, hence each $p$
gives a different first-order sentence. Also, being a division algebra over
$K(t)$ is not first-order in $K$, since it involves rational functions of
unbounded degree.
\end{remark}

\subsection{Explicit constructions}\label{ssec:open-explicit}

For $\ell\neq p$, Saltman's proof produces a single element $c\in F^\times$
such that $F(c^{1/\ell})$ splits $\alpha$ \cite[Thm.~4.6, Thm.~5.1]{Saltman2007}. For
$\ell=p$, such an element exists once Theorem~\ref{thm:A} is known. Indeed, if
$\alpha$ is the class of a cyclic division algebra $(\chi,b)$ of degree $p$,
then the element $z$ of its standard presentation satisfies $z^p=b$, hence
$F(b^{1/p})$ is a maximal subfield and splits $\alpha$.

\begin{question}\label{q:explicit}
Let $K$ be a finite extension of $\Qp$, let $F$ be a function field in one
variable over $K$, and let $\alpha\in\Br(F)$ have index $p$.
\begin{enumerate}
\item Is there an element $c\in F^\times\smallsetminus F^{\times p}$, described
  in terms of the ramification of $\alpha$ on a model of $F$, such that
  $F(c^{1/p})$ splits $\alpha$?
\item Is there a bound, depending only on $p$ and $e$, on the length $r$ of the
  chains in Theorem~\ref{thm:D}(a) over a two-dimensional local field $L$ with
  $e=v_L(p)$?
\end{enumerate}
\end{question}

For $\ell\neq p$, the local splitting data at the closed points of a model are
determined by the residues of $\alpha$, and Saltman assembles them into one
global radical. For $\ell=p$, the radicals at the closed points
(\S\S\ref{sec:onewild}--\ref{sec:wildwild}) are explicit, but they depend on
choices, and the cyclic splitting fields over a complete discretely valued field
are not determined by the ramification data. Our splitting character is
obtained by patching, and it is not explicit. For (b), the proof of
Theorem~\ref{thm:D}(a) reaches the leading level through the connectivity of a
graph on refined Swan conductors (Theorem~\ref{thm:nottingham}), proved with
commutators in the Nottingham group, and the argument gives no bound on the
number of steps.

By Corollary~\ref{cor:prescribed-exact}, splitting characters can be prescribed
exactly on one component, and on finitely many components if $\mu_p\subset K$.

\begin{question}\label{q:prescribed}
\begin{enumerate}
\item In Theorem~\ref{thm:prescribed}, let $r\ge2$, and assume that
  $\mu_p\not\subset K$. Can $\chi$ be chosen with $\chi|_{F_{E_i}}=\psi_i$ for
  each $i$?
\item In Proposition~\ref{prop:closed-points-compat}, drop the hypothesis that
  the reduction graph of $\Xc$ is a tree. Does condition (b) still imply
  condition (a)?
\end{enumerate}
\end{question}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Albert1929}
A.~Adrian Albert, \emph{A determination of all normal division algebras in
  sixteen units}, Trans. Amer. Math. Soc. \textbf{31} (1929), no.~2, 253--260.

\bibitem{Albert1933}
\bysame, \emph{Non-cyclic algebras of degree and exponent four}, Trans. Amer.
  Math. Soc. \textbf{35} (1933), no.~1, 112--121.

\bibitem{Albert1961}
\bysame, \emph{Structure of algebras}, revised ed., American Mathematical
  Society Colloquium Publications, vol.~24, American Mathematical Society,
  Providence, RI, 1961, Reprinted with corrections, 2003.

\bibitem{Amitsur1972}
S.~A. Amitsur, \emph{On central division algebras}, Israel J. Math. \textbf{12}
  (1972), no.~4, 408--420.

\bibitem{AAIKL2019}
Benjamin Antieau, Asher Auel, Colin Ingalls, Daniel Krashen, and Max Lieblich,
  \emph{Period-index bounds for arithmetic threefolds}, Invent. Math.
  \textbf{216} (2019), no.~2, 301--335.

\bibitem{ABGV2011}
Asher Auel, Eric Brussel, Skip Garibaldi, and Uzi Vishne, \emph{Open problems
  on central simple algebras}, Transform. Groups \textbf{16} (2011), no.~1,
  219--264.

\bibitem{AuslanderGoldman1960}
Maurice Auslander and Oscar Goldman, \emph{The {B}rauer group of a commutative
  ring}, Trans. Amer. Math. Soc. \textbf{97} (1960), no.~3, 367--409.

\bibitem{BelmansVandenBergh2026}
Pieter Belmans and Michel Van~den Bergh, \emph{Division algebras of degree 5
  are cyclic}, Preprint, arXiv:2612.05994, 2026.

\bibitem{BLR1990}
Siegfried Bosch, Werner L{\"u}tkebohmert, and Michel Raynaud, \emph{N\'eron
  models}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~21,
  Springer-Verlag, Berlin, 1990.

\bibitem{Brussel2014}
Eric Brussel, \emph{Cyclicity in prime degree over a {$p$}-adic curve},
  Preprint, arXiv:1402.0896, 2014.

\bibitem{Brussel2020}
\bysame, \emph{Noncyclic division algebras over fields of {B}rauer dimension
  one}, Adv. Math. \textbf{366} (2020), 107058.

\bibitem{BMT2011}
Eric Brussel, Kelly McKinnie, and Eduardo Tengan, \emph{Indecomposable and
  noncrossed product division algebras over function fields of smooth
  {$p$}-adic curves}, Adv. Math. \textbf{226} (2011), no.~5, 4316--4337.

\bibitem{BMT2016}
\bysame, \emph{Cyclic length in the tame {B}rauer group of the function field
  of a {$p$}-adic curve}, Amer. J. Math. \textbf{138} (2016), no.~2, 251--286.

\bibitem{BrusselTengan2014}
Eric Brussel and Eduardo Tengan, \emph{Tame division algebras of prime period
  over function fields of {$p$}-adic curves}, Israel J. Math. \textbf{201}
  (2014), no.~1, 361--371.

\bibitem{Brussel2001}
Eric~S. Brussel, \emph{Noncrossed products over {$k_{\mathfrak p}(t)$}}, Trans.
  Amer. Math. Soc. \textbf{353} (2001), no.~5, 2115--2129.

\bibitem{Chipchakov2022}
Ivan~D. Chipchakov, \emph{Henselian discrete valued stable fields}, Turkish J.
  Math. \textbf{46} (2022), no.~5, 1735--1748.

\bibitem{GilleSzamuely2017}
Philippe Gille and Tam{\'a}s Szamuely, \emph{Central simple algebras and
  {G}alois cohomology}, second ed., Cambridge Studies in Advanced Mathematics,
  vol. 165, Cambridge University Press, Cambridge, 2017.

\bibitem{Greenberg1966}
Marvin~J. Greenberg, \emph{Rational points in {H}enselian discrete valuation
  rings}, Inst. Hautes \'Etudes Sci. Publ. Math. \textbf{31} (1966), 59--64.

\bibitem{Grothendieck1966}
Alexander Grothendieck, \emph{Le groupe de {B}rauer. {I}. {A}lg\`ebres
  d'{A}zumaya et interpr\'etations diverses}, S\'eminaire {B}ourbaki, {V}ol.~9
  (1964/65--1965/66), Soci\'et\'e Math\'ematique de France, Paris, 1966,
  Exp.~No.~290, pp.~199--219.

\bibitem{GrothendieckBrauerII}
\bysame, \emph{Le groupe de {B}rauer. {II}. {T}h\'eories cohomologiques},
  S\'eminaire {B}ourbaki, {V}ol.~9 (1964/65--1965/66), Soci\'et\'e
  Math\'ematique de France, Paris, 1966, Exp.~No.~297, pp.~287--307.

\bibitem{Haile1989}
Darrell Haile, \emph{A useful proposition for division algebras of small
  degree}, Proc. Amer. Math. Soc. \textbf{106} (1989), no.~2, 317--319.

\bibitem{HH2010}
David Harbater and Julia Hartmann, \emph{Patching over fields}, Israel J. Math.
  \textbf{176} (2010), no.~1, 61--107.

\bibitem{HHK2009}
David Harbater, Julia Hartmann, and Daniel Krashen, \emph{Applications of
  patching to quadratic forms and central simple algebras}, Invent. Math.
  \textbf{178} (2009), no.~2, 231--263.

\bibitem{HHK2014}
\bysame, \emph{Local-global principles for {G}alois cohomology}, Comment. Math.
  Helv. \textbf{89} (2014), no.~1, 215--253.

\bibitem{HHK2015}
\bysame, \emph{Local-global principles for torsors over arithmetic curves},
  Amer. J. Math. \textbf{137} (2015), no.~6, 1559--1612.

\bibitem{HHK2015b}
\bysame, \emph{Refinements to patching and applications to field invariants},
  Int. Math. Res. Not. IMRN (2015), no.~20, 10399--10450.

\bibitem{HKP2021}
David Harbater, Daniel Krashen, and Alena Pirutka, \emph{Local-global
  principles for curves over semi-global fields}, Bull. Lond. Math. Soc.
  \textbf{53} (2021), no.~1, 177--193.

\bibitem{Hu2013}
Yong Hu, \emph{Division algebras and quadratic forms over fraction fields of
  two-dimensional henselian domains}, Algebra Number Theory \textbf{7} (2013),
  no.~8, 1919--1952.

\bibitem{JacobWadsworth1990}
Bill Jacob and Adrian~R. Wadsworth, \emph{Division algebras over {H}enselian
  fields}, J. Algebra \textbf{128} (1990), no.~1, 126--179.

\bibitem{Kato1986}
Kazuya Kato, \emph{A {H}asse principle for two dimensional global fields}, J.
  Reine Angew. Math. \textbf{366} (1986), 142--183, With an appendix by
  Jean-Louis Colliot-Th\'el\`ene.

\bibitem{Kato1989}
\bysame, \emph{Swan conductors for characters of degree one in the imperfect
  residue field case}, Algebraic {$K$}-Theory and Algebraic Number Theory
  ({H}onolulu, {HI}, 1987), Contemp. Math., vol.~83, American Mathematical
  Society, Providence, RI, 1989, pp.~101--131.

\bibitem{Kato1994}
\bysame, \emph{Class field theory, {$\mathcal{D}$}-modules, and ramification on
  higher dimensional schemes. {P}art {I}}, Amer. J. Math. \textbf{116} (1994),
  no.~4, 757--784.

\bibitem{Krashen2016}
Daniel Krashen, \emph{Period and index, symbol lengths, and generic splittings
  in {G}alois cohomology}, Bull. Lond. Math. Soc. \textbf{48} (2016), no.~6,
  985--1000.

\bibitem{Lang1952}
Serge Lang, \emph{On quasi algebraic closure}, Ann. of Math. (2) \textbf{55}
  (1952), no.~2, 373--390.

\bibitem{Lieblich2015}
Max Lieblich, \emph{The period-index problem for fields of transcendence degree
  2}, Ann. of Math. (2) \textbf{182} (2015), no.~2, 391--427.

\bibitem{LPS2014}
Max Lieblich, R.~Parimala, and V.~Suresh, \emph{Colliot-{T}h\'el\`ene's
  conjecture and finiteness of {$u$}-invariants}, Math. Ann. \textbf{360}
  (2014), no.~1--2, 1--22.

\bibitem{Lipman1978}
Joseph Lipman, \emph{Desingularization of two-dimensional schemes}, Ann. of
  Math. (2) \textbf{107} (1978), no.~2, 151--207.

\bibitem{Liu2002}
Qing Liu, \emph{Algebraic geometry and arithmetic curves}, Oxford Graduate
  Texts in Mathematics, vol.~6, Oxford University Press, Oxford, 2002,
  Translated from the French by Reinie Ern\'e.

\bibitem{MammoneTignol1987}
Pascal Mammone and Jean-Pierre Tignol, \emph{Dihedral algebras are cyclic},
  Proc. Amer. Math. Soc. \textbf{101} (1987), no.~2, 217--218.

\bibitem{Matsumura1989}
Hideyuki Matsumura, \emph{Commutative ring theory}, Cambridge Studies in
  Advanced Mathematics, vol.~8, Cambridge University Press, Cambridge, 1989,
  Translated from the Japanese by M. Reid. Paperback edition with corrections.

\bibitem{Mehmeti2019}
Vler\"e Mehmeti, \emph{Patching over {B}erkovich curves and quadratic forms},
  Compos. Math. \textbf{155} (2019), no.~12, 2399--2438.

\bibitem{Merkurjev1983}
A.~S. Merkurjev, \emph{Brauer groups of fields}, Comm. Algebra \textbf{11}
  (1983), no.~22, 2611--2624.

\bibitem{ParimalaSuresh2014}
R.~Parimala and V.~Suresh, \emph{Period-index and {$u$}-invariant questions for
  function fields over complete discretely valued fields}, Invent. Math.
  \textbf{197} (2014), no.~1, 215--235.

\bibitem{Pierce1982}
Richard~S. Pierce, \emph{Associative algebras}, Graduate Texts in Mathematics,
  vol.~88, Springer-Verlag, New York, 1982.

\bibitem{Poonen1993}
Bjorn Poonen, \emph{Maximally complete fields}, Enseign. Math. (2) \textbf{39}
  (1993), no.~1--2, 87--106.

\bibitem{ReddySuresh2013}
B.~Surendranath Reddy and V.~Suresh, \emph{Admissibility of groups over
  function fields of {$p$}-adic curves}, Adv. Math. \textbf{237} (2013),
  316--330.

\bibitem{Roquette1970}
Peter Roquette, \emph{Analytic theory of elliptic functions over local fields},
  Hamburger Mathematische Einzelschriften (N.F.), vol.~1, Vandenhoeck \&
  Ruprecht, G\"ottingen, 1970.

\bibitem{Rost1999}
Markus Rost, \emph{The chain lemma for {K}ummer elements of degree 3}, C. R.
  Acad. Sci. Paris S\'er. I Math. \textbf{328} (1999), no.~3, 185--190.

\bibitem{RowenSaltman1982}
Louis~H. Rowen and David~J. Saltman, \emph{Dihedral algebras are cyclic}, Proc.
  Amer. Math. Soc. \textbf{84} (1982), no.~2, 162--164.

\bibitem{RowenSaltman1992}
\bysame, \emph{Prime to {$p$} extensions of division algebra}, Israel J. Math.
  \textbf{78} (1992), no.~2--3, 197--207.

\bibitem{Saito1986}
Shuji Saito, \emph{Arithmetic on two dimensional local rings}, Invent. Math.
  \textbf{85} (1986), no.~2, 379--414.

\bibitem{Saltman1997}
David~J. Saltman, \emph{Division algebras over {$p$}-adic curves}, J. Ramanujan
  Math. Soc. \textbf{12} (1997), no.~1, 25--47.

\bibitem{Saltman1998}
\bysame, \emph{Correction to: ``{D}ivision algebras over {$p$}-adic curves''},
  J. Ramanujan Math. Soc. \textbf{13} (1998), 125--129.

\bibitem{Saltman1999}
\bysame, \emph{Lectures on division algebras}, CBMS Regional Conference Series
  in Mathematics, vol.~94, American Mathematical Society, Providence, RI, 1999.

\bibitem{Saltman2007}
\bysame, \emph{Cyclic algebras over {$p$}-adic curves}, J. Algebra \textbf{314}
  (2007), no.~2, 817--843.

\bibitem{Saltman2009}
\bysame, \emph{Ramification in bad characteristics}, Abstract of a talk,
  Canadian Mathematical Society Summer Meeting, St.\ John's, June 2009, 2009.

\bibitem{Saltman2021}
\bysame, \emph{Mixed characteristic {A}rtin {S}chreier polynomials}, Preprint,
  arXiv:2104.03433v3, 2021.

\bibitem{Saltman2022}
\bysame, \emph{Mixed characteristic cyclic matters}, Preprint,
  arXiv:2212.03713v1, 2022.

\bibitem{Scholze2012}
Peter Scholze, \emph{Perfectoid spaces}, Publ. Math. Inst. Hautes \'Etudes Sci.
  \textbf{116} (2012), 245--313.

\bibitem{Serre1979}
Jean-Pierre Serre, \emph{Local fields}, Graduate Texts in Mathematics, vol.~67,
  Springer-Verlag, New York, 1979, Translated from the French by Marvin Jay
  Greenberg.

\bibitem{Serre1992}
\bysame, \emph{Lie algebras and {L}ie groups}, second ed., Lecture Notes in
  Mathematics, vol. 1500, Springer-Verlag, Berlin, 1992.

\bibitem{Serre2002}
\bysame, \emph{Galois cohomology}, Springer Monographs in Mathematics,
  Springer-Verlag, Berlin, 2002, Translated from the French by Patrick Ion.
  Corrected second printing of the 1997 English edition.

\bibitem{Suresh2010}
V.~Suresh, \emph{Bounding the symbol length in the {G}alois cohomology of
  function fields of {$p$}-adic curves}, Comment. Math. Helv. \textbf{85}
  (2010), no.~2, 337--346.

\bibitem{Tengan2020}
Eduardo Tengan, \emph{Indecomposability and cyclicity in the {$p$}-primary part
  of the {B}rauer group of a {$p$}-adic curve}, Comm. Algebra \textbf{48}
  (2020), no.~6, 2591--2607.

\bibitem{Tignol1990}
Jean-Pierre Tignol, \emph{Alg\`ebres \`a division et extensions de corps
  sauvagement ramifi\'ees de degr\'e premier}, J. Reine Angew. Math.
  \textbf{404} (1990), 1--38.

\bibitem{Wedderburn1921}
J.~H.~M. Wedderburn, \emph{On division algebras}, Trans. Amer. Math. Soc.
  \textbf{22} (1921), no.~2, 129--135.

\bibitem{Weil1974}
Andr\'e Weil, \emph{Basic number theory}, third ed., Grundlehren der
  Mathematischen Wissenschaften, vol. 144, Springer-Verlag, New York--Berlin,
  1974.

\end{thebibliography}
\end{document}